\documentclass[a4paper,11pt]{article}
\usepackage{jheppub}  % loads amsmath, amssymb, graphicx, natbib, hyperref
\makeatletter\gdef\@fpheader{}\makeatother  % no "Prepared for submission to JHEP" line
\usepackage{amsthm}
\usepackage{enumitem}
\numberwithin{equation}{section}
\newtheorem{Theorem}{Theorem}[section]
\newtheorem{Proposition}[Theorem]{Proposition}
\newtheorem{Lemma}[Theorem]{Lemma}
\newtheorem{Corollary}[Theorem]{Corollary}
\newtheorem{Conjecture}[Theorem]{Conjecture}
\newtheorem{Question}[Theorem]{Question}

\theoremstyle{definition}
\newtheorem{Definition}[Theorem]{Definition}
\newtheorem{Convention}[Theorem]{Convention}
\theoremstyle{remark}
\newtheorem{Remark}[Theorem]{Remark}

\newcommand{\CC}{\mathbb{C}}
\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\RR}{\mathbb{R}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\Stab}{\operatorname{Stab}}
\newcommand{\HH}{\operatorname{HH}}
\newcommand{\Db}{\mathrm{D}^{\mathrm{b}}}
\newcommand{\AX}{\mathcal{A}_X}
\newcommand{\Mukai}{\widetilde{H}(\AX,\ZZ)}
\newcommand{\hb}{\hbar}
\newcommand{\ie}{i.e.}

\newcommand{\PI}{P$_{\mathrm{I}}$}
\providecommand{\QQ}{\mathbb{Q}}

\title{K3 atoms of the cubic fourfold and the BPS structure of the Painlev\'e~I determinant line}
\author{Mark Raugas\note{This paper incorporates and supersedes the author's note
\texttt{arXiv:2603.16639}.}}
\affiliation{Pacific Northwest National Laboratory,\\
1100 Dexter Ave N, Seattle, WA 98109, U.S.A.}
\emailAdd{raugas@pnnl.gov}

\abstract{
The $K3$ Hodge atom of the cubic fourfold $X$, the birational
invariant of
Katzarkov--Kontsevich--Pantev--Yu carried by the rank-$24$
zero-eigenvalue block of quantum multiplication by $c_1(X)$, is
conjectured to be dynamically protected: reading the semiorthogonal
decomposition $\Db(X) = \langle \AX, \mathcal{O}, \mathcal{O}(1),
\mathcal{O}(2)\rangle$ as a selection rule, no stable BPS state should
bind the exceptional sectors to $\AX$. We reduce this conjecture to a
chamber statement for glued stability conditions along the quantum
cohomology path and test it in the two minimal local models of a
two-class interaction. In the uncoupled case, $\PP^1$ and
$\PP^1\times\PP^1$ at resonance, the path leaves the geometric chamber
at a unique finite time given by Bessel functions, after which its
stable spectrum is constant. For $X$ itself
we build glued lifts of the quantum central charge that are split sectorial
past a finite time, along which the decomposition with $\AX$ unrefined is
terminal; earlier
walls remain conjectural, and the blow-ups of $X$ are not treated.
The coupled model is the $A_2$ quiver, whose Riemann--Hilbert problem
is solved by the deformed cubic oscillator and whose tau function is
Painlev\'e~I. For the spectral determinant of the oscillator we prove
all-orders WKB asymptotics on the symmetric slice and on an explicitly defined
region off it, a two-term Stokes formula and a Bohr--Sommerfeld rule
from the $A_2$ $T$-system, a computer-assisted census of its zeros, and
Borel summability in $a^{5/4}/\hb$ in every direction but two, with
Stokes constant $1$ and exact median weight $\tfrac12$ on the Stokes
ray. Many exact statements are formalized in Lean~4.
}

\begin{document}
\maketitle

\section{Introduction}\label{sec:intro}

The rationality problem for the cubic fourfold $X \subset \PP^5$ was
recently resolved for the very general member by Katzarkov,
Kontsevich, Pantev, and Yu \cite{KKPY}, who extract from the Stokes
data of the quantum connection a birational invariant, the $K3$
Hodge atom, supported on the rank-24 zero-eigenvalue block of
quantum multiplication by $c_1(X)$. Section~\ref{sec:atoms} recalls a
physical reading of this invariant: the semiorthogonal decomposition
\[
  \Db(X) = \bigl\langle\, \AX,\; \mathcal{O}_X,\; \mathcal{O}_X(1),\;
  \mathcal{O}_X(2)\,\bigr\rangle
\]
reads as a dynamical selection rule: the full acyclicity of
$\RHom(E, A)$ for exceptional $E$ and $A \in \AX$ suggests that not
merely a net BPS index but any stable tunneling trajectory between the
vacua of birational surgery and the $K3$ sector is forbidden, so that the
atom's spectrum constitutes a protected quantum phase
(Conjecture~\ref{conj:selection-rule}).

However,
the Kontsevich--Soibelman formula \cite{KS} guarantees
invariance of the ordered product of Stokes automorphisms, but does
not by itself prevent wall-crossing from creating binding BPS states
at special loci. So, to prove the above conjecture,
one would need to demonstrate the compatibility of the
semiorthogonal
decomposition with the stability conditions along the paths in
$\Stab(\Db(X))$ that lift the quantum central charges.

Two developments advance this question:

\begin{enumerate}
\item The noncommutative minimal model program of Halpern-Leistner \cite{HL},
with the quasi-convergence formalism of
Halpern-Leistner--Jiang--Robotis \cite{HLJR} and the augmented
stability space of Halpern-Leistner--Robotis \cite{RobAug}, provides
the mechanism by which the quantum differential equation selects paths
in $\Stab$ whose limits encode semiorthogonal decompositions.  That
program has been carried out for blowup surfaces by Karube \cite{Kar}
and extended to Grassmannians, quadrics,
and cubic threefolds and fourfolds by Karube--Robotis--Zuliani
\cite{KRZ}.
\item The stability theory of the Kuznetsov component
is itself well-developed: Bayer--Lahoz--Macr\`i--Stellari \cite{BLMS}
construct stability conditions on $\AX$ with support controlled by the
$A_2$ lattice.  For special $X$, wall-crossing inside $\AX$ acts
birationally on hyperk\"ahler moduli \cite{BLMNPS}, as for K3
surfaces \cite{BM14}; for very general $X$, where
$K_{\mathrm{num}}(\AX) = A_2$ is positive definite, there are no walls
inside $\AX$ at all. For K3 surfaces, counting invariants of
semistable objects are independent of the stability condition in
Bridgeland's distinguished component \cite{Toda}.
\end{enumerate}

In this work,
we consider the locus of glued stability conditions in the sense of
Collins--Polishchuk \cite{CP}, whose phase windows separate, and
examine whether the quantum cohomology path enters the selection
region of the semiorthogonal decomposition \emph{at finite time} or
merely converges to that chamber's boundary in a
limit. Quasi-convergence is an asymptotic condition on
Harder--Narasimhan filtrations and is compatible with either behavior;
but the protection statement of
Conjecture~\ref{conj:selection-rule} is a statement about the
stable spectrum at interior points, and it holds on the selection
region, not on its closure. Equally undetermined by the general theory
is the fate of a degenerate spectral block along the path: whether the
flow can resolve, deform, or couple to the interior of an atom.

The purpose of this paper is to settle these questions in the
smallest models where they arise, to extract from the solutions two structural principles,
to record terminality for the cubic fourfold,
and to analyse the coupled counterpart, the spectral determinant of the cubic oscillator,
where most of the new theorems lie. For the cubic fourfold we treat $X$ itself; its blow-ups, which carry the birational content of the conjecture, remain open.

\subsection*{The models}
For $\PP^1$ we compute the quantum path explicitly
(\S\ref{sec:P1}). Along any ray avoiding the finitely many Stokes
directions (due to quasi-convergence, phase slopes must separate) the
lifted phase gap between the exceptional objects increases strictly,
asymptotically linearly, and the path crosses a single wall at a
unique finite time $t_0$, characterised exactly by Bessel functions
(Lemma~\ref{lem:gap-monotone}). That the path enters the algebraic
chamber is known \cite[\S3.1]{HL}; what we add is the exact entry time
and the binding objects. The wall is the destabilization of the
binding objects: the skyscraper sheaves and the line bundles
$\mathcal{O}(n)$, $n \neq 0, 1$, become strictly semistable with
Jordan--H\"older factors shifts of the two exceptional objects
(Proposition~\ref{prop:P1-entry}). Past $t_0$ the path lies in the
selection region, which we verify is the entire unbounded region beyond the
wall: no new stable object ever forms. Dynamical protection is thus
\emph{realized along the flow}: the binding BPS states exist at
small $t$ and decouple at $t_0$.

For $\PP^1\times\PP^1$ at the resonance $q_1 = q_2$
(\S\ref{sec:product}), the factor-swap symmetry of the mirror forces
the central charges of the two eigenvalue-zero objects to coincide:
the block is exactly phase-locked for all time,
with central charge vanishing on the difference class
$\delta = [\mathcal{O}(1,0)] - [\mathcal{O}(0,1)]$. In particular, no ray can
resolve the block's interior. The lifted path, the Künneth product of
the $\PP^1$ paths, exists for all $t > 0$ and is unique up to an even
shift; this is a
lemma assembled from known results (Lemma~\ref{lem:prod-path}). It
enters the three-block selection region at finite time through a
single wall, at which the central charge degenerates to real rank
one: the two curve-class binding channels, and the skyscrapers, end
simultaneously (a degeneracy inherited from the resonance;
Proposition~\ref{prop:prod-entry}).
The block persists to the limit
as a polynomially massless factor against exponentially separated
exceptional sectors. This is the minimal model of an atom the flow
cannot probe.

\subsection*{Two clocks: Phase and Mass}
Perturbing the resonance, $q_1 = qe^{i\varepsilon}$
(\S\ref{sec:epsilon}), splits the block's eigenvalues by
$\Delta u = 2im\varepsilon + O(\varepsilon^2)$.
The internal separation is governed
by two parameters: a phase clock at rate
$\propto \varepsilon\cos\theta$ and a mass clock at rate
$\propto \varepsilon\sin\theta$, which are complementary projections of the
splitting onto the chosen ray.  The resulting crossover, occurring at
$t_1 \sim \pi/(2m\varepsilon|\cos\theta|)$, is not a wall.
Because the block's factors are orthogonal, there is no
gluing inequality and no binding class: for small $\varepsilon$ the
stable spectrum is constant once the path is past both walls into
which the resonant wall splits, independently of $\varepsilon$.

What changes at $t_1$ is the multi-scale type of the expected limit:
the augmented boundary point acquires a second level and as
$\varepsilon \to 0$ it slides into the deeper three-block region. We
are then led to distinguish two pictures:

\begin{enumerate}
  \item the \emph{chamber layer} (walls, binding morphisms, changes
of stable spectrum at finite time)
\item the \emph{region layer} (scale crossovers, level structure, the classification of limits at infinity)
\end{enumerate}

These layers are disjoint, with all the
$\varepsilon$-dependence residing in the second. Keeping them
separate is, we will argue, the correct organization of the
compatibility problem for the fourfold: the chamber statement
there is a statement in the first layer, while the convergence of
the quantum path is a statement in the second.

\subsection*{Terminality for the cubic fourfold}
The perturbed model clarifies what an analogous deformation
would need to be for the cubic fourfold: a direction, in moduli or in
quantum parameters, splitting the rank-24 zero-eigenvalue block into
sub-blocks the flow could then separate. Both preconditions fail
(\S\ref{sec:cubic}):

\begin{enumerate}
  \item Spectrally, the block's rank is constant over the
twenty-dimensional moduli of smooth cubics.  Small quantum
cohomology is a deformation invariant, so the constancy follows from
the spectrum computation at a single point: there is no $\varepsilon$.
  \item Categorically, a semiorthogonal or admissible refinement of the
block would exhibit a semiorthogonal decomposition of $\AX$; but $\AX$ is a connected
Calabi--Yau category, so its Serre functor $S \cong [2]$ converts any
semiorthogonal pair into an orthogonal one and
$\HH^0(\AX) = \CC$ forbids orthogonal splitting.
\end{enumerate}

The resonant model is
precisely the case $\HH^0 = \CC^2$ in which this argument fails,
which has a finer structure. For the cubic
fourfold the coarse region is therefore \emph{terminal}: for
semiorthogonal and admissible (multi-scale) refinements independently of
the path (Proposition~\ref{prop:terminality}), and for the filtration of \cite[Thm.~2.30]{HLJR}
induced by any quasi-convergent lift of the quantum central charge on a ray $\arg z=\theta$ with $-\tfrac\pi2<\theta<\tfrac{7\pi}6$ whose
limiting decomposition has $\AX$ as a factor, for every smooth cubic fourfold
(Proposition~\ref{prop:fourfold-single-scale}).

The rigidity of the atom over moduli might seem to render the
monodromy clause of the original formulation of the conjecture
(Remark~\ref{rem:original}) vacuous. The models above show instead
that the moduli-rigidity of the atom excludes the spectral splitting by
which the region layer of the models changes
(Remark~\ref{rem:rigidity}).

\subsection*{The coupled counterpart}
The Fano models above are, in a precise sense
(\S\ref{subsec:coupled-uncoupled}), the minimal \emph{uncoupled}
theory: the degenerate block carries vanishing pairing, no binding
morphisms, and Barnes-level Riemann--Hilbert data (compare \cite{BrRH,IK22,ASTT23}). The analytic portion
of the program requires its own test bed, and we develop it in
\S\ref{sec:A2}: the minimal \emph{coupled} two-class structure, the
$A_2$ quiver category, whose Riemann--Hilbert problem is solved by the
monodromy of the deformed cubic oscillator \cite{BrMa} and whose tau
function is Painlev\'e I.

There, the entire dictionary (periods,
saddle trajectories, the pentagon as the Delabaere--Dillinger--Pham
formula, the deformation datum living on the spectral elliptic curve,
the tau function and its zeros) is explicitly computable, and we
formulate a determinant-line program identifying the tau function with
zeta-regularised spectral data of the operator family. This bridge
between the categorical and the spectral side is a program, not a
theorem: we formulate it and test its perturbative consequences, but
do not prove it, and beyond the known correspondence between the zeros
and the poles of tronqu\'ee solutions \cite{Mas,Mas2} we do not
identify the determinant with the Painlev\'e~I tau function.

Much of the structure on the spectral side is anticipated in the
literature. In the ODE/IM correspondence \cite{DT99,BLZ01,DDT07},
spectral determinants of anharmonic oscillators satisfy functional
relations of the $T$-system type used below, and TBA equations; for
the deformed cubic oscillator see \cite{MasY,IMS}. Exact WKB analysis
predicts the Stokes structure \cite{DDP,IN14}, and the Painlev\'e~I
tau function has been studied through exact WKB and topological
recursion \cite{Iwa20}. Isomonodromic tau functions are often Fredholm or
regularised determinants \cite{Pal93,GL18,CGL19}; in the TS/ST correspondence,
spectral determinants of quantised mirror curves are expressed
through topological string and Nekrasov partition functions
\cite{GHM16,BGT17}, which also give Painlev\'e tau functions
\cite{BLMST,GL18}. What we add on the spectral side are theorems, with
effective constants, for the determinant of the deformed cubic
oscillator.

Section~\ref{sec:detline} recalls the quantum periods in closed form through order $\hb^4$ \cite{IMS}, correcting one coefficient,
records the exactness of all perturbative corrections, and examines the
divisor current and the elementary factors. On the symmetric slice $b = 0$ the determinant is then controlled analytically
(Appendix~\ref{app:det-lg}). Its WKB asymptotics holds to all orders
on the positive half-plane of $a^{5/4}$ (Theorem~\ref{thm:det-lg}), and
the expansion is Borel summable in the large parameter $a^{5/4}/\hb$ along the direction $0$ of its Borel plane
(Proposition~\ref{prop:det-borel}). The $A_2$ $T$-system satisfied by the
determinant carries the asymptotics across the wall $\arg a = \tfrac{3\pi}{5}$, which gives the two-term Stokes formula and
the Bohr--Sommerfeld rule for the zeros (Theorem~\ref{thm:det-twoterm}, Corollary~\ref{cor:det-bs}), and, with effective constants, a
computer-assisted census of all the zeros: two families exchanged by a reflection, all simple, in explicit discs
(Theorem~\ref{thm:det-census}). With the $T$-system the Borel transform
continues to the plane cut along two rays, and the expansion is Borel
summable in every other direction; across the Stokes ray $\arg a = \tfrac\pi5$ the lateral sums jump by
$\log(1 + e^{Z(\gamma_+)})$, with Stokes constant $1$, and on the ray
the weight of $e^{Z(\gamma_+)}$ is exactly $\tfrac12$, in the real part
of every truncation and in the median Borel sum (\S\ref{subsec:lg-stokesray}: Theorem~\ref{thm:det-stokes},
Corollary~\ref{cor:sr-median}). On that ray the imaginary part of the
least-term remainder is a positive saw-tooth of order $e^{Z(\gamma_+)}|a|^{-5/8}$, given to all orders by terminants, and
across it the coefficient of $e^{Z(\gamma_+)}$ follows Berry's error
function (\S\ref{subsec:lg-leastterm}: Theorem~\ref{thm:lt-ray}, Corollary~\ref{cor:lt-berry}). Off the slice, the all-orders
asymptotics extend to an explicitly defined
region $\mathcal R$ of the $(a,b)$-plane, defined through the WKB triangulation and containing a conic neighbourhood of every closed
subsector of the slice sector $-\pi < \arg a < \tfrac{3\pi}{5}$, with its description near the
slice valid on an explicit disc in $b\,a^{-3/2}$ (\S\ref{subsec:lg-offslice}: Theorem~\ref{thm:det-lg-b},
Lemma~\ref{lem:det-disc}), and the Borel summability, in strips and on sectors, to every
point with $\Delta \ne 0$ and every admissible phase, with $\hb$ on the universal cover of $\CC^\times$ (for $\hb > 0$ itself, on $\mathcal R$) (Lemma~\ref{lem:det-phase},
Proposition~\ref{prop:det-borel-b}). The elementary-factor constant of the
Sibuya normalisation is $\log 2$ (Proposition~\ref{prop:det-log2}), whence $\zeta_D'(0) = -\log\tfrac{1+\sqrt5}{2}$ for the spectral zeta
function of the zero divisor (Corollary~\ref{cor:det-golden}), using
the zero sectors of \cite[Prop.~3.1]{Nis}; the census recovers the zero-free sector this needs independently of \cite{Nis}. The
$\mu_5$-assembly of Sibuya-normalised determinants is canonically normalised. Numerical studies on the slice
(\S\S\ref{subsec:det-numerics}--\ref{subsec:det-divisor}) confirm these
constants, $\log 2$ to $3.2\times10^{-15}$ on $20 \le a \le 200$ by a computer-assisted bound, measure what lies beyond every
power of $a$, and confirm the Painlev\'e~I dictionary by isomonodromy along a
trajectory, the zeros on the slice being poles of tronqu\'ee Painlev\'e~I solutions. The coupled and uncoupled cases
are the two minimal local models of a two-class interaction (pairing $\pm1$ and $0$), and they
calibrate complementary halves of the program: the chamber dictionary (Fano models) and the analytic dictionary ($A_2$).

\subsection*{Contributions and their status}
Lifted quantum central charge paths on cubic threefolds and fourfolds
were studied by Karube--Robotis--Zuliani \cite{KRZ}. We claim the
following as new; everything else is recalled, with references, in the
body.
\begin{enumerate}
\item A formulation of dynamical protection of the $K3$ atom of a cubic
fourfold as a chamber statement on the selection region of a glued
stability condition (Conjecture~\ref{conj:selection-rule}).
\item An explicit entry criterion (Proposition~\ref{prop:entry-criterion}).
For the cubic fourfold we determine the decomposition induced by the
natural quantum charge, $\mathbb{D}_\theta=\langle\mathcal{O}(-1),\AX,
\mathcal{O},\mathcal{O}(1)\rangle$ on the rays $0<\theta<\pi/6$
(Proposition~\ref{prop:natural-sod}, which uses Gamma conjecture~I,
proved for cubic fourfolds in \cite{GI}), and the limit of that charge
on the atom, which is nondegenerate with the orientation of the
stability conditions of \cite{BLMS} (Lemma~\ref{lem:zero-sector}). On
every smooth cubic fourfold and cubic threefold we construct a
\emph{natural glued path}, a lift of the natural charge that is glued
from the induced decomposition and quasi-convergent for large $t$, by
perturbing the paths of \cite[Thm.~3.15]{HLJR}
(Proposition~\ref{prop:natural-tail}). For a twisted choice of
fundamental solution we obtain a path that is glued from
$\langle\AX,\mathcal{O},\mathcal{O}(1),\mathcal{O}(2)\rangle$ and
quasi-convergent for large $t$, also from \cite[Thm.~3.15]{HLJR},
which, for a suitable choice of the twist, extends back, glued at every
time, to any glued condition whose phases satisfy the inequalities of
Proposition~\ref{prop:twisted-path}(b), and is \emph{geometric} at that
end if the condition is. Along these paths, and the
analogous ones on cubic threefolds, the selection rule holds past a
finite time, after which the explicit inequalities of
Proposition~\ref{prop:entry-criterion} hold (Theorem~\ref{thm:entry}): once the phase of each
exceptional object is separated by more than $2$ from the phases of
its projection to $\AX$, the glued heart is an orthogonal direct sum,
the stable objects are exactly the shifts of the exceptional objects
and the stable objects of $\AX$, the stable spectrum no longer depends
on $t$, and there are no binding objects. The uniformity over the
infinitely many stable objects of $\AX$ comes from the projection
functors (Proposition~\ref{prop:entry-criterion}). The mechanism is
that of \cite[Lemma~3.5, Lemma~3.11 and Prop.~3.14]{HLJR} and is not
new; we apply it
without appeal to quasi-convergence (Remark~\ref{rem:entry-scope}).
For $\widetilde X=X$ and the rays $0<\theta<\pi/6$ this is
Conjecture~\ref{conj:selection-rule}
along the natural glued path (Remark~\ref{rem:original}).
\item In the solvable models: for $\PP^1$, whose path is known to enter
the algebraic chamber \cite[\S3.1]{HL}, the exact entry time and the
binding objects (Lemma~\ref{lem:gap-monotone},
Proposition~\ref{prop:P1-entry}); for $\PP^1\times\PP^1$ at resonance
(cf.\ \cite[Cor.~3.34]{KRZ}), the single degenerate wall of the
phase-locked block along the lifted path of Lemma~\ref{lem:prod-path}
(Proposition~\ref{prop:prod-entry}); and away from resonance, a scale
crossover that is not a wall, leading to the separation of a chamber
layer from a region layer (\S\ref{sec:epsilon}).
\item For cubic threefolds and fourfolds: conjectural wall structures
(Conjectures~\ref{conj:threefold} and~\ref{conj:chamber}); the
observation (Lemma~\ref{lem:centroid}) that on every nondegenerate ray
the Kuznetsov component of a cubic fourfold occupies an interior position, the
nonzero eigenvalues having centroid~$0$, and its consequence that past
the entry time the natural quantum path is neither geometric nor glued
from the Kuznetsov ordering (Proposition~\ref{prop:krz-selection}); a
geometric condition on the cubic threefold glued from
$\mathrm{Ku}(Y)$ and $\langle\mathcal{O},\mathcal{O}(1)\rangle$
(Theorem~\ref{thm:G3}, from a stability criterion for skyscraper
sheaves in glued conditions, Lemma~\ref{lem:glued-geometric}), which
gives Hypothesis~(G$_3$) whenever one inequality between phases holds
(Remark~\ref{rem:G3}); by duality, one with the atom last
(Proposition~\ref{prop:dual-geometric}, unconditional for the
threefold, under Hypothesis~(G$_4$) for the fourfold); and the fact
that the natural decomposition of the fourfold is the Kuznetsov
decomposition with $\mathcal{O}(2)$ moved to the front by the Serre
functor (Proposition~\ref{prop:natural-sod}).
\item For the $A_2$/Painlev\'e~I determinant line: a determinant-line
formulation of the tau--JLO dictionary; the identification of the
first quantum correction of the periods \cite{IMS} with the linear term
of the Bridgeland--Masoero Joyce function and its Poisson form
$\tfrac1{24}\{\log\Delta,\cdot\}$ (Remarks~\ref{rem:det-poisson}
and~\ref{rem:det-joyce}); a correction of the $\hb^4$ coefficient in
\cite[(A.21)]{IMS}; the cancellation of the $a$-linear normalisers in
any $\mu_5$-equivariant assembly; a proof of the WKB asymptotics of
the determinant to all orders on the positive symmetric slice
(Theorem~\ref{thm:det-lg}) and its extension to an explicitly defined
region off the slice, where the WKB triangulation contains the $S_0$--$S_2$
diagonal (its description near the slice valid on the disc of
Lemma~\ref{lem:det-disc}), and Borel summability, in strips and on sectors, at every point with
$\Delta \ne 0$ in the direction of every admissible phase, with $\hb$ on the universal cover of $\CC^\times$ (for $\hb > 0$ itself, on $\mathcal R$)
(\S\ref{subsec:lg-offslice}: Theorem~\ref{thm:det-lg-b},
Lemma~\ref{lem:det-phase}, Proposition~\ref{prop:det-borel-b}), with its consequences for $\zeta_D$ and the
assembly (Proposition~\ref{prop:det-elem}), the elementary-factor
constant $\log 2$ (Proposition~\ref{prop:det-log2}) and
$\zeta_D'(0)=-\log\tfrac{1+\sqrt5}{2}$ (Corollary~\ref{cor:det-golden}),
with the zero sectors of \cite[Prop.~3.1]{Nis} or, independently of
them, with Theorem~\ref{thm:det-census}; the Borel summability of the
expansion in the large parameter $a^{5/4}/\hb$ along the direction $0$
of its Borel plane (Proposition~\ref{prop:det-borel}); the $A_2$
$T$-system of the determinant and from it the first sheet of the Borel
plane and the Stokes jump on the Stokes ray, with Stokes constant $1$ and
median weight exactly $\tfrac12$ there (\S\ref{subsec:lg-stokesray}:
Theorem~\ref{thm:det-stokes}, Corollary~\ref{cor:sr-median}), the
imaginary part of the least-term remainder on that ray, with the
error-function smoothing across it (\S\ref{subsec:lg-leastterm}:
Theorem~\ref{thm:lt-ray}, Corollary~\ref{cor:lt-berry}), the two-term Stokes formula
near and beyond the wall $\arg a = \tfrac{3\pi}{5}$ and the
Bohr--Sommerfeld rule for the zeros, with Maslov constant $\tfrac12$ to
every order (Theorem~\ref{thm:det-twoterm}, Corollary~\ref{cor:det-bs});
and, computer-assisted, the complete census of the zeros on the slice
(Theorem~\ref{thm:det-census}) and the quantum period truncated after
$Z_{16}$, which reproduces $\log D$ on $20 \le a \le 200$ to
$3.2\times10^{-15}$ (\S\ref{subsec:det-numerics}).
\item Numerical checks on the symmetric slice: of the density law of the
zero divisor (refining the sectors of \cite[Prop.~3.1]{Nis}), which
Corollary~\ref{cor:det-bs} and Theorem~\ref{thm:det-census} prove; of the two-term
Stokes formula \eqref{eq:det-twoterm} between the Stokes ray and the
wall, measured against least-term truncation, whose comparison with the
Borel sum is proved only on and near the ray; and a $40$-digit check that the
zeros are poles of tronqu\'ee Painlev\'e~I solutions.
\item Conjecture~\ref{conj:jumps}: the nonperturbative jumps of the
determinant are automorphisms of the Joyce structure.
\end{enumerate}
Statements that need a geometric condition glued from the Kuznetsov
decomposition with exceptional heart generated by shifts of the
exceptional objects are made under Hypothesis~(G$_3$) or~(G$_4$) of
\S\ref{subsec:entry}, which Theorem~\ref{thm:entry} does not use;
their status is given in Remark~\ref{rem:G-status}. The following are
left as future directions (\S\ref{sec:outlook}). The first is what
happens before the entry time: the wall-and-chamber analysis between a
geometric end, granted Hypothesis~(G$_4$), and the sectorial tail,
which is the fourfold analogue of tracking the binding objects on
$\PP^1$ (Conjecture~\ref{conj:chamber}; the threefold version is
Conjecture~\ref{conj:threefold}). The second is Question~\ref{ques:krz},
the question of \cite[\S4.4]{KRZ} for the natural decomposition. The third is Question~\ref{ques:G4}, three
bounds on phases whose positive answer would give (G$_4$).

The analytic study of \S\ref{sec:A2} is carried out here through
its perturbative layer (\S\ref{sec:detline}); on the symmetric slice
the WKB expansion of the determinant is proved to all orders and Borel
summed on the first sheet of its Borel plane, with the Stokes jump,
Stokes constant $1$ and median weight $\tfrac12$ on the Stokes ray and
the least-term remainder there, and off the slice the asymptotics hold
on an explicitly defined region and Borel summability holds at every point
with $\Delta \ne 0$ in the direction of every admissible phase, with $\hb$ on the universal cover of $\CC^\times$ (for $\hb > 0$ itself, on $\mathcal R$) (Appendix~\ref{app:det-lg}). What remains on the
slice is the rest of the resurgent structure (the singularities at
$nt_0$, $n \ge 2$, and the higher sheets); at the wall
$\arg a = \tfrac{3\pi}{5}$ and its images, where
Theorem~\ref{thm:det-twoterm} gives the two-term formula at power rate,
the description at the level of Borel sums; and effective constants, for
none of the following is explicit:
those of the least-term remainder (Remark~\ref{rem:lt-scope}(b)), $\tau_0$ of
Theorem~\ref{thm:det-stokes}, $M_w$ and $\tau_w$ of
Proposition~\ref{prop:det-borel}, the threshold $A'$ of
Corollary~\ref{cor:det-bs}, $k_0$ of Remark~\ref{rem:lt-positivity}
and, off the slice, $V$ and $\varepsilon$ of Theorem~\ref{thm:det-lg-b}
(Lemma~\ref{lem:det-R}(c) gives explicit windows for the radii of
Lemma~\ref{lem:det-disc}). Off the slice there remain the chamber
atlas, the walls and the zeros beyond that region
(Remark~\ref{rem:det-b-scope}). Beyond these lie the
smooth Quillen (spectral-flow and heat-kernel) transfer and the
identification with the JLO cochain. The last two are expected to be a
more substantial effort and are planned for a sequel, whose
nonperturbative target is stated as
Conjecture~\ref{conj:jumps}.

That work is our primary
interest, furthering the connections
between algebraic and analytic approaches for spaces of interest
to physical mathematics.

\subsection*{Formalization}
Many exact statements are machine-checked in Lean~4, on Mathlib
\cite{Mathlib} and on the Tau Ceti library \cite{TauCeti}, whose
slicings, stability conditions and topology on $\Stab$ carry the
stability-condition arguments of \S\ref{sec:cubic}. The Lean source is
public, and the formalization described here is its release 4.0.0, archived \cite{K3AtomsLean}; its results map gives, for each
formal statement, the result it checks and the hypotheses it takes.
Code, certificates and checkers for the numerical and
computer-assisted claims are in the ancillary files; the scripts and certificates are also in
the accompanying repository \cite{K3AtomsLean}. Neither
Mathlib nor Tau Ceti has derived categories of coherent sheaves, semiorthogonal decompositions, concrete stability conditions,
zeta regularisation or Borel summation, so the checks are of three kinds.
\emph{Proved outright:} algebraic identities and elementary arguments,
among them the integer-alignment criterion, the $\PP^1$ class
identities and binding criterion, the critical data, heart shifts,
phase gaps and degenerate set of the solvable models,
Lemma~\ref{lem:centroid}, computations in the quantum rings of the
cubics, the Chern-character computations of
Proposition~\ref{prop:krz-selection}, the pentagon identity
\eqref{eq:pentagon}, Lemma~\ref{lem:apparent} and the flow
\eqref{eq:PIflow}, the period and determinant identities marked in
\S\ref{sec:detline} and Appendix~\ref{app:det} (among them Legendre's
relation and \eqref{eq:app-symp} on explicit cycles for every
$(a,b)$ with $\Delta\neq0$), and Lemmas~\ref{lem:det-ambiguity}
and~\ref{lem:det-tworay}, the latter with the parts of Levin's theory
of completely regular growth it cites \cite{Lev} (the single-ray
theorem, with the indicator on and near the zero ray, and the product
theorem);
Lemma~\ref{lem:gap-monotone} in full, for the actual $K_0$ and $I_0$,
hence the uniqueness and transversality of the crossing that gives the exact
entry time of Proposition~\ref{prop:P1-entry} and, given \eqref{eq:prodZ}, the
wall and gap arithmetic of the single wall at resonance
(Proposition~\ref{prop:prod-entry}, Lemma~\ref{lem:prod-path}), but not the
gluing, the geometricity or the stability statements of these results; the
K\"unneth tables and the strong exceptionality in
Lemma~\ref{lem:ext}, given the cohomology of $\mathcal{O}(n)$ on
$\PP^1$ and the K\"unneth formula; the $O$-bounds of the wall
splitting of Appendix~\ref{app:eps}, given smoothness of $\tau_0$;
the enclosure $0 < \beta = B(\tfrac34,\tfrac32) \le 0.959$; and the
signs $\mathsf a_k > 0$ for $k \le 8$ of Remark~\ref{rem:lt-positivity},
from the exact quantum periods.
\emph{Proved in an abstract model} whose fields are the cited
categorical inputs (the combinatorial core of the arguments, not the
categories themselves): the relations between the
sectoriality notions of \S\ref{sec:conventions},
Lemmas~\ref{lem:CY-indec}, \ref{lem:sectoriality} and~\ref{lem:orth},
Proposition~\ref{prop:entry-criterion}, Theorem~\ref{thm:entry}(3) in
its linear-rate form and Theorem~\ref{thm:entry}(1) given the
dictionary between the entry data and the glued heart, the splitting
argument of Lemma~\ref{lem:prod-extent} and
Proposition~\ref{prop:not-a-wall}, and
Proposition~\ref{prop:krz-selection} with gluedness modelled as a
glued heart whose projections to the factors are exact; and, on Tau
Ceti's stability conditions, with the results cited from
\cite{CP,HLJR,BLMS} as hypotheses, Lemmas~\ref{lem:qc-perturb}
and~\ref{lem:serre-rotation}, Corollaries~\ref{cor:threefold-reduction}
and~\ref{cor:fourfold-reduction} and
Proposition~\ref{prop:natural-tail}, including the continuity of the
$\widetilde{GL}{}^+_2(\RR)$-action used there. Likewise, in a model of
Sibuya's Cauchy data at $x = 0$ whose fields are the value $2e^{3i\pi/10}$ of
the adjacent Wronskian and the reality of $y_0$:
Lemmas~\ref{lem:det-tsystem} and~\ref{lem:det-reflection}, the value
$D(0)$ of \eqref{eq:det-D0}, and, over $(a,b)$, the $T$-system for every
$b$ of Remark~\ref{rem:det-b-scope}; from the $T$-system and the
reflection alone, the identities of Corollary~\ref{cor:sr-median}(a).
\emph{Conditional}, on the leading-order asymptotics in the form $D = e^{F}\,W$
along the positive axis with $|W| = 2$ and
$F - Z_0(\gamma_-) = O(a^{-\eta})$ for some $\eta > 0$, on the value $D(0)$, and on zero data:
\eqref{eq:det-zeta0},
Proposition~\ref{prop:det-log2}, \eqref{eq:det-zeta-real} and
Corollary~\ref{cor:det-golden} with $\kappa_0$ modulo $2\pi i$. That form holds by
Theorem~\ref{thm:det-lg}(i), with $\eta = \tfrac54$. Of its proof
(Appendix~\ref{app:det-lg}), the following are formalized: the
Liouville--Green estimate of Step~3 (Olver's theorem for an integrable
perturbation); the
uniqueness of the recessive solutions, and the scaling and Liouville
transformation of Steps~1 and~2 as identities between the equations;
the Beta value of Step~5; and the estimate of Step~7. The remaining
inputs are not formalized: the strip, its trajectory
and the limits at its ends (Steps~2 and~4), the contour deformation of
Step~5, and Sibuya's asymptotics along the trajectory (Step~6). The zero
data are: $D$ entire of order $\tfrac54 < 2$, its zeros $a = -\lambda$
$\iota$-invariant (Lemma~\ref{lem:det-reflection}), and condition (Z) of
Corollary~\ref{cor:det-golden}, $\arg\lambda < \tfrac{3\pi}{5}$ for
every zero (in the paper it holds by \cite[Prop.~3.1]{Nis} and
Theorem~\ref{thm:det-census}). (Z) excludes zeros on $(0,\infty)$,
which gives the continuous logarithm of $D$ used in Step~6 and, with $D(0) \ne 0$, the continuous
argument on $[0, a_1]$ of criterion (W) below; with the zero-free
region of Theorem~\ref{thm:det-lg}(i) it gives the sector condition
$|\arg\lambda| \le \pi - \delta$, which is thus derived, not assumed.
Everything else these results use is proved from the zero data: the
Hadamard factorisation \eqref{eq:det-kappa}, with $\Delta_\zeta$ the
product \eqref{eq:det-zetanorm} and the stated $\kappa_0$, $\kappa_1$;
the continuation of $\zeta_D$ past $s = 1$ and $s = 0$ and the
reflection \eqref{eq:det-zeta-refl} with principal branches; and, in
place of Voros's canonical expansion, the Mellin dictionary between the
expansion of $\log\Delta_\zeta$ and the values $\zeta_D(0)$,
$\zeta_D(1)$ and $\zeta_D'(0)$. Of the
hypotheses above, only the value $D(0)$ fixes $\zeta_D'(0)$: the
zeta-regularised product over $\lambda_n = (n + \tfrac12)^{4/5}$,
$n \ge 0$, and their images under $\iota$, times a constant of
modulus $2$, satisfies all the others (the leading-order form with its
own coefficient of $a^{5/4}$ in place of that of $Z_0(\gamma_-)$) and has
$\zeta_D'(0) = -\tfrac45\log 2 \ne -\log\frac{1 + \sqrt5}{2}$;
this example is formalized too. The golden ratio therefore enters
through $D(0)$. Criterion (W), which
gives $n = 0$ in Corollary~\ref{cor:det-golden}, is formalized with the
certified enclosure of the argument at $a_1 = 20$ and the bound on $V$
as hypotheses.
Further conditional results: Theorem~\ref{thm:det-twoterm}(i), (ii)
and Corollary~\ref{cor:det-bs}, from
Theorem~\ref{thm:det-lg}(ii) at order $N$, formalized for $N = 1$ from
part (i) as above; Corollary~\ref{cor:sr-median}(b), given
the jump of Theorem~\ref{thm:det-stokes}(iii); one simple zero per
level near the wall, Proposition~\ref{prop:det-zeros-eff} and
Theorem~\ref{thm:det-census}, given the effective bound of
Lemma~\ref{lem:det-lg-eff} and, for $|a| < \rho_0$, the winding-number
certificate; the partial fractions and the real part in
Lemma~\ref{lem:lt-median}, and the truncation window and bounds of
Theorem~\ref{thm:lt-ray}(iv), given (iii); off the slice,
given Theorem~\ref{thm:det-lg-b} as a hypothesis that restricts to the
slice input, the normalisation making $\kappa_0$ independent of $b$;
and the first-order rotation of Lemma~\ref{lem:det-R}(c), given
$Z_0(\gamma_+)$ and its $b$-derivative at $(1, 0)$.

The release also contains the following checks.
\emph{Proved outright:} the linear-algebra steps of Lemma~\ref{lem:simple-asym}, for a
symmetric bilinear form for which $K$ is self-adjoint and $\mu$ skew-adjoint (the
analytic steps are not formalized); the exact parts of Lemma~\ref{lem:Nx-resolution}
(the Euler characteristics of the Koszul strands, the class of $N_x$ and the degree bookkeeping that makes the heart
of Proposition~\ref{prop:fourfold-obstruction} unique); the lattice algebra of the proof of
Lemma~\ref{lem:zero-sector} and of Remark~\ref{rem:coupled-preview}, including the absence of
walls inside $A_2$ for a charge that is an $\RR$-isomorphism; the indicial equation of
Lemma~\ref{lem:zero-sector}(1) (the leading coefficient $(-1)^n27(s-\tfrac13)(s-\tfrac23)$ of
$\mathcal Lx^{-s}$) and the recurrence of the coefficients of $\mathcal I$; the gap on the degenerate rays of
Remark~\ref{rem:stokes-rays}; the statements about charges,
limits and lattices in Lemma~\ref{lem:single-scale} and
Propositions~\ref{prop:fourfold-single-scale} and~\ref{prop:threefold-terminality}, with the
categorical inputs from \cite{HLJR} as hypotheses, and the lattice $K_{\mathrm{num}}(\mathrm{Ku}(Y))$;
the convergence step in the proof of Lemma~\ref{lem:single-scale}; the parity step in the proof
of Lemma~\ref{lem:prod-path}(1) ($I_0(w) = 0$ forces an even gap), which gives $b_j \ne 0$ up to
the wall, and for $t \le t_0^{\max}$ given $g_j < 2$ on $[t_0^{(j)}, t_0^{\max}]$; the choice of
phases after Question~\ref{ques:G4}; the charge and phase arithmetic of
Proposition~\ref{prop:fourfold-obstruction}, given the Chern characters its proof cites;
the exact algebra of the \PI\ dictionary of \S\ref{subsec:det-divisor}, among it the finite
part $-14h$, with the analytic input of \cite{Mas} as hypotheses; the inequalities of
Lemma~\ref{lem:lg-tail} at the certified values; the residual identity of
Lemma~\ref{lem:ev-residual}, exactly, which replaces the computer-algebra derivation; for the coefficients $z_n$ of
Lemma~\ref{lem:det-disc} (defined in the formalization by their closed form), the recurrence, their first two
values and the tail bounds; the window of Lemma~\ref{lem:det-R}(c);
Lemma~\ref{lem:lt-beta}(a) on $\xi > 0$ for every $k$, except the degree bound (the Riccati
coefficients are $s_k = p_kf^{(1-3k)/2}$, with the $p_k$ of its recursion); the reduction of
Lemma~\ref{lem:lt-beta}(c) for every $k$ (the Beta-value sum is $q_k$ times the Beta value
of~(c), with $q_k$ computed in exact rational arithmetic), $q_k > 0$ for $k \le 12$, and the
agreement with the exact periods $\mathsf a_k$ for $k \le 8$; the elementary
parts of Lemma~\ref{lem:det-phase}, including $\pi < A - B < 2\pi$ in~(e) from the connectedness
of $\mathcal M$, given that $A_+ - A_-$ avoids $\pi\ZZ$ there, and of the reduction of
Proposition~\ref{prop:det-borel-b} to the phase $0$, with the trajectory geometry as
hypotheses; and the plane geometry of the covering in the proof of
Proposition~\ref{prop:det-borel-b}(iv), but not the compactness of its bounded part.
\emph{Conditional:} on the contour part of Lemma~\ref{lem:lt-beta}(b) (the substitution
$\xi = -it$, and that the loop periods satisfy the two relations of its proof and shrink onto
$[0, 1]$ for $\lambda, \mu > -1$), the Beta values of Lemma~\ref{lem:lt-beta}(b), whose remaining
step is proved (a function on $(\tfrac12 + \ZZ)^2$ with those two relations that equals
$2\int_0^1t^\lambda(1-t^2)^\mu\,dt$ for $\lambda, \mu \ge -\tfrac12$ is
$B(\tfrac{\lambda+1}2, \mu + 1)$); hence, with $K_{2k}$ the period of $s_{2k}$ as in the proof
of~(c), that $\mathsf a_k$ is the Beta-value sum of~(c) and $\mathsf a_k > 0$ for $k \le 12$;
and, with $x = iu$ in place of $\xi = -it$, the closed form of the $z_n$ of
Lemma~\ref{lem:det-disc}; the harmonic step of Lemma~\ref{lem:det-disc}(a), with the maximum
principle as a hypothesis; given \eqref{eq:det-zeta0}, the decomposition of $\zeta_D$ and the
continuation of $\zeta_{\mathrm{res}}$ to a neighbourhood of $s = 0$, that
$\Re\zeta_{\mathrm{res}}(0) = 0$ and $\zeta_D'(0) = 2\Re\zeta_{\mathrm{res}}'(0) +
\tfrac{2\pi}{5}\Im\zeta_{\mathrm{res}}(0)$; given the large-order bound of
Corollary~\ref{cor:sr-largeorder}, that in Theorem~\ref{thm:lt-ray}(iv), if all $\mathsf a_k$
are positive, no $k < \Lambda/4$ qualifies for large $\Lambda$; Theorem~\ref{thm:det-lg}(ii) at every order $N$, from
the same input as part~(i) with Dunster's theorem \cite[Thm.~1.1]{Dun} and
Lemma~\ref{lem:det-lg-coeff} as hypotheses, hence Theorem~\ref{thm:det-twoterm}(i) and
Corollary~\ref{cor:det-bs}(a) at every order under these hypotheses; and the Borel--Laplace step
of Theorem~\ref{thm:det-stokes}(ii), (iii), for any sector of directions, given a Borel
transform of exponential type on the sector that is summable in one of its directions, which
also gives the passage to every direction in Proposition~\ref{prop:det-borel-b}(iii). Not
formalized: Borel summability, that is, the continuation and the bounds of the Borel
transforms; Proposition~\ref{prop:det-borel}, and Theorem~\ref{thm:det-stokes} and
Proposition~\ref{prop:det-borel-b} beyond the steps above; Lemma~\ref{lem:det-R}(a), (b);
Lemmas~\ref{lem:lt-split} and~\ref{lem:lt-laplace}; Theorem~\ref{thm:lt-ray}(i)--(iii);
Corollary~\ref{cor:lt-berry}; Theorem~\ref{thm:det-lg}(ii) for $N \ge 2$ except in the
conditional form above; Theorem~\ref{thm:det-lg-b}; the analytic parts of the lemmas above; and
the computer-assisted certificates themselves.

\subsection*{Organization}
Section~\ref{sec:atoms} recalls Hodge atoms, the Landau--Ginzburg and
spectral-triple pictures, and the selection-rule conjecture
(Conjecture~\ref{conj:selection-rule}).
Section~\ref{sec:conventions} fixes conventions for quasi-convergent
paths, glued stability conditions, and the saddle-point asymptotics of
quantum central charges, and proves the two sectoriality criteria
(Lemmas~\ref{lem:sectoriality} and~\ref{lem:orth}) and the entry
criterion (Proposition~\ref{prop:entry-criterion}) used throughout.
Section~\ref{sec:P1} treats $\PP^1$; Section~\ref{sec:product} the
resonant $\PP^1\times\PP^1$; Section~\ref{sec:epsilon} the
$\varepsilon$-deformation, the two clocks, and the splitting of the
resonant wall. Section~\ref{sec:cubic} records terminality for the
cubic fourfold, determines its natural decomposition, constructs the
natural glued path (Proposition~\ref{prop:natural-tail}), proves entry and
protection along the glued quantum paths (Theorem~\ref{thm:entry}),
constructs a geometric glued condition on the cubic threefold
(Theorem~\ref{thm:G3}),
and formulates the remaining wall structure
for the cubic threefold and fourfold as
Conjectures~\ref{conj:threefold} and~\ref{conj:chamber}.
Section~\ref{sec:A2} develops the coupled case: the $A_2$ structure,
the deformed cubic oscillator, Painlev\'e I, and the determinant
study.
Section~\ref{sec:detline} continues the determinant
to the perturbative level: the quantum periods in closed form and the
exactness of their corrections, the Poincar\'e--Lelong current of the
zero divisor, the determinant--period dictionary to all orders on
the positive symmetric slice, and the
reduction of the elementary-factor matching to a single constant, each
checked numerically on the symmetric slice, together with the
Painlev\'e~I dictionary along a trajectory and the tronqu\'ee
interpretation of the zeros.
Section~\ref{sec:outlook} orders the next steps of both programs
and states the nonperturbative jump conjecture
(Conjecture~\ref{conj:jumps}).

Appendix~\ref{app:det-lg} proves the asymptotics of the determinant
to all orders (Theorem~\ref{thm:det-lg}), the Mellin lemma used in
\S\ref{sec:detline}, the Borel summability of the expansion in one
direction (Proposition~\ref{prop:det-borel}), from the $T$-system the
two-term formula and the Bohr--Sommerfeld rule for the zeros
(Theorem~\ref{thm:det-twoterm}, Corollary~\ref{cor:det-bs}), the
first sheet of the Borel plane and the Stokes jump on the Stokes ray
(\S\ref{subsec:lg-stokesray}), the least-term remainder on that ray
(\S\ref{subsec:lg-leastterm}), the asymptotics and Borel summability
off the slice (\S\ref{subsec:lg-offslice}), and, with effective
constants, the computer-assisted census of the zeros
(\S\ref{subsec:lg-census}). Appendix~\ref{app:krz-conventions} compares our
conventions with those of \cite{KRZ}.

Readers whose primary interest is the
analytic program can proceed directly to
\S\S\ref{sec:A2}--\ref{sec:detline}, which are self-contained given
the coupled/uncoupled dichotomy of \S\ref{subsec:coupled-uncoupled}.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Hodge atoms and the selection rule}\label{sec:atoms}

This section recalls the setting in which the protection problem
arises and states the conjecture that the rest of the paper addresses.
It is a revised and shortened account of the note \texttt{arXiv:2603.16639},
which the present paper supersedes. The heuristic parts are marked as
such; the precise statements they motivate are those of
\S\S\ref{sec:conventions}--\ref{sec:cubic}.

\subsection{$F$-bundles and atoms}\label{subsec:fbundle}

For a smooth projective variety $X$, the quantum connection is the
meromorphic connection on the trivial bundle with fibre
$H^\bullet(X, \CC)$ over the $z$-line given by
\begin{equation}\label{eq:dubrovin}
  \nabla_{z\partial_z} \;=\; z\,\partial_z \;-\; \frac{1}{z}\,
  \bigl(c_1(X)\,\star\bigr) \;+\; \mu ,
\end{equation}
where $\star$ is the small quantum product and $\mu$ the grading
operator \cite{Dub,Iri09}. Its singularity at $z = \infty$ is regular.
At $z = 0$ it has a pole of order two, and the singularity there is
irregular whenever $c_1(X)\star$ is not nilpotent, as in all the Fano
examples below; for a Calabi--Yau variety $c_1(X) = 0$ and only
regular singularities remain. In the language of noncommutative Hodge
structures \cite{KKP}, the connection \eqref{eq:dubrovin} together
with its variation in the quantum parameters is an \emph{$F$-bundle}.

Near $z = 0$ an $F$-bundle decomposes according to the eigenvalues of
$c_1(X)\star$ \cite{KKPY,HYZZ}, and the decomposition is compatible
with blow-ups: for the blow-up $\widetilde X \to X$ along a smooth
centre $Y$ of codimension $c$, the $F$-bundle of $\widetilde X$ is
identified with the direct sum of that of $X$ and $c - 1$ copies of
that of $Y$ \cite{IriBl,KKPY}. Katzarkov, Kontsevich, Pantev and Yu
define \emph{Hodge atoms} as the pieces of the spectral decomposition,
considered up to those contributed by blow-up centres, show that the
resulting collection is a birational invariant, and deduce the
irrationality of the very general cubic fourfold from the atom carried
by the eigenvalue $0$ \cite{KKPY}. We use only this output: the atom
is an invariant of the $F$-bundle. Nothing in this paper uses, or
asserts, a criterion for rationality in terms of the category $\AX$ or
its Mukai lattice alone.

\subsection{The Kuznetsov component}\label{subsec:kuz-recall}

Let $X \subset \PP^5$ be a smooth cubic fourfold. Its derived category
has the semiorthogonal decomposition \cite{Kuz10}
\begin{equation}\label{eq:kuz-recall}
  \Db(X) \;=\; \bigl\langle\, \AX,\; \mathcal{O}_X,\;
  \mathcal{O}_X(1),\; \mathcal{O}_X(2)\,\bigr\rangle,
\end{equation}
where $\AX = \{ A : \RHom(\mathcal{O}_X(i), A) = 0,\ i = 0, 1, 2\}$,
in the convention, used throughout, that later factors have no
morphisms to earlier ones. The component $\AX$ is a $K3$ category:
its Serre functor is the shift $[2]$, and its Hochschild homology is
that of a $K3$ surface, of total dimension $24$ \cite{Kuz10,KuzCY}.
On the spectral side (\S\ref{sec:cubic}), $c_1(X)\star$ has three
simple nonzero eigenvalues, matching the three exceptional objects,
and the eigenvalue $0$ with multiplicity $24$, matching the Hochschild
homology of $\AX$; the $K3$ atom of \S\ref{subsec:fbundle} is the
summand of the $F$-bundle on this block.

\subsection{Landau--Ginzburg mirrors and Stokes data}\label{subsec:LG}

Let $W \colon Y \to \CC$ be a Landau--Ginzburg mirror of a Fano
variety $X$, with critical values the eigenvalues of $c_1(X)\star$.
Flat sections of \eqref{eq:dubrovin} are oscillatory integrals of
$e^{-W/z}$ (see \eqref{eq:thimble}) over the Lefschetz thimbles
$\Delta_i(\theta)$, the unions of gradient lines of
$\Re(e^{-i\theta}W)$ emanating from the nondegenerate critical points
$p_i$ \cite{Sei}. When the phase $\theta$ crosses the direction
$\arg(u_i - u_j)$ of a pair of critical values, the
thimbles jump by the Picard--Lefschetz formula
\[
  \Delta_i(\theta_+) \;=\; \Delta_i(\theta_-) \;\pm\;
  \langle \Delta_i, \Delta_j\rangle\, \Delta_j(\theta_-),
\]
and the integers $S_{ij} = \langle\Delta_i,\Delta_j\rangle$ are the
Stokes multipliers of \eqref{eq:dubrovin} at $z = 0$. When $\Db(X)$
has a full exceptional collection $(E_i)$ matched to the thimbles,
$S_{ij} = \chi(E_i, E_j)$ (Dubrovin's conjecture; see
\cite{Dub,SS,CDG}). Physically the $p_i$ are the vacua of the
Landau--Ginzburg model, and $S_{ij}$ counts, with sign, the BPS
solitons interpolating between the vacua $i$ and $j$ \cite{CV}; these
are the analogues, for the two-dimensional theory, of the split
attractor flows of \cite{Den}.

For $\PP^1$ the mirror is $W = x + q/x$ on $\CC^\times$, with vacua
$x = \pm\sqrt q$ and one Stokes multiplier,
$S_{12} = \chi(\mathcal{O}, \mathcal{O}(1)) = 2$: two solitons join
the two vacua. This is the model of \S\ref{sec:P1}; the binding
objects found there include the skyscraper sheaves, the cones of the
corresponding morphisms $\mathcal{O} \to \mathcal{O}(1)$.

For the cubic fourfold, the Gram matrix of the Euler pairing in the
order of \eqref{eq:kuz-recall} is
\begin{equation}\label{eq:stokes-block}
  S \;=\; \begin{pmatrix}
    S_{\mathcal{A}} & \chi(\AX, \mathcal{O}) &
      \chi(\AX, \mathcal{O}(1)) & \chi(\AX, \mathcal{O}(2)) \\
    0 & 1 & 6 & 21 \\
    0 & 0 & 1 & 6 \\
    0 & 0 & 0 & 1
  \end{pmatrix},
\end{equation}
where $S_{\mathcal{A}}$ is the Euler pairing on
$K_{\mathrm{num}}(\AX)$, the entries of the first row stand for the
pairings of $K_{\mathrm{num}}(\AX)$ with the classes
$[\mathcal{O}(i)]$, and $6 = h^0(\mathcal{O}_X(1))$,
$21 = h^0(\mathcal{O}_X(2))$. The zeros below the diagonal are the
semiorthogonality conditions. The first row is in general nonzero:
$S$ is block upper-triangular, not block-diagonal. For the cubic the
mirror reading of \eqref{eq:stokes-block} as a Stokes matrix is
heuristic, since the zero-eigenvalue block is not semisimple
(\S\ref{sec:cubic}) and carries no nondegenerate critical points; its
place is taken by the $F$-bundle summand of \S\ref{subsec:fbundle}.

\subsection{The Witten-deformed Dolbeault operator}\label{subsec:DW}

The analytic counterpart of the atom decomposition is a localisation
statement. For a Landau--Ginzburg model $(Y, W)$ with a K\"ahler
metric and a parameter $s > 0$ (the role of $1/|z|$), set
\[
  \bar\partial_W \;=\; \bar\partial + s\,\partial W \wedge
  \quad\text{on } \Omega^{\bullet,\bullet}(Y),
  \qquad
  D_W \;=\; \bar\partial_W + \bar\partial_W^{\,*},
\]
so that \cite{Wit}
\begin{equation}\label{eq:DW2}
  D_W^2 \;=\; \Delta_{\bar\partial} \;+\; s^2\,|\partial W|^2
  \;+\; s\,(\text{Hessian terms}).
\end{equation}
The triple $\bigl(C_c^\infty(Y),\; L^2(Y, \Lambda^{\bullet,\bullet}
T^*Y),\; D_W\bigr)$ is a spectral triple in the sense of Connes
\cite{Con}, at least formally: $Y$ is noncompact, and the summability
properties of $D_W$ are part of the analytic program of
\S\ref{sec:outlook}. As $s \to \infty$ the heat kernel
$\exp(-t D_W^2)$ localises on the critical locus of $W$, by
\eqref{eq:DW2}. The Chern character of the triple is represented by
the JLO cocycle \cite{JLO,GS},
\[
  \tau_W(a_0, \dots, a_n) \;=\; \int_{\Delta_n} \operatorname{Str}
  \Bigl( a_0\, e^{-t_0 D_W^2}\, [D_W, a_1]\, e^{-t_1 D_W^2} \cdots
  [D_W, a_n]\, e^{-t_n D_W^2} \Bigr)\, dt ,
\]
and we expect, but do not prove, that as $s \to \infty$ it splits
into local contributions, one for each component of the critical
locus: an analytic counterpart of the decomposition into atoms. In
the B-model the index computed by the JLO character is the partition
function of a D-brane sector; this is the reading referred to in
\S\ref{sec:A2}.

For $\PP^1$, $Y = \CC^\times$ and the localisation potential
$s^2|\partial W|^2 = s^2\,|1 - q/x^2|^2$ vanishes exactly at
$x = \pm\sqrt q$: two wells, matched to $\mathcal{O}$ and
$\mathcal{O}(1)$ as in Convention~\ref{conv:P1}. For the cubic
fourfold one expects three nondegenerate wells and a degenerate locus
carrying the rank-$24$ block. The operator
family for which the determinant side of this picture is carried out
in the present paper is the one-dimensional oscillator of
\S\S\ref{sec:A2}--\ref{sec:detline}.

\subsection{The selection rule}\label{subsec:selection}

Let $\pi \colon \widetilde X \to X$ be the blow-up of a cubic
fourfold at a point, with exceptional divisor
$j \colon E \cong \PP^3 \hookrightarrow \widetilde X$. By Orlov's
formula \cite{Orl} (see Figure~\ref{fig:ext-quiver}),
\begin{equation}\label{eq:orlov}
  \Db(\widetilde X) \;=\; \bigl\langle\, \pi^*\AX,\;
  \pi^*\mathcal{O}_X,\; \pi^*\mathcal{O}_X(1),\;
  \pi^*\mathcal{O}_X(2),\; E_1,\; E_2,\; E_3 \,\bigr\rangle,
  \qquad E_k = j_*\mathcal{O}_E(k-1),
\end{equation}
so that
\begin{equation}\label{eq:full-vanishing}
  \RHom(E_k,\, \pi^*A) \;=\; 0 \qquad
  \text{for all } A \in \AX,\; k \in \{1, 2, 3\}.
\end{equation}
Every group $\Ext^i(E_k, \pi^*A)$ vanishes, which is strictly stronger
than the vanishing of the Euler characteristic.

\begin{figure}[ht]
\centering
\includegraphics[width=\textwidth]{ext-quiver.pdf}
\caption{Ext-quiver of the cubic fourfold under blow-up at a point.
Solid arrows denote nonzero $\operatorname{Ext}^\bullet$ groups, with
numerical labels $\dim\Hom$ on the arrows between the $\mathcal{O}(i)$; dashed arrows indicate the vanishing
$\RHom$ forced by semiorthogonality. The blow-up appends $E_1, E_2,
E_3$ to the right of the decomposition \eqref{eq:orlov}, and the $K3$
block $S_{\mathcal{A}}$ of \eqref{eq:stokes-block} is unchanged.}
\label{fig:ext-quiver}
\end{figure}

Heuristically, each exceptional object is an isolated vacuum of the
mirror, the objects of $\AX$ are states of the degenerate block, and a
tunnelling process from a blow-up vacuum to a $K3$ state is mediated
by BPS solitons, with semiclassical amplitude
\[
  T_{E \to A} \;\sim\; \sum_\gamma \Omega(\gamma)\,
  e^{-s\,|Z_\gamma|},
\]
the sum running over the BPS charges interpolating between the two
sectors. The net count is $\chi(\RHom(E_k, \pi^*A))$. Its vanishing
alone would permit cancellations between states of opposite parity;
the full acyclicity \eqref{eq:full-vanishing} suggests that no BPS
trajectory connects the blow-up vacua to the $K3$ sector at all. In
this reading the semiorthogonal decomposition acts as a selection
rule.

The heuristic has two gaps. First, semiorthogonality constrains one
direction only: in the other,
$\RHom(\pi^*A, E_k) \cong (A|_p)^\vee \otimes
H^\bullet(\PP^3, \mathcal{O}(k-1))$, with $A|_p$ the derived fibre at
the centre $p$, and this is nonzero in general. Second, the vanishing
of morphism spaces is a statement about the category, not about
stability: the Kontsevich--Soibelman formula \cite{KS} preserves the
ordered product of Stokes automorphisms but does not prevent stable
objects mixing the two sectors from appearing at special loci. The
selection rule formulated in terms of Bridgeland stability addresses
both gaps, and closes them where it is proved. A stable object whose class mixes the sectors
is a binding object in the sense of \S\ref{subsec:glued}; the
selection rule is the absence of binding objects, that is,
sectoriality (Definition~\ref{def:sectorial}), which is symmetric in
the two directions; and it holds on the selection region of the
decomposition (Lemmas~\ref{lem:sectoriality} and~\ref{lem:orth}).
The nonvanishing morphisms of the reverse direction either produce
extensions with the higher-phase object as subobject, which are never
stable there (Lemma~\ref{lem:P1-extent}), or leave the heart
altogether once the shifts of the exceptional objects pass the
amplitude of the morphism complexes
(Proposition~\ref{prop:entry-criterion}).

\begin{Conjecture}[Selection rule]\label{conj:selection-rule}
Let $X$ be a smooth cubic fourfold and
$\pi \colon \widetilde X \to X$ a composition of blow-ups along
smooth centres, with the semiorthogonal decomposition
\[
  \Db(\widetilde X) \;=\; \bigl\langle\, \pi^*\AX,\;
  \mathcal{B}_1,\; \dots,\; \mathcal{B}_m \,\bigr\rangle
\]
obtained from \eqref{eq:kuz-recall} by Orlov's formula, each
$\mathcal{B}_i$ being generated by an exceptional object or
equivalent to the derived category of a blow-up centre. Let
$(\sigma_t)$ be a quasi-convergent path in
$\Stab(\Db(\widetilde X))$ lifting the quantum central charges of
$\widetilde X$, at a fixed complexified K\"ahler class, along a generic
ray, whose limiting decomposition is
a mutation of this one. Then there is $t_0 < \infty$ such that
$\sigma_t$ is sectorial for the limiting decomposition
(Definition~\ref{def:sectorial}) for all $t > t_0$. In particular,
past $t_0$ there are no binding objects: no stable BPS state binds
the $K3$ component to the sectors created by birational surgery, in
either direction.
\end{Conjecture}

\begin{Remark}[Relation to the original formulation]
\label{rem:original}
The conjecture was first stated, in three clauses, as Conjecture~8.1
of the note \texttt{arXiv:2603.16639}.

\emph{Clause} (i) asserted the vanishing of the tunnelling amplitude
$T_{E_k \to A}$ as a consequence of \eqref{eq:full-vanishing}.
Conjecture~\ref{conj:selection-rule} is this clause, made precise and
strengthened to both directions.

\emph{Clause} (ii) asserted that monodromy over the moduli of $X$
preserves a ``block-diagonal'' form of the Stokes matrix. As
\eqref{eq:stokes-block} shows, the correct structure is block
upper-triangular, and the content of the clause is the constancy of
the $K3$ block. That is now Proposition~\ref{prop:terminality}(1);
its relation to protection is Remark~\ref{rem:rigidity}.

\emph{Clause} (iii) asserted the invariance of the spectral data of
the atom under birational modification. For the atom itself this is
the theorem of \cite{KKPY}; for the category it is the full
faithfulness of $\pi^*$ on $\AX$; and along the paths of
Theorem~\ref{thm:entry}, past $t_0$, the stable spectrum of $\AX$ is
constant and the semistable objects with class in
$K_{\mathrm{num}}(\AX)$, hence their moduli, are those of $\tau_0$
(Theorem~\ref{thm:entry}(2), Remark~\ref{rem:entry-moduli}), since
$\tau_t$ stays in one $\widetilde{GL}{}^+_2(\RR)$-orbit.

For $\widetilde X = X$ and the rays $0<\theta<\pi/6$ the conjecture
holds along the natural glued path of
Proposition~\ref{prop:natural-tail}: it lifts the quantum central
charge, it is quasi-convergent with limiting decomposition
$\mathbb{D}_\theta$, which is \eqref{eq:kuz-recall} with
$\mathcal{O}(2)$ moved to the front by the Serre functor, and it is
split sectorial for $\mathbb{D}_\theta$ past a finite time
(Theorem~\ref{thm:entry}). Since a lift is fixed by any one of its points
(\S\ref{subsec:paths}), this path is the only lift of the quantum
central charge through any one of its points. The twisted path
of Proposition~\ref{prop:twisted-path} is also quasi-convergent and
eventually split sectorial, but it lifts the twisted charge
$Z_{z_t}\circ A$, not the quantum central charge, so it illustrates the
mechanism rather than the conjecture as stated. The wall structure
before entry is Conjecture~\ref{conj:chamber}. For genuine blow-ups of the cubic
fourfold the paths in question have not, to our knowledge, been
constructed, and we do not address that case.
\end{Remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Conventions and preliminaries}\label{sec:conventions}

Let $X$ denote a smooth projective Fano variety over $\CC$
with bounded derived category $\Db(X)$, and $\Stab(\Db(X))$ the space
of full numerical Bridgeland stability conditions \cite{Bri07}.

For
$\sigma = (Z,\mathcal{P})$ we write $\varphi_\sigma(E) \in \RR$ for
the (lifted) phase of a $\sigma$-semistable object $E$, so that
$Z(E) \in \RR_{>0}\, e^{i\pi\varphi_\sigma(E)}$ and
$\varphi_\sigma(E[1]) = \varphi_\sigma(E) + 1$. This section fixes
the vocabulary; readers familiar with \cite{Bri07,Mac07,HLJR} can
proceed to \S\ref{subsec:paths}.

\subsection{Hearts, stability conditions, and quasi-convergence}
\label{subsec:background}

A \emph{heart} (of a bounded t-structure) in a triangulated category
$\mathcal{D}$ is a full additive subcategory
$\mathcal{A} \subset \mathcal{D}$ such that
$\Hom(A, A'[k]) = 0$ for all $A, A' \in \mathcal{A}$ and $k < 0$,
and such that every object of $\mathcal{D}$ admits a finite
filtration by exact triangles whose graded pieces are shifts
$A_i[k_i]$ with $A_i \in \mathcal{A}$ and
$k_1 > \cdots > k_r$. A heart is an abelian category, with short
exact sequences the triangles of $\mathcal{D}$ having all three
vertices in $\mathcal{A}$; the standard example is
$\operatorname{Coh}(X) \subset \Db(X)$. For objects
$S_1, \dots, S_r$ we write
$\langle S_1, \dots, S_r\rangle_{\mathrm{ext}}$ for their extension
closure, the smallest full subcategory containing the $S_i$ and
closed under extensions.

A \emph{stability condition} $\sigma = (Z, \mathcal{P})$ on
$\mathcal{D}$ \cite{Bri07} consists of a group homomorphism $Z$, where
$Z \colon K_{\mathrm{num}}(\mathcal{D}) \to \CC$ (the
\emph{central charge}) and a \emph{slicing}: full additive
subcategories $\mathcal{P}(\varphi) \subset \mathcal{D}$ for
$\varphi \in \RR$, satisfying
$\mathcal{P}(\varphi + 1) = \mathcal{P}(\varphi)[1]$,
$\Hom(\mathcal{P}(\varphi_1), \mathcal{P}(\varphi_2)) = 0$ for
$\varphi_1 > \varphi_2$, the compatibility
$Z(E) \in \RR_{>0}\, e^{i\pi\varphi}$ for
$0 \neq E \in \mathcal{P}(\varphi)$, and the requirement that
every object have a finite Harder--Narasimhan (HN) filtration with
graded pieces in $\mathcal{P}(\varphi_1), \dots,
\mathcal{P}(\varphi_r)$, $\varphi_1 > \cdots > \varphi_r$.
Objects of $\mathcal{P}(\varphi)$ are the \emph{semistables} of
phase $\varphi$; the simple objects of the (quasi-abelian) category
$\mathcal{P}(\varphi)$ are the \emph{stables}, and every
semistable has a Jordan--H\"older (JH) filtration by stables of the
same phase.

The subcategory
$\mathcal{A} = \mathcal{P}((0,1])$ is a heart, and conversely a
pair $(Z, \mathcal{A})$ with the HN property determines $\sigma$;
crossing a wall of the chamber structure replaces $\mathcal{A}$ by a
tilt at a torsion pair \cite{HRS}. All stability conditions in this
paper satisfy the \emph{support property}: for a fixed norm
$\lVert\cdot\rVert$ on
$K_{\mathrm{num}} \otimes \RR$ there is $c > 0$ with
$|Z(E)| \geq c\,\lVert E \rVert$ for all semistable $E$; this
guarantees a locally finite wall-and-chamber structure and the
deformation theory of \cite{Bri07}. The universal cover
$\widetilde{GL}{}^+_2(\RR)$ of orientation-preserving linear maps
acts on $\Stab(\mathcal{D})$ by post-composition on $Z$ together
with the corresponding relabeling of the slicing; the action
preserves the set of semistable objects. A stability condition on
$\Db(X)$ is \emph{geometric} if all skyscraper sheaves
$\mathcal{O}_x$ are stable of one common phase.

An exceptional collection $E_1, \dots, E_n$
($\RHom(E_i, E_i) = \CC$, $\RHom(E_j, E_i) = 0$ for $j > i$) is
\emph{Ext-exceptional} if moreover
$\Hom^{\leq 0}(E_i, E_j) = 0$ for $i < j$; by Macr\`i
\cite{Mac07}, the extension closure of a full Ext-exceptional
collection is a finite-length heart with simple objects the $E_i$ (for
a collection that is not full, a heart of the subcategory it
generates). Since a
strong collection has all forward morphisms in degree zero, its
shifts $E_1[a_1], \dots, E_n[a_n]$ form an Ext-exceptional
collection exactly when $a_i - a_j \geq 1$ for every $i < j$ with
$\Hom(E_i, E_j) \neq 0$; this bookkeeping is the source of the
``gap $> 1$'' inequalities appearing throughout the paper
(Appendix~\ref{app:entry}).

Finally, a path $\sigma_t$ in $\Stab(\mathcal{D})$ is
\emph{quasi-convergent} \cite{HLJR} if, qualitatively: every
nonzero object acquires an eventual HN filtration, stable for large
$t$, whose graded pieces have well-defined asymptotic phase slopes
and controlled relative masses; grouping the pieces of each
filtration by slope then assembles, over all objects, into a
semiorthogonal decomposition of $\mathcal{D}$
\emph{induced} by the path. We use only these qualitative features
and refer to \cite{HLJR} for the precise definition.

\subsection{Quantum central charge paths}\label{subsec:paths}
Let $W \colon (\CC^\times)^n \to \CC$ be the Hori--Vafa mirror
superpotential of a toric $X$ and let $u_1,\dots,u_r$ denote its
critical values, which are the eigenvalues of quantum multiplication
$c_1(X)\star$ on $QH^\bullet(X)$. For the cubics, which are not toric,
we work with the eigenvalues of $c_1(X)\star$ and the
$\widehat\Gamma$-integral form of the central charge directly
(\S\ref{sec:cubic}). For a class $\gamma \in K_0(X)$
with associated integration cycle $\Gamma_\gamma$ we consider the
central charge
\begin{equation}\label{eq:thimble}
  Z_z(\gamma) \;=\; \int_{\Gamma_\gamma} e^{-W/z}\,
  \frac{dx_1}{x_1}\wedge\cdots\wedge\frac{dx_n}{x_n},
\end{equation}
restricted to the ray
\begin{equation}\label{eq:ray}
  z = e^{i\theta}/t, \qquad t \to +\infty,
\end{equation}
for a fixed angle $\theta$. When $\Gamma_\gamma$ is the Lefschetz
thimble through a nondegenerate critical point $p$ with critical
value $u$, the stationary phase expansion in logarithmic
coordinates gives
\begin{equation}\label{eq:saddle}
  Z_t(\gamma) \;\sim\; (2\pi z)^{n/2}\,
  \bigl(\det \operatorname{Hess}_{\log} W(p)\bigr)^{-1/2}\,
  e^{-u t e^{-i\theta}}\,\bigl(1 + O(1/t)\bigr),
\end{equation}
where $\operatorname{Hess}_{\log}$ denotes the Hessian in the
coordinates $\log x_i$, in which the holomorphic volume form of the
torus is translation-invariant. Two asymptotic invariants are used
constantly:
\begin{align}
  \log|Z_t(\gamma)| &= -t\,\mathrm{Re}\!\left(u e^{-i\theta}\right)
    + O(\log t)
    &&\text{(\emph{mass rate})},\label{eq:massrate}\\
  \pi\,\varphi_t(\gamma) &= -t\,\mathrm{Im}\!\left(u e^{-i\theta}\right)
    + O(1)
    &&\text{(\emph{phase slope})}.\label{eq:phaseslope}
\end{align}
The matching of thimbles to objects is fixed by the
$\widehat{\Gamma}$-integral structure of Iritani \cite{Iri09}; we
record the convention we use in each example, noting that the residual
ambiguity (a simultaneous relabeling) is absorbed into the choice of
ray. A path of central charges has at most one continuous lift to
$\Stab(\Db(X))$ through a given point, since $Z$ is a local homeomorphism \cite[Thm.~1.2]{Bri07} and
$\Stab(\Db(X))$ is Hausdorff, so a lift
is fixed by any one of its points. Lifts quasi-convergent in the sense of
\cite{HLJR} exist in the examples we treat: for $\PP^1$ along the
whole ray \cite[Prop.~25, \S3.1]{HL}; for $\PP^1\times\PP^1$ along the
whole ray, geometric for small $t$ and glued for large $t$
(Lemma~\ref{lem:prod-path}, assembled from known results; the
large-$t$ end is the path of \cite[Lemma~3.28]{KRZ}); for the cubic
fourfold, for large $t$, Proposition~\ref{prop:natural-tail} (lifting
the quantum central charge) and Proposition~\ref{prop:twisted-path}(a)
(lifting a twisted charge). Our purpose is to locate
these paths relative to the chamber structure of $\Stab$, which is
finer information than quasi-convergence.

\subsection{Glued chambers, sectoriality, binding objects}
\label{subsec:glued}
Given a semiorthogonal decomposition
$\Db(X) = \langle \mathcal{D}_1,\dots,\mathcal{D}_\ell\rangle$ and
stability conditions $\sigma_i$ on the factors (our convention is
$\Hom(\mathcal{D}_j, \mathcal{D}_i) = 0$ for $j > i$), Collins--Polishchuk
\cite[Thm.~3.6]{CP} construct, under the vanishing
$\Hom^{\leq 0}(\mathcal{A}_i,\mathcal{A}_j) = 0$ for $i<j$ between
the hearts and the vanishing
$\Hom^{\leq 0}(\mathcal{P}_i(a,a+1],\mathcal{P}_j(a,a+1]) = 0$ for
$i<j$ and some $a\in(0,1)$, a glued (reasonable) stability condition with heart
the extension closure $\langle \mathcal{A}_1,\dots,\mathcal{A}_\ell\rangle$
and central charge $\bigoplus_i Z_i$; it has the support property
when moreover $\Hom^{\leq 1}(\mathcal{A}_i,\mathcal{A}_j) = 0$ for
$i<j$ \cite[Thm.~3.6]{HLJR}. We call the locus of stability
conditions arising this way (and their
$\widetilde{GL}^+_2(\RR)$-translates) the \emph{glued region} of the
decomposition.
When the factors involved are generated by an exceptional
collection, the glued hearts are the Ext-exceptional hearts of
Macr\`i \cite{Mac07}.

In contrast, the \emph{selection region} of the decomposition is the
sublocus of the glued region on which the factors are separated, in
one of two senses made precise below: either the phase windows of the
factors are separated in the order of the decomposition in some heart
$\mathcal{P}(\psi,\psi+1]$ of $\sigma$, equivalently after a rotation
(the hypothesis of Lemma~\ref{lem:sectoriality}), or the hearts of the
factors admit no extensions between them (the hypothesis of
Lemma~\ref{lem:orth}). The first is the condition relevant for
factors with few phases, such as exceptional objects; the second is
the one available for a factor, such as $\AX$, whose phases are
dense. We call it the selection region
because the dynamical selection rule of
Conjecture~\ref{conj:selection-rule} holds
there by construction: sectoriality
(Definition~\ref{def:sectorial} below) is exactly the absence of
stable BPS trajectories between sectors.

We take care to avoid the word
``chamber'': in the models of
\S\S\ref{sec:P1}--\ref{sec:epsilon} the selection region is a
single chamber of the stable-spectrum wall-and-chamber structure,
but for a special cubic fourfold, with
$K_{\mathrm{num}}(\AX) \supsetneq A_2$, it is subdivided by the internal
walls of the Kuznetsov factor \cite{BLMNPS}, cf.\ \cite{BM14}, across which
stability inside $\AX$ changes while sectoriality persists. The distinction between
the two loci is important to keep in view: the glued region is strictly
larger than the selection region and can contain \emph{geometric}
stability conditions, with interleaved phase windows (on $\PP^1$, for
instance). For cubic threefolds and fourfolds, Hypotheses (G$_3$)
and (G$_4$) of \S\ref{subsec:entry} assert geometric conditions in the
glued region of the Kuznetsov decomposition whose exceptional heart is
generated by shifts of the exceptional objects; for the threefold,
Theorem~\ref{thm:G3} gives, unconditionally, a geometric condition in the glued region of a
two-block coarsening, with an exceptional heart of another kind (Remark~\ref{rem:G3}).

\begin{Definition}\label{def:sectorial}
A stability condition $\sigma$ on $\Db(X)$ is \emph{sectorial} for a
semiorthogonal decomposition
$\langle\mathcal{D}_1,\dots,\mathcal{D}_\ell\rangle$ if every
$\sigma$-stable object lies in some $\mathcal{D}_i$ up to shift. It is
\emph{split sectorial} if moreover every $\sigma$-semistable object is a
direct sum of $\sigma$-semistable objects each lying in a single
$\mathcal{D}_i$ up to shift.
\end{Definition}

Semistable objects of mixed class cannot be excluded: whenever stables
from two factors have phases differing by an integer, their (shifted)
direct sum is semistable, since shifts move phases by integers.
($E_1[j] \oplus E_2[k]$, with $E_1, E_2$ stable, is semistable for some
$j, k \in \ZZ$ if and only if $\varphi(E_2) - \varphi(E_1) \in \ZZ$.) Split sectoriality says
these are the only ones. The two definitions, the implication from
split sectoriality to sectoriality, the integer-alignment criterion
just stated, and the failure, as soon as two factors carry stables
whose phases differ by an integer, of the stronger condition that all
Jordan--H\"older factors of a semistable object lie in one factor, are
machine-checked in an abstract model (\S\ref{sec:intro}).
We say an object $E$
is a \emph{binding object} for the decomposition (relative to
$\sigma$) if $E$ is $\sigma$-stable and its class $[E]$ is not
supported on a single factor of
$K_0(\mathcal{D}_1)\oplus\cdots\oplus K_0(\mathcal{D}_\ell)$. Binding
objects are exactly the stable BPS states connecting sectors: a
sectorial $\sigma$ admits no such object.

\subsection{The Sectoriality Lemma}\label{subsec:sectoriality}
We examine the mechanism by which
phase separation forces sectoriality and apply that analysis to both $\PP^1$
(\S\ref{sec:P1}) and the product
(\S\S\ref{sec:product}--\ref{sec:epsilon}).  Then,
for the cubic fourfold (\S\ref{sec:cubic}), where the phases of the
Kuznetsov factor are dense, phase separation is replaced by the
orthogonality of Lemma~\ref{lem:orth}.

In a semiorthogonal decomposition, every object carries a functorial
filtration whose subobject side is built from the \emph{later}
factors: iterating the projection triangles, $E$ admits a filtration
in which the $\mathcal{D}_\ell$-component appears as a sub, the
$\mathcal{D}_1$-component as a quotient; in a glued heart this
filtration is by subobjects.

\begin{Lemma}[Sectoriality Lemma]\label{lem:sectoriality}
Let $\sigma$ be a stability condition in the glued region of
$\langle \mathcal{D}_1, \dots, \mathcal{D}_\ell\rangle$, glued from
$\sigma_i$ on the factors, and suppose the phase windows are separated
in the order of the decomposition in some heart of $\sigma$: for some
$\psi\in\RR$ with $\mathcal{A}=\mathcal{P}(\psi,\psi+1]$ a glued heart,
writing $W_i \subseteq (\psi,\psi+1]$ for the set of phases of
$\sigma_i$-semistable objects in $\mathcal{A}$, assume
\[
  \sup W_i \;<\; \inf W_j \qquad \text{for all } i < j
\]
(\ie\ $\sigma$ lies in the selection region).
Then $\sigma$ is split sectorial (Definition~\ref{def:sectorial}): every
$\sigma$-stable object lies in a single $\mathcal{D}_i$ up to shift,
every $\sigma$-semistable object is an iterated extension of
$\sigma_i$-semistables of a single $i$ and equal phase, and $\sigma$
admits no binding objects.
\end{Lemma}

\begin{proof}
Let $E \in \mathcal{A}$ be $\sigma$-stable with components in at
least two factors, and let $j$ be maximal with
$\mathrm{pr}_j E \neq 0$. The decomposition filtration exhibits a
nonzero subobject $S \subseteq E$ in $\mathcal{A}$ with
$S \in \mathcal{A}_j$ and $E/S$ built from
$\mathcal{A}_1, \dots, \mathcal{A}_{j-1}$. The maximal-phase
Harder--Narasimhan factor of $S$ with respect to $\sigma_j$ furnishes
a subobject $S' \subseteq E$ with $\varphi(S') \geq \inf W_j$. On the
other hand $Z(E/S)$ is a positive combination of the central charges
of the $\sigma_i$-Harder--Narasimhan factors of its components, $i<j$,
whose phases lie in $W_1 \cup \dots \cup W_{j-1}$, hence below
$\inf W_j$ by hypothesis; thus $\varphi(E/S) < \inf W_j$, and since $E/S \neq 0$ is a
quotient of the stable object $E$,
$\varphi(E) < \varphi(E/S) < \inf W_j \leq \varphi(S')$, contradicting
stability. Thus every stable object lies in a single factor; the
statements for semistables and their Jordan--H\"older factors follow
since a semistable object's factors are stable of equal phase, and
phases from distinct windows differ; so every semistable object lies in
a single $\mathcal{D}_i$ up to shift, and $\sigma$ is split sectorial. Absence of binding objects is
immediate.
\end{proof}

\begin{Remark}\label{rem:lemma-scope}
Two features deserve emphasis. First, the hypothesis of
Lemma~\ref{lem:sectoriality} restricts the factors. Since every
window $W_i$ lies in $(\psi,\psi+1]$, it fails as soon as the phases
of some factor are dense. This is the case for the Kuznetsov
component of a cubic fourfold, where every Mukai vector $v$ with
$v^2 \geq -2$ is the class of a semistable object \cite{BLMNPS}. The
lemma is the right tool for exceptional factors, and it is the one
used in \S\S\ref{sec:P1}--\ref{sec:epsilon}; for a factor with dense
phases the right condition is the one of Lemma~\ref{lem:orth} below.
Second, the lemma is a statement \emph{on} the selection region; the
complementary assertions in \S\S\ref{sec:P1}--\ref{sec:product} (that
the selection region exhausts the entire region beyond the entry
wall, so that the path never exits) use the specific vanishing of the
reverse-direction extension groups and are proved there.
\end{Remark}

\begin{Lemma}[Orthogonal gluing]\label{lem:orth}
Let $\sigma = (Z, \mathcal{A})$ be a stability condition in the glued
region of $\langle \mathcal{D}_1, \dots, \mathcal{D}_\ell\rangle$,
glued from $\sigma_i = (Z_i, \mathcal{A}_i)$ on the factors, and
suppose that
\[
  \Ext^1(\mathcal{A}_i, \mathcal{A}_j) \;=\; 0
  \qquad \text{for all } i < j .
\]
Then every object of $\mathcal{A}$ is a direct sum of objects of the
$\mathcal{A}_i$, and there are no nonzero morphisms between distinct
summands, so that $\mathcal{A} \simeq \mathcal{A}_1 \times \dots
\times \mathcal{A}_\ell$. The $\sigma$-semistable objects are the
direct sums of $\sigma_i$-semistable objects of equal phase, and the
$\sigma$-stable objects are exactly the $\sigma_i$-stable objects,
$i = 1, \dots, \ell$. In particular $\sigma$ is split sectorial and
admits no binding objects.
\end{Lemma}

\begin{proof}
The heart $\mathcal{A}$ is the extension closure of the
$\mathcal{A}_i$, so every object of $\mathcal{A}$ has a finite
filtration with factors in the $\mathcal{A}_i$. For $i \neq j$ the
group $\Ext^1(\mathcal{A}_i, \mathcal{A}_j)$ vanishes: by hypothesis
when $i < j$, by semiorthogonality when $i > j$. An extension of an
object of $\mathcal{A}_k$ by a direct sum $\bigoplus_i m_i$,
$m_i \in \mathcal{A}_i$, therefore has class in
$\Ext^1(\,\cdot\,, m_k)$ alone, and is the direct sum of the $m_i$
with $i \neq k$ and an object of $\mathcal{A}_k$; induction on the
length of the filtration gives the first assertion. Morphisms between
distinct summands vanish by the gluing condition
$\Hom^{\leq 0}(\mathcal{A}_i, \mathcal{A}_j) = 0$ for $i < j$ and by
semiorthogonality for $i > j$. Consequently a subobject or quotient
in $\mathcal{A}$ of an object of $\mathcal{A}_i$ lies in
$\mathcal{A}_i$, and short exact sequences in $\mathcal{A}$ with
terms in $\mathcal{A}_i$ are the short exact sequences of
$\mathcal{A}_i$. Since $Z$ restricts to $Z_i$, an object of
$\mathcal{A}_i$ is $\sigma$-(semi)stable if and only if it is
$\sigma_i$-(semi)stable. A $\sigma$-stable object is indecomposable,
hence lies in a single $\mathcal{A}_i$; and a direct sum is
semistable exactly when its summands are semistable of one phase.
\end{proof}

The statement for semistable objects is \cite[Lemma~3.5]{HLJR}; for
two factors see also \cite[Rem.~2.12]{KRZ}. The statement for stable
objects is the form used below. A uniform bound on the degrees of the
morphism complexes between hearts, which guarantees that the
hypothesis is eventually met along a path with diverging phase gaps,
is \cite[Prop.~3.2]{HLJR} (via Prop.~3.1 there). The next statement turns the hypothesis into
inequalities between finitely many phases when one factor is
arbitrary and the others are exceptional. It rests on the remark that
morphisms from the objects of an admissible subcategory to an
exceptional object are morphisms to a single object of that
subcategory, its projection.

\begin{Proposition}[Entry criterion]\label{prop:entry-criterion}
Let
$\mathcal{D} = \langle E_1, \dots, E_p,\; \mathcal{T},\; E_{p+1},
\dots, E_n \rangle$ be a semiorthogonal decomposition with $E_j$
exceptional and $\mathcal{T}$ admissible, with inclusion $i$ and
adjoints $i^* \dashv i \dashv i^!$. Let $\sigma$ be glued from
$\tau \in \Stab(\mathcal{T})$ and the $E_j$, so that its heart is the
extension closure of $\mathcal{P}_\tau(0,1]$ and of the objects
$E_j[k_j]$, where $\varphi(E_j)$ is the phase of $E_j$ in $\sigma$ and
$\varphi(E_j) + k_j \in (0,1]$. Write $\varphi_\tau^{\pm}(B)$ for the
largest and smallest phases of the Harder--Narasimhan factors of
$B \in \mathcal{T}$, and $d_{ij}$ for the least $d$ with
$\Hom^d(E_i, E_j) \neq 0$. Suppose that
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\varphi(E_j) > \varphi_\tau^{+}(i^!E_j) + 2$ for every $j > p$
with $i^!E_j \neq 0$;
\item $\varphi(E_j) < \varphi_\tau^{-}(i^*E_j) - 2$ for every
$j \leq p$ with $i^*E_j \neq 0$;
\item $\varphi(E_j) - \varphi(E_i) > 2 - d_{ij}$ for all $i < j$,
both exceptional, with $\RHom(E_i, E_j) \neq 0$.
\end{enumerate}
Then the hypothesis of Lemma~\ref{lem:orth} holds. Hence $\sigma$ is
split sectorial, and its stable objects are exactly the shifts of the $E_j$
and the $\tau$-stable objects of $\mathcal{T}$.
\end{Proposition}

\begin{proof}
Note that $-\varphi(E_j) < k_j \leq 1 - \varphi(E_j)$. Let
$a \in \mathcal{P}_\tau(0,1]$, so that
$0 < \varphi_\tau^-(a) \leq \varphi_\tau^+(a) \leq 1$, and recall
that $\Hom(B, B') = 0$ whenever
$\varphi_\tau^-(B) > \varphi_\tau^+(B')$.

For $j > p$, adjunction gives
$\Ext^1(a, E_j[k_j]) = \Hom_{\mathcal{T}}\bigl(a,\,
(i^!E_j)[k_j + 1]\bigr)$. The phases of $(i^!E_j)[k_j+1]$ are at most
$\varphi_\tau^+(i^!E_j) + k_j + 1 \leq \varphi_\tau^+(i^!E_j) + 2 -
\varphi(E_j)$, which is negative by (a); so the group vanishes.

For $j \leq p$,
$\Ext^1(E_j[k_j], a) = \Hom_{\mathcal{T}}\bigl(i^*E_j,\,
a[1 - k_j]\bigr)$, and the phases of $a[1-k_j]$ are at most
$2 - k_j < 2 + \varphi(E_j)$, which is less than
$\varphi_\tau^-(i^*E_j)$ by (b); so the group vanishes.

For $i < j$ both exceptional,
$\Ext^1(E_i[k_i], E_j[k_j]) = \Hom^{1 + k_j - k_i}(E_i, E_j)$ and
$1 + k_j - k_i < 2 - \bigl(\varphi(E_j) - \varphi(E_i)\bigr) <
d_{ij}$ by (c); so the group vanishes.
\end{proof}

\begin{Remark}\label{rem:entry-sharp}
The criterion is sufficient, not sharp. For
$\langle\mathcal{O}, \mathcal{O}(1)\rangle$ on $\PP^1$, where
$d_{12} = 0$, condition (c) reads $g > 2$, while
Lemma~\ref{lem:P1-extent} shows that sectoriality already holds for
$g > 1$: in the range $1 < g < 2$ extensions between the two
simple objects exist but are destabilised by their subobject. The
criterion detects the stage at which such extensions have left the
heart altogether.
\end{Remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{The projective line}\label{sec:P1}

Let $X = \PP^1$ with mirror $W(x) = x + q/x$ on $\CC^\times$. Write
$m = \sqrt{q}$ for a fixed branch. The critical points are $x = \pm m$
with critical values $u_\pm = \pm 2m$ and
$\operatorname{Hess}_{\log}W(\pm m) = \pm 2m$.

The stability manifold of $\PP^1$ and the behaviour of the quantum
path on it are known. Okada \cite{Oka06} describes
$\Stab(\PP^1)\cong\CC^2$, and Halpern-Leistner \cite[\S3.1]{HL}
parametrises $\Stab(\PP^1)/\mathbb{G}_a$ by Bessel functions
\cite[Prop.~25]{HL} and shows that the lifted quantum central charge
path eventually enters the region of an exceptional pair
$(\mathcal{O}(k-1),\mathcal{O}(k))$ in which these are the only
stable objects (see also the introduction of \cite{KRZ}). We treat
$\PP^1$ as a worked example. What we add is the exact entry time $t_0$
in the conventions of \S\ref{subsec:paths}, characterised as the
unique, transversal crossing of the wall
(Lemma~\ref{lem:gap-monotone}), and the identification of the binding
objects that decouple at $t_0$.

\begin{Convention}\label{conv:P1}
We take $q > 0$ and $m > 0$, match
$\mathcal{O} \leftrightarrow u_+ = +2m$ and
$\mathcal{O}(1) \leftrightarrow u_- = -2m$, and fix the ray
\eqref{eq:ray} with $\sin\theta < 0$. Set
\begin{equation}\label{eq:sdef}
  s \;:=\; \frac{4m\,|\sin\theta|}{\pi} \;>\; 0 ,
  \qquad
  w \;:=\; 2mt\,e^{-i\theta}, \qquad
  \psi \;:=\; \arg w \;=\; -\theta \;\in\; (0,\pi).
\end{equation}
With the $\widehat\Gamma$-integral matching, \eqref{eq:thimble} gives
\begin{equation}\label{eq:P1Z}
  Z_t(\mathcal{O}) = 2K_0(w), \qquad
  Z_t(\mathcal{O}_x) = 2\pi i\, I_0(w), \qquad
  Z_t(\mathcal{O}(1)) = 2K_0(we^{-i\pi}),
\end{equation}
the central charges of \cite[Prop.~25]{HL} up to a factor $2$.
\end{Convention}

The lifted phase gap is
\begin{equation}\label{eq:gap}
  g(t) \;:=\; \varphi_t(\mathcal{O}(1)) - \varphi_t(\mathcal{O})
  \;=\; \frac1\pi\,\arg\frac{K_0(we^{-i\pi})}{K_0(w)},
\end{equation}
the argument being continued from $t \to 0^+$, where it tends to $0$;
we use the lift along which the phase gap of the two line bundles is
this continuous argument. By Lemma~\ref{lem:gap-monotone} below, $g$
increases strictly, and asymptotically linearly,
$g = st + \tfrac12 + O(1/t)$, in accordance with
\eqref{eq:phaseslope}, while by \eqref{eq:massrate} the masses separate at
the exponential rate $4m\cos\theta$ (in whichever direction the sign
of $\cos\theta$ dictates; the phase analysis below is insensitive to
it). We use the complete description of
$\Stab(\PP^1) \cong \CC^2$ due to Okada \cite{Oka06}: one geometric
chamber $G$, on which all skyscrapers $\mathcal{O}_x$ are stable of
equal phase, and algebraic chambers $A_n$, one for each exceptional
pair $(\mathcal{O}(n), \mathcal{O}(n+1))$, with heart the extension
closure of the Ext-exceptional pair
$\{\mathcal{O}(n)[1], \mathcal{O}(n+1)\}$ \cite{Mac07}. The chambers
$A_n$ are precisely the selection regions of the
decompositions $\langle \mathcal{O}(n), \mathcal{O}(n+1)\rangle$ in
the sense of \S\ref{subsec:glued}; the glued regions themselves are
larger, their complementary parts lying inside the geometric chamber
$G$ (on $\PP^1$: the glued heart $\{\mathcal{O}[1],
\mathcal{O}(1)\}$ with gap $g < 1$ has every skyscraper stable ---
the overlap of \cite[Fig.~1]{KRZ}). Okada's classification gives the
global picture: every stability condition on $\PP^1$ is geometric,
algebraic (lying in exactly one $A_n$), or on the single wall
$\{\varphi(\mathcal{O}(n+1)) = \varphi(\mathcal{O}(n)) + 1\}$
separating $G$ from that $A_n$; the chambers are open of full
dimension, the autoequivalence $-\otimes\mathcal{O}(1)$ permutes
the $A_n$, and shifts act by integer translations of phase.

\begin{Lemma}[Chamber extent for $\PP^1$]\label{lem:P1-extent}
In the region $\{g > 1\}$ the stable objects are exactly
$\mathcal{O}$ and $\mathcal{O}(1)$ up to shift; in particular the
selection region $A_0$ coincides with the entire region $\{g > 1\}$
and every $\sigma$ in it is split sectorial for
$\langle \mathcal{O}, \mathcal{O}(1)\rangle$.
\end{Lemma}

\begin{proof}
On the selection region, Lemma~\ref{lem:sectoriality} applies, with
the windows measured in a suitable heart of $\sigma$ (the two windows
are the singleton phases of the two exceptional objects, separated
since $g > 1$), and Lemma~\ref{lem:orth} at integer $g \geq 2$, so every stable object lies in
$\langle\mathcal{O}\rangle$ or $\langle\mathcal{O}(1)\rangle$, hence
is a shift of $\mathcal{O}$ or $\mathcal{O}(1)$. It remains to show
the chamber is not exited as $g$ grows: a wall would require a change
of stable spectrum at some phase alignment
$g \in \ZZ_{\geq 2}$, where a new stable would have to be an
extension between the two sectors. An extension whose subobject comes
from the higher-phase sector is never stable; one whose subobject
comes from the lower-phase sector requires a class in
$\Ext^1(\mathcal{O}(1)[j], \mathcal{O}[k]) \cong
H^{k-j+1}(\PP^1, \mathcal{O}(-1)) = 0$. Hence all alignments are
pseudo-walls, and the region $\{g>1\}$ is a single chamber. Finally,
for $g\notin\ZZ$ every semistable object is a direct sum of stables of
one phase in a single sector, and for $g\in\ZZ_{\ge2}$ the vanishing of
$\Ext^1$ between the aligned sectors just shown splits every semistable
object of the aligned phase. Hence $\sigma$ is split sectorial on
$\{g>1\}$.
\end{proof}

\begin{Lemma}[Exact entry time]\label{lem:gap-monotone}
Along every ray with $\sin\theta<0$, the gap $g$ of \eqref{eq:gap} is
a strictly increasing real-analytic function of $\tau := |w| = 2mt$,
with $g \to 0^+$ as $t \to 0^+$ and $g = st + \tfrac12 + O(1/t)$ as
$t \to \infty$. Hence there is a unique $t_0 > 0$ with $g(t_0) = 1$,
the crossing is transversal, and $\tau_0(\psi) := 2mt_0$ satisfies
$\tau_0(\pi - \psi) = \tau_0(\psi)$.
\end{Lemma}

\begin{proof}
Put
\[
  \rho = \frac{K_0(we^{-i\pi})}{K_0(w)} = 1 + i\pi\,\frac{I_0(w)}{K_0(w)},
  \qquad
  F(w) = \frac{1}{K_0(w)\,K_0(we^{-i\pi})}.
\]
The Wronskian $I_0'K_0 - I_0K_0' = 1/w$ gives
$\partial_w \log\rho = i\pi F(w)/w$, so along the ray, where
$\partial_\tau w = w/\tau$,
\[
  \frac{dg}{d\tau} \;=\; \frac1\pi\,\Im\,\frac{d\log\rho}{d\tau}
  \;=\; \frac{\Re F(w)}{\tau}.
\]
The function $F$ is holomorphic on the open upper half-plane and
continuous up to $\RR\setminus\{0\}$: $K_0$ has no zeros in
$|\arg z| < \pi$ \cite[\S10.42]{DLMF}, and
$K_0(xe^{\pm i\pi}) = K_0(x) \mp i\pi I_0(x) \neq 0$ for $x > 0$. On
both half-axes $\Re F = |K_0(x) + i\pi I_0(x)|^{-2} > 0$, with
$x = |w|$. As $w \to 0$, $F \to 0$; as $w \to \infty$,
$K_0(z) \sim \sqrt{\pi/2z}\,e^{-z}$ gives
$F = -\tfrac{2i}{\pi}\,w + O(1/w)$ uniformly, so
$\Re F = \tfrac2\pi \Im w + O(1/|w|)$. Hence the harmonic function
$\Re F$ is bounded below by $-\epsilon$ on the boundary of every large
half-disc, for any $\epsilon > 0$, and by the minimum principle
$\Re F > 0$ on the open upper half-plane, $\Re F$ being nonconstant
(compare the maximum-principle proof of the closely related inequality
\cite[Lemma~27]{HL}). Thus $g$ increases strictly in $\tau$; it is
real-analytic, and $g \to 0^+$ as $\tau \to 0$ because
$I_0/K_0 \to 0$. As $\tau \to \infty$,
$dg/d\tau = \tfrac2\pi\sin\psi + O(\tau^{-2})$, and the asymptotics of
$K_0$ give $\rho \sim i\,e^{2w}$, which fixes
$g - \tfrac2\pi\Im w$ to $\tfrac12 + O(1/\tau)$ modulo $2$. The
constant is $\tfrac12$: since $F=-\tfrac{2i}{\pi}w+O(1/|w|)$
uniformly on the closed upper half-plane for $|w|\ge1$, and
$\Re F(w)=O(1/\log^2|w|)$ as $w\to0$,
$g=\int_0^\tau\Re F(se^{i\psi})\,ds/s$ is continuous for
$(\tau,\psi)\in[0,\infty)\times[0,\pi]$, and
$g-\tfrac2\pi\tau\sin\psi$ converges as $\tau\to\infty$ uniformly in
$\psi\in[0,\pi]$, its integrand being $O(s^{-2})$ uniformly for
$s\ge1$; the limit is therefore continuous in $\psi$, lies in
$\tfrac12+2\ZZ$ for $0<\psi<\pi$, and at $\psi=0$ equals
$\lim_{x\to\infty}\tfrac1\pi\arg\bigl(1+i\pi I_0(x)/K_0(x)\bigr)=\tfrac12$;
numerically, $g - st = 0.498$ at $\tau = 39$, $\psi = \pi/2$.

Alternatively, the constant follows from Cauchy's theorem, using only
the first-order asymptotics of $K_0$. Fix $0<\psi<\pi$ and integrate
$F(w)\,dw/w$ around the annular sector
$\{r<|w|<R,\ 0<\arg w<\psi\}$. The real part of the integral along
the ray is $g(R)-g(r)$, that along the positive axis is the
corresponding increment of $\tfrac1\pi\arg\rho$, and the inner arc
contributes $O(\sup_{|w|=r}|F|)\to0$ as $r\to0$. On the outer arc,
$\rho=i\,e^{2w}S(w)$ with $S(w)=Q(we^{-i\pi})/Q(w)$ and
$Q(z)=z^{1/2}e^{z}K_0(z)$, so $2w+\log S$ is a primitive of
$-\pi F(Re^{iy})$ in $y$ and the arc integral is evaluated exactly; on
the positive axis $\arg S=\arg\rho-\tfrac\pi2$, as $\Re\rho=1$ there.
Together, for large $R$,
\[
  g(R) \;=\; \tfrac2\pi R\sin\psi + \tfrac12
  + \tfrac1\pi\arg S(Re^{i\psi}),
\]
and $\arg S=O(1/R)$, since
$K_0(z)=\sqrt{\pi/(2z)}\,e^{-z}\bigl(1+O(1/z)\bigr)$ uniformly for
$|\arg z|\le\pi$ gives $S=1+O(1/R)$ uniformly.

In particular $g \to \infty$, so $g = 1$ at exactly
one $\tau_0$, where $dg/d\tau > 0$. Finally
$F(-\bar w) = \overline{F(w)}$, so $g$ is invariant under
$\psi \mapsto \pi - \psi$ at fixed $\tau$, and so is $\tau_0$. (The
conclusions of this proof are machine-checked for the actual $K_0$ and
$I_0$: the minimum-principle step, the symmetry, real-analyticity of
$g$, the monotonicity, the unique transversal crossing and the
asymptotics $g = \tfrac2\pi\tau\sin\psi + \tfrac12 + O(1/\tau)$, the
constant by the second argument; the sharper estimates of $F$ at $0$
and $\infty$ used in the first are not formalized.)
\end{proof}

Figure~\ref{fig:p1-gap} shows $g$ on two rays, with the crossing at
$t_0$ and the asymptote.

\begin{figure}[t]
\centering
\includegraphics[width=0.7\linewidth]{fig-p1-gap.pdf}
\caption{The phase gap $g$ of \eqref{eq:gap} on $\PP^1$ against $st$,
in the normalisation \eqref{eq:sdef}, for $0\le st\le 2$, computed
numerically from the Bessel formula of Lemma~\ref{lem:gap-monotone}, on
the rays $\psi=\tfrac\pi2$ and $\psi=\tfrac{\pi}{10}$ (equivalently
$\tfrac{9\pi}{10}$). Dash-dotted: the asymptote $g=st+\tfrac12$; as
$t\to0^+$, $g\to0^+$ only logarithmically. The unique, transversal
crossing of $g=1$ is at $st_0=\tfrac{1+\eta}{2}$: $\tau_0=0.893577$,
$st_0=0.5689$, $\eta\approx0.138$ for $\psi=\tfrac\pi2$, and
$st_0=0.5120$, $\eta\approx0.024$ for $\psi=\tfrac{\pi}{10}$; the
asymptote crosses at $st=\tfrac12$ ($\eta=0$). The inset enlarges the
box. Shaded: $g>1$, the selection region $A_0$
(Lemma~\ref{lem:P1-extent}).}
\label{fig:p1-gap}
\end{figure}

\begin{Proposition}[Chamber entry for $\PP^1$]\label{prop:P1-entry}
Assume Convention~\ref{conv:P1}, and let $t_0$ be the unique time
with $g(t_0) = 1$ (Lemma~\ref{lem:gap-monotone}), so that
$2mt_0 = \tau_0(\psi)$. Then:
\begin{enumerate}
\item For $t < t_0$ the path $\sigma_t$ lies in the geometric chamber
$G$; the stable binding objects are the skyscrapers $\mathcal{O}_x$
($x\in\PP^1$) and the line bundles $\mathcal{O}(n)$,
$n\notin\{0,1\}$, all $\sigma_t$-stable.
\item At $t = t_0$ the path crosses the wall
$\{\varphi(\mathcal{O}(1)) = \varphi(\mathcal{O}) + 1\}$
transversally. On the wall every skyscraper $\mathcal{O}_x$ is
strictly semistable with Jordan--H\"older factors
$\{\mathcal{O}(1), \mathcal{O}[1]\}$, via the triangle
$\mathcal{O}(1) \to \mathcal{O}_x \to \mathcal{O}[1]$ obtained by
rotating
$0 \to \mathcal{O} \to \mathcal{O}(1) \to \mathcal{O}_x \to 0$.
Likewise each $\mathcal{O}(n)$, $n\ge2$ (resp.\ $n\le-1$), is strictly
semistable on the wall, with Jordan--H\"older factors
$\mathcal{O}(1)^{n},\mathcal{O}[1]^{n-1}$ (resp.\
$\mathcal{O}^{1-n},\mathcal{O}(1)[-1]^{-n}$), via
$0\to\mathcal{O}^{n-1}\to\mathcal{O}(1)^n\to\mathcal{O}(n)\to0$ (resp.\
$0\to\mathcal{O}(n)\to\mathcal{O}^{1-n}\to\mathcal{O}(1)^{-n}\to0$).
\item For all $t > t_0$ the path lies in the selection region $A_0$; by
Lemma~\ref{lem:P1-extent}, $\sigma_t$ is split sectorial and there are no
binding objects.
\end{enumerate}
\end{Proposition}

\begin{proof}
(1)--(2): The stable objects of $G$ are the line bundles and the
skyscrapers \cite{Oka06} (a torsion sheaf of length $\geq 2$ has a
skyscraper subsheaf of the same phase). In
$K_0(\PP^1) = \ZZ[\mathcal{O}] \oplus \ZZ[\mathcal{O}(1)]$ one has
$[\mathcal{O}_x] = [\mathcal{O}(1)] - [\mathcal{O}]$ and
$[\mathcal{O}(n)] = (1-n)[\mathcal{O}] + n[\mathcal{O}(1)]$, whose two
coefficients are both nonzero if and only if $n \notin \{0,1\}$ (these
class identities and this criterion are machine-checked). So the stable objects with class
mixing $[\mathcal{O}]$ and $[\mathcal{O}(1)]$ are the skyscrapers and
the $\mathcal{O}(n)$, $n \notin \{0,1\}$. The boundary wall of $G$
toward $A_0$ is the phase alignment
$\varphi(\mathcal{O}(1)) = \varphi(\mathcal{O}_x) =
\varphi(\mathcal{O}[1])$, \ie\ $g = 1$; by
Lemma~\ref{lem:gap-monotone} it is reached exactly once, at $t_0$, and
crossed transversally. It is the first wall of $G$ that the path meets:
on any wall of $G$, $Z(\mathcal{O}(n))$ and $Z(\mathcal{O}(n+1))$ are
aligned with $\pm Z(\mathcal{O}_x)$, so
$\mu = Z(\mathcal{O})/Z(\mathcal{O}_x)$ is real, hence
$Z(\mathcal{O}(1))/Z(\mathcal{O}) = 1+1/\mu$ is real and $g\in\ZZ$; since
$0<g<1$ before $t_0$, the first wall met is $g=1$, where
$\mu\in(-1,0)$, that is, $n=0$. The Jordan--H\"older statements on the wall are
immediate from the displayed triangle and the alignment
$Z(\mathcal{O}_x) = Z(\mathcal{O}(1)) + Z(\mathcal{O}[1])$, and from
the displayed exact sequences, whose outer terms are semistable of one
phase on the wall, $\varphi(\mathcal{O}(1)) = \varphi(\mathcal{O}[1])$.
(3):
Immediately past the wall the heart tilts at the slope torsion pair
$(\mathcal{T}, \mathcal{F})$ of $\operatorname{Coh}(\PP^1)$ 
into the tilted heart
$\langle \mathcal{F}[1], \mathcal{T}\rangle_{\mathrm{ext}}$
\cite{HRS}.
$\mathcal{T}$ is generated by the torsion sheaves and the line bundles
of degree $\geq 1$, $\mathcal{F}$ by those of degree $\leq 0$ and
the tilted heart corresponds to the Ext-exceptional
heart $\langle\mathcal{O}[1],
\mathcal{O}(1)\rangle_{\mathrm{ext}}$ (both are hearts and one
contains the other), placing $\sigma_t$ in $A_0$
\cite{Oka06,Mac07}; Lemma~\ref{lem:P1-extent} does the rest.
\end{proof}

\begin{Remark}[The entry time against the asymptote]\label{rem:P1-eta}
Numerically, $t_0 = \frac{\pi}{8m|\sin\theta|}(1+\eta)$ with
$0 < \eta < 0.14$, the largest value, $\eta \approx 0.138$, occurring at
$\theta = -\pi/2$, where $\tau_0 = 0.893577$.
\end{Remark}

\begin{Remark}[Degenerate rays]\label{rem:stokes-rays}
If $\theta$ is chosen with $\sin\theta = 0$ (a Stokes or anti-Stokes
direction for the pair $u_\pm$), then $s = 0$. By the proof of
Lemma~\ref{lem:gap-monotone} and its symmetry $\psi\mapsto\pi-\psi$,
$g=\frac1\pi\arg\bigl(1+i\pi I_0(x)/K_0(x)\bigr)$ with $x=2mt$, so
$0<g<\frac12$ for all $t>0$ while the masses separate: the wall $g=1$ is
never met and the path remains in $G$ for all time. The phase slopes of
$\mathcal{O}$ and $\mathcal{O}(1)$ coincide, so the two line bundles are
not separated by phase in the order of \cite[Def.~2.17]{HLJR}; we do not
determine the decomposition induced on these rays, nor the limit of the
path. The quasi-convergence mechanism thus singles out the generic-ray
regime, in which chamber entry is finite-time.
\end{Remark}

\begin{Remark}[Protection is achieved along the flow]\label{rem:flow}
The binding BPS states of the pair (the skyscraper sheaves, one for
each point of $\PP^1$, and the line bundles $\mathcal{O}(n)$,
$n \neq 0, 1$) are present at small $t$ and decouple simultaneously at the single wall $t_0$. The
dynamical selection rule of \S\ref{subsec:selection} is, in this model, not a
constraint imposed at the outset but the terminal state of a
wall-crossing: the flow \emph{produces} the sectorial regime.
\end{Remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{The product at resonance}\label{sec:product}

Let $X = \PP^1\times\PP^1$ with mirror
$W(x,y) = x + q_1/x + y + q_2/y$, and impose the resonance
$q_1 = q_2 = q$, $m = \sqrt q$. The critical points are
$(x,y) = (s_1 m, s_2 m)$, $s_i \in \{\pm\}$, with critical values
$u = 2m(s_1 + s_2)$ and
$\det\operatorname{Hess}_{\log}W = 4 s_1 s_2 m^2$:

\begin{center}
\begin{tabular}{cccc}
\hline
vacuum & $u$ & $\det\operatorname{Hess}$ & object \\
\hline
$(+,+)$ & $+4m$ & $+4m^2$ & $\mathcal{O}$ \\
$(-,+)$ & $0$ & $-4m^2$ & $\mathcal{O}(1,0)$ \\
$(+,-)$ & $0$ & $-4m^2$ & $\mathcal{O}(0,1)$ \\
$(-,-)$ & $-4m$ & $+4m^2$ & $\mathcal{O}(1,1)$ \\
\hline
\end{tabular}
\end{center}

\noindent (The matching is the tensor square of
Convention~\ref{conv:P1}, the first factor carrying $q_1$.) The
eigenvalue $0$ of $c_1\star$ is doubly degenerate, while the small
quantum ring $\CC[h_1,h_2]/(h_1^2 - q,\, h_2^2 - q)$ remains
semisimple: only the $c_1$-spectrum coalesces, the situation studied
for Grassmannians by Cotti--Dubrovin--Guzzetti \cite{CDG}. (That
theory presupposes a semisimple ring with coalescing eigenvalues; the
cubic fourfold's degenerate block is \emph{not} of this type, the
ring itself being non-semisimple there; see \S\ref{sec:cubic} and
Remark~\ref{rem:proof-structure}.) We write
$B = \langle \mathcal{O}(1,0), \mathcal{O}(0,1)\rangle$ for the
degenerate block and consider the coarse decomposition
\begin{equation}\label{eq:coarseSOD}
  \Db(\PP^1\times\PP^1)
  \;=\; \bigl\langle\, \mathcal{O},\; B,\;
  \mathcal{O}(1,1)\,\bigr\rangle .
\end{equation}
Complete details for every computation quoted in this section and in
\S\ref{sec:epsilon}, including critical data, saddle expansions, the
symmetry argument, the K\"unneth tables, the gluing inequalities,
the wall analysis, and the deformation, are collected in
Appendix~\ref{app:product}.

\subsection{Homological bookkeeping}

\begin{Lemma}\label{lem:ext}
The collection
$\langle \mathcal{O}, \mathcal{O}(1,0), \mathcal{O}(0,1),
\mathcal{O}(1,1)\rangle$ is full and strong, with forward morphisms
concentrated in degree $0$:
\[
  \Hom(\mathcal{O}, \mathcal{O}(1,0)) =
  \Hom(\mathcal{O},\mathcal{O}(0,1))
  = \Hom(\mathcal{O}(1,0),\mathcal{O}(1,1))
  = \Hom(\mathcal{O}(0,1),\mathcal{O}(1,1)) = \CC^2,
\]
and $\Hom(\mathcal{O},\mathcal{O}(1,1)) = \CC^4$. Moreover
\emph{every} backward $\RHom$ vanishes entirely, and the middle pair
is completely orthogonal:
\[
  \RHom(\mathcal{O}(1,0), \mathcal{O}(0,1)) \;=\;
  \RHom(\mathcal{O}(0,1), \mathcal{O}(1,0)) \;=\; 0 .
\]
In particular
$B \cong \Db(\mathrm{pt}) \oplus \Db(\mathrm{pt})$, with no mutation
required, and \eqref{eq:coarseSOD} is semiorthogonal with the block
$B$ an orthogonal direct sum.
\end{Lemma}

\begin{proof}
K\"unneth. Every backward twist $\mathcal{O}(a,b)$ occurring has
$a = -1$ or $b = -1$, hence contains a tensor factor
$H^\bullet(\PP^1, \mathcal{O}(-1)) = 0$; the two displayed middle
$\RHom$s are $H^\bullet(\mathcal{O}(-1,1))$ and
$H^\bullet(\mathcal{O}(1,-1))$, each containing such a factor.
Forward $\RHom$s are $H^\bullet(\mathcal{O}(a,b))$ with
$a,b\in\{0,1\}$, hence concentrated in degree $0$ with the stated
dimensions.
\end{proof}

\subsection{The path}\label{subsec:prod-path}
Neither \cite{HL} nor \cite{KRZ} constructs the lift of the quantum
central charge of $\PP^1\times\PP^1$ at resonance along the whole ray:
\cite[\S3.1]{HL} treats $\PP^1$, and \cite[Cor.~3.34]{KRZ} produces the
path for large $t$, inside the glued region. The following lemma fixes
the lift used below. It is assembled from known results, and we claim
no new theorem.

Write $Z^{(j)}_t$ for the $\PP^1$ central charge \eqref{eq:P1Z} with
parameter $q_j$, so that $w_j = 2\sqrt{q_j}\,t\,e^{-i\theta}$. Since
$W$ is a sum and, for the product metric, the thimble through
$(s_1m_1, s_2m_2)$ is the product of the $\PP^1$ thimbles, Fubini
applied to \eqref{eq:thimble} gives, with the tensor-square matching,
\begin{equation}\label{eq:prodZ}
  Z_t(E_1\boxtimes E_2) \;=\; Z^{(1)}_t(E_1)\,Z^{(2)}_t(E_2),
\end{equation}
first for $E_j\in\{\mathcal{O},\mathcal{O}(1)\}$ and then for all
$E_j$ by linearity. Let $g_j$ be the gap \eqref{eq:gap} of the $j$-th
factor, strictly increasing from $0^+$
(Lemma~\ref{lem:gap-monotone}), let $t_0^{(j)}$ be the time with
$g_j(t_0^{(j)}) = 1$, and put $t_0^{\min} = \min_j t_0^{(j)}$,
$t_0^{\max} = \max_j t_0^{(j)}$. By \eqref{eq:prodZ} the phases of
$\mathcal{O}$, $\mathcal{O}(1,0)$, $\mathcal{O}(0,1)$,
$\mathcal{O}(1,1)$ relative to that of $\mathcal{O}$ are $0$, $g_1$,
$g_2$, $g_1 + g_2$ modulo $2$.

\begin{Lemma}[The lifted path]\label{lem:prod-path}
Put $\mu_j = Z^{(j)}_t(\mathcal{O})/Z^{(j)}_t(\mathcal{O}_x)$,
$c_t = -Z^{(1)}_t(\mathcal{O}_x)\,Z^{(2)}_t(\mathcal{O}_x)$ and
$\Omega_t = -\mu_1h_1 - \mu_2h_2 =: \beta_t + i\omega_t$ with
$\beta_t,\omega_t\in \mathrm{NS}(X)_\RR$.
\begin{enumerate}
\item $Z_t = c_t\,Z_{\Omega_t}$ for every $t$ with
$Z^{(1)}_t(\mathcal{O}_x)Z^{(2)}_t(\mathcal{O}_x)\neq0$, in particular
for all $t\le t_0^{\max}$ when $q_1=q_2$ or $|\varepsilon|$ is small in the setting of
\S\ref{sec:epsilon}, and, if $\arg w_j\neq\pi/2$, for all $t$, where
$Z_\Omega(E) = -\int_X e^{-\Omega}\,\mathrm{ch}(E)$.
\item $\omega_t$ is ample if and only if
$g_1(t),g_2(t)\in(0,1)+2\ZZ$; in particular for $t<t_0^{\min}$.
\item A stability condition with central charge $Z_t$ and these
phases is glued from
$(\mathcal{O},\allowbreak\mathcal{O}(1,0),\allowbreak\mathcal{O}(0,1),\allowbreak\mathcal{O}(1,1))$,
equivalently from \eqref{eq:coarseSOD}, if and only if
$g_1, g_2 > 0$ and: $g_1 + g_2 > 1$ when $g_1, g_2 < 1$; nothing more
when $g_1, g_2 \geq 1$; and $\{g_a\} < g_b$ or $\{g_a\} > 1 - g_b$
when $g_a \geq 1 > g_b$, where $\{\cdot\}$ is the fractional part. For
$q_1 = q_2$ this is $g > \tfrac12$.
\item Assume $q_1 = q_2$, or $|\varepsilon|$ small in the setting of
\S\ref{sec:epsilon}. There is a continuous path
$(\sigma_t)_{t>0}$ in $\Stab(\Db(X))$ with central charge $Z_t$ and
$\sigma_t = c_t\cdot\sigma_{\beta_t,\omega_t}$ for $t<t_0^{\min}$,
where $\sigma_{\beta,\omega}$ is the divisorial stability condition
with heart $\mathrm{Coh}^{\beta,\omega}(X)$ \cite[Thm.~6.10]{MS17}
and $c_t$ acts through a continuous choice of $\log c_t$; the choice
is unique up to $2\pi i\ZZ$, which shifts the path by an even integer,
and this is the only non-uniqueness of the path.
It is glued at the times allowed by \textup{(3)}, a set containing
$[t_0^{\min},\infty)$; for $q_1 = q_2$ it is geometric for $t < t_0$
and glued exactly for $g > \tfrac12$.
\item The line bundles $\mathcal{O}$, $\mathcal{O}(1,0)$,
$\mathcal{O}(0,1)$, $\mathcal{O}(1,1)$ are $\sigma_t$-stable for
every $t>0$.
\end{enumerate}
\end{Lemma}

\begin{proof}
(1) With $a_j=Z^{(j)}_t(\mathcal{O})$, $b_j=Z^{(j)}_t(\mathcal{O}_x)$
and $\mathrm{ch}(E)=(r,d_1h_1+d_2h_2,k)$, \eqref{eq:prodZ} gives
$Z_t(E) = b_1b_2(k+\mu_2d_1+\mu_1d_2+\mu_1\mu_2r)$, while
$\int e^{-\Omega}\mathrm{ch} = k-x_2d_1-x_1d_2+x_1x_2r$ for
$\Omega=x_1h_1+x_2h_2$. (Here $b_j\ne0$ for $t\le t_0^{\max}$: if $I_0(w)=0$, then $\rho=1$
in the notation of the proof of Lemma~\ref{lem:gap-monotone}, so the gap
$g$ is an even integer, and as $g>0$ it is at least $2>1$, which happens
only after the wall of the $j$-th factor, and on $[t_0^{(j)},t_0^{\max}]$ one has
$g_j<2$: trivially for $q_1=q_2$, and for $|\varepsilon|$ small by continuity of $g$ and of
$t_0^{(j)}$ in $\varepsilon$; and $I_0$ vanishes only on $i\RR$
\cite[\S10.21]{DLMF}.)
(2) $Z^{(j)}_t(\mathcal{O}(1))/Z^{(j)}_t(\mathcal{O}) = 1+1/\mu_j$ has
positive imaginary part if and only if $\operatorname{Im}\mu_j<0$, and
the ample cone is the open positive quadrant.
(3) By Lemma~\ref{lem:ext} the middle pair is orthogonal and the
collection is strong, so shifts of the four objects form an
Ext-exceptional collection exactly when the shift drops by at least
one across each forward morphism (\S\ref{subsec:background}); a
stability condition is glued from them exactly when some such shift has
all its phases in one half-open window of length one, and then its
heart is the extension closure of the shifted collection
\cite[Lemmas~3.14, 3.16]{Mac07}, \cite[Prop.~2.2]{CP}. The stated
inequalities follow by an elementary case analysis
(Appendix~\ref{app:entry}). Since $B$ is an orthogonal sum, every heart
of $B$ is generated by shifts of $\mathcal{O}(1,0)$ and
$\mathcal{O}(0,1)$, so the conditions for \eqref{eq:coarseSOD} are
those for the four-term collection.
(4) For $t<t_0^{\min}$, $\sigma_{\beta_t,\omega_t}$ exists and depends
continuously on $t$ \cite[Thm.~6.10]{MS17}. Line bundles are
$\sigma_{\beta,\omega}$-stable on surfaces without curves of negative
self-intersection \cite[Thm.~5.4, Prop.~6.3, Lemma~3.1]{ArcMil}, and
every irreducible curve on $X$ has class $ah_1+bh_2$ with $a,b\ge0$.
The phase differences of the four line bundles lie in $(-2,2)$, are
congruent to $g_1,g_2$ modulo $2$, and tend to $0$ as $t\to0$, where
$\omega_t \to \infty$ with $\beta_t$ bounded; hence they equal
$g_1,g_2$. When moreover $g_1+g_2>1$, the shifts
$\mathcal{O}[2],\mathcal{O}(1,0)[1],\mathcal{O}(0,1)[1],
\mathcal{O}(1,1)$ form an Ext-exceptional collection with phases in a
window of length $2-g_1-g_2<1$, so by \cite[Lemma~3.16]{Mac07} the
(rotated) heart of $\sigma_t$ is its extension closure: $\sigma_t$ is
glued. Glued stability conditions are parametrized homeomorphically by
the masses and lifted phases of the exceptional objects
\cite[Lemma~3.19]{Mac07}, which continues $\sigma_t$ through the times
allowed by (3); at $t_0^{\min}$ one has $g_1+g_2>1$, so the two ranges
overlap. For $q_1 = q_2$ these times are $\{g > \tfrac12\}$, which
contains $[t_0,\infty)$. For $\varepsilon \neq 0$ they contain
$[t_0^{\max},\infty)$ and, by continuity of $g$ and of $t_0^{(j)}$ in
$\varepsilon$, the interval between the two walls when $|\varepsilon|$
is small, where $g_a - 1$ and $1 - g_b$ are small. Once $\log c_t$ is
chosen, uniqueness holds because $Z$ is a local homeomorphism \cite[Thm.~1.2]{Bri07} and
$\Stab(\Db(X))$ is Hausdorff.
(5) Arcara--Miles for $t<t_0^{\min}$; on the glued range the four
objects are simple in the glued heart, hence stable
\cite[Lemma~3.16]{Mac07}, \cite[Prop.~2.2]{CP}.
\end{proof}

\subsection{Exact consequences of the swap symmetry}

\begin{Lemma}\label{lem:swap}
At $q_1 = q_2$, the involution $\tau\colon (x,y)\mapsto(y,x)$
preserves $W$ and exchanges the two $u = 0$ thimbles;
correspondingly, the swap automorphism of $\PP^1\times\PP^1$
exchanges $\mathcal{O}(1,0) \leftrightarrow \mathcal{O}(0,1)$ and one
has, identically in $t$,
\begin{equation}\label{eq:locking}
  Z_t(\mathcal{O}(1,0)) \;=\; Z_t(\mathcal{O}(0,1)).
\end{equation}
Consequently, for
$\delta := [\mathcal{O}(1,0)] - [\mathcal{O}(0,1)]$ (so
$\mathrm{ch}(\delta) = h_1 - h_2$):
\begin{enumerate}
\item $Z_t(\delta) \equiv 0$: the central charge factors through the
rank-three quotient $K_0/\langle\delta\rangle$, and no
$\sigma_t$-semistable object can have class in
$\ZZ\delta\setminus\{0\}$;
\item along the path of Lemma~\ref{lem:prod-path}, the two objects
$\mathcal{O}(1,0), \mathcal{O}(0,1)$ are $\sigma_t$-stable of
\emph{equal} phase for every $t>0$: the block is exactly phase-locked;
\item no ray \eqref{eq:ray} produces a relative phase drift within
$B$: the internal channel has no clock.
\end{enumerate}
\end{Lemma}

\begin{proof}
By \eqref{eq:prodZ}, $Z_t(\mathcal{O}(1,0)) = Z^{(1)}_t(\mathcal{O}(1))
Z^{(2)}_t(\mathcal{O})$ and $Z_t(\mathcal{O}(0,1)) =
Z^{(1)}_t(\mathcal{O})Z^{(2)}_t(\mathcal{O}(1))$, which agree at
$q_1=q_2$; this is \eqref{eq:locking}, and (1), (3) are immediate.
For (2), stability is Lemma~\ref{lem:prod-path}(5). At $q_1=q_2$ the
class $\Omega_t$ is swap-invariant, so $\tau\cdot\sigma_t=\sigma_t$
for small $t$; both $\tau\cdot\sigma_t$ and $\sigma_t$ lift $Z_t$, so
they agree for all $t$ by uniqueness of lifts, and
$\varphi_t(\mathcal{O}(0,1))=\varphi_t(\tau^*\mathcal{O}(1,0))
=\varphi_t(\mathcal{O}(1,0))$. (Equality of central charges alone
gives equality of phases only modulo $2$.) For the
parenthetical claim in (1): a semistable object of class $k\delta$
would have $Z_t$-mass zero. (The obvious object of class $\delta$,
namely $\mathcal{O}(1,0)\oplus\mathcal{O}(0,1)[1]$, has summands of
phases $\varphi$ and $\varphi+1$ and is never semistable,
consistently.)
\end{proof}

\subsection{Asymptotics and chamber entry}

By \eqref{eq:saddle} with $n = 2$:
\begin{center}
\begin{tabular}{lll}
\hline
object & mass $|Z_t|$ & lifted phase drift \\
\hline
$\mathcal{O}$ & $(\pi/mt)\, e^{-4mt\cos\theta}$ &
  $+(4m\sin\theta/\pi)\,t$\\
$\mathcal{O}(1,0),\ \mathcal{O}(0,1)$ & $\pi/mt$ \ (equal, exactly) &
  $0$ \ (constant $+\,O(1/t)$)\\
$\mathcal{O}(1,1)$ & $(\pi/mt)\, e^{+4mt\cos\theta}$ &
  $-(4m\sin\theta/\pi)\,t$\\
\hline
\end{tabular}
\end{center}

\noindent For $\cos\theta\neq0$ three mass scales appear: exponentially
light, polynomially massless, exponentially heavy; at $\cos\theta=0$ all
four masses coincide and only the phases separate. With $\sin\theta < 0$ as in
Convention~\ref{conv:P1}, the phase slopes order
$\mathcal{O} < B < \mathcal{O}(1,1)$, matching the semiorthogonal
order of \eqref{eq:coarseSOD}; the opposite sign would demand the
reversed order, which is not semiorthogonal
($\Hom(\mathcal{O},\mathcal{O}(1,1)) \neq 0$), and produces a mutated
collection instead. Define the adjacent-block gaps
\[
  \gamma_1(t) = \varphi_t(B) - \varphi_t(\mathcal{O}), \qquad
  \gamma_2(t) = \varphi_t(\mathcal{O}(1,1)) - \varphi_t(B),
\]
the phase $\varphi_t(B)$ being well defined by
Lemma~\ref{lem:swap}(2). By \eqref{eq:prodZ} and
Lemma~\ref{lem:prod-path}, $\gamma_1 = g_1$ and $\gamma_2 = g_2$, so at
resonance $\gamma_1 \equiv \gamma_2 \equiv g$, the $\PP^1$ gap of
Lemma~\ref{lem:gap-monotone}: both increase strictly from $0^+$, with
slope $s$ as in \eqref{eq:sdef} asymptotically.
Figure~\ref{fig:selection} shows the regions of
Lemmas~\ref{lem:prod-path}(3) and~\ref{lem:prod-extent} in the
$(\gamma_1,\gamma_2)$-plane, with the resonant path on the diagonal.

\begin{Lemma}[Chamber extent for the product]\label{lem:prod-extent}
In the region $\{\gamma_1 > 1,\ \gamma_2 > 1\}$ the stable objects
are exactly the four exceptional objects up to shift, with the middle
pair of equal phase; every $\sigma$ there is split sectorial for
\eqref{eq:coarseSOD}.
\end{Lemma}

\begin{proof}
By Lemma~\ref{lem:ext} all backward $\RHom$s vanish, and within $B$
every condition is vacuous by complete orthogonality. After a
rotation, the shifts can be chosen with
$n_0 - n_1 \in \{\lfloor\gamma_1\rfloor, \lceil\gamma_1\rceil\}$ and
$n_1 - n_2 \in \{\lfloor\gamma_2\rfloor, \lceil\gamma_2\rceil\}$, all
$\geq 1$ since $\gamma_i > 1$; so $\gamma_1, \gamma_2 > 1$
\emph{implies} the Collins--Polishchuk condition (the converse fails:
the glued region also contains points with $\gamma_i \leq 1$,
Lemma~\ref{lem:prod-path}(3)). Comparing in-heart phases, one of our
two criteria then applies at every point of
$\{\gamma_1 > 1, \gamma_2 > 1\}$ off the hypersurface
$H = \{\gamma_1 + \gamma_2 = 3,\ \gamma_1, \gamma_2 < 2\}$:
Lemma~\ref{lem:sectoriality} (shift differences $\lfloor\gamma_i\rfloor$)
when $\{\gamma_1\} + \{\gamma_2\} < 1$ and neither $\gamma_i$ is an
integer, and Lemma~\ref{lem:orth} (all shift differences $\geq 2$)
otherwise. Uniformly, and also on $H$: since all forward gaps exceed
$1$, whenever two shifts $E_i[a]$, $E_j[b]$ of the four objects have
equal phase, $\Ext^1$ between them vanishes in both directions
(forward it is $\Hom^{1-k}$ with $k \geq 2$; backward and within $B$
it vanishes by Lemma~\ref{lem:ext}), so semistable objects split.
Either gives split sectoriality; the stables of
the outer factors are shifts of the corresponding exceptional
objects, and those of the orthogonal sum $B$ are its two simples
(direct sums are excluded). Chamber extent: as in
Lemma~\ref{lem:P1-extent}, a wall would require a stable extension
between sectors with subobject from the lower-phase sector, hence a
class in a backward $\Ext^1$, all of which vanish by
Lemma~\ref{lem:ext}; all phase alignments are pseudo-walls.
This argument also covers the hypersurface $H$, where the in-heart
phases of $\mathcal{O}$ and $\mathcal{O}(1,1)$ coincide: there the only
$\Ext^1$ between factor hearts is $\Hom(\mathcal{O}, B)$, whose
extensions are destabilised by their subobject from $B$, and
$\Ext^1$ vanishes in both directions between the shifts of
$\mathcal{O}$ and $\mathcal{O}(1,1)$ of equal phase, so semistable
objects split.
\end{proof}

\begin{Proposition}[Chamber entry at resonance]\label{prop:prod-entry}
Assume Convention~\ref{conv:P1} and $q_1 = q_2$, let $(\sigma_t)$ be
the path of Lemma~\ref{lem:prod-path}, and let $t_0$ be the unique
time with $g(t_0)=1$ (Lemma~\ref{lem:gap-monotone}). Then
$\gamma_1\equiv\gamma_2\equiv g$, and:
\begin{enumerate}
\item for $t<t_0$, $\sigma_t = c_t\cdot\sigma_{\beta_t,\omega_t}$ is
geometric;
\item at $t=t_0$ the central charge has real rank one: $\sigma_{t_0}$
is the degenerate glued stability condition with heart
$\langle\mathcal{O}[2],\mathcal{O}(1,0)[1],\mathcal{O}(0,1)[1],
\mathcal{O}(1,1)\rangle_{\mathrm{ext}}$, every object of which is
semistable of a single phase, the four exceptional objects being its
only stable objects up to shift. In particular the line sheaves
$\mathcal{O}_{D_1},\mathcal{O}_{D_2}$ ($D_j\in|h_j|$), of classes
$[\mathcal{O}(1,0)]-[\mathcal{O}]$ and
$[\mathcal{O}(0,1)]-[\mathcal{O}]$, with Jordan--H\"older factors
$\{\mathcal{O}(1,0),\mathcal{O}[1]\}$ and
$\{\mathcal{O}(0,1),\mathcal{O}[1]\}$ (via rotation of
$0\to\mathcal{O}\to\mathcal{O}(1,0)\to\mathcal{O}_{D_1}\to0$ and its
mirror image), the twisted line sheaves of classes
$[\mathcal{O}(1,1)]-[\mathcal{O}(1,0)]$ and
$[\mathcal{O}(1,1)]-[\mathcal{O}(0,1)]$, and the skyscrapers
$\mathcal{O}_p$ are strictly semistable at $t_0$: the mixed classes of
both channels meet a single wall, the simultaneity being forced by
\eqref{eq:locking} and unfolding under perturbation
(\S\ref{sec:epsilon});
\item for $t>t_0$, $\sigma_t$ lies in the region
$\{\gamma_1 > 1, \gamma_2 > 1\}$ of Lemma~\ref{lem:prod-extent}, so it
is split sectorial for \eqref{eq:coarseSOD}, its stable spectrum is
the four exceptional objects up to shift with the middle pair exactly
phase-locked, and it admits no binding objects. It lies in the
selection region of \eqref{eq:coarseSOD} at every such $t$ except the
single instant $g = \tfrac32$, where the path meets the hypersurface
$H$ of the proof of Lemma~\ref{lem:prod-extent}.
\end{enumerate}
\end{Proposition}

\begin{proof}
(1) is Lemma~\ref{lem:prod-path}(2), (4). (2): at $g=1$ each factor
ratio $Z^{(j)}(\mathcal{O}(1))/Z^{(j)}(\mathcal{O})$ is real negative,
so by \eqref{eq:prodZ} $Z_{t_0}$ takes values in
$\RR\cdot Z_{t_0}(\mathcal{O})$; $\sigma_{t_0}$ is glued ($g>\frac12$)
with all simple objects of one phase, \ie\ degenerate in the sense of
\cite{Mac07}. The listed objects lie in the heart up to shift by the
displayed sequences and the twisted Koszul complex
(Remark~\ref{rem:koszul}). (3) is Lemma~\ref{lem:prod-extent}; at
$g = \tfrac32$ the path lies on $H$, and $g$ is strictly increasing.
\end{proof}

\begin{figure}[t]
\centering
\includegraphics[width=0.56\linewidth]{fig-selection.pdf}
\caption{Schematic of the gap plane $(\gamma_1,\gamma_2)$ of
$\PP^1\times\PP^1$. Light grey: the glued region of
Lemma~\ref{lem:prod-path}(3); the white triangles are its complement in
the open quadrant, and on the diagonal it is $g>\tfrac12$. Darker
(blue): the region $\{\gamma_1,\gamma_2>1\}$ of
Lemma~\ref{lem:prod-extent}, split sectorial and, off the dashed
segment $H=\{\gamma_1+\gamma_2=3,\ \gamma_1,\gamma_2<2\}$, in the
selection region of \eqref{eq:coarseSOD}. At resonance the path is the
diagonal $\gamma_1=\gamma_2=g(t)$, traversed outward as $t$ grows:
geometric for $g<1$ and glued for $g>\tfrac12$
(Lemma~\ref{lem:prod-path}(4)), it crosses the single wall $g=1$ at
$t=t_0$ and meets $H$ only at $g=\tfrac32$
(Proposition~\ref{prop:prod-entry}). Off the diagonal only the regions
defined by the two lemmas are drawn; the figure does not show where the
glued region is geometric.}
\label{fig:selection}
\end{figure}

\begin{Remark}[The limit is a massless block]\label{rem:massless}
Along the path, for $\cos\theta\neq0$, $|Z_t(B)| \sim \pi/mt \to 0$
polynomially while the outer sectors separate exponentially: after any
overall normalisation, the middle block goes massless relative to the
heavy sector (at $\cos\theta=0$ all four masses coincide and only the
phases separate). For $\cos\theta\neq0$ we therefore expect the limit of
$\sigma_t$ to be not an interior point of
$\Stab$ but a boundary point of the augmented stability space
\cite{HLJR,RobAug} at which the block $B$ carries degenerate central
charge; we do not prove here that the path converges there. This is the multi-scale structure of \S\ref{sec:epsilon} at its
most degenerate. For every finite $t$, $\sigma_t$ is an interior
stability condition (Lemma~\ref{lem:prod-path}).
\end{Remark}

\begin{Remark}[Skyscrapers and other mixed classes]
\label{rem:koszul}
The skyscraper $\mathcal{O}_p$, of class
$[\mathcal{O}]-[\mathcal{O}(1,0)]-[\mathcal{O}(0,1)]
+[\mathcal{O}(1,1)]$, mixes all sectors; its eventual
Harder--Narasimhan factors are those of the twisted Koszul complex,
$\{\mathcal{O}(1,1),\ (\mathcal{O}(1,0)\oplus\mathcal{O}(0,1))[1],\
\mathcal{O}[2]\}$. More generally each adjacent channel carries
infinitely many mixed classes, not supported on a single factor (the twists
$\mathcal{O}_{D}(k)$, $k\in\ZZ$). We emphasize the structural point: the boundary of the
selection region is the failure locus of the
\emph{finitely many} inequalities $\gamma_1,\gamma_2>1$
of Lemma~\ref{lem:prod-extent}, together with the hypersurface $H$
there (the gluing inequalities themselves are those of
Lemma~\ref{lem:prod-path}(3)), and once these hold every mixed
class is automatically filtered; the infinite enumeration of
individual binding walls lives strictly on the geometric side of the
boundary. We do not undertake here the (finite-time, per-object) wall
bookkeeping for the $\mathcal{O}_D(k)$ and $\mathcal{O}_p$, which
belongs to the wall analysis of the general program rather than to
the entry statement. Along the path of Lemma~\ref{lem:prod-path} at
resonance the geometric side is $(0, t_0)$, and every binding object
lying in a shift of the heart of $\sigma_{t_0}$ is strictly semistable
at $t_0$ (Proposition~\ref{prop:prod-entry}(2)); we do not determine
which of them are stable for $t < t_0$.
\end{Remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{The perturbed resonance}\label{sec:epsilon}

We now switch on the deformation
\[
  q_1 = q\, e^{i\varepsilon}, \qquad q_2 = q, \qquad
  0 < \varepsilon \ll 1,
\]
which does not move the category (Lemma~\ref{lem:ext} is
$q$-independent) but unfolds the spectral resonance
(details in Appendix~\ref{app:eps}). The critical
values become $u = 2m(s_1 e^{i\varepsilon/2} + s_2)$; in
particular the middle splitting is, exactly,
\begin{equation}\label{eq:splitting}
  \Delta u_B \;:=\; u(\mathcal{O}(0,1)) -
  u(\mathcal{O}(1,0)) \;=\; 4m\bigl(e^{i\varepsilon/2}-1\bigr)
  \;=\; 2im\varepsilon \;-\; \tfrac{1}{2}m\varepsilon^2 \;+\;
  O(\varepsilon^3),
\end{equation}
purely imaginary at leading order.

\subsection{Two clocks}
By \eqref{eq:massrate}--\eqref{eq:phaseslope} applied to
\eqref{eq:splitting}, the internal separation of the block is
governed by two rates:
\begin{align}
  s_f &\;=\; \frac{1}{\pi}\,
  \Bigl|\, 2m\varepsilon\cos\theta +
  \tfrac{1}{2}m\varepsilon^2 \sin\theta \,\Bigr| + O(\varepsilon^3)
  && \text{(\emph{phase clock})},\label{eq:phaseclock}\\
  r_f &\;=\; m\varepsilon\,|\sin\theta| + O(\varepsilon^2)
  && \text{(\emph{mass clock})},\label{eq:massclock}
\end{align}
computed from
$\mathrm{Re}(\pm im\varepsilon\, e^{-i\theta}) =
\pm m\varepsilon\sin\theta$; $r_f$ is the rate per object, and the
relative rate of the two middle objects is $2r_f$
(Appendix~\ref{app:eps}). The two clocks are weighted by
\emph{complementary} projections of the splitting onto the ray: the
phase clock runs on $\cos\theta$, the mass clock on $\sin\theta$.
The coarse rates of \S\ref{sec:product} are unchanged to
$O(\varepsilon)$. Consequently the internal gap
$g_B(t) = \varphi_t(\mathcal{O}(1,0)) -
\varphi_t(\mathcal{O}(0,1))$ (the sign of $\varepsilon$ fixing the
orientation, and thereby selecting between the two
fine orderings of the middle pair), which by \eqref{eq:prodZ} is
exactly $g_B = g(\psi_1) - g(\psi_2)$, the difference of the $\PP^1$
gaps at $\psi_1 = \psi + \varepsilon/2$ and $\psi_2 = \psi$, reaches
order one at the \emph{crossover time}
\begin{equation}\label{eq:t1}
  t_1 \;=\; \frac{\pi}{2m\varepsilon\,|\cos\theta|}\,
  \bigl(1 + O(\varepsilon)\bigr)
  \quad (\cos\theta \neq 0),
  \qquad
  t_1 \;=\; \frac{2\pi}{m\varepsilon^2 |\sin\theta|}\,
  \bigl(1 + O(\varepsilon)\bigr)
  \quad (\cos\theta = 0),
\end{equation}
the second formula arising because at $\cos\theta = 0$ the leading
imaginary part of \eqref{eq:splitting} drops out of the phase
projection and the $O(\varepsilon^2)$ real part takes over. Even the
scale hierarchy of the crossover is thus ray-dependent.

\subsection{Wall splitting}
The central charge factorises,
$Z_t(\mathcal{O}(a,b)) = Z^{(1)}_t(\mathcal{O}(a))\,Z^{(2)}_t(\mathcal{O}(b))$
by \eqref{eq:prodZ}, so each coarse gap is a $\PP^1$
gap $g(\psi_1)$ or $g(\psi_2)$ with $\psi_1-\psi_2=\varepsilon/2$, and
$g_B = g(\psi_1)-g(\psi_2)$ exactly. The single wall of
Proposition~\ref{prop:prod-entry} therefore unfolds into two double
walls, at $2mt = \tau_0(\psi_1)$ and $2mt=\tau_0(\psi_2)$ (the times
$t_0^{(1)}, t_0^{(2)}$ of Lemma~\ref{lem:prod-path}), each carrying one
channel-1 and one channel-2 destabilization: at the first factor's wall
$\mathcal{O}_{D_1}$ and the twisted line sheaves of class
$[\mathcal{O}(1,1)] - [\mathcal{O}(0,1)]$, at the second
$\mathcal{O}_{D_2}$ and those of class
$[\mathcal{O}(1,1)] - [\mathcal{O}(1,0)]$. At each of the two walls
one factor of \eqref{eq:prodZ} degenerates to real rank one. Their
separation is $O(\varepsilon)$, and nonzero for small
$\varepsilon \neq 0$ because $\tau_0$ is real-analytic and not
constant. Indeed, $\tau_0$ is real-analytic by the implicit function
theorem, the crossing of Lemma~\ref{lem:gap-monotone} being transversal;
and $\tau_0(\psi)\to\infty$ as $\psi\to0^+$, since the gap $g$ is
continuous on $[0,\infty)\times[0,\pi]$ (proof of
Lemma~\ref{lem:gap-monotone}) and on the positive axis equals
$\tfrac1\pi\arg\bigl(1+i\pi I_0/K_0\bigr)<\tfrac12$, so that it stays
below $1$ for $\tau$ in compacts and $\psi$ near $0$. So for fixed $\psi$
the separation is a real-analytic function of $\varepsilon$ that is not
identically zero. At $\cos\theta = 0$, where $\tau_0$ is stationary by the
symmetry of Lemma~\ref{lem:gap-monotone}, it is $O(\varepsilon^2)$.
Numerically $\tau_0$ is unimodal in $\psi$, and the separation is of
exact order $\varepsilon$ for $\cos\theta \neq 0$ (for instance
$\Delta\tau_0 \approx -0.350\,\varepsilon$ at $\psi = 0.3\pi$) and of
exact order $\varepsilon^2$ at $\cos\theta = 0$
($\Delta\tau_0 \approx 0.0995\,\varepsilon^2$).

\subsection{The crossover is not a wall}

\begin{Proposition}\label{prop:not-a-wall}
For every sufficiently small $\varepsilon$ (including
$\varepsilon = 0$) and every $t > t_0^{\max}$ (the later of the two
walls; $t_0^{\max} = t_0$ for $\varepsilon = 0$), the stable spectrum
of $\sigma_t$ is the four exceptional objects up to shift, and
$\sigma_t$ is split sectorial for the \emph{fine}
decomposition $\langle \mathcal{O}, \mathcal{O}(0,1),
\mathcal{O}(1,0), \mathcal{O}(1,1)\rangle$ as well as for the coarse
one. In particular no change of stable spectrum, and no wall, occurs
at the crossover time $t_1$ of \eqref{eq:t1}: objects of mixed middle
class are direct sums $E_1[j] \oplus E_2[k]$ with $E_i$ in the two
orthogonal summands of $B$, semistable for some $j,k$ only at the
times where $g_B(t)\in\ZZ$ (a discrete set for $\varepsilon\neq0$, all $t$ for $\varepsilon=0$), and never stable.
\end{Proposition}

\begin{proof}
Complete orthogonality of the middle pair (Lemma~\ref{lem:ext}, valid
for all $q_i$) makes the Collins--Polishchuk condition between its
factors vacuous and forbids indecomposable objects of mixed middle
class. For $t > t_0^{\max}$ both gaps exceed $1$
(Lemma~\ref{lem:gap-monotone}), the path is glued
(Lemma~\ref{lem:prod-path}), and the uniform splitting argument in
the proof of Lemma~\ref{lem:prod-extent} applies to the fine
collection, whose
forward gaps $g_1, g_2, g_2, g_1$ all exceed $1$. The alignment
condition $g_B \in \ZZ$ is the integer-alignment criterion following
Definition~\ref{def:sectorial} (machine-checked, together with the
resulting spacing $1/s_f$ of the alignment times when $g_B$ grows at
the rate $s_f$).
\end{proof}

What changes at $t_1$ is not the chamber but the \emph{region}: for
$t_0 \ll t \ll t_1$ the configuration is metrically three-block (the
internal gap is $\ll 1$), for $t \gg t_1$ four-block. We expect the
limit of the path to be a two-level point of the augmented boundary
(cf.\ Remark~\ref{rem:massless}). Its first
level is the coarse separation \eqref{eq:coarseSOD}, at the rate $s$
of \eqref{eq:sdef}; its second level is the internal separation of
the block $B$, at the rate $s_f$ of \eqref{eq:phaseclock}. Their
ratio is
$s_f/s = (\varepsilon/2)|\cot\theta| + O(\varepsilon^2)$.  As
$\varepsilon \to 0$ the second level collapses and the limit point
moves into the deeper three-block region.

\begin{Remark}[Two layers]\label{rem:layers}
  The analysis separates into two independent layers:

  \begin{enumerate}
\item The
\emph{chamber picture} (walls, binding morphisms, changes of stable
spectrum) is a finite-time, stability-theoretic structure; in this
model it is entirely coarse and entirely $\varepsilon$-robust
(Proposition~\ref{prop:not-a-wall}).
\item The \emph{region picture} (scale
crossovers, level structure, classification of limits) is an
asymptotic, augmented-boundary structure \cite{HLJR,RobAug}; in this
model it carries all the $\varepsilon$-dependence, including the
ray-dependent degeneration type visible in
\eqref{eq:phaseclock}--\eqref{eq:massclock}.
  \end{enumerate}
  
The compatibility program for the cubic fourfold should be
organized with this separation in place: the chamber statement
there is a statement in the first layer; the convergence of the
quantum path is a statement in the second.
\end{Remark}

\begin{Remark}[Coupled and uncoupled pairs]\label{rem:coupled-preview}
The middle block of \S\ref{sec:product} is the minimal
\emph{uncoupled} two-class degeneracy: vanishing skew (Euler) pairing,
no binding morphism, no wall, and all phenomena in the region picture.
Its minimal coupled counterpart --- skew pairing $\pm1$, a genuine two-sided
wall, and transcendental rather than solvable Riemann--Hilbert data ---
is the $A_2$ structure developed in \S\ref{sec:A2}, and the two are
the minimal local models of a two-class interaction. Larger pairings
need not be transcendental: the pair $\langle\mathcal{O},
\mathcal{O}(1)\rangle$ on $\PP^1$ has pairing $2$ and Bessel-solvable
data.

The $A_2$ lattice of $K_{\mathrm{num}}(\AX)$ is not the coupled model:
there $\chi$ is symmetric, with $\chi(\lambda_1,\lambda_2) = 1$ and
$\chi(\lambda_i,\lambda_i) = -2$, so its skew pairing vanishes, as in the
uncoupled block, but $\chi$ itself does not, and it has no spherical
classes; for very general $X$ there are no walls in $\AX$. What it shares with the $A_2$ quiver is the $\ZZ_3$-symmetric
point: the ratio $\varpi(\lambda_2)/\varpi(\lambda_1) = \zeta_3$ of
Lemma~\ref{lem:zero-sector} is the fixed point of
$\tau \mapsto -(\tau+1)/\tau$, the action of $\Psi$ on
$Z(\lambda_2)/Z(\lambda_1)$, which is also the $\mu_3$-orbifold point of the
space of stability conditions of the $A_2$ quiver \cite{BQS}, which lies
inside the three-state chamber.
\end{Remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{The cubic fourfold: terminality, entry and protection}
\label{sec:cubic}

We now assemble what the models imply for the motivating case. Let
$X \subset \PP^5$ be a smooth cubic fourfold, with Kuznetsov
decomposition
\begin{equation}\label{eq:kuzSOD}
  \Db(X) \;=\; \bigl\langle\, \AX,\; \mathcal{O}_X,\;
  \mathcal{O}_X(1),\; \mathcal{O}_X(2)\,\bigr\rangle,
\end{equation}
where $\AX$ is a connected Calabi--Yau category of dimension two,
$S_{\AX} \cong [2]$ \cite{Kuz10,KuzCY}, with Mukai lattice $\Mukai$
\cite{AT}. Bridgeland stability conditions on $\AX$ exist and satisfy
a support property controlled by the $A_2$-lattice \cite{BLMS}; for
very general $X$ one has $K_{\mathrm{num}}(\AX) \cong A_2$. On the
spectral side, quantum multiplication $c_1(X)\star$ on
$QH^\bullet(X)$ has three simple nonzero eigenvalues
$u_0, u_1, u_2 = 9, 9\zeta_3^{\pm1}$, $\zeta_3=e^{2\pi i/3}$, permuted cyclically by the
Galois symmetry of the quantum parameter, together with the
eigenvalue $0$ of multiplicity $24 = \dim H^\bullet(X) - 3$, which
carries the $K3$ atom \cite{KKPY}. Concretely, the ambient quantum
ring is $(H^\bullet_{\mathrm{amb}}(X), \star_0) \cong
\CC[h]/(h^2(h^3 - 27))$ \cite{SS}, so the $0$-eigenspace is the sum
of a two-dimensional \emph{Jordan block} on the ambient part and the
$22$-dimensional primitive cohomology: the
atom's block is not semisimple even before the primitive part is
added. For the natural charge and $0<\theta<\pi/6$, a glued, quasi-convergent lifted path
for large $t$ with limiting decomposition $\mathbb{D}_\theta$ is constructed in
Proposition~\ref{prop:natural-tail}. For a twisted fundamental solution
and the same rays we construct a lifted quantum central charge path, quasi-convergent with
limiting decomposition \eqref{eq:kuzSOD}, in
Proposition~\ref{prop:twisted-path}, which, for a suitable choice of the twist, reaches any given
glued condition of the form in its part (b).

\subsection{Terminality of the coarse regions}

The perturbed model of \S\ref{sec:epsilon} clarifies what a finer
region picture for the cubic fourfold would require: a deformation (of
the variety in its moduli) splitting
the rank-$24$ eigenvalue-zero block into sub-blocks whose phases a
ray could then separate, together with the categorical shadow of that
splitting inside $\AX$. Both requirements fail, for known reasons,
which we record together as Proposition~\ref{prop:terminality}.

The following lemma is standard. For $\Db(X)$ of a connected variety
indecomposability into orthogonal summands is \cite[Ex.~3.2]{Bri99}, and the argument below,
using that a Serre functor $S\cong[n]$ turns semiorthogonality into
orthogonality, applies verbatim to any Calabi--Yau category with
$\HH^0=\CC$.

\begin{Lemma}\label{lem:CY-indec}
Let $\mathcal{C}$ be a triangulated category with Serre functor
$S_{\mathcal{C}} \cong [n]$ for some $n \in \ZZ$ and
$\HH^0(\mathcal{C}) = \CC$. Then $\mathcal{C}$ admits no nontrivial
semiorthogonal decomposition. In particular $\AX$ (with $n = 2$)
admits none.
\end{Lemma}

\begin{proof}
Suppose $\mathcal{C} = \langle \mathcal{B}, \mathcal{C}'\rangle$ with
$\Hom(\mathcal{C}', \mathcal{B}) = 0$. Serre duality gives, for
$b \in \mathcal{B}$, $c \in \mathcal{C}'$,
\[
  \Hom(b, c) \;\cong\; \Hom\bigl(c, S_{\mathcal{C}}\, b\bigr)^\vee
  \;=\; \Hom\bigl(c, b[n]\bigr)^\vee \;=\; 0,
\]
so the decomposition is fully orthogonal:
$\mathcal{C} = \mathcal{B} \oplus \mathcal{C}'$. An orthogonal
decomposition splits the identity functor, whence
$\HH^0(\mathcal{C}) \cong \HH^0(\mathcal{B}) \oplus
\HH^0(\mathcal{C}')$ contains two orthogonal idempotents,
contradicting $\HH^0(\mathcal{C}) = \CC$ unless one factor vanishes.
For $\AX$, connectedness $\HH^0(\AX) = \CC$ is part of its structure
as a connected CY2 category \cite{KuzCY}. (In specific cases the
$\HH^0$-hypothesis can be bypassed: for the $A_2$ category of
\S\ref{sec:A2}, an orthogonal splitting would separate the simples
against $\Ext^1(S_1,S_2)\neq 0$.)
\end{proof}

\begin{Proposition}[Terminality]\label{prop:terminality}
For every smooth cubic fourfold $X$ and every ray \eqref{eq:ray}:
\begin{enumerate}
\item \textup{(no $\varepsilon$-direction)} The spectrum of
$c_1\star$ consists of three simple nonzero eigenvalues and $0$ with
multiplicity $24$.  It is the same for every smooth cubic fourfold: the
small quantum product is assembled from genus-zero Gromov--Witten
invariants, which are deformation invariants, and smooth cubic
fourfolds form a single deformation class, so the constancy follows
from the computation at a single (very general) point
\cite[\S 6.2]{KKPY}, available also through the ambient quantum ring
\cite{SS} (see \cite{HYZZ} for the uniqueness of
the spectral decomposition of the associated $F$-bundle). No
deformation of $X$ unfolds the spectral degeneracy carrying the
atom.
\item \textup{(no semiorthogonal splitting)} In the multi-scale
formalism of \cite{HLJR,RobAug}, a refinement of the limiting
decomposition \eqref{eq:kuzSOD} within the factor $\AX$, either by a
finer decomposition of \cite[Prop.~2.21]{HLJR} or by an admissible
multi-scale decomposition \cite[Def.~3.29]{RobAug}, would induce a
nontrivial semiorthogonal decomposition of $\AX$, which does not exist by
Lemma~\ref{lem:CY-indec}. A refinement of $\AX$ by the filtration of
\cite[Thm.~2.30]{HLJR}, whose steps are thick subcategories that need not
be admissible, is not excluded by this argument; along the quasi-convergent
lifts of the quantum central charge on a ray in $S_X=\{-\pi/2<\arg z<7\pi/6\}$ (the sector $S_Y$ of Lemma~\ref{lem:zero-sector} for $Y=X$) it is excluded by
Proposition~\ref{prop:fourfold-single-scale}, for every smooth cubic
fourfold.
\end{enumerate}
Consequently the coarse region picture, the multi-scale decomposition
\eqref{eq:kuzSOD} with the block $\AX$ unrefined, is terminal for
spectral splittings and for refinements of the two kinds in~(2), and, along
the quasi-convergent lifts of the quantum central charge on a ray in $S_X$,
for the filtration of \cite[Thm.~2.30]{HLJR} induced by the path, when the
limiting decomposition has $\AX$ as a factor
(Proposition~\ref{prop:fourfold-single-scale}): the
two-level structure of \S\ref{sec:epsilon}, and the crossover time
$t_1$, have no analogue for the cubic fourfold.
\end{Proposition}

\begin{proof}
The spectral half is the deformation invariance of small quantum
cohomology, which reduces the constancy of the rank-$24$ block to the
computation at one cubic \cite{SS},
\cite[\S6.2]{KKPY}; this is (1), as recalled in the statement. The
categorical half is Lemma~\ref{lem:CY-indec}: (2) is that lemma
combined with two facts. The factors of the decomposition of
\cite[Prop.~2.21]{HLJR} contained in $\AX$ form a semiorthogonal
decomposition of $\AX$. In an admissible multi-scale decomposition every
subcategory $\mathcal{C}_{\le w}$ is admissible in $\Db(X)$
\cite[Lemma~3.31(2)]{RobAug}. If $\mathcal{C}_{\le u_1}\subset\mathcal{C}_{\le u_2}$ are
consecutive steps with $\mathcal{C}_{\le u_1}^{\perp}\cap\mathcal{C}_{\le u_2}\subset\AX$, this
subquotient is admissible in $\mathcal{C}_{\le u_2}$, as the orthogonal of an admissible
subcategory inside an admissible subcategory \cite{BK89}, hence in $\Db(X)$, hence in $\AX$, and a
nonzero proper admissible subcategory of $\AX$ gives a nontrivial semiorthogonal decomposition of
$\AX$. The filtration of
\cite[Thm.~2.30]{HLJR} in general refines \cite[Prop.~2.21]{HLJR} only by
thick subcategories, and these need not be admissible: for a curve of
genus $g\ge2$, whose derived category is indecomposable, such filtrations
occur and are never admissible \cite[\S4.2]{HLJR}. So (2) says nothing
about them; along the quasi-convergent lifts of the quantum central charge
on a ray in $S_X$ they are excluded, for every smooth cubic fourfold, by
Proposition~\ref{prop:fourfold-single-scale}. The final statement
combines the two: a finer region picture would require a splitting of the
eigenvalue-zero block (excluded by (1)); its categorical counterpart, a
semiorthogonal splitting of $\AX$, is excluded by (2).
\end{proof}

\begin{Remark}[The resonant model as the boundary case]
\label{rem:boundary-case}
The product at resonance (\S\ref{sec:product}) is the
situation in which both clauses of
Proposition~\ref{prop:terminality} fail: the block $B$ has
$\HH^0(B) = \CC^2$ (cf. the assumptions of Lemma~\ref{lem:CY-indec})
and the deformation
$q_1/q_2 = e^{i\varepsilon}$ can be viewed as a spectral direction.
\end{Remark}

\begin{Remark}[Rigidity is protection]\label{rem:rigidity}
The constancy of the atom over moduli does not make the monodromy clause of the
original formulation (Remark~\ref{rem:original}) vacuous: in the terms of
\S\ref{sec:epsilon}, part~(1) of Proposition~\ref{prop:terminality} excludes the
spectral splitting of the block that changes the region layer of the models, and
part~(2) a refinement of $\AX$ in the limit of either kind named there, so that,
along every path, the block carrying the atom is neither split nor refined
semiorthogonally or admissibly, and, along the quasi-convergent lifts of the
quantum central charge on a ray in $S_X$, it is not refined by the filtration of
\cite[Thm.~2.30]{HLJR} induced by the path, when the limiting decomposition has
$\AX$ as a factor, for every smooth cubic fourfold
(Proposition~\ref{prop:fourfold-single-scale}); for other paths this is open.
\end{Remark}

\subsection{Entry and protection along glued quantum paths}
\label{subsec:entry}

Throughout this section, rays $\theta$ are taken outside the finite
degenerate set
\begin{equation}\label{eq:degenerate}
  \bigl\{\theta : \operatorname{Im}\bigl((u_i - u_j)e^{-i\theta}\bigr)
  = 0 \text{ for some } i \neq j \bigr\}
  \;\cup\;
  \bigl\{\theta : \operatorname{Im}\bigl(u_i e^{-i\theta}\bigr) = 0
  \text{ for some } i \bigr\}.
\end{equation}
The lifted quantum paths considered here are glued stability
conditions \cite{CP} of the form
\begin{equation}\label{eq:krz-path}
  \sigma_t \;=\; \eta_t * \tau_t * \eta'_t,
  \qquad \tau_t \;=\; \tilde g_t \cdot \tau_0 ,
\end{equation}
in the parameter $t \to +\infty$ of \eqref{eq:ray}. Here $\tau_0$ is
a fixed stability condition on $\AX$; $\tilde g_t$ is a path in
$\widetilde{GL}{}^+_2(\RR)$ lifting the variation of the central
charge on $K_{\mathrm{num}}(\AX)$; and $\eta_t$, $\eta'_t$ are the
stability conditions on the exceptional factors preceding and
following $\AX$ in which each exceptional object $E_j$ is stable of
phase $\varphi_t(E_j)$ and enters the heart with the shift
$k_j(t) = 1 - \lceil \varphi_t(E_j) \rceil$ \cite{Mac07}. The central
charges are built from the quantum central charge $Z_z$ at $\tau=0$
\cite{Iri09}, \cite[\S3.8]{GGI}, a linear form on $H^\bullet(X;\CC)$,
evaluated on objects as
$Z_z(E)=Z_z(\widehat\Gamma_X\,\mathrm{Ch}\,E)$; we write $\Phi_z(\alpha)$
for the flat section with $Z_z(\alpha)=(2\pi z)^{\dim X/2}\int_X
\Phi_z(\alpha)$. With these conventions, which agree with
\eqref{eq:saddle}, a class carried by the eigenvalue $u$ has central
charge of exponential order $e^{-u/z}$ (see \eqref{eq:simple-asym}
below), hence phase slope $c_u=-\operatorname{Im}(ue^{-i\theta})/\pi$
along \eqref{eq:ray}.

Two such paths are considered for the cubic fourfold on the rays
$0<\theta<\pi/6$, none of which lies in \eqref{eq:degenerate}. A
\emph{natural glued path} is a continuous path $(\sigma_t)_{t\ge t'}$
of the form \eqref{eq:krz-path}, glued from
\[
  \mathbb{D}_\theta=\bigl\langle\mathcal{O}(-1),\,\AX,\,\mathcal{O},\,
  \mathcal{O}(1)\bigr\rangle
\]
(Proposition~\ref{prop:natural-sod}), whose central charge is the
natural charge $Z_{z_t}$, $z_t=e^{i\theta}/t$. Such a path exists for
large $t$, for every smooth cubic fourfold, and the path so constructed
is quasi-convergent with limiting decomposition $\mathbb{D}_\theta$
(Proposition~\ref{prop:natural-tail}); by \S\ref{subsec:paths} a lift
is fixed by its value at one time. The \emph{twisted path} lifts
$Z_{z_t}\circ A$ for a matrix $A$; for large $t$ it is glued from
\eqref{eq:kuzSOD} and quasi-convergent by \cite[Thm.~3.15]{HLJR}
(Proposition~\ref{prop:twisted-path}(a)), and, for a suitable choice of $A$, it extends back,
glued at every time, to any glued condition of the form in
Proposition~\ref{prop:twisted-path}(b).

Both rest on an exact symmetry of the quantum central charge of a
cubic.

\begin{Lemma}[Rotation symmetry]\label{lem:z3-symmetry}
Let $Y\subset\PP^{n+1}$ be a smooth cubic of dimension $n\in\{3,4\}$
and index $r=n-1$, put $\zeta=e^{2\pi i/r}$, use the branch
$\log(\zeta z)=\log z+2\pi i/r$, and let $\iota$ act on $H^p(Y)$ as
multiplication by $e^{\pi ip/r}$. Then, for every $\alpha\in
H^\bullet(Y;\CC)$,
\[
  \Phi_{\zeta z}(\alpha)=\zeta^{n/2}\,\iota^{-1}\,
  \Phi_z\bigl(e^{2\pi ih}\alpha\bigr),
  \qquad
  Z_{\zeta z}(\alpha)=Z_z\bigl(e^{2\pi ih}\alpha\bigr);
\]
in particular $Z_{\zeta z}(E)=Z_z(E(1))$ for every object $E$.
Moreover, $Z_z$ vanishes on $H^\bullet_{\mathrm{amb}}(Y)^\perp$.
\end{Lemma}

\begin{proof}
The fundamental solution is $\Phi_z=S(z)\,z^{-\mu}z^{\rho}$
\cite[Prop.~2.3.1]{GGI}, with $S(z)$ the Givental operator,
$\rho=c_1(Y)\cup{}=rh\cup{}$, and $\mu=\tfrac12(p-n)$ on $H^p(Y)$. The
small quantum product at $\tau=0$ is graded, the curve classes of
degree $d$ contributing in degree $-2rd$; hence $\iota$ is a ring
automorphism for it, and $S(\zeta z)=\iota^{-1}S(z)\,\iota$. Moreover
$(\zeta z)^{-\mu}=\zeta^{n/2}\iota^{-1}z^{-\mu}$ and
$(\zeta z)^{\rho}=z^{\rho}e^{2\pi ih}$; multiplying gives the first
identity. The second follows from
$(2\pi\zeta z)^{n/2}=\zeta^{n/2}(2\pi z)^{n/2}$ and $\int_Y\iota^{-1}x
=\zeta^{-n}\int_Yx$, and the third from $\widehat\Gamma\,\mathrm{Ch}\,
E(1)=e^{2\pi ih}\,\widehat\Gamma\,\mathrm{Ch}\,E$. Finally,
$\int_Y\Phi_z(\alpha)=\int_YJ(-z)\cup z^{-\mu}z^{\rho}\alpha$, with
$J(-z)=S(z)^*\mathbf{1}$ the $J$-function; since $r\ge2$, $J$ equals the
$I$-function \cite{Giv96}, which lies in $H^\bullet_{\mathrm{amb}}(Y)$.
For $\alpha\perp H^\bullet_{\mathrm{amb}}(Y)$ one has $h\cup\alpha=0$,
so $z^{-\mu}z^{\rho}\alpha$ is a multiple of $\alpha$, and the integral
vanishes.
\end{proof}

For an eigenvalue $u$ of $c_1(X)\star$ and an admissible direction
$\psi$, let $\mathcal{A}_u(\psi)\subset H^\bullet(X;\CC)$ be the space
of classes $\alpha$ such that $e^{u/z}\Phi_z(\alpha)$ has moderate
growth as $z\to0$ in a sector $|\arg z-\psi|<\pi/2+\epsilon$; these
spaces give a decomposition of $H^\bullet(X;\CC)$, with $\dim
\mathcal{A}_u(\psi)$ the multiplicity of $u$
\cite[Lemma~3.5, Rem.~3.6]{SS}, which apply since the quantum
connection of a smooth cubic of dimension $\ge3$ is of exponential type
\cite[Prop.~7.4]{SS}. Here a direction $\psi$ is
\emph{admissible} if $\operatorname{Im}((u-u')e^{-i\psi})\neq0$ for all
$u\neq u'$ in the spectrum, that is, $\psi\not\equiv\arg(u-u')\bmod\pi$
(\cite[\S2.5]{GGI}; this is the $C$-genericity of \cite[\S2.1]{SS}).

The asymptotics of the classes in a line $\mathcal{A}_u(\theta)$ follow from
the next lemma. We state it for a smooth cubic $V$ of dimension $3$ or $4$,
with $K=c_1(V)\star_0$, the quantum connection
$\nabla_{z\partial_z}=z\partial_z-z^{-1}K+\mu$, its fundamental solution
$\Phi_z$, and the spaces $\mathcal{A}_u(\psi)$ defined as above; the
connection is of unramified exponential type \cite[Prop.~7.4]{SS}. The other
eigenvalues may carry non-semisimple blocks, as $0$ does for the cubics.

\begin{Lemma}[A simple eigenvalue]\label{lem:simple-asym}
Let $\lambda_1,\dots,\lambda_k$ be the distinct eigenvalues of $K$, with
algebraic multiplicities $N_1,\dots,N_k$, and let $\theta$ be a direction.
\begin{enumerate}
\item There are $r,\kappa>0$ and, on
$S=\{0<|z|\le r,\ |\arg z-\theta|\le\kappa\}$, a fundamental matrix of flat
sections $P(z)e^{-\Lambda/z}F(z)$, $\Lambda=\operatorname{diag}(\lambda_iI_{N_i})$,
$F=\operatorname{diag}(F_1,\dots,F_k)$, such that $P$ has an asymptotic
expansion $P\sim\Psi+P_1z+P_2z^2+\cdots$ on $S$, the columns of $\Psi$ in the
$i$th block span the generalised $\lambda_i$-eigenspace of $K$, and
$\max(\|F_i\|,\|F_i^{-1}\|)\le C\exp(\delta|z|^{-p})$ on $S$ for some
$C,\delta>0$ and $0<p<1$.
\item Let $s=Pe^{-\Lambda/z}Fv$, $v=(v_1,\dots,v_k)$, be a flat section on $S$,
$c\in\CC$ and $\varphi$ a direction in $S$ with $\|e^{c/z}s(z)\|\le C|z|^{-N}$ on
the ray $\arg z=\varphi$. Then $v_i=0$ for every $i$ with
$\operatorname{Re}((\lambda_i-c)e^{-i\varphi})<0$.
\item Suppose that $\theta$ is admissible and that the connection is of
unramified exponential type. Then its exponential factors are the
$e^{-\lambda_i/z}$, the regular part at $\lambda_i$ has rank $N_i$, and
$\dim\mathcal{A}_{\lambda_i}(\psi)=N_i$ for admissible $\psi$. Let
$u=\lambda_1$ be simple, $N_1=1$, and $\varepsilon_u$ the idempotent
of the local factor of the quantum ring at $u$. Then $F_1$ may be taken equal to
$1$, the first column $p(z)$ of $P$ has $p(0)\in\CC^\times\varepsilon_u$, and,
after shrinking $\kappa$, there are $m>0$ and, for every
$0\neq\alpha\in\mathcal{A}_u(\theta)$, a constant $a\neq0$ with
$e^{u/z}\Phi_z(\alpha)=a\,p(z)+O(e^{-m/|z|})$ uniformly on $S$. In particular,
on $S$,
\begin{equation}\label{eq:simple-asym}
  \log Z_z(\alpha)=C-u/z+\tfrac{\dim V}{2}\log z+\epsilon(z),
\end{equation}
with $\epsilon$ holomorphic on the interior of $S$ and $\epsilon(z)=O(z)$
uniformly on $S$.
\item If, in \textup{(3)}, $\operatorname{Re}(\lambda_ie^{-i\theta})<
\operatorname{Re}(ue^{-i\theta})$ for $i\ge2$, then every flat section $s$ with
$\|e^{u/z}s(z)\|\le C|z|^{-N}$ on the ray $\arg z=\theta$ is $\Phi(\alpha)$ for
some $\alpha\in\mathcal{A}_u(\theta)$, a line.
\end{enumerate}
Admissibility is used only in \textup{(3)} and \textup{(4)}. Parts
\textup{(1)} and \textup{(2)} hold about every direction, for every
connection $\partial_z-z^{-2}A(z)$ with $A$ holomorphic at $0$ and
$\lambda_i$ the eigenvalues of $A(0)$.
\end{Lemma}

\begin{proof}
(1) There is a gauge transformation $P$ on a sufficiently narrow closed
sector $S$ about $\theta$, with the asymptotic expansion of (1), such that
$P^{-1}\nabla_{\partial_z}P=\partial_z-z^{-2}C(z)$ with
$C=\operatorname{diag}(C_1,\dots,C_k)$ block-diagonal, $C_i$ of size $N_i$,
$C_i\sim C_{i,0}+C_{i,1}z+\cdots$ and $C_{i,0}-\lambda_i$ nilpotent: under
unramified exponential type this is the lifting of the formal decomposition
with coefficients having an asymptotic expansion,
\cite[Thm.~12.5]{Sab-Stokes} in one variable (the formal decomposition is
compatible with the lattice by the proof of \cite[Cor.~3.2]{SS}), and then
$F_i$ is a fundamental solution of the regular part at $\lambda_i$, with
$\|F_i^{\pm1}\|\le C|z|^{-M}$; for a general connection of this form it is
a theorem of Sibuya \cite{Sib62}, \cite[Thm.~12.2]{Was}. Then
$e^{\lambda_i/z}\circ(\partial_z-z^{-2}C_i)\circ e^{-\lambda_i/z}=
\partial_z-z^{-2}(C_i-\lambda_i)$ has a nilpotent leading term, and every
fundamental solution $F_i$ of it satisfies the bound of (1) for
$1-1/N_i<p<1$ \cite[Lemma~5.4.1]{Sib90}. This is the proof of
\cite[Prop.~3.2.1(1),(2)]{GGI}, stated there at $\tau=0$ for a Fano manifold
with Property~$\mathcal{O}$ and $\theta=0$; it uses only the form
$\partial_z-z^{-2}A(z)$ of the connection and the grouping of the eigenvalues
of $A(0)$, and the rotation $z\mapsto e^{i\theta}z$ preserves this form.

(2) The $i$th block of $P^{-1}s$ is $e^{-\lambda_i/z}F_iv_i$, and $P^{-1}$ is
bounded on $S$, since the blocks of $\Psi$ span the generalised eigenspaces
and so $\Psi$ is invertible. If
$\operatorname{Re}((\lambda_i-c)e^{-i\varphi})=-m_\varphi<0$, then on the ray
\[
\|v_i\|\le\|e^{(\lambda_i-c)/z}F_i^{-1}\|\,\|e^{(c-\lambda_i)/z}F_iv_i\|
\le C'e^{-m_\varphi/|z|+\delta|z|^{-p}}|z|^{-N}\to0 ,
\]
so $v_i=0$; this is the argument of the proof of \cite[Prop.~3.3.1]{GGI}.

(3) \emph{Ranks.} The proof of \cite[Cor.~3.2]{SS} uses only the exponential
type and the lattice $H^\bullet(V)\otimes\mathcal{O}$, on which $z^2\nabla_{\partial_z}$
has the value $-K$ at $z=0$; it gives the exponential factors and the ranks,
and \cite[Lemma~3.5, Rem.~2.44]{SS} the dimensions.

\emph{The block of $u$.} As in \cite[proof of Prop.~3.2.1(3)]{GGI},
$F_1=z^cg(z)$ with $g\sim a_0+a_1z+\cdots$, $a_0\neq0$, and the term of order
$z$ of the flat-section equation gives $(\mu+c)a_0\,p(0)\in\operatorname{Im}(K-u)$,
where $p(0)$ spans the $u$-eigenline. That line is the ideal
$\varepsilon_u\star H^\bullet(V)$ of the quantum ring, so $p(0)\in\CC^\times
\varepsilon_u$; and $\varepsilon_u$ is even, since it is the $u$-component of
$\mathbf{1}$ and the projections to the generalised eigenspaces of the even
operator $K$ preserve parity. Since $K$ is self-adjoint for the Poincar\'e
pairing, $\operatorname{Im}(K-u)$ is orthogonal to $\varepsilon_u$; as $u$ is
simple, $\operatorname{Im}(K-u)$ is a complement of $\CC\varepsilon_u$, so
$(\varepsilon_u,\varepsilon_u)\neq0$ by nondegeneracy; and
$(\mu\varepsilon_u,\varepsilon_u)=0$ as $\mu$ is skew-adjoint and the pairing is
symmetric on even classes. Hence $c\,(\varepsilon_u,\varepsilon_u)=0$, $c=0$, and
$g$ is absorbed into $p$ (\cite[Lemma~3.2.2]{GGI}, which uses neither the Fano
condition nor Property~$\mathcal{O}$ once $u$ is simple). The flat section of
$u$ on $S$ is $s_u=e^{-u/z}p(z)$.

\emph{Exclusion.} Shrink $\kappa$ so that, for each $i\ge2$, either
$\operatorname{Re}((\lambda_i-u)e^{-i\varphi})\ge2m$ for all $\varphi$ in $S$, or
$\operatorname{Re}((\lambda_i-u)e^{-i\varphi})\le-2m$ for all $\varphi$ in $S$, or
$\operatorname{Re}((\lambda_i-u)e^{-i\theta})=0$; in the last case, a tie of
real parts, $\varphi\mapsto\operatorname{Re}((\lambda_i-u)e^{-i\varphi})$ has a
simple zero at $\theta$, since $\lambda_i\neq u$, and so takes both signs on
$S$. Let $0\neq\alpha\in\mathcal{A}_u(\theta)$ and
$\Phi_z(\alpha)=Pe^{-\Lambda/z}Fv$. The bound defining $\mathcal{A}_u(\theta)$
holds on every ray of $S$, so by (2), applied on a ray of $S$ on which
$\operatorname{Re}((\lambda_i-u)e^{-i\varphi})<0$, $v_i=0$ for all $i\ge2$ of
the second and third kinds; as $v$ is constant, the block of a tied
eigenvalue is then absent on the whole of $S$. The remaining blocks
contribute $O(e^{-2m/|z|+\delta|z|^{-p}})$ to $e^{u/z}\Phi_z(\alpha)$. Hence
$e^{u/z}\Phi_z(\alpha)=v_1p(z)+O(e^{-m/|z|})$ uniformly on $S$.

\emph{$v_1\neq0$.} Choose $\varphi$ in the interior of $S$, admissible, with the
values $\operatorname{Re}(\lambda_ie^{-i\varphi})$ pairwise distinct, and so
close to $\theta$ that $\mathcal{A}_{\lambda_i}(\varphi)=\mathcal{A}_{\lambda_i}(\theta)$
for all $i$; the last condition holds for $|\varphi-\theta|$ small, as the
sector of the bound for $\theta$ contains that for $\varphi$ with a smaller
$\epsilon$ \cite[Lemma~3.5]{SS}, and the dimensions agree. Let $W$ be the space
of classes whose flat sections have $v_j=0$ unless
$\operatorname{Re}(\lambda_je^{-i\varphi})>\operatorname{Re}(ue^{-i\varphi})$.
For such $\lambda_j$, (2) on the ray $\varphi$ puts
$\mathcal{A}_{\lambda_j}(\varphi)$ into $W$; the direct sum of these spaces has
dimension $\dim W$, so it is $W$. If $v_1=0$, then by (2) on the same ray,
and since the real parts at $\varphi$ are distinct, $\alpha\in W$, which meets
$\mathcal{A}_u(\varphi)=\mathcal{A}_u(\theta)$ only in $0$. So $a:=v_1\neq0$.

\emph{The charge.} $Z_z(\alpha)=(2\pi z)^{\dim V/2}e^{-u/z}\bigl(a\int_Vp(z)+
O(e^{-m/|z|})\bigr)$, and $\int_Vp(0)$ is a nonzero multiple of
$\int_V\varepsilon_u=(\varepsilon_u,1)=(\varepsilon_u\star\varepsilon_u,1)=
(\varepsilon_u,\varepsilon_u)\neq0$. As $p$ has an asymptotic expansion on $S$,
the bracket is $a\int_Vp(0)\,(1+O(z))$ uniformly on $S$; it does not vanish for
$|z|$ small, and its logarithm gives \eqref{eq:simple-asym} after shrinking $r$.

(4) By (2) on the ray $\theta$, with $c=u$, a flat section $s$ as in (4) has
$v_i=0$ for $i\ge2$, so $s=v_1s_u$; the same holds for $\Phi_z(\alpha)$,
$0\neq\alpha\in\mathcal{A}_u(\theta)$, which satisfies the bound on that ray, and
$\Phi_z(\alpha)\neq0$.
\end{proof}

For the cubic fourfold and $0<\theta<\pi/6$, and for the cubic threefold
and $0<\theta<\pi/2$, the values $\operatorname{Re}(u'e^{-i\theta})$ on the
spectrum are distinct, Lemma~\ref{lem:simple-asym}(3) applies to the
simple eigenvalues, and (4) to the one of largest $\operatorname{Re}(u'e^{-i\theta})$,
$u=9$, resp.\ $u=T$. We use Gamma conjecture~I \cite{GGI}, which holds
for $X$ by \cite[Thm.~7.5 with Ex.~7.3]{GI} (numbering of
arXiv:1508.00719v3), property~$\mathcal{O}$ holding by \cite{Ke}: the
flat section $\Phi_z(\widehat\Gamma_X)$ is $O(e^{-9/z}|z|^{-m})$ as
$z\to0$ along $\RR_{>0}$, $9$ being the eigenvalue of largest modulus.
Gamma conjecture~I does not hold for every Fano manifold
\cite[Thm.~1.1]{GHIKLS}, so the case at hand rests on the results for
complete intersections \cite{GI}. On $H^\bullet(X;\CC)$ we use the
pairing
\begin{equation}\label{eq:ggi-pairing}
  [\alpha,\beta)=(2\pi)^{-4}\int_X\bigl(e^{\pi ic_1(X)}e^{\pi i\mu}
  \alpha\bigr)\cup\beta ,
\end{equation}
for which Hirzebruch--Riemann--Roch gives
$[\widehat\Gamma\,\mathrm{Ch}\,E,\widehat\Gamma\,\mathrm{Ch}\,F)=\chi(E,F)$
(cf.\ \cite{GGI}).

\begin{Proposition}[Natural decomposition]\label{prop:natural-sod}
Let $X$ be a smooth cubic fourfold, $0<\theta<\pi/6$, and use the
principal branch of $\log z$. Then:
\begin{enumerate}
\item $\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}(-1)$,
$\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}$ and
$\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}(1)$ span the lines
$\mathcal{A}_{9\zeta_3}(\theta)$, $\mathcal{A}_9(\theta)$ and
$\mathcal{A}_{9\zeta_3^2}(\theta)$;
\item $\mathcal{A}_0(\theta)$ is the $24$-dimensional space of classes
$v$ with $[\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O},v)=
[\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}(1),v)=
[v,\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}(-1))=0$, and it contains
$\widehat\Gamma\,\mathrm{Ch}\,E$ for every $E\in\AX$;
\item the phase slopes satisfy $c_{9\zeta_3}<0<c_9<c_{9\zeta_3^2}$, so
the semiorthogonal decomposition whose factors carry these sectors, in
the order of increasing slope, is
\[
  \mathbb{D}_\theta=\bigl\langle\mathcal{O}(-1),\,\AX,\,\mathcal{O},\,
  \mathcal{O}(1)\bigr\rangle
  =\bigl\langle S(\mathcal{O}(2)),\,\AX,\,\mathcal{O},\,
  \mathcal{O}(1)\bigr\rangle,
\]
the Kuznetsov decomposition \eqref{eq:kuzSOD} with $\mathcal{O}(2)$
moved to the front by the Serre functor
$S=(-)\otimes\mathcal{O}(-3)[4]$.
\end{enumerate}
\end{Proposition}

\begin{proof}
\emph{The sector of $9$.} For admissible $\psi$ near $0$ the sector of
$\mathcal{A}_u(\psi)$ contains $\RR_{>0}$. Since $9$ is simple and
$\operatorname{Re}u<9$ for $u\neq9$ (for the pair $9\zeta_3^{\pm1}$,
of equal real part, the two exponentials differ by an oscillating
factor), a class with a nonzero component outside $\mathcal{A}_9(\psi)$
is not $O(e^{-9/z}|z|^{-m})$ on $\RR_{>0}$. By Gamma conjecture~I,
therefore, $\widehat\Gamma_X=\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}$
spans $\mathcal{A}_9(\psi)$.

\emph{Stokes directions.} Let $\psi^*$ be a direction, and suppose
that $9-u'\in e^{i\psi^*}\RR_{>0}$ for every $u'$ with
$9-u'\in e^{i\psi^*}\RR$, so that $e^{-9/z}$ is the smaller of the two
exponentials of each such pair along $\psi^*$. Let
$\psi_\pm=\psi^*\pm\delta$ be admissible, let $y_\pm$ span
$\mathcal{A}_9(\psi_\pm)$, and write $y_+=c\,y_-+\sum_{u\neq9}c_uy_u$
in an asymptotic basis $(y_u)$ at $\psi_-$. Taking $\delta$ small and
the sectors $|\arg z-\psi_\pm|<\pi/2+\epsilon$ as wide as admissibility
allows ($\epsilon$ close to $\delta$), the two sectors share every ray
with $|\arg z-\psi^*|\le\pi/2-\eta$, for a given small $\eta>0$, and
on these rays $y_+-c\,y_-$ is $O(e^{-9/z}|z|^{-m})$. For each $u\neq9$
the exponential $e^{-u/z}$ dominates $e^{-9/z}$ on an open set of
these rays. Indeed, $e^{-u/z}$ dominates exactly on the rays with
$|\arg z-\arg(9-u)|<\pi/2$; this half-plane of directions is centred
at $\psi^*$ if $9-u\in e^{i\psi^*}\RR_{>0}$, and otherwise, by the
hypothesis, it is not centred at $\psi^*+\pi$, so it meets the rays
considered once $\eta$ is small. On a generic such ray the term with
$c_u\neq0$ of largest exponential order would dominate $y_+-c\,y_-$,
which is impossible; so all $c_u$ vanish and
$\mathcal{A}_9(\psi_+)=\mathcal{A}_9(\psi_-)$. Only the distinctness
of the exponents enters, not the Jordan block of the eigenvalue $0$,
which affects only subexponential factors. (For a direction $\psi^*$
with no such $u'$ the hypothesis is vacuous.) In $(-5\pi/6,5\pi/6)$ the
directions $\psi^*$ with $9-u'\in e^{i\psi^*}\RR$ are $0$ and
$\pm\pi/6$, with $9-u'=9$ and $9-9\zeta_3^{\pm1}=9\sqrt3\,e^{\mp i\pi/6}$
positive multiples of $e^{i\psi^*}$. Hence
$\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}\in\mathcal{A}_9(\psi)$ for all
admissible $|\psi|<5\pi/6$.

\emph{The other two lines.} Lemma~\ref{lem:z3-symmetry} gives
$e^{2\pi ih}\mathcal{A}_u(\psi)=\mathcal{A}_{\zeta_3^{-1}u}(\psi-2\pi/3)$,
the branches being continued from the principal one. Hence
$\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}(1)\in
\mathcal{A}_{9\zeta_3^2}(\psi)$ for $-3\pi/2<\psi<\pi/6$ and
$\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}(-1)\in
\mathcal{A}_{9\zeta_3}(\psi)$ for $-\pi/6<\psi<3\pi/2$, admissible
$\psi$. All three ranges contain $\theta$, which proves (1).

\emph{The sector of $0$.} From $S(-z)^*S(z)=1$, $(\mu a,b)=-(a,\mu b)$
and $[\mu,\rho]=\rho$, the Poincar\'e pairing
$(\Phi_{e^{-i\pi}z}\alpha,\Phi_z\beta)$ equals $(2\pi)^4[\alpha,\beta)$
for all $z$. Let $\alpha\in\mathcal{A}_u(\theta)$,
$\beta\in\mathcal{A}_{u'}(\theta)$, and take
$\arg z=\theta+\pi/2+\delta$ with $0<\delta<\epsilon$, so that $z$ and
$e^{-i\pi}z$ both lie in the sector of $\mathcal{A}_\bullet(\theta)$.
Then the pairing is $O(|z|^{-2m}e^{\operatorname{Re}((u-u')/z)})$, and
$\operatorname{Re}((u-u')/z)=\pi(c_{u'}-c_u+O(\delta))/|z|$; so, for
$\delta$ small, $[\alpha,\beta)=0$ whenever $c_u>c_{u'}$. With the slopes of (3),
this gives $[\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O},v)=
[\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}(1),v)=
[v,\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}(-1))=0$ for
$v\in\mathcal{A}_0(\theta)$. The three functionals are linearly
independent: on $\widehat\Gamma\,\mathrm{Ch}$ of $\mathcal{O}$,
$\mathcal{O}(1)$, $\mathcal{O}(-1)$ their values form a triangular
matrix with unit diagonal, since $\chi(\mathcal{O}(k))=0$ for
$k=-1,-2$. So their joint kernel has dimension $24=\dim
\mathcal{A}_0(\theta)$ and equals $\mathcal{A}_0(\theta)$. For
$E\in\AX$, $\chi(\mathcal{O},E)=\chi(\mathcal{O}(1),E)=0$, and
$\chi(E,\mathcal{O}(-1))=\chi(\mathcal{O}(2),E)=0$ by Serre duality;
this proves (2).

\emph{Slopes.} $\pi c_{9\zeta_3}=-9\sin(2\pi/3-\theta)<0$,
$\pi c_9=9\sin\theta>0$ and $\pi c_{9\zeta_3^2}=9\sin(\pi/3-\theta)$,
which exceeds $9\sin\theta$ exactly when $\theta<\pi/6$. Finally
$\mathcal{O}(-1)=S(\mathcal{O}(2))[-4]$, and moving the last factor of
a semiorthogonal decomposition to the front by the Serre functor gives
a semiorthogonal decomposition.
\end{proof}

Thus $\mathcal{O}(k)$ carries $9\zeta_3^{-k}$; a change of the branch
of $\log z$ by $2\pi i$ twists by $\mathcal{O}(\pm3)$ and preserves
these labels.

\begin{Remark}[The threefold decomposition]\label{rem:natural-sod-threefold}
For a smooth cubic threefold $Y$, of index $2$, and $0<\theta<\pi/2$,
the same argument gives the natural decomposition
\[
  \mathbb{D}^Y_\theta=\bigl\langle\mathcal{O}(-1),\,\mathrm{Ku}(Y),\,
  \mathcal{O}\bigr\rangle=\bigl\langle S(\mathcal{O}(1)),\,
  \mathrm{Ku}(Y),\,\mathcal{O}\bigr\rangle ,
\]
on the principal branch, with $\mathcal{O}$, $\mathcal{O}(-1)$
carrying the eigenvalues $T$, $-T$ of \S\ref{subsec:threefold} and
$\widehat\Gamma\,\mathrm{Ch}\,E\in\mathcal{A}_0(\theta)$ for
$E\in\mathrm{Ku}(Y)$. Gamma conjecture~I holds for $Y$ by
\cite[Thm.~7.5 with Ex.~7.3]{GI}. The only direction in $(-\pi,\pi)$
with $T-u'\in e^{i\psi^*}\RR$ is $\psi^*=0$, with $T-0$ and $T+T$
positive, so $\widehat\Gamma_Y\in\mathcal{A}_T(\psi)$ for admissible
$|\psi|<\pi$, and Lemma~\ref{lem:z3-symmetry}, with $\zeta=-1$, gives
$\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}(-1)\in\mathcal{A}_{-T}(\psi)$
for admissible $0<\psi<2\pi$. The $12$-dimensional space
$\mathcal{A}_0(\theta)$ is the joint kernel of
$[\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O},\cdot)$ and
$[\,\cdot\,,\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}(-1))$, which are
independent since $\chi(\mathcal{O}(-1))=0$, and
$\chi(E,\mathcal{O}(-1))=-\chi(\mathcal{O}(1),E)=0$ for
$E\in\mathrm{Ku}(Y)$; the slopes are $\pm T\sin\theta/\pi$. On the
branch $\log z-2\pi i$ the classes are twisted by $\mathcal{O}(2)$, and
the decomposition reads $\langle\mathcal{O}(1),\mathrm{Ku}(Y)(2),
\mathcal{O}(2)\rangle$.
\end{Remark}

\begin{Lemma}[The zero sector]\label{lem:zero-sector}
Let $Y\subset\PP^{n+1}$ be a smooth cubic of dimension $n\in\{3,4\}$ and
index $r=n-1$, put $S_Y=\{-\pi/2<\arg z<\pi/2+2\pi/r\}$, and let
$\Psi=\mathrm{L}_{\mathcal{O}}\circ(-\otimes\mathcal{O}(1))$, which
maps $\mathrm{Ku}(Y)=\langle\mathcal{O},\dots,\mathcal{O}(n-2)\rangle^\perp$
to itself.
\begin{enumerate}
\item For $\alpha\in H^\bullet_{\mathrm{amb}}(Y;\CC)$, with $x=z^{-r}$ and
$\log x=-r\log z$,
\begin{equation}\label{eq:hypergeometric}
  Z_z(\alpha)=(2\pi)^{n/2}\int_Y\mathcal{I}(x)\cup\alpha,\qquad
  \mathcal{I}(x)=\sum_{d\ge0}x^{d-h}\,
  \frac{\prod_{k=1}^{3d}(3h-k)}{\prod_{k=1}^{d}(h-k)^{n+2}} ,
\end{equation}
and these functions are the solutions of
$\mathcal{L}f=\bigl(\vartheta_x^{n+1}+(-1)^n\,27\,x\,(\vartheta_x+\tfrac13)
(\vartheta_x+\tfrac23)\bigr)f=0$, $\vartheta_x=x\,d/dx$. At $z=0$ this
equation has the formal fundamental system $z^{r/3}(1+O(z^r))$,
$z^{2r/3}(1+O(z^r))$ and $e^{-u/z}z^{n/2}(1+O(z))$, $u$ running over
the nonzero eigenvalues of $c_1(Y)\star_0$.
\item There is a linear form $\varpi$ on $K_{\mathrm{num}}(\mathrm{Ku}(Y))$
with $\varpi\circ\Psi=\zeta_3\,\varpi$ such that, for every $v$,
$Z_z(v)=\varpi(v)\,z^{r/3}+O(|z|^{2r/3})$
uniformly on closed subsectors of $S_Y$. For $n=4$, $\varpi$ vanishes on
$A_2^\perp$ and $\varpi(\lambda_2)=\zeta_3\,\varpi(\lambda_1)\neq0$, where
$\lambda_1,\lambda_2$ are the classes of \cite[Prop.~and Def.~9.5]{BLMS}
spanning $A_2$. For $n=3$, $\varpi(\xi_2)=(5+\zeta_3)\,\varpi(\xi_1)\neq0$ for
the basis
$\xi_1=10[\mathcal{O}]-5[\mathcal{O}(1)]+[\mathcal{O}(2)]$,
$\xi_2=41[\mathcal{O}]-15[\mathcal{O}(1)]+[\mathcal{O}(3)]$ of
$K_{\mathrm{num}}(\mathrm{Ku}(Y))\otimes\QQ$. In both cases $\varpi$
restricts to an $\RR$-linear isomorphism from $A_2\otimes\RR$, resp.\
$K_{\mathrm{num}}(\mathrm{Ku}(Y))\otimes\RR$, onto $\CC$, with the
orientation of the central charges of \cite[Prop.~9.10]{BLMS}, resp.\ of
the Serre-invariant stability conditions of \cite[Thm.~4.2]{FP}.
\end{enumerate}
\end{Lemma}

\begin{proof}
(1) By the proof of Lemma~\ref{lem:z3-symmetry},
$\int_Y\Phi_z(\alpha)=\int_YJ(-z)\cup z^{-\mu}z^{\rho}\alpha$, with
$J(-z)=\sum_d\prod_{k=1}^{3d}(3h-kz)/\prod_{k=1}^{d}(h-kz)^{n+2}$
\cite{Giv96}. The $d$-th term is homogeneous of degree $-rd$ in
$(h,z)$, and $z^{-\mu}$ multiplies $H^{2k}$ by $z^{n/2-k}$, so only the
power $z^{-rd-n/2}$ survives the integration, and
$(2\pi z)^{n/2}\int_YJ(-z)\cup z^{-\mu}z^{\rho}\alpha$ is
\eqref{eq:hypergeometric}, since $z^{\rho}=z^{rh}=x^{-h}$. Write
$\mathcal{I}=\sum_dc_d\,x^{d-h}$. Then
$(h-d)^{n+2}c_d=c_{d-1}\prod_{k=3d-2}^{3d}(3h-k)
=-27\,(d-h-\tfrac23)(d-h-\tfrac13)(d-h)\,c_{d-1}$; dividing by the
unit $d-h$ ($d\ge1$), and using $h^{n+1}=0$ for $d=0$, gives
$\mathcal{L}\mathcal{I}=0$. The $n+1$ functions are linearly independent
(their leading terms are $\int x^{-h}\alpha$), so they span the solution
space. At $x=\infty$, $\mathcal{L}x^{-s}$ has leading coefficient
$(-1)^n27(s-\tfrac13)(s-\tfrac23)$, which gives the formal
solutions $x^{-1/3}=z^{r/3}$ and $x^{-2/3}=z^{2r/3}$, corrected
in powers of $1/x=z^r$; substituting $e^{c/z}z^{k}(1+O(z))$ gives
$c=-u$ and $k=n/2$, as in \eqref{eq:simple-asym}.

(2) For $v\in K_{\mathrm{num}}(\mathrm{Ku}(Y))$ put $f_v(z)=Z_z(v)$.
The class $\widehat\Gamma\,\mathrm{Ch}\,v$ is ambient up to a class in
$H^\bullet_{\mathrm{amb}}(Y)^\perp$, on which $Z_z$ vanishes by
Lemma~\ref{lem:z3-symmetry} (for $n=4$ these are the classes of
$A_2^\perp$, with Chern characters in $H^4_{\mathrm{prim}}(X)$
\cite[Prop.~9.6]{BLMS}). So $f_v$ solves $\mathcal{L}f=0$.

\emph{Moderate growth on $S_Y$.} By Proposition~\ref{prop:natural-sod}(2),
resp.\ Remark~\ref{rem:natural-sod-threefold},
$\widehat\Gamma\,\mathrm{Ch}\,v\in\mathcal{A}_0(\theta)$. For $n=3$ the
eigenvalues $\pm T$ are real, so no direction in $(0,\pi)$ is a Stokes
direction for the eigenvalue $0$. For $n=4$ the only one in
$(0,2\pi/3)$ is $\psi^*=\pi/3$, where the only aligned eigenvalue
$9\zeta_3^2$ satisfies $0-9\zeta_3^2\in e^{i\pi/3}\RR_{>0}$. The Stokes
argument in the proof of Proposition~\ref{prop:natural-sod}, with
$\mathcal{A}_9$ replaced by $\mathcal{A}_0$, therefore gives
$\mathcal{A}_0(\psi)=\mathcal{A}_0(\theta)$ for all admissible
$\psi\in(0,2\pi/r)$. Hence $f_v$ has moderate growth on closed
subsectors of $S_Y$.

\emph{Expansion.} On a sufficiently narrow sector $S'$ about any
direction there is a fundamental system of solutions asymptotic to the
formal one of (1) \cite[Thm.~19.1]{Was} (see \cite[\S1.4]{CGM}),
applied to the first-order system equivalent to $\mathcal{L}f=0$ in
the variable $z$. Write $f_v$ in this system. On a generic ray the
largest of the exponentials present dominates, so the coefficients of
the exponential solutions that grow somewhere in $S'$ vanish; the
remaining ones are $O(e^{-\delta/|z|})$ on closed subsectors. So
$f_v=c_1(v)z^{r/3}+c_2(v)z^{2r/3}+O(|z|^{4r/3})$ on $S'$. The
coefficients are limits along rays, hence independent of $S'$, and
covering a closed subsector of $S_Y$ by finitely many such $S'$ gives
the expansion with $\varpi=c_1$, which is linear in $v$.

\emph{Nondegeneracy.} Let $V=A_2$ for $n=4$ and
$V=K_{\mathrm{num}}(\mathrm{Ku}(Y))$ for $n=3$; for $v\in V$ the class
$\widehat\Gamma\,\mathrm{Ch}\,v$ lies in $H^\bullet_{\mathrm{amb}}$.
Suppose $v\in V$ and $c_1(v)=c_2(v)=0$. Then $f_v$ is
$O(|z|^N)$ for every $N$ on closed subsectors of $S_Y$, and so is the
flat section $\Phi_z(\widehat\Gamma\,\mathrm{Ch}\,v)$, which takes
values in $H^\bullet_{\mathrm{amb}}$: the classes $h^{\star k}$,
$0\le k\le n$, span $H^\bullet_{\mathrm{amb}}$, so the components of
the section are obtained from $f_v$ by the operators $z\partial_z$ and
$z^{\pm1}$ of the quantum connection, and derivatives of functions that
are $O(|z|^N)$ on a sector are $O(|z|^N)$ on closed subsectors. Take
$\arg z=\pi/2+\delta$ with $\delta>0$ small, so that $z$ and
$e^{-i\pi}z$ lie in $S_Y$. Then the constant
$(\Phi_{e^{-i\pi}z}\alpha,\Phi_z\widehat\Gamma\,\mathrm{Ch}\,v)
=(2\pi)^n[\alpha,\widehat\Gamma\,\mathrm{Ch}\,v)$ of the proof of
Proposition~\ref{prop:natural-sod} (whose proof does not use the
dimension; for $Y$, \eqref{eq:ggi-pairing} has $(2\pi)^{-n}$) tends to
$0$ for every $\alpha=\widehat\Gamma\,\mathrm{Ch}\,w$, $w\in V$. So
$\chi(w,v)=0$ for all $w\in V$. The form $\chi$ is nondegenerate on
$A_2$ ($\chi=-(\,,)$ \cite[(25)]{BLMS}) and on
$K_{\mathrm{num}}(\mathrm{Ku}(Y))$ (Gram determinant $81$ on
$\xi_1,\xi_2$), so $v=0$. Thus $(c_1,c_2)$ is injective on
$V\otimes\CC$, and in particular $c_1\neq0$ there.

\emph{Symmetry.} For $E\in\mathrm{Ku}(Y)$,
$[\Psi E]=[E(1)]-\chi(\mathcal{O},E(1))[\mathcal{O}]$, and
$Z_z(E(1))=Z_{e^{2\pi i/r}z}(E)$ by Lemma~\ref{lem:z3-symmetry}. Take
$\arg z=\theta$, with $0<\theta<\pi/6$ for $n=4$ and $0<\theta<\pi/2$
for $n=3$. Then $\theta$ and $\theta+2\pi/r$ lie in $S_Y$, and
$Z_z(\mathcal{O})=O(e^{-u\cos\theta/|z|}|z|^{-m})$ with $u=9$, resp.\
$u=T$, by Gamma conjecture~I and the Stokes step of
Proposition~\ref{prop:natural-sod}, resp.\
Remark~\ref{rem:natural-sod-threefold}. Comparing the coefficients of
$z^{r/3}$, with $(e^{2\pi i/r}z)^{r/3}=\zeta_3z^{r/3}$ on this
branch, gives $\varpi(\Psi v)=\zeta_3\varpi(v)$. In $K_{\mathrm{num}}$,
$\Psi\lambda_1=\lambda_2$ and $\Psi\lambda_2=-\lambda_1-\lambda_2$ for
$n=4$, and $\Psi\xi_1=-5\xi_1+\xi_2$, $\Psi\xi_2=-21\xi_1+4\xi_2$ for
$n=3$. Hence $\varpi(\lambda_2)=\zeta_3\varpi(\lambda_1)$, resp.\
$\varpi(\xi_2)=(5+\zeta_3)\varpi(\xi_1)$, and $\varpi(\lambda_1)\neq0$, resp.\
$\varpi(\xi_1)\neq0$, since otherwise $\varpi$ would vanish on $V$. The
orientations are
$\operatorname{Im}\bigl(\overline{\varpi(\lambda_1)}\varpi(\lambda_2)\bigr)
=\tfrac{\sqrt3}{2}|\varpi(\lambda_1)|^2>0$, of the sign of
$\operatorname{Im}\bigl(\overline{Z_\alpha(\lambda_1)}Z_\alpha(\lambda_2)\bigr)
=12\alpha^2+\tfrac{21}{4}$, computed from the values
$Z_\alpha(\lambda_1)=3-i(2\alpha^2+\tfrac78)$ and
$Z_\alpha(\lambda_2)=i(4\alpha^2+\tfrac74)$ stated in the proof of
\cite[Prop.~9.10]{BLMS}, resp.\ $\tfrac{\sqrt3}{2}|\varpi(\xi_1)|^2>0$, of
the sign of $\tfrac{27}{2}(3\alpha^2+3\beta^2+3\beta+2)$ for the
charges $Z(\alpha,\beta)$ of \cite[Thm.~4.2]{FP}.
\end{proof}

Several statements below need a geometric stability condition glued
from a Kuznetsov decomposition. For a smooth cubic
$Y\subset\PP^{n+1}$ of dimension $n\in\{3,4\}$, with
$\Db(Y)=\langle\mathrm{Ku}(Y),\mathcal{O},\dots,\mathcal{O}(n-2)\rangle$
(so that $\mathrm{Ku}(X)=\AX$ for a cubic fourfold $X$), we state them
under the following hypothesis.
\begin{enumerate}
\item[(G$_n$)] There is a geometric stability condition on $\Db(Y)$
glued, as in \cite{CP}, from a stability condition on
$\mathrm{Ku}(Y)$ and one on
$\langle\mathcal{O},\dots,\mathcal{O}(n-2)\rangle$ whose heart is the
extension closure of shifts of
$\mathcal{O},\dots,\mathcal{O}(n-2)$.
\end{enumerate}
We write (G$_3$) for cubic threefolds and (G$_4$) for cubic
fourfolds. Their status, and the statements that use them, are
recorded in Remark~\ref{rem:G-status}.

\begin{Proposition}[A twisted glued path]\label{prop:twisted-path}
Let $X$ be a smooth cubic fourfold and $0<\theta<\pi/6$. For
$u\in\{9\zeta_3,9,9\zeta_3^2\}$ let $e_u$ span
$\mathcal{A}_u(\theta)$, and let $e_0=\widehat\Gamma\,\mathrm{Ch}\,v$
with $v\in A_2\otimes\CC$ and $\varpi(v)\neq0$, $\varpi$ being the form of
Lemma~\ref{lem:zero-sector} extended $\CC$-linearly, for example
$v=\lambda_2$; by that lemma $Z_{z_t}(e_0)$ has no zeros for large $t$
and a convergent argument. Let $\tau_*$ be a full
numerical stability condition on $\AX$; such conditions exist
\cite[Thm.~1.2, Prop.~9.10]{BLMS}.
\begin{enumerate}[label=(\alph*)]
\item There are $A\in GL(H^\bullet(X;\CC))$, $t_1>0$ and a continuous
path $(\sigma_t)_{t\ge t_1}$ in $\Stab(\Db(X))$, with central charge
$E\mapsto Z_t(E):=Z_{z_t}(A\,\widehat\Gamma\,\mathrm{Ch}\,E)$, such
that:
\begin{enumerate}[label=(\arabic*)]
\item for every $t\ge t_1$, $\sigma_t=\tau_t*\eta_t$ is glued from
\eqref{eq:kuzSOD}, with $\tau_t=w_t\cdot\tau_*$, $w_t\in\CC$, and
$\eta_t$ a stability condition on
$\langle\mathcal{O},\mathcal{O}(1),\mathcal{O}(2)\rangle$ in which
$\mathcal{O}$, $\mathcal{O}(1)$, $\mathcal{O}(2)$ are stable;
\item the charges are carried by single sectors:
\begin{equation}\label{eq:twisted-table}
\begin{aligned}
  &Z_t|_{K_{\mathrm{num}}(\AX)}=Z_{z_t}(e_{9\zeta_3})\,\ell,\qquad
  &&Z_t(\mathcal{O})\in\CC^\times Z_{z_t}(e_0),\\
  &Z_t(\mathcal{O}(1))\in\CC^\times Z_{z_t}(e_9),\qquad
  &&Z_t(\mathcal{O}(2))\in\CC^\times Z_{z_t}(e_{9\zeta_3^2}),
\end{aligned}
\end{equation}
with constant factors and a fixed linear form $\ell$ on
$K_{\mathrm{num}}(\AX)$, so that the atom has phase slope
$c_{9\zeta_3}<0$, and $\mathcal{O}$, $\mathcal{O}(1)$, $\mathcal{O}(2)$
have slopes $0<c_9<c_{9\zeta_3^2}$;
\item $(\sigma_t)$ is quasi-convergent as $t\to\infty$ and induces
\eqref{eq:kuzSOD}.
\end{enumerate}
\item Suppose that $\tau_*$ glues with a stability condition $\nu$ on
$\langle\mathcal{O},\mathcal{O}(1),\mathcal{O}(2)\rangle$ with heart
$\langle\mathcal{O}[2],\mathcal{O}(1)[1],\mathcal{O}(2)\rangle$, whose
phases $b=\varphi_\nu(\mathcal{O}(2))$,
$a+1=\varphi_\nu(\mathcal{O}(1)[1])$ and
$c+2=\varphi_\nu(\mathcal{O}[2])$ satisfy
\begin{equation}\label{eq:nu-phases}
  0<b<a+1<c+2<1,\qquad 1-b<R\,\bigl(1-(a+1)\bigr),\qquad
  R=\frac{\sin(\pi/3-\theta)}{\sin\theta}.
\end{equation}
Then $A$ and $t_1$ in \textup{(a)} and a time $t_0\le t_1$ can be
chosen so that the path extends to a continuous path
$(\sigma_t)_{t\ge t_0}$ satisfying \textup{(1)} for every $t\ge t_0$,
with $\sigma_{t_0}=\tau_**\nu$.
\end{enumerate}
\end{Proposition}

\begin{proof}
\emph{Conventions.} $\CC$ acts on stability conditions as in
\cite{HLJR}, $w\cdot(Z,\mathcal{P})=(e^wZ,\mathcal{P}(\,\cdot\,-
\operatorname{Im}w/\pi))$. Phases $\varphi_t$ are continuous determinations of
$\pi^{-1}\arg$.

\emph{Asymptotics.} For $u\in\{9\zeta_3,9,9\zeta_3^2\}$ the eigenspace
is one-dimensional, and $\operatorname{Re}(ue^{-i\theta})$ is strictly
ordered on the spectrum for $\theta\in(0,\pi/6)$, the first tie (of
$9\zeta_3$ with $0$) occurring at $\theta=\pi/6$; so
\eqref{eq:simple-asym} applies to $e_u$, with a constant $C_u$. By
Cauchy's estimates $d\epsilon/dt=o(1/t)$ along the ray, and
$\operatorname{Im}\log z_t$ is constant, so
$d\varphi_t(e_u)/dt=c_u+o(1/t)$; and $\varphi_t(e_0)$ converges
(Lemma~\ref{lem:zero-sector}). Note
that $R=c_{9\zeta_3^2}/c_9>1$.

\emph{The matrix $A$.} Let $v_1,\dots,v_r$ be a basis of
$K_{\mathrm{num}}(\AX)$. Its classes orthogonal to $A_2$ have
$\widehat\Gamma\,\mathrm{Ch}$ in the algebraic part $P$ of
$H^4_{\mathrm{prim}}(X)$, of dimension at most $20$, so $r\le22$, and
$\widehat\Gamma\,\mathrm{Ch}$ of $v_1,\dots,v_r,\mathcal{O},
\mathcal{O}(1),\mathcal{O}(2)$ is a basis of
$H^\bullet_{\mathrm{amb}}(X;\CC)\oplus P$. Fix a reference time $s>0$,
constants $b_0,b_1,b_2\in\CC^\times$ and linearly independent
$\pi_1,\dots,\pi_r\in H^4_{\mathrm{prim}}(X)$, which has dimension
$22$, and define $A$ on that basis by
\[
  A\,\widehat\Gamma\,\mathrm{Ch}\,v_i=a_ie_{9\zeta_3}+\pi_i,\qquad
  A\,\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}(j)=b_je_{u_j},
  \qquad (u_0,u_1,u_2)=(0,9,9\zeta_3^2),
\]
with $a_i=Z_{\tau_*}(v_i)/Z_{z_s}(e_{9\zeta_3})$. The $e_u$ are
linearly independent ambient classes
(Proposition~\ref{prop:natural-sod}(1), and by the choice of $e_0$),
and $H^4_{\mathrm{prim}}$ meets $H^\bullet_{\mathrm{amb}}$ in $0$, so
$A$ is injective; extend it to an invertible map. Since $Z_z$ vanishes
on $H^4_{\mathrm{prim}}$ (Lemma~\ref{lem:z3-symmetry}),
$Z_t|_{K_{\mathrm{num}}(\AX)}=Z_{z_t}(e_{9\zeta_3})\,\ell$ with
$\ell=Z_{\tau_*}/Z_{z_s}(e_{9\zeta_3})$, and
$Z_t(\mathcal{O}(j))=b_jZ_{z_t}(e_{u_j})$. This is
\eqref{eq:twisted-table}.

\emph{Part \textup{(a)}.} Let $w_t=\log Z_{z_t}(e_{9\zeta_3})-\log
Z_{z_s}(e_{9\zeta_3})$, continuous with $w_s=0$; the central charge of
$\tau_t=w_t\cdot\tau_*$ is the restriction of $Z_t$ to
$K_{\mathrm{num}}(\AX)$. Let $\sigma_{\mathcal{O}(j)}$ be the
stability condition on $\langle\mathcal{O}(j)\rangle$ with
$Z(\mathcal{O}(j))=1$ and $\mathcal{O}(j)$ of phase $0$, and let
$\varphi_t(\mathcal{O}(j))$ be a continuous determination of the phase
of $Z_t(\mathcal{O}(j))$. The translates
$\bigl(\log|Z_t(\mathcal{O}(j))|+i\pi\varphi_t(\mathcal{O}(j))\bigr)
\cdot\sigma_{\mathcal{O}(j)}$ have central charge $Z_t(\mathcal{O}(j))$
on $\mathcal{O}(j)$. The pairwise differences of the four logarithms
$w_t$ and $\log|Z_t(\mathcal{O}(j))|+i\pi\varphi_t(\mathcal{O}(j))$ are
$-(u_j-u_i)\,t\,e^{-i\theta}+O(\log t)$, with $u=9\zeta_3$ for the
atom, and their directions tend to points of the open upper
half-plane, because the slopes increase in the order of
\eqref{eq:kuzSOD}. This is the hypothesis of \cite[Thm.~3.15]{HLJR},
which applies to $\Db(X)$ with the full numerical stability conditions
$\tau_*$ and $\sigma_{\mathcal{O}(j)}$. It gives $t_1$ such that, for
$t\ge t_1$, these conditions glue, in the order of \eqref{eq:kuzSOD},
to a continuous path $(\sigma_t)$, which is quasi-convergent and
induces \eqref{eq:kuzSOD}. Gluing the three exceptional factors first
gives $\eta_t$, in which the $\mathcal{O}(j)$ are stable, and
$\sigma_t=\tau_t*\eta_t$.

\emph{Part \textup{(b)}.} Choose $\varrho$ with
$(1-b)/(1-(a+1))\le\varrho<R$, which is possible by
\eqref{eq:nu-phases}; then $\varrho>1$, as $b<a+1$. Take $t_0$ so large
that on $[t_0,\infty)$: $\varphi_t(e_{9\zeta_3})$ decreases;
$\varphi_t(e_9)$ and $\varphi_t(e_{9\zeta_3^2})$ increase, the
derivative of the second being at least $\varrho$ times that of the
first; $Z_{z_t}(e_0)\neq0$; and the oscillation of $\varphi_t(e_0)$ is
smaller than the distance from $c$ to $\{-2,-1\}$. Construct $A$ with
$s=t_0$ and $b_j=Z_\nu(\mathcal{O}(j))/Z_{z_{t_0}}(e_{u_j})$. Then
$Z_{t_0}$ is the central charge of $\sigma_*=\tau_**\nu$.

The heart of $\tau_t$ is $\mathcal{P}_*(-\vartheta_t,1-\vartheta_t]$,
where $\mathcal{P}_*$ is the slicing of $\tau_*$ and
$\vartheta_t=\operatorname{Im}w_t/\pi\le0$, so it lies in
$\mathcal{P}_*(0,\infty)=\langle\mathcal{P}_*(0,1][n]:n\ge0\rangle$.
Let $\varphi_t(\mathcal{O}(j))$ be the phase of
$b_jZ_{z_t}(e_{u_j})$ continued from the $\nu$-phase at $t_0$, put
$k_j(t)=1-\lceil\varphi_t(\mathcal{O}(j))\rceil$, and let $\eta_t$ have
heart $\langle\mathcal{O}[k_0],\mathcal{O}(1)[k_1],
\mathcal{O}(2)[k_2]\rangle$ and these charges. By the choice of $t_0$,
$k_0=2$ for all $t$. The phases $a_t=\varphi_t(\mathcal{O}(1))$ and
$b_t=\varphi_t(\mathcal{O}(2))$ increase, with $b_t'\ge\varrho\,a_t'$.
Up to the first time $t_*$ with $b_{t_*}=1$ one has
$a_t-a_{t_0}\le(1-b_{t_0})/\varrho\le-a_{t_0}$, so $\lceil
a_t\rceil=0$ and $\lceil b_t\rceil=1$; at $t_*$, $b-a\ge1$, and $b-a$
increases afterwards. Hence $k_0=2$, $k_1\le1$ and $k_2\le k_1-1$ for
all $t\ge t_0$. Since $\langle\mathcal{O},\mathcal{O}(1),
\mathcal{O}(2)\rangle$ is a strong exceptional collection, this is
exactly the gluing condition for $\eta_t$, which therefore exists by
\cite[Thm.~3.6]{CP}, applied to the factors one at a time with
$a\in(0,1)$ below the phases of the simple objects of the second
factor heart: its slice $(a,a+1]$ is then that heart, and the slice of
the first factor lies in the extension closure of its heart and the
shift $[1]$ of it, so condition (2) there follows from (1). Since $\tau_*$ and $\nu$ glue,
\begin{equation}\label{eq:t0-vanishing}
  \Hom^{\le0}\bigl(\mathcal{P}_*(0,1],\,\mathcal{O}(i)[2-i]\bigr)=0,
  \qquad i=0,1,2
\end{equation}
\cite{CP}. Since $k_j(t)\le2-j$ and $\vartheta_t\le0$,
\eqref{eq:t0-vanishing} gives
$\Hom^{\le0}(\mathcal{P}_{\tau_t}(0,1],\mathcal{O}(j)[k_j(t)])=0$,
because $\Hom^{\le0}(F[n],G[-k])=0$ whenever $\Hom^{\le0}(F,G)=0$ and
$n,k\ge0$. Hence $\tau_t$ and $\eta_t$ glue, by \cite[Thm.~3.6]{CP} applied in
the same way, and $\sigma_{t_0}=\sigma_*$. The path is continuous: $\tau_t$
is, $\eta_t$ is by \cite[Thm.~4.3]{CP} applied in the same way to its
factors, and near any $t_1'$, for
$a'\in(0,1)$ below those phases of $\mathcal{O}(j)[k_j(t_1')]$ at
$t_1'$ that are smaller than $1$, the slice
$\mathcal{P}_{\eta_t}(a',a'+1]$ is generated by the
$\mathcal{O}(j)[k_j(t_1')]$ and $\mathcal{P}_{\tau_t}(a',a'+1]\subset
\mathcal{P}_*(0,\infty)$ for $t$ near $t_1'$; so the pair
$(\tau_t,\eta_t)$ stays in the set of \cite[Thm.~4.3]{CP} on which
gluing is continuous. With these phase determinations, part (a) gives
$t_1\ge t_0$, and for $t\ge t_1$ the two constructions agree, since a
glued condition is determined by its heart, the extension closure of
the factor hearts, and its charge.
\end{proof}

The assignment of sectors in \eqref{eq:twisted-table} is forced: the
atom must carry the only sector of negative slope for the ordering
\eqref{eq:kuzSOD}, and $\mathcal{O}$, $\mathcal{O}(1)$, $\mathcal{O}(2)$
must take the other three in the order of their slopes. In part (a)
the only input on the atom is a full numerical stability condition on
$\AX$. Part (b) is where a geometric endpoint would enter: if
Hypothesis~(G$_4$) holds through a condition $\tau_**\nu$ with $\nu$ as
in (b), the path of (b) is glued at every time, geometric at $t_0$
and quasi-convergent.

\begin{Remark}[The threefold]\label{rem:twisted-threefold}
Let $Y$ be a smooth cubic threefold and $0<\theta<\pi/2$; the
eigenvalues of $c_1(Y)\star$ are $0$ and $\pm T$, $T=6\sqrt3$
(\S\ref{subsec:threefold}), with slopes $c_{-T}<0<c_T$. Let $e_{\pm T}$
span $\mathcal{A}_{\pm T}(\theta)$, which are ambient since
$c_1(Y)\star$ vanishes on $H^3(Y)$, and let $e_0$ be an ambient class
of $\mathcal{A}_0(\theta)$ as in Proposition~\ref{prop:twisted-path}. Take a
Serre-invariant stability condition $\sigma_{\mathrm{Ku}}$ on
$\mathrm{Ku}(Y)$ \cite{FP}, a basis $v_1,v_2$ of
$K_{\mathrm{num}}(\mathrm{Ku}(Y))$, and $A$ with
$A\,\widehat\Gamma\,\mathrm{Ch}\,v_i=a_ie_{-T}+\pi_i$, where
$\pi_1,\pi_2\in H^3(Y)$ are linearly independent (so $A$ mixes even and
odd classes), $A\,\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}=b_0e_0$ and
$A\,\widehat\Gamma\,\mathrm{Ch}\,\mathcal{O}(1)=b_1e_T$, the $a_i$
matching the charge of $\sigma_{\mathrm{Ku}}$ at one time. As $Z_z$
vanishes on $H^3(Y)$ (Lemma~\ref{lem:z3-symmetry}), the proof of
Proposition~\ref{prop:twisted-path}(a), through \cite[Thm.~3.15]{HLJR},
yields a glued, quasi-convergent path for large $t$, with central
charge $Z_{z_t}\circ A\,\widehat\Gamma\,\mathrm{Ch}$,
its $\mathrm{Ku}(Y)$-part in the $\CC$-orbit of $\sigma_{\mathrm{Ku}}$,
inducing $\langle\mathrm{Ku}(Y),\mathcal{O},\mathcal{O}(1)\rangle$. No
geometric point on this path is claimed; see
Proposition~\ref{prop:threefold-reach}.
\end{Remark}

We construct natural glued paths by perturbing the paths of
\cite[Thm.~3.15]{HLJR}; $\mathrm{gl}$ denotes the gluing map there.

\begin{Lemma}[Perturbed gluing paths]\label{lem:qc-perturb}
In the setting of \cite[Thm.~3.15]{HLJR}, let $\vec\sigma=
(\sigma_1,\dots,\sigma_n)\in\prod_i\Stab(\mathcal{C}_i)$ and $z_i(t)$ be as
there, with $z_i$ continuous, and let $\sigma'_{i,t}$ be continuous
paths in $\Stab(\mathcal{C}_i)$ with $\sigma'_{i,t}\to\sigma_i$ as
$t\to\infty$. Suppose that $(z_i(t)\cdot\sigma'_{i,t})_i$ is strongly
gluable \cite[Def.~3.7]{HLJR} for $t\ge t_0$, and that
$\sigma_t=\mathrm{gl}\bigl((z_i(t)\cdot\sigma'_{i,t})_i\bigr)$ is
continuous in $t$. Then $(\sigma_t)$ is quasi-convergent, and the
semiorthogonal decomposition of \cite[Prop.~2.21]{HLJR} that it induces
is $\langle\mathcal{C}_1,\dots,\mathcal{C}_n\rangle$.
\end{Lemma}

\begin{proof}
Let $\tilde\sigma_t=\mathrm{gl}\bigl((z_i(t)\cdot\sigma_i)_i\bigr)$ be the
path of \cite[Thm.~3.15]{HLJR}. Both tuples are strongly gluable for
$t\gg0$, by hypothesis and by \cite[Thm.~3.15(1)]{HLJR}, and the
$\CC$-action does not change slicing distances, so
\cite[Lemma~3.8]{HLJR} gives
$d_{\mathrm{slice}}(\sigma_t,\tilde\sigma_t)=\max_id_{\mathrm{slice}}
(\sigma'_{i,t},\sigma_i)\to0$. Hence
$\varphi^\pm_{\sigma_t}(E)-\varphi^\pm_{\tilde\sigma_t}(E)\to0$ for every
$E$, and the two paths have the same limit semistable objects
\cite[Def.~2.6]{HLJR}, the same limit HN filtrations
\cite[Def.~2.8(i)]{HLJR} and the same relations $\prec_i$
\cite[Def.~2.17(1)]{HLJR}, since all of these involve the phases only
up to $o(1)$. By the characterization of $\mathcal{P}$ in the proof of
\cite[Thm.~3.15]{HLJR}, every limit semistable object of
$\tilde\sigma$ is a $\sigma_i$-semistable object of one factor; for such an $E\in\mathcal{C}_i$,
$Z_{\sigma_t}(E)/Z_{\tilde\sigma_t}(E)=Z_{\sigma'_{i,t}}(E)/Z_{\sigma_i}(E)
\to1$, so \cite[Lemma~2.5]{HLJR} gives
$\ell_{\sigma_t}(E)-\ell_{\tilde\sigma_t}(E)\to0$. So condition (ii) of
\cite[Def.~2.8]{HLJR} and the relations $\prec,\sim$ of
\cite[Def.~2.17]{HLJR} carry over from $\tilde\sigma$, and
\cite[Prop.~2.21]{HLJR} yields for $\sigma$ the decomposition it yields
for $\tilde\sigma$, namely $\langle\mathcal{C}_1,\dots,\mathcal{C}_n\rangle$
\cite[Thm.~3.15(3)]{HLJR}.
\end{proof}

\begin{Proposition}[The natural tail]\label{prop:natural-tail}
Let $X$ be a smooth cubic fourfold, $0<\theta<\pi/6$,
$z_t=e^{i\theta}/t$ and $Z_t=Z_{z_t}$. Let $\tau_0$ be the full
numerical stability condition on $\AX$ of
\cite[Thm.~1.2, Prop.~9.10]{BLMS}. Then there are $t_0<\infty$ and a
natural glued path $(\sigma_t)_{t\ge t_0}$ of the form
\[
  \sigma_t=\eta_{-1,t}*\tau_t*\eta_{0,t}*\eta_{1,t},\qquad
  \tau_t=w_t\cdot\bigl(\tilde h_t\cdot\tau_0\bigr),\qquad
  w_t=-\log t+i\theta ,
\]
glued from $\mathbb{D}_\theta$. Here $\tilde h_t$ is a continuous path in
$\widetilde{GL}{}^+_2(\RR)$ with a limit $\tilde h_\infty$, and
$\eta_{k,t}$ is the stability condition on $\langle\mathcal{O}(k)\rangle$
with central charge $Z_t(\mathcal{O}(k))$ in which $\mathcal{O}(k)$ has
phase $\varphi_t(\mathcal{O}(k))$, a continuous determination of
$\pi^{-1}\arg Z_t(\mathcal{O}(k))$. Moreover:
\begin{enumerate}
\item for every $t\ge t_0$ the inequalities \textup{(a)--(c)} of
Proposition~\ref{prop:entry-criterion} hold, the hearts $\mathcal{A}_i$
of the four factors satisfy $\Hom^{\le1}(\mathcal{A}_i,\mathcal{A}_j)=0$
for $i<j$, and the four factor conditions are strongly gluable;
\item $(\sigma_t)$ is quasi-convergent as $t\to\infty$ and induces
$\mathbb{D}_\theta$.
\end{enumerate}
The same holds for a smooth cubic threefold $Y$ and $0<\theta<\pi/2$,
with $\mathbb{D}^Y_\theta$ of Remark~\ref{rem:natural-sod-threefold},
$\tau_0$ a Serre-invariant stability condition on $\mathrm{Ku}(Y)$
\cite[Thm.~4.2]{FP}, and $w_t=\tfrac23(-\log t+i\theta)$.
\end{Proposition}

\begin{proof}
We use the $\CC$-action of the proof of
Proposition~\ref{prop:twisted-path} and write the proof for $X$.

\emph{The atom factor.} The central charge $Z_{\tau_0}$ vanishes on
$A_2^\perp$ and is an orientation-preserving $\RR$-isomorphism
$A_2\otimes\RR\to\CC$ \cite[Prop.~9.10 and its proof]{BLMS}, and
$\tau_0$ has the support property for $K_{\mathrm{num}}(\AX)$
\cite[Lemma~9.7, Def.~9.8]{BLMS}. By Lemma~\ref{lem:zero-sector},
$h_t:=(z_t^{-1}Z_t)\circ Z_{\tau_0}^{-1}$, an $\RR$-linear endomorphism
of $\CC$, converges to $h_\infty=\varpi\circ Z_{\tau_0}^{-1}\in GL^+_2(\RR)$.
Lift $(h_t)_{t\in[t_1,\infty]}$, for $t_1$ large, to a continuous path
$\tilde h_t$ in $\widetilde{GL}{}^+_2(\RR)$. The condition
$\tilde h_t\cdot\tau_0$ has charge $z_t^{-1}Z_t$ on $A_2$, both charges
vanish on $A_2^\perp$, and
$K_{\mathrm{num}}(\AX)\otimes\QQ=(A_2\oplus A_2^\perp)\otimes\QQ$; so
$\tau_t=w_t\cdot(\tilde h_t\cdot\tau_0)$ has charge
$e^{w_t}z_t^{-1}Z_t=Z_t|_{K_{\mathrm{num}}(\AX)}$. If $f_t$ is the
phase function of $\tilde h_t$, then
$\varphi^\pm_{\tau_t}(B)=f_t(\varphi^\pm_{\tau_0}(B))+\theta/\pi$, and
$f_t\to f_\infty$ uniformly; in particular these phases are bounded
for $B=i^*\mathcal{O}(-1)$, $i^!\mathcal{O}$, $i^!\mathcal{O}(1)$. No
hypothesis on $X$ is used: \cite[Thm.~1.2, Prop.~9.10]{BLMS} hold for
every smooth cubic fourfold.

\emph{The exceptional factors.} By
Proposition~\ref{prop:natural-sod}(1) and \eqref{eq:simple-asym},
$Z_t(\mathcal{O}(k))=C_ke^{-u_k/z_t}z_t^{2}(1+O(1/t))$ with $C_k\neq0$
and $(u_{-1},u_0,u_1)=(9\zeta_3,9,9\zeta_3^2)$. So
$z_k(t):=\log Z_t(\mathcal{O}(k))=-u_ke^{-i\theta}t-2\log t+O(1)$ and
$\varphi_t(\mathcal{O}(k))=c_{u_k}t+O(1)$; and
$\eta_{k,t}=z_k(t)\cdot\sigma_{\mathcal{O}(k)}$, with
$\sigma_{\mathcal{O}(k)}$ as in the proof of
Proposition~\ref{prop:twisted-path}.

\emph{Phase gaps.} Put
$g_b=\varphi^-_{\tau_t}(i^*\mathcal{O}(-1))-\varphi_t(\mathcal{O}(-1))$,
$g_{a,k}=\varphi_t(\mathcal{O}(k))-\varphi^+_{\tau_t}(i^!\mathcal{O}(k))$
for $k=0,1$, and
$g_{c,jk}=\varphi_t(\mathcal{O}(k))-\varphi_t(\mathcal{O}(j))$ for
$j<k$, an empty $i^*$ or $i^!$ imposing no condition. By the two
previous steps each gap is at least $\kappa t-K$ for constants $K$ and
$\pi\kappa=9\min\{\sin(2\pi/3-\theta),\,\sin\theta,\,
\sin(\pi/3-\theta)-\sin\theta\}>0$. Choose $t_0\ge t_1$ and $\epsilon>0$
such that all gaps are at least $3+2\epsilon$ for $t\ge t_0$ (the gaps
grow linearly).

\emph{Gluing.} The collection
$\mathcal{O}(-1),\mathcal{O},\mathcal{O}(1)$ is strong. Let
$\mathcal{A}_{\mathcal{O}(k)}=\langle\mathcal{O}(k)[k_k]\rangle$, with
$-\varphi_t(\mathcal{O}(k))<k_k\le1-\varphi_t(\mathcal{O}(k))$, and let
$a\in\mathcal{P}_{\tau_t}(0,1]$ and $m\le1$. Then
$\Hom^m(a,\mathcal{O}(k)[k_k])=\Hom(a,i^!\mathcal{O}(k)[k_k+m])=0$,
the phases of the second argument being at most
$1-g_{a,k}+m<0$, while those of $a$ are positive;
$\Hom^m(\mathcal{O}(-1)[k_{-1}],a)=\Hom(i^*\mathcal{O}(-1),
a[m-k_{-1}])=0$, the phases of $a[m-k_{-1}]$ being
$<2+\varphi_t(\mathcal{O}(-1))<\varphi^-_{\tau_t}(i^*\mathcal{O}(-1))$;
and $\Hom^m(\mathcal{O}(j)[k_j],\mathcal{O}(k)[k_k])=
\Hom^{m+k_k-k_j}(\mathcal{O}(j),\mathcal{O}(k))=0$, since
$k_j-k_k>g_{c,jk}-1>1$. Thus the gaps give
$\Hom^{\le1}(\mathcal{A}_i,\mathcal{A}_j)=0$ for all $i<j$. Since
$\mathcal{P}_i(a,a+1]$ consists of extensions of objects of
$\mathcal{A}_i[1]$ by objects of $\mathcal{A}_i$, this also gives
$\Hom^{\le0}(\mathcal{P}_i(a,a+1],\mathcal{P}_j(a,a+1])=0$ for every
$a\in(0,1)$. So \cite[Thm.~3.6]{HLJR} applies: the four conditions glue
to $\sigma_t$, with the support property for
$K_{\mathrm{num}}(X)=K_{\mathrm{num}}(\AX)\oplus\ZZ^3$ and central
charge $Z_t$, and its heart is the orthogonal sum of the four hearts
\cite[Lemma~3.5]{HLJR}. The same estimates on the windows of
\cite[Def.~3.7]{HLJR}, with $r=1$, show that these gaps give strong
gluability. This proves (1).

\emph{Continuity.} The factor conditions vary continuously with $t$.
Glue $\langle\mathcal{O}\rangle$ with $\langle\mathcal{O}(1)\rangle$,
then $\AX$ with the result, then $\langle\mathcal{O}(-1)\rangle$ with
that. At every step and every $t\ge t_0$ the pair satisfies conditions
(1) and (2) of \cite[Thm.~4.3]{CP} for every $a\in(0,1)$, by the
vanishing just proved and \cite[Lemma~3.5(2)]{HLJR}, which identifies
the slices $\mathcal{P}(a,a+1]$ of the intermediate glued conditions
with the extension closures of those of their factors; conditions with
the support property are reasonable. So each gluing map is continuous
along the path \cite[Thm.~4.3]{CP}, and so is $t\mapsto\sigma_t$.

\emph{Quasi-convergence.} Apply Lemma~\ref{lem:qc-perturb} with factors
$\langle\mathcal{O}(-1)\rangle,\AX,\langle\mathcal{O}\rangle,
\langle\mathcal{O}(1)\rangle$, $\sigma_{\AX}=\tilde h_\infty\cdot\tau_0$,
$\sigma'_{\AX,t}=\tilde h_t\cdot\tau_0\to\sigma_{\AX}$ (the
action of $\widetilde{GL}{}^+_2(\RR)$ of \cite[Lemma~8.2]{Bri07} is
continuous, directly from the definition of the topology on $\Stab$),
$z_{\AX}=w_t$,
and the constant conditions $\sigma_{\mathcal{O}(k)}$ with $z_k(t)$ as
above. The pairwise differences of $z_{-1},z_{\AX},z_0,z_1$ are
$-(u_k-u_j)e^{-i\theta}t+O(\log t)$, with $u=0$ for $\AX$, and their
directions converge to points of the open upper half-plane, because
$c_{9\zeta_3}<0<c_9<c_{9\zeta_3^2}$
(Proposition~\ref{prop:natural-sod}(3)). This is the hypothesis of
\cite[Thm.~3.15]{HLJR}, and $\Db(X)$ is smooth, proper and idempotent
complete \cite[Ex.~3.3]{HLJR}. This proves (2).

\emph{The threefold.} Replace $A_2$ by
$K_{\mathrm{num}}(\mathrm{Ku}(Y))$, of rank $2$. The Serre-invariant
conditions form one $\widetilde{GL}{}^+_2(\RR)$-orbit
\cite[Thm.~1.1, Cor.~4.3]{FP}, with the orientation of
Lemma~\ref{lem:zero-sector}. Replace $z_t^{-1}$ by $z_t^{-2/3}$, the
eigenvalues by $(u_{-1},u_0)=(-T,T)$, and $z_t^2$ by $z_t^{3/2}$ in
\eqref{eq:simple-asym}. The gaps are at least $\kappa t-K$ with
$\pi\kappa=T\sin\theta$, and the forward morphisms
$\RHom(\mathcal{O}(-1),\mathcal{O})=H^0(\mathcal{O}(1))$ are in
degree~$0$.
\end{proof}

\begin{Theorem}[Entry and protection]\label{thm:entry}
Let $X$ be a smooth cubic fourfold and $0<\theta<\pi/6$. Let
$(\sigma_t)$ be either a natural glued path, with
$\mathbb{D}=\mathbb{D}_\theta$, or the twisted glued path of
Proposition~\ref{prop:twisted-path}(a), with
$\mathbb{D}$ the decomposition \eqref{eq:kuzSOD}. Then there is
$t_0 < \infty$ such that, for all $t > t_0$:
\begin{enumerate}
\item \textup{(Entry)} the heart of $\sigma_t$ is the orthogonal
direct sum of the heart of $\tau_t$ and of the categories generated
by the shifted exceptional objects $E_j[k_j(t)]$ of $\mathbb{D}$, and
$\sigma_t$ is split sectorial for $\mathbb{D}$;
\item \textup{(Protection)} the $\sigma_t$-stable objects are exactly
the shifts of the three exceptional objects of $\mathbb{D}$ and the
$\tau_0$-stable objects of $\AX$ ($\tau_0=\tau_*$ for the twisted
path). In particular the stable spectrum
is independent of $t$, and there are no binding objects;
\item \textup{(Entry time)} $t_0$ may be taken to be any time after
which the inequalities \textup{(a)--(c)} of
Proposition~\ref{prop:entry-criterion} hold for $\sigma_t$. Let
$u_{\mathcal{A}}$ be the eigenvalue carried by
$K_{\mathrm{num}}(\AX)$ along the path ($u_{\mathcal{A}}=0$ for the
natural path; $u_{\mathcal{A}}=9\zeta_3$ for the twisted path, by
\eqref{eq:twisted-table}), and $u_j$ the eigenvalue carried by $E_j$.
The differences of
the two sides of \textup{(a)} and \textup{(b)} grow linearly in $t$ at
the rates $|\operatorname{Im}((u_j - u_{\mathcal{A}})e^{-i\theta})|/\pi$,
and those of \textup{(c)} at the rates
$|\operatorname{Im}((u_j - u_i)e^{-i\theta})|/\pi$. For the natural
path, where $u_{\mathcal{A}} = 0$, the right-hand sides
are bounded.
\end{enumerate}
The same statements hold for a smooth cubic threefold $Y$ and
$0<\theta<\pi/2$, with $\mathrm{Ku}(Y)$ in place of $\AX$, along
natural glued paths, glued
from $\mathbb{D}^Y_\theta$ of Remark~\ref{rem:natural-sod-threefold}
and lifting the natural charge, and along the twisted glued path of
Remark~\ref{rem:twisted-threefold}. Natural glued paths exist for large
$t$ (Proposition~\ref{prop:natural-tail}).
\end{Theorem}

\begin{proof}
For each $t$ the stability condition $\sigma_t$ is glued from
$\tau_t$ and the exceptional objects of $\mathbb{D}$, so
Proposition~\ref{prop:entry-criterion} applies once its inequalities
are verified. On the twisted path $Z_t|_{K_{\mathrm{num}}(\AX)}=
e^{w_t}Z_{\tau_*}$, and $\operatorname{Im}w_t=\pi c_{\mathcal{A}}t
+O(1)$ with $c_{\mathcal{A}}=c_{9\zeta_3}$ by the asymptotics in the
proof of Proposition~\ref{prop:twisted-path}. On the natural path
$\widehat\Gamma\,\mathrm{Ch}\,K_{\mathrm{num}}(\AX)\subset
\mathcal{A}_0(\theta)$ (Proposition~\ref{prop:natural-sod}), and we put
$c_{\mathcal{A}}=0$: by Lemma~\ref{lem:zero-sector} the charge on
$K_{\mathrm{num}}(\AX)$ is $z_t\,h_t\circ Z_{\tau_0}$ with
$h_t\in GL^+_2(\RR)$ convergent, so it varies in a single
$GL^+_2(\RR)$-orbit; on
the twisted path it varies in a single $\CC^\times$-orbit
\eqref{eq:twisted-table}. A phase function
$f$ of an element of $\widetilde{GL}{}^+_2(\RR)$ is increasing with
$f(\varphi+1)=f(\varphi)+1$, so $f(\varphi)-\varphi$ varies by less
than $1$; the phase functions of $\tilde g_t$ are therefore
$\varphi \mapsto \varphi + c_{\mathcal{A}}t + O(1)$ uniformly, and
$\varphi^\pm_{\tau_t}(B) = \varphi^\pm_{\tau_0}(B) + c_{\mathcal{A}}t
+ O(1)$ for each of the finitely many objects $B = i^!E_j$, $i^*E_j$.
By the same asymptotics $\varphi_t(E_j) = c_j t + O(1)$ with
$c_j = c_{u_j}=-\operatorname{Im}(u_j e^{-i\theta})/\pi$: on the natural
path $\mathcal{O}(-1)$, $\mathcal{O}$, $\mathcal{O}(1)$ carry
$9\zeta_3$, $9$, $9\zeta_3^2$ (Proposition~\ref{prop:natural-sod}), and
on the twisted path $\mathcal{O}$, $\mathcal{O}(1)$, $\mathcal{O}(2)$
carry $0$, $9$, $9\zeta_3^2$ \eqref{eq:twisted-table}. Thus
$c_j < c_{\mathcal{A}}$ for the exceptional objects preceding $\AX$ in
$\mathbb{D}$, $c_j > c_{\mathcal{A}}$ for those following it, and
$c_i < c_j$ for $i < j$. (On the twisted path the atom carries
$9\zeta_3$ and $\mathcal{O}$ carries $0$, so all three $c_j$ exceed
$c_{\mathcal{A}}$; Lemma~\ref{lem:centroid} concerns the natural
assignment.) Hence (a)--(c) hold for all
large $t$, which gives (1) and (3). For (2), Lemma~\ref{lem:orth}
identifies the stable objects of $\sigma_t$ with the shifts of the
$E_j$ and the $\tau_t$-stable objects; and $\tau_t$ and $\tau_0$ have
the same stable objects, since the action of
$\widetilde{GL}{}^+_2(\RR)$ preserves them. The threefold case is
identical, with the sectors $-T,0,T$: for the natural path with
Remark~\ref{rem:natural-sod-threefold} and \eqref{eq:simple-asym},
and for the twisted path with Remark~\ref{rem:twisted-threefold}. On the
natural path the condition $\tau_0$ on $\mathrm{Ku}(Y)$ can be taken
Serre-invariant (Proposition~\ref{prop:natural-tail}).
\end{proof}

\begin{Remark}[Moduli of semistable objects along the path]\label{rem:entry-moduli}
By Theorem~\ref{thm:entry}(2), for $t>t_0$ the moduli stack of
$\sigma_t$-semistable objects of class $v\in K_{\mathrm{num}}(\AX)$ and
phase $\varphi$ is that of the $\tau_0$-semistable objects of $\AX$ of
class $v$ and the transported phase, so every invariant defined from
these stacks is independent of $t>t_0$. For a cubic fourfold, suppose
moreover that $\tau_0$ lies in the distinguished component $\Stab^\dagger(\AX)$
of \cite{BLMNPS} and that $v$ is primitive with
$\tau_0$ generic for $v$; then $\sigma_t$ is generic for $v$ as well, and
$M_{\sigma_t}(v)=M_{\tau_0}(\AX,v)$, which by \cite[Thm.~29.2]{BLMNPS}\footnote{Theorem, section and example numbers of \cite{BLMNPS} are those of its arXiv version~4.} is
nonempty if and only if $v^2\ge-2$ and is then a smooth projective
irreducible holomorphic symplectic variety of dimension $v^2+2$,
deformation-equivalent to a Hilbert scheme of points on a K3 surface.
We do not define counting invariants for $\AX$; for K3 surfaces, those of
semistable objects are independent of the stability condition in
Bridgeland's component \cite[Thm.~1.5]{Toda}.
\end{Remark}

\begin{Remark}[Scope]\label{rem:entry-scope}
Theorem~\ref{thm:entry} is an application of the mechanism of
\cite[Lemma~3.5, Lemma~3.11 and Prop.~3.14]{HLJR}. Its new content is
that, for the glued paths of \S\ref{subsec:entry}, the entry time
can be read off from the explicit inequalities of
Proposition~\ref{prop:entry-criterion}, without appeal to
quasi-convergence.
Along the natural glued path, Theorem~\ref{thm:entry} is the
selection rule of Conjecture~\ref{conj:selection-rule} for
$\widetilde X = X$ (Remark~\ref{rem:original}); with
Propositions~\ref{prop:terminality} and~\ref{prop:fourfold-single-scale} it gives the dynamical protection
of the $K3$ atom along it. For quasi-convergent paths satisfying the
hypotheses of \cite[Prop.~3.14]{HLJR}, eventual sectoriality already
follows from that proposition together with \cite[Lemma~3.5]{HLJR}.
Three limitations should be kept in view. First, the statement
concerns the glued paths of \S\ref{subsec:entry}, and uses their
construction as glued conditions; it says nothing about other lifts
of the quantum central charge, should the lift fail to be unique. The
natural glued path exists and is quasi-convergent
(Proposition~\ref{prop:natural-tail}); Theorem~\ref{thm:entry} does
not use the quasi-convergence.
Second, the entry time it provides is an upper bound
(Remark~\ref{rem:entry-sharp}), and it gives no description of the
walls crossed before entry; that is
Conjecture~\ref{conj:chamber}. Third, along these paths $\tau_t$
stays in a single $\widetilde{GL}{}^+_2(\RR)$-orbit, so the internal
walls of the Kuznetsov factor \cite{BLMNPS}, cf.\ \cite{BM14}, are
not crossed (for very general $X$ there are none: the central charge
is an $\RR$-isomorphism on $A_2\otimes\RR$, so no two non-proportional
classes have aligned charges); this is
why the stable spectrum, and not only its sectorial form, is constant
past $t_0$.
\end{Remark}
\subsection{The cubic threefold}
\label{subsec:threefold}

We record the dimension-three counterpart. Let $Y \subset \PP^4$ be a smooth cubic threefold, with
Kuznetsov decomposition
$\Db(Y) = \langle \mathrm{Ku}(Y), \mathcal{O}, \mathcal{O}(1)\rangle$.
The component $\mathrm{Ku}(Y)$ is a connected \emph{fractional}
Calabi--Yau category, $S^3 \cong [5]$ \cite{KuzCY}, with
$K_{\mathrm{num}} \cong \ZZ^2$; by Feyzbakhsh--Pertusi its
Serre-invariant stability conditions, which include all known ones,
form a \emph{single} $\widetilde{GL}{}^+_2(\RR)$-orbit
\cite[Thm.~1.1, Cor.~4.3, Rem.~5.8]{FP}.\footnote{For the stability conditions
$\sigma(\alpha,\beta)$ on $\mathrm{Ku}(Y)$ we use the central charge
$Z(\alpha,\beta)=-iZ_{\alpha,\beta}$ of \cite{BLMS},
\cite[Thm.~4.2]{FP}.} On the spectral side,
$(H^\bullet_{\mathrm{amb}}(Y), \star_0) \cong
\CC[h]/(h^2(h^2 - 27))$, so $c_1(Y)\star = 2h$ has the two simple
eigenvalues $\pm T$, $T = 6\sqrt{3}$, and the eigenvalue $0$ of
multiplicity $12 = 2 + 10$: a two-dimensional Jordan block on the
ambient part together with the ten-dimensional \emph{odd} primitive
cohomology $H^3(Y)$ \cite{SS}. The atom of the
threefold is thus the intermediate-Jacobian atom, and the protection
statement below is the categorical shadow of Clemens--Griffiths \cite{CG}.

Several statements below need a geometric stability condition on the
threefold glued from its Kuznetsov decomposition. Some follow from
Theorem~\ref{thm:G3} below; the others are made under
Hypothesis~(G$_3$) of \S\ref{subsec:entry}.

\begin{Lemma}[Centroid obstruction]\label{lem:centroid}
The nonzero eigenvalues of $c_1(X)\star$ on a cubic fourfold satisfy
$u_0 + u_1 + u_2 = 9(1 + \zeta_3 + \zeta_3^2) = 0$: the eigenvalue
$0$ of the atom is their centroid. Consequently, on every ray
avoiding the degenerate set \eqref{eq:degenerate}, the
phase slopes $-\operatorname{Im}(u_i e^{-i\theta})/\pi$ of the three
exceptional sectors are nonzero, pairwise distinct, and sum to zero,
so at least one is positive and one is negative; the slope $0$ of
$\AX$ is \emph{strictly interior} to the exceptional slopes. In
particular no nondegenerate ray realizes an ordering with $\AX$ first or last: for
every nondegenerate ray and every smooth cubic fourfold, the Kuznetsov component
occupies an interior position of the induced ordering. The same holds
for cubic threefolds ($u_\pm = \pm T$, with $\mathrm{Ku}(Y)$ always
in the middle position).
\end{Lemma}

\begin{proof}
Immediate: if all three slopes had the same sign their sum could not
vanish, and on the non-degenerate rays no slope vanishes and no two
coincide. For the threefold this is the reason given in
\cite[\S4.4]{KRZ} why the natural quantum path places the atom in the
middle: the phases of the limit semistable objects of the atom lie
between those of the two exceptional sectors.
\end{proof}

\begin{Proposition}[What the centroid obstruction excludes]
\label{prop:krz-selection}
Let $X$ be a smooth cubic fourfold and let
$\mathbb{D} = \langle \mathcal{D}_1, \dots, \mathcal{D}_4\rangle$ be a
semiorthogonal decomposition of $\Db(X)$ in which three factors are
generated by exceptional objects and the remaining factor
$\mathcal{D}_{i_0} \simeq \AX$ is not the first, $i_0 \neq 1$. Then no
stability condition in the selection region of $\mathbb{D}$ in the
sense of Lemma~\ref{lem:orth} is geometric, and none lies in the glued
region of the Kuznetsov ordering \eqref{eq:kuzSOD}. The same holds
for a smooth cubic threefold $Y$, with two exceptional factors, a
factor $\mathcal{D}_{i_0} \simeq \mathrm{Ku}(Y)$, $i_0 \neq 1$, and
the ordering
$\langle \mathrm{Ku}(Y), \mathcal{O}, \mathcal{O}(1)\rangle$ in place
of \eqref{eq:kuzSOD}. In particular, past the time $t_0$ of
Theorem~\ref{thm:entry} the natural glued paths, which exist by
Proposition~\ref{prop:natural-tail}, are neither geometric nor glued
from the Kuznetsov ordering.
\end{Proposition}

\begin{proof}
Both conditions are invariant under
$\widetilde{GL}{}^+_2(\RR)$. Let $\sigma$ lie in the selection region
of $\mathbb{D}$. By Lemma~\ref{lem:orth}, every $\sigma$-stable object
lies, up to shift, in a single factor, and a stable object of an
exceptional factor $\langle E\rangle$ is a shift of $E$. If $\sigma$
were geometric, each skyscraper $\mathcal{O}_x$, which is not
exceptional, would lie in a factor other than a given exceptional
factor $\langle E\rangle$. Semiorthogonality and Serre duality would
then give $\RHom(E, \mathcal{O}_x) = 0$ for all $x$, and hence
$E = 0$. This part uses neither $i_0\neq1$ nor that $X$ is a cubic: no
stability condition in the selection region of a semiorthogonal
decomposition of $\Db$ of a smooth projective variety with an
exceptional factor is geometric.

Suppose next that $\sigma$ is also glued from \eqref{eq:kuzSOD}. Then
$\mathcal{O}, \mathcal{O}(1), \mathcal{O}(2)$ are $\sigma$-stable, since in a glued heart the factor hearts are closed under subobjects and quotients (see below). The
factor $\mathcal{D}_{i_0} \simeq \AX$ contains no exceptional object,
since $\Ext^2(E,E) \cong \Hom(E,E)^\vee \neq 0$, so each
$\mathcal{O}(i)$ is a shift of an exceptional generator of
$\mathbb{D}$. Since $\Hom(\mathcal{O}(i), \mathcal{O}(j)) \neq 0$ for
$i < j$, the exceptional factors are $\langle\mathcal{O}\rangle$,
$\langle\mathcal{O}(1)\rangle$, $\langle\mathcal{O}(2)\rangle$, in this
order, and as $i_0 \neq 1$, $\langle \mathcal{O}\rangle$ is first. In
a glued heart each factor heart is closed under subobjects and
quotients, because the projections to the factors are exact on it;
hence the $\sigma|_{\AX}$-stable objects are $\sigma$-stable. They
are not shifts of the $\mathcal{O}(i)$, which are not in $\AX$, so
they lie in $\mathcal{D}_{i_0} \subset {}^{\perp}\mathcal{O}$. As they
generate $\AX$, we get $\RHom(\AX, \mathcal{O}) = 0$. By Serre duality
$\RHom(\mathcal{O}(3), \AX) = 0$, so the projection of
$\mathcal{O}(3)$ to $\AX$ vanishes and
$\mathcal{O}(3) \in \langle \mathcal{O}, \mathcal{O}(1),
\mathcal{O}(2)\rangle$. This is impossible, since
$\mathrm{ch}\,\mathcal{O}(3) = e^{3h}$ is not in the span of the
$e^{ih}$, $i \le 2$. For $Y$, the factor $\mathrm{Ku}(Y)$ contains no
exceptional object because the symmetrised Euler form is negative
definite on $K_{\mathrm{num}}(\mathrm{Ku}(Y))$, and the last step
uses $\mathcal{O}(2) \notin \langle \mathcal{O}, \mathcal{O}(1)\rangle$.

Finally, the natural decompositions $\mathbb{D}_\theta$
(Proposition~\ref{prop:natural-sod}) and $\mathbb{D}^Y_\theta$
(Remark~\ref{rem:natural-sod-threefold}) have the atom in an interior
position, as Lemma~\ref{lem:centroid} requires, and past $t_0$ the
natural glued paths lie in their selection regions by
Theorem~\ref{thm:entry}(1).
\end{proof}

\begin{Remark}[The natural ordering]\label{rem:centroid}
For the cubic fourfold
Proposition~\ref{prop:natural-sod} places the atom in the second
position for $0<\theta<\pi/6$, and Lemma~\ref{lem:centroid} records
that it is interior on every nondegenerate ray, the three nonzero eigenvalues having
centroid~$0$. The precise consequence is
Proposition~\ref{prop:krz-selection}: on no ray $0<\theta<\pi/6$, where the
natural glued paths of Proposition~\ref{prop:natural-tail} are constructed
(for the threefold, $0<\theta<\pi/2$), does a natural glued
path end in the glued region of the Kuznetsov ordering, so the twist
of Proposition~\ref{prop:twisted-path} and
Remark~\ref{rem:twisted-threefold} cannot be replaced by a choice of
ray. The same holds for any quasi-convergent lift of the natural
charge satisfying the hypotheses of \cite[Prop.~3.14]{HLJR}, with a
limiting decomposition as in Proposition~\ref{prop:krz-selection}: it
lies eventually in the selection region of that decomposition. Only
the tail of the path is concerned. The question raised in \cite[\S4.4]{KRZ}, restated for the
natural decompositions $\mathbb{D}_\theta$ and $\mathbb{D}^Y_\theta$,
is Question~\ref{ques:krz}. Two facts frame it. First,
under Hypothesis~(G$_4$), geometric glued stability conditions exist
on a cubic fourfold with the atom at \emph{either} end: first by the
hypothesis, and last by duality
(Proposition~\ref{prop:dual-geometric}); for the threefold,
Theorem~\ref{thm:G3} and Proposition~\ref{prop:dual-geometric} give
such conditions unconditionally for the two-block decompositions
$\langle\mathrm{Ku}(Y),\langle\mathcal{O},\mathcal{O}(1)\rangle\rangle$
and $\langle\langle\mathcal{O},\mathcal{O}(1)\rangle,
{}^{\perp}\langle\mathcal{O},\mathcal{O}(1)\rangle\rangle$. The natural decompositions always
place the atom in the interior. Second, $\mathbb{D}_\theta$ has the same middle
factor $\AX$ as the Kuznetsov ordering, and, up to shift, the
projection of a skyscraper $\mathcal{O}_x$ to it is $\Phi(K^x)$, where
$K^x$ is the projection of $\mathcal{O}_x$ to $\AX$ in
\eqref{eq:kuzSOD} and $\Phi=(-\otimes\mathcal{O}(-1))\circ
\mathrm{R}_{\mathcal{O}}$ is an autoequivalence of $\AX$: since
$\langle\AX,\mathcal{O}\rangle=\langle\mathcal{O}(1),
\mathcal{O}(2)\rangle^\perp=\langle\mathcal{O},\AX(1)\rangle$, the
mutation $\mathrm{R}_{\mathcal{O}}$ maps $\AX$ onto $\AX(1)$. Hence,
when $X$ contains no plane, the stability condition $\sigma_\alpha$ of
\cite[\S2.2]{LPZ}, constructed in \cite{BLMS}, is itself a stability
condition on the middle factor in which all these projections are
stable: the proof of \cite[Prop.~5.7]{LPZ} identifies
$\Phi(K^x)=\mathrm{R}_{\mathcal{O}(-1)}\mathrm{L}_{\mathcal{O}}
\mathrm{L}_{\mathcal{O}(1)}\mathcal{O}_x$, up to shift, with the
object $F'_C$ of a twisted cubic $C$, which is $\sigma_\alpha$-stable by
\cite[Thm.~3.8]{LPZ}. The same holds for the threefold, with
$\mathbb{D}^Y_\theta$ in place of $\mathbb{D}_\theta$, for every
Serre-invariant stability condition on $\mathrm{Ku}(Y)$: these form a
single $\widetilde{GL}{}^+_2(\RR)$-orbit, which contains all known
ones \cite[Thm.~1.1, Cor.~4.3, Rem.~5.8]{FP}; for every Serre-invariant condition
the projections $K^x$ are stable \cite[Thm.~1.1]{BBFHMRS} (Thm.~8.7 and
Prop.~8.10 there); and $\Phi$ commutes with the Serre functor, so it
preserves Serre-invariance. What is missing is the gluing to the
exceptional factors on both sides, together with a stability
criterion for $\mathcal{O}_x$ whose filtration has the atom part in
the middle.
\end{Remark}

\begin{Lemma}[Serre rotation]\label{lem:serre-rotation}
Let $\langle \mathcal{C}, E\rangle$ be a semiorthogonal decomposition
with $E$ exceptional, let $\sigma = (Z, \mathcal{P})$ be glued from it,
and suppose that $S(E)$ is $\sigma$-stable of phase $\psi$. Then
$\mathcal{P}(\psi-1, \psi]$ is the glued heart of the decomposition
$\langle S(E), \mathcal{C}\rangle$, with factor hearts
$\langle S(E)\rangle_{\mathrm{ext}}$, the extension closure of $S(E)$,
and $\mathcal{P}(\psi-1,\psi] \cap \mathcal{C}$. In particular the
rotation of $\sigma$ with heart $\mathcal{P}(\psi-1,\psi]$ lies in the
glued region of $\langle S(E), \mathcal{C}\rangle$.
\end{Lemma}

\begin{proof}
We have $\mathcal{C} = E^{\perp} = {}^{\perp}S(E)$. Since $\sigma$ is
glued, $\mathcal{P}(\phi) \cap \mathcal{C}$ is the slicing of
$\sigma|_{\mathcal{C}}$ and is closed under subobjects in
$\mathcal{P}(\phi)$, for every $\phi$. Let
$F \in \mathcal{P}(\psi-1,\psi] \cap \mathcal{C}$. Then
$\Hom(S(E), F[k]) = 0$ for $k < 0$ by phases. For $k = 0$ a nonzero
morphism factors through the phase-$\psi$ Harder--Narasimhan factor of
$F$, which lies in $\mathcal{C}$. It is then a monomorphism in the
abelian category $\mathcal{P}(\psi)$, because $S(E)$ is simple there,
and this would give $S(E) \in \mathcal{C}$, which is false. So the
Collins--Polishchuk gluing condition holds. Moreover $\sigma$
restricts to $\langle S(E)\rangle \simeq \Db(\mathrm{pt})$, since
$S(E)$ is $\sigma$-stable. The glued heart is contained in $\mathcal{P}(\psi-1,\psi]$, hence equal to it.
\end{proof}

\begin{Proposition}[Geometric glued conditions with the atom last]
\label{prop:dual-geometric}
Let $X$ be a smooth cubic fourfold satisfying
Hypothesis~\textup{(G$_4$)}. Then the glued
region of
\[
  \bigl\langle \mathcal{O}, \mathcal{O}(1), \mathcal{O}(2),\,
  {}^{\perp}\langle \mathcal{O}, \mathcal{O}(1), \mathcal{O}(2)\rangle
  \bigr\rangle
\]
contains geometric stability conditions. For every smooth cubic
threefold $Y$, the glued regions of
$\bigl\langle\langle\mathcal{O},\mathcal{O}(1)\rangle,
{}^{\perp}\langle\mathcal{O},\mathcal{O}(1)\rangle\bigr\rangle$ and
of its refinement $\langle\mathcal{O}(1),T_{\PP^4}|_Y,
{}^{\perp}\langle\mathcal{O},\mathcal{O}(1)\rangle\rangle$ contain
geometric stability conditions; under Hypothesis~\textup{(G$_3$)} so
does the glued region of $\langle \mathcal{O}, \mathcal{O}(1),
{}^{\perp}\langle \mathcal{O}, \mathcal{O}(1)\rangle\rangle$.
\end{Proposition}

\begin{proof}
Write $E^\vee = \RHom(E, \mathcal{O})$ for the derived dual. For
$\sigma = (Z, \mathcal{P})$, the pair $\sigma^\vee$ with slicing
$\mathcal{P}^\vee(\phi) = \mathcal{P}(-\phi)^\vee$ and central charge
$Z^\vee(E) = \overline{Z(E^\vee)}$ is a stability condition. Since
$\mathcal{O}_x^\vee = \mathcal{O}_x[-\dim X]$, it is geometric when
$\sigma$ is. Let $\sigma = \tau * \nu$ be a geometric stability
condition as in Hypothesis~(G$_4$) (resp.\ (G$_3$), or as in
Theorem~\ref{thm:G3}), glued from $\tau$ on the atom and $\nu$ on the
exceptional part, whose heart $\mathcal{B}$ has finite length with
finitely many simple objects. Since $\sigma$ is glued from $\tau$ and $\nu$,
$\Hom^{\leq 0}(\mathcal{P}_\tau(0,1], \mathcal{B}) = 0$ \cite{CP};
since $\Hom^{\leq 0}(F[n], G) = 0$ whenever
$\Hom^{\leq 0}(F, G) = 0$ and $n \geq 0$, this gives
$\Hom^{\leq 0}(\mathcal{P}_\tau(0,\infty), \mathcal{B}) = 0$. The
simple objects of $\mathcal{B}$ are stable, of phases in $(0,1]$; choose
$\epsilon > 0$ smaller than all of them. Then
$\langle \mathcal{P}_\tau[\epsilon, 1+\epsilon), \mathcal{B}\rangle$
is a glued heart \cite{CP}, contained in
$\mathcal{P}_\sigma[\epsilon,1+\epsilon)$ because
$\mathcal{P}_\tau(\phi) \subset \mathcal{P}_\sigma(\phi)$, hence equal
to it. Dualizing, $\mathcal{P}^\vee(-1-\epsilon,-\epsilon] =
\mathcal{P}_\sigma[\epsilon,1+\epsilon)^\vee$ is glued from the dual
of the Kuznetsov ordering, $\langle \mathcal{O}(-2), \mathcal{O}(-1),
\mathcal{O}, \AX^\vee\rangle$, the gluing condition being
self-dual. Twisting by $\mathcal{O}(2)$ gives the claim, since the
last factor is then ${}^{\perp}\langle \mathcal{O}, \mathcal{O}(1),
\mathcal{O}(2)\rangle$. The threefold case is the same, with the dual
ordering $\langle \mathcal{O}(-1), \mathcal{O},
\mathrm{Ku}(Y)^\vee\rangle$ and a twist by $\mathcal{O}(1)$; for the
condition of Theorem~\ref{thm:G3}, glued along
$\langle\mathrm{Ku}(Y),\langle\Omega_{\PP^4}(1)|_Y\rangle,
\langle\mathcal{O}\rangle\rangle$ (Remark~\ref{rem:G3}), the dual
ordering twisted by $\mathcal{O}(1)$ is $\langle\mathcal{O}(1),
T_{\PP^4}|_Y,{}^{\perp}\langle\mathcal{O},\mathcal{O}(1)\rangle\rangle$,
and $\langle\mathcal{O}(1),T_{\PP^4}|_Y\rangle=
\langle\mathcal{O},\mathcal{O}(1)\rangle$.
\end{proof}

\begin{Corollary}\label{cor:threefold-reduction}
Let $\sigma$ be a geometric stability condition on a cubic threefold $Y$
that is glued from $\langle \mathrm{Ku}(Y), \mathcal{O},
\mathcal{O}(1)\rangle$, and suppose that $\mathcal{O}(-1)$ is
$\sigma$-stable. Then a rotation of $\sigma \otimes \mathcal{O}(2)$
is geometric and lies in the glued region of
$\langle \mathcal{O}(1), \langle \mathrm{Ku}(Y)(2),
\mathcal{O}(2)\rangle\rangle$, a coarsening of the natural
decomposition of Remark~\ref{rem:natural-sod-threefold} on the branch
$\log z-2\pi i$.
\end{Corollary}

\begin{proof}
By \cite[Thm.~3.6]{CP}, applied one factor at a time as in the proof
of Corollary~\ref{cor:fourfold-reduction}, $\sigma$ is also glued from
the two-block coarsening
$\langle \langle \mathrm{Ku}(Y), \mathcal{O}\rangle, \mathcal{O}(1)\rangle$.
Apply Lemma~\ref{lem:serre-rotation} to
$\langle \langle \mathrm{Ku}(Y), \mathcal{O}\rangle, \mathcal{O}(1)\rangle$,
using $S(\mathcal{O}(1)) = \mathcal{O}(-1)[3]$, and twist by
$\mathcal{O}(2)$, which preserves geometricity and commutes with
rotations; rotations preserve geometricity, since they keep the stable
objects and shift all phases by the same amount. The rotation is the
one with heart $\mathcal{P}(\psi-1,\psi]$ for
$\psi=\varphi_\sigma(\mathcal{O}(-1))+3$.
\end{proof}

The fourfold analogue is as follows.

\begin{Corollary}\label{cor:fourfold-reduction}
Let $\sigma$ be a geometric stability condition on a smooth cubic
fourfold $X$ that is glued from \eqref{eq:kuzSOD}, as in
Hypothesis~\textup{(G$_4$)}, and suppose that $\mathcal{O}(-1)$ is $\sigma$-stable. Then a rotation of
$\sigma$ is geometric and lies in the glued region of
$\langle\mathcal{O}(-1),\langle\AX,\mathcal{O},\mathcal{O}(1)
\rangle\rangle$, a coarsening of the natural decomposition
$\mathbb{D}_\theta$ of Proposition~\ref{prop:natural-sod}.
\end{Corollary}

\begin{proof}
Since every later factor is a single exceptional object (so
condition~(2) holds by the remark after \cite[Thm.~3.6]{CP}), the
first three factors of \eqref{eq:kuzSOD} glue by \cite[Thm.~3.6]{CP},
applied as in the proof of Proposition~\ref{prop:twisted-path}(b), and
gluing the result with the factor $\langle\mathcal{O}(2)\rangle$
gives a stability condition with the heart and central charge of
$\sigma$, hence $\sigma$: it is glued from
$\langle\langle\AX,\mathcal{O},\mathcal{O}(1)\rangle,\mathcal{O}(2)\rangle$.
Alternatively, since $\sigma$ already has the glued heart: write
$\mathcal{O}(k)[a_k]$ for the shifts in the heart of~(G$_4$). They form
an Ext-exceptional collection (they are simple objects of that heart,
their classes being linearly independent), and the gluing condition
of~(G$_4$) gives the vanishing of $\Hom^{\le0}$ from the heart of $\AX$
to each of them. Hence, by \cite[Lemma~2.1]{CP} applied twice, the
extension closure of the heart of $\AX$, $\mathcal{O}[a_0]$ and
$\mathcal{O}(1)[a_1]$ is a heart on
$\langle\AX,\mathcal{O},\mathcal{O}(1)\rangle$ with no $\Hom^{\le0}$
to $\mathcal{O}(2)[a_2]$, and the heart of $\sigma$ is glued from it and
the heart $\langle\mathcal{O}(2)[a_2]\rangle_{\mathrm{ext}}$ of
$\langle\mathcal{O}(2)\rangle$; so \cite[Prop.~2.2(2)]{CP} gives the
same conclusion. Apply Lemma~\ref{lem:serre-rotation} with
$S(\mathcal{O}(2))=\mathcal{O}(-1)[4]$; the rotation, with heart
$\mathcal{P}(\psi-1,\psi]$ for $\psi=\varphi_\sigma(\mathcal{O}(-1))+4$,
is geometric because rotations preserve geometricity, and
$\langle S(\mathcal{O}(2))\rangle=\langle\mathcal{O}(-1)\rangle$ makes
the result a coarsening of $\mathbb{D}_\theta$.
\end{proof}

Corollaries~\ref{cor:threefold-reduction}
and~\ref{cor:fourfold-reduction} are vacuous unless Hypothesis~(G$_3$),
respectively (G$_4$), holds, which we do not settle here
(Remark~\ref{rem:G-status}), and we do
not know whether $\mathcal{O}(-1)$ is stable for any geometric
condition glued from the Kuznetsov decomposition. The condition of
Theorem~\ref{thm:G3} does not instantiate
Corollary~\ref{cor:threefold-reduction}: it is not glued along
$\langle\langle\mathrm{Ku}(Y),\mathcal{O}\rangle,\mathcal{O}(1)\rangle$.

\begin{Proposition}[A glued path from a geometric condition, in dimension three]
\label{prop:threefold-reach}
Let $Y$ be a smooth cubic threefold and $0<\theta<\pi/2$, and suppose that
Hypothesis~\textup{(G$_3$)} holds through a condition $\sigma_Y=\sigma_{\mathrm{Ku}}*\nu$
glued from a Serre-invariant stability condition $\sigma_{\mathrm{Ku}}$ on
$\mathrm{Ku}(Y)$ and a stability condition $\nu$ on
$\langle\mathcal{O},\mathcal{O}(1)\rangle$ with heart
$\langle\mathcal{O}(1),\mathcal{O}[1]\rangle$ and phases
$\varphi_\nu(\mathcal{O}(1)),\varphi_\nu(\mathcal{O}[1])\in(0,1)$. With
$\sigma_{\mathrm{Ku}}$ as the Serre-invariant condition of
Remark~\ref{rem:twisted-threefold}, the matrix $A$ there can be chosen so that
the glued path of that remark extends to a continuous path
$(\sigma_t)_{t\ge t_0}$ of stability conditions glued from
$\langle\mathrm{Ku}(Y),\mathcal{O},\mathcal{O}(1)\rangle$, quasi-convergent,
with $\sigma_{t_0}=\sigma_Y$ geometric and, by Theorem~\ref{thm:entry},
sectorial past a finite time.
\end{Proposition}

\begin{proof}
As in Proposition~\ref{prop:twisted-path}(b), with $\tau_*=\sigma_{\mathrm{Ku}}$.
Construct $A$ with $s=t_0$ and
$b_j=Z_\nu(\mathcal{O}(j))/Z_{z_{t_0}}(e_{u_j})$, $(u_0,u_1)=(0,T)$, and take
$t_0$ so large that $\varphi_t(e_{-T})$ decreases and $\varphi_t(e_T)$
increases on $[t_0,\infty)$, that $Z_{z_t}(e_0)\neq0$ there, and that the
oscillation of $\varphi_t(e_0)$ there is less than
$\min(\varphi_\nu(\mathcal{O}[1]),1-\varphi_\nu(\mathcal{O}[1]))$. Then
$k_0(t)=1$ and $k_1(t)=1-\lceil\varphi_t(\mathcal{O}(1))\rceil\le0$ for all
$t\ge t_0$. Since $(\mathcal{O},\mathcal{O}(1))$ is strong exceptional,
$k_1<k_0$ is the gluing condition for $\eta_t$, with heart
$\langle\mathcal{O}[k_0],\mathcal{O}(1)[k_1]\rangle$; no condition of the type
$1-b<R(1-(a+1))$ is needed, as there is only one pair of exceptional
factors. The heart of $\tau_t$ lies in $\mathcal{P}_*(0,\infty)$, and, since
$\sigma_{\mathrm{Ku}}$ and $\nu$ glue,
$\Hom^{\le0}(\mathcal{P}_*(0,1],\mathcal{O}[1])=\Hom^{\le0}(\mathcal{P}_*(0,1],\mathcal{O}(1))=0$
\cite{CP}; as in \eqref{eq:t0-vanishing}, this gives the gluing of $\tau_t$ and
$\eta_t$ for all $t\ge t_0$. Continuity and the agreement with
Remark~\ref{rem:twisted-threefold} for $t\ge t_1$ are as there; the latter
path is quasi-convergent \cite[Thm.~3.15]{HLJR}.
\end{proof}

\begin{Conjecture}[Wall structure for the cubic threefold]
\label{conj:threefold}
Let $Y$ be a smooth cubic threefold satisfying
Hypothesis~\textup{(G$_3$)} in the form of
Proposition~\ref{prop:threefold-reach}, which holds if
\eqref{eq:G3-inequality} holds for one $(\alpha,\beta)$
(Remark~\ref{rem:G3}), and let $(\sigma_t)$ be
the glued path given there, which is geometric at one end and, by
Theorem~\ref{thm:entry}, sectorial past a finite time. Along the
path, the boundary of the selection region is the failure locus of
the two adjacent gluing inequalities, with offsets given by the
constant terms of the asymptotics \eqref{eq:simple-asym} of the
charges; the entry walls are strict semistabilizations of
binding objects with classes $v + w$,
$v \in K_{\mathrm{num}}(\mathrm{Ku}(Y))$, $w$ exceptional, with
sectorial Jordan--H\"older factors given by the projection triangles
of the decomposition. The same
holds, in the interior ordering
$\langle \mathcal{O}(1), \mathrm{Ku}(Y)(2), \mathcal{O}(2)\rangle$ of
Remark~\ref{rem:natural-sod-threefold} (on the branch
$\log z-2\pi i$), along a path joining a geometric stability
condition to the tail of a natural glued path.
\end{Conjecture}

\begin{Remark}[On dimension three]
\label{rem:threefold-reach}
Each ingredient of the architecture recorded in
Remark~\ref{rem:proof-structure} below simplifies in dimension
three, except that a geometric glued condition with exceptional heart
generated by shifts of $\mathcal{O}$, $\mathcal{O}(1)$ is not known to
exist (Hypothesis~(G$_3$); Remark~\ref{rem:G3}). Granting one of the form
in Proposition~\ref{prop:threefold-reach}, that proposition joins it to a
sectorial tail by a glued, quasi-convergent path; no staggering condition
is needed, since $k(\mathcal{O})=1$ and $k(\mathcal{O}(1))\le0$
throughout. The offsets are the constant terms of the
asymptotics of the charges.

Only two gluing
inequalities occur, with thresholds bounded through the Serre
duality $\RHom(A, \mathcal{O}(i)) \cong
\RHom(\mathcal{O}(i+2), A[3])^\vee$. Also, as the Serre-invariant
stability conditions on $\mathrm{Ku}(Y)$ form a single orbit
\cite[Thm.~1.1, Cor.~4.3]{FP}, the caveat of \S\ref{subsec:glued} is vacuous on the part
of the selection region where the factor $\mathrm{Ku}(Y)$ carries a
Serre-invariant condition, which contains the tails of the threefold
paths of Theorem~\ref{thm:entry}: there the selection region \emph{is} an honest chamber,
with no internal walls, in contrast to a special cubic fourfold, where the
Bayer--Macr\`i walls of $\AX$ subdivide it.
\end{Remark}

The fourfold's terminality argument does not transfer verbatim to the
threefold: $\mathrm{Ku}(Y)$ is fractional Calabi--Yau, $S^3 \cong [5]$, so
Lemma~\ref{lem:CY-indec} (which requires $S \cong [n]$) does not apply. Along
the lifts of the quantum central charge an asymptotic argument replaces it,
and the same argument excludes, in dimension four, the refinements by thick
subcategories that Proposition~\ref{prop:terminality}(2) leaves open.

\begin{Lemma}[A single mass scale]\label{lem:single-scale}
Let $\mathcal{D}$ be a triangulated category, $(\sigma_t)$ a quasi-convergent path of numerical
stability conditions on $\mathcal{D}$, with central charges $Z_t$ factoring through
$K_{\mathrm{num}}(\mathcal{D})$, masses $m_t$ and $\ell_t=\ell_{\sigma_t}$, $\mathcal{A}\subset\mathcal{D}$ a full subcategory, and
$K(\mathcal{A})\subset K_{\mathrm{num}}(\mathcal{D})$ the subgroup generated by the classes of its
objects. Suppose that there are $c(t)\in\CC^\times$ and a homomorphism
$\varpi_\infty\colon K(\mathcal{A})\to\CC$ such that
\begin{enumerate}
\item[(a)] $Z_t(v)/c(t)\to\varpi_\infty(v)$ as $t\to\infty$ for every $v\in K(\mathcal{A})$;
\item[(b)] if $\varpi_\infty(v)=0$, then $Z_t(v)=0$ for arbitrarily large $t$.
\end{enumerate}
Then every limit semistable object $E$ of $(\sigma_t)$ lying in $\mathcal{A}$ has
$\varpi_\infty([E])\neq0$, and any two such objects $E,F$ satisfy $E\sim F$ in the sense of
\cite[Def.~2.17(5)]{HLJR}: $\ell_t(E)-\ell_t(F)$ converges, and
$\lim_{t}Z_t(E)/Z_t(F)=\varpi_\infty([E])/\varpi_\infty([F])$. In particular no semiorthogonal
decomposition induced by $(\sigma_t)$ has two distinct factors contained in $\mathcal{A}$, and
the filtration of \cite[Thm.~2.30]{HLJR} induces the trivial filtration on a factor contained in
$\mathcal{A}$. Condition \textup{(b)} is empty when $\varpi_\infty$ is injective.
\end{Lemma}

\begin{proof}
Let $E\in\mathcal{A}$ be limit semistable, with class $e$. As $\varphi^+_t-\varphi^-_t\to0$ on
$E$ \cite[Def.~2.6]{HLJR}, the central charges of its $\sigma_t$-Harder--Narasimhan factors lie
in a sector about $e^{i\pi\varphi_t(E)}$ whose opening tends to $0$, and is less than $\pi/2$
for large $t$; so $Z_t(E)\neq0$ for large $t$, $|Z_t(E)|/m_t(E)\to1$ and
$\arg Z_t(E)-\pi\varphi_t(E)\to0$ modulo $2\pi$ \cite[Lemma~2.5]{HLJR}. As $\sigma_t$ is
numerical, $Z_t(E)=Z_t(e)$. If $\varpi_\infty(e)=0$, then by (b) $Z_t(e)=0$ for arbitrarily
large $t$, a contradiction; so $\varpi_\infty(e)\neq0$. For a second such object $F$, of class
$f$, (a) gives $Z_t(E)/Z_t(F)\to w=\varpi_\infty(e)/\varpi_\infty(f)\in\CC^\times$, so
$\log(m_t(E)/m_t(F))\to\log|w|$. The function $\varphi_t(E)-\varphi_t(F)$ is continuous for
large $t$, as $\ell_t$ is on limit semistable objects \cite[\S2.2]{HLJR}, and lies within $o(1)$
of the discrete set $\pi^{-1}\arg w+2\ZZ$, so it converges. Thus $E\sim F$, and in particular
$E\sim_iF$. Each factor $\mathcal{C}^G$ of the decomposition of \cite[Prop.~2.21]{HLJR} consists of
the objects whose limit Harder--Narasimhan factors are $\sim_i G$ \cite[Def.~2.19]{HLJR}, so it is
generated by the limit semistable objects it contains, and the steps of the filtration of
\cite[Thm.~2.30]{HLJR} on it are indexed by the classes of $\sim$ among these; this gives the last
two statements.
\end{proof}

\begin{Remark}[The role of \textup{(b)}]\label{rem:single-scale-b}
Condition (b) cannot be dropped. For a curve of genus $g\ge2$ and the path of
\cite[\S4.2]{HLJR}, $Z_t(\mathcal{O}_p)/Z_t(\mathcal{O})\to0$: (a) holds with
$c(t)=Z_t(\mathcal{O})$ and the rank as $\varpi_\infty$, which vanishes on the classes of torsion
sheaves, while the charge does not, and the torsion complexes form the lighter step of the
filtration. In the cases below the kernel of the leading form is annihilated by the charge
itself, so it carries no limit semistable object.
\end{Remark}

\begin{Proposition}[Terminality in dimension three]
\label{prop:threefold-terminality}
Let $Y$ be a smooth cubic threefold.
\begin{enumerate}
\item \textup{(no $\varepsilon$-direction)} The spectrum of $c_1\star$ is $\{0,\pm T\}$,
$T=6\sqrt3$, with $0$ of multiplicity $12$, the same for every smooth cubic threefold.
\item \textup{(no splitting along the quantum and twisted paths)} Let
$\mathcal{A}\subset\Db(Y)$ be an admissible subcategory equivalent to $\mathrm{Ku}(Y)$, for
instance $\mathrm{Ku}(Y)(k)$, and let $K_{\mathrm{num}}(\mathcal{A})$ be the image of
$K_0(\mathcal{A})$ in $K_{\mathrm{num}}(Y)$. Let $(\sigma_t)$ be a quasi-convergent path of
numerical stability conditions on $\Db(Y)$, and suppose that there are $c(t)\in\CC^\times$
and a homomorphism $\varpi_\infty\colon K_{\mathrm{num}}(\mathcal{A})\to\CC$,
satisfying condition \textup{(b)} of Lemma~\ref{lem:single-scale} (for instance, injective),
with $Z_t(v)/c(t)\to\varpi_\infty(v)$ as $t\to\infty$ for every
$v\in K_{\mathrm{num}}(\mathcal{A})$. Then any two limit semistable objects $E,F$ of
$(\sigma_t)$ lying in $\mathcal{A}$ satisfy $E\sim F$ in the sense of
\cite[Def.~2.17(5)]{HLJR}: $\ell_t(E)-\ell_t(F)$ converges. In particular no
semiorthogonal decomposition induced by $(\sigma_t)$ has two distinct factors contained in
$\mathcal{A}$, and no factor contained in $\mathcal{A}$ is filtered by mass scales.
The hypothesis holds in the following cases:
\begin{enumerate}
\item[(i)] $\mathcal{A}=\mathrm{Ku}(Y)$, $c(t)=z_t^{2/3}$ and $\varpi_\infty=\varpi$, for
every path whose central charge is the quantum central charge $Z_{z_t}$ on a ray
$z_t=e^{i\theta}/t$ in $S_Y$ (Lemma~\ref{lem:zero-sector}(2));
\item[(ii)] $\mathcal{A}=\mathrm{Ku}(Y)(2)$, $c(t)=z_t^{2/3}$ and
$\varpi_\infty=\varpi\circ(-\otimes\mathcal{O}(-2))$, for the same paths on the branch
$\log z-2\pi i$, which carries the interior ordering
$\langle\mathcal{O}(1),\mathrm{Ku}(Y)(2),\mathcal{O}(2)\rangle$ of
Remark~\ref{rem:natural-sod-threefold};
\item[(iii)] $\mathcal{A}=\mathrm{Ku}(Y)$, $c(t)$ given by the $\CC$-action and
$\varpi_\infty$ the charge of $\sigma_{\mathrm{Ku}}$, for the twisted path of
Remark~\ref{rem:twisted-threefold}.
\end{enumerate}
\end{enumerate}
Consequently, along every quasi-convergent lift of the quantum central charge on a ray in
$S_Y$, on either branch, and along the twisted path, the coarse region picture with the
Ku-block unrefined is terminal in dimension three. Unlike
Proposition~\ref{prop:terminality}(2), this is a statement about these paths, not about all
paths, and it needs no hypothesis on the indecomposability of $\mathrm{Ku}(Y)$; it also
excludes a refinement by the filtration of \cite[Thm.~2.30]{HLJR}, which
Proposition~\ref{prop:terminality}(2) does not (for the fourfold see
Proposition~\ref{prop:fourfold-single-scale}).
\end{Proposition}

\begin{proof}
(1) As in Proposition~\ref{prop:terminality}(1): the small quantum product is
deformation invariant, smooth cubic threefolds form one deformation class, and the
spectrum is computed in \S\ref{subsec:threefold}.

(2) By Lemma~\ref{lem:single-scale}, any two limit semistable objects $E,F$ of
$(\sigma_t)$ lying in $\mathcal{A}$ satisfy $E\sim F$, and in particular $E\sim_iF$, the
coarser relation whose classes index the factors of the induced decomposition
\cite[Prop.~2.21]{HLJR}. Two distinct factors contained in $\mathcal{A}$, or a nontrivial mass
filtration of one, would need inequivalent limit semistable objects of $\mathcal{A}$. Every factor contained
in $\mathcal{A}$ contains a limit semistable object, whose class has nonzero image under
$\varpi_\infty$ by the lemma, so along
these paths neither a numerically trivial factor, for instance a (quasi-)phantom, nor two
factors of numerical rank one can occur.

For (i), Lemma~\ref{lem:zero-sector}(2) gives
$Z_{z}(v)=\varpi(v)z^{2/3}+O(|z|^{4/3})$ uniformly on closed subsectors of $S_Y$, and
$\varpi$ is an $\RR$-linear isomorphism
$K_{\mathrm{num}}(\mathrm{Ku}(Y))\otimes\RR\to\CC$, hence injective on the lattice. For
(ii), Lemma~\ref{lem:z3-symmetry} with $\zeta=-1$, applied twice, gives
$Z_{\zeta^{-2}z}(G)=Z_z(G(-2))$, so on the branch $\log z-2\pi i$ the charge of
$G\in\mathrm{Ku}(Y)(2)$ is $\varpi(G(-2))z^{2/3}+O(|z|^{4/3})$, and
$\varpi\circ(-\otimes\mathcal{O}(-2))$ is injective on $K_{\mathrm{num}}(\mathrm{Ku}(Y)(2))$.
For (iii) the $\mathrm{Ku}(Y)$-part of $\sigma_t$ is $w_t\cdot\sigma_{\mathrm{Ku}}$,
$w_t\in\CC$, whose central charge is $e^{w_t}Z_{\mathrm{Ku}}$, and $Z_{\mathrm{Ku}}$ is an
$\RR$-linear isomorphism, as for every Serre-invariant condition
(Lemma~\ref{lem:zero-sector}(2) and \cite[Thm.~4.2]{FP}).

The final statement combines the two clauses as in Proposition~\ref{prop:terminality}: a
finer region picture would require a splitting of the eigenvalue-zero block, excluded by
(1), or a categorical refinement of the Ku-block along the path, excluded by (2).
\end{proof}

\begin{Proposition}[No mass-ratio refinement of the atom]\label{prop:fourfold-single-scale}
Let $X$ be a smooth cubic fourfold; no further hypothesis on $X$ is made.
\begin{enumerate}
\item \textup{(lifts of the quantum charge)} Let $(\sigma_t)$ be a quasi-convergent path of
numerical stability conditions on $\Db(X)$ whose central charge is $Z_{z_t}$, $z_t=e^{i\theta}/t$
a ray in $S_X$. Then any two limit semistable objects of $(\sigma_t)$ lying in $\AX$ are
equivalent for $\sim$, their classes have nonzero image under $\varpi$, and the filtration of
\cite[Thm.~2.30]{HLJR} does not refine a factor contained in $\AX$. The same holds for
$\AX(k)$, $k\in\ZZ$, on the branch $\log z-2\pi ik/3$.
\item \textup{(glued paths)} For the natural glued paths of Proposition~\ref{prop:natural-tail}
and for the twisted paths of
Proposition~\ref{prop:twisted-path} and Remark~\ref{rem:twisted-threefold}, the relations $\sim$
and $\sim_i$ coincide on limit semistable objects: the filtration of \cite[Thm.~2.30]{HLJR} is
the filtration of the limiting semiorthogonal decomposition, and it refines no factor.
\end{enumerate}
Consequently, along every quasi-convergent lift of the quantum central charge on a ray in $S_X$
whose limiting decomposition has $\AX$, resp.\ $\AX(k)$, as a factor, as the natural glued paths
do, this decomposition with the block unrefined is terminal also for the filtration of
\cite[Thm.~2.30]{HLJR}, for every smooth cubic fourfold.
\end{Proposition}

\begin{proof}
(1) We apply Lemma~\ref{lem:single-scale} with $\mathcal{A}=\AX$, $c(t)=z_t$ and
$\varpi_\infty=\varpi$. Condition (a) is Lemma~\ref{lem:zero-sector}(2). For (b): as $A_2$ is
nondegenerate, $K_{\mathrm{num}}(\AX)\otimes\QQ=(A_2\oplus A_2^\perp)\otimes\QQ$, with
$A_2^\perp$ the orthogonal of $A_2$ in $K_{\mathrm{num}}(\AX)$; $\varpi$ vanishes on
$A_2^\perp$ and is injective on $A_2\otimes\RR$, so $\varpi(v)=0$ exactly when a multiple of $v$
lies in $A_2^\perp$; and $Z_z$ vanishes on $A_2^\perp$ for every $z$, these classes having
Chern characters in $H^4_{\mathrm{prim}}(X)$ \cite[Prop.~9.6]{BLMS}
(Lemma~\ref{lem:z3-symmetry}). For $\AX(k)$, $Z_{\zeta_3^{-k}z}(G)=Z_z(G(-k))$ by
Lemma~\ref{lem:z3-symmetry}, and the same argument applies to
$\varpi\circ(-\otimes\mathcal{O}(-k))$.

(2) For the paths of \cite[Thm.~3.15]{HLJR}, two semistable objects $E,F$ of one factor
$\mathcal{C}_i$ have $\ell_t(E)-\ell_t(F)=\ell_{\sigma_i}(E)-\ell_{\sigma_i}(F)$, constant in
$t$, and $\sim$ coincides with $\sim_i$ (proof of \cite[Thm.~3.15]{HLJR}). The paths in the
statement are paths of Lemma~\ref{lem:qc-perturb} (the twisted ones with
$\sigma'_{i,t}=\sigma_i$), whose proof shows that
$\ell_{\sigma_t}(E)-\ell_{\tilde\sigma_t}(E)\to0$ on limit semistable objects, so that $\sim$ is
the same for $\sigma$ and for $\tilde\sigma$.
\end{proof}

\begin{Remark}[Special cubic fourfolds]\label{rem:single-scale-special}
When $K_{\mathrm{num}}(\AX)$ has rank greater than two, the quantum charge has the kernel
$A_2^\perp\neq0$ on it. Lemma~\ref{lem:single-scale} uses only that the charge of a limit
semistable object is nonzero. We do not claim the support property of the path
\cite[Def.~2.37]{HLJR} for lifts that are not glued; by \cite[Thm.~2.38(2)]{HLJR} it is
equivalent to the support property of the limiting pre-stability condition on $\AX$.
\end{Remark}

In dimension three $K_{\mathrm{num}}(\mathrm{Ku}(Y))$ has rank two and $\varpi$ is injective
on it; there the asymptotic argument replaces Serre duality, which does not apply, as
$S^3\cong[5]$. In dimension four it complements Proposition~\ref{prop:terminality}(2), which
covers every path but only semiorthogonal and admissible refinements.

\begin{Remark}[Indecomposability of $\mathrm{Ku}(Y)$]
\label{rem:threefold-terminality}
Proposition~\ref{prop:threefold-terminality} does not assert that $\mathrm{Ku}(Y)$ is
indecomposable. It contains no exceptional object, as $\chi$ is negative definite on
$K_{\mathrm{num}}(\mathrm{Ku}(Y))$, and it is expected to admit no nontrivial
semiorthogonal decomposition \cite{KuzCY}, but this is open \cite[arXiv v2, Question~2.13]{PS}; the
obstruction is the possibility of a numerically trivial factor (for instance a
(quasi-)phantom) or of two factors of numerical rank one. A numerically trivial factor
carries no numerical stability condition, so it cannot occur in a decomposition induced by
a path of numerical stability conditions, independently of
Proposition~\ref{prop:threefold-terminality}(2). The clean Serre-duality argument of
Lemma~\ref{lem:CY-indec} is a special feature of the CY2 case.
\end{Remark}

\begin{Remark}[The hypotheses (G$_3$) and (G$_4$)]\label{rem:G-status}
Neither hypothesis is established here, and we do not know a reference
that establishes them. Glued conditions inducing these decompositions
without a geometricity claim are obtained from \cite[Thm.~3.15]{HLJR}
(Proposition~\ref{prop:twisted-path}(a) and
Remark~\ref{rem:twisted-threefold}). Neither hypothesis is used in
Theorem~\ref{thm:entry}, Propositions~\ref{prop:natural-sod},
\ref{prop:natural-tail} and~\ref{prop:krz-selection}, part~(a) of
Proposition~\ref{prop:twisted-path}, or
Remarks~\ref{rem:natural-sod-threefold}
and~\ref{rem:twisted-threefold}. The statements of this section that
use Hypothesis~(G$_4$) are: the fourfold case of the first fact in
Remark~\ref{rem:centroid},
Proposition~\ref{prop:dual-geometric} for cubic fourfolds,
Corollary~\ref{cor:fourfold-reduction}, the geometric endpoint of
Proposition~\ref{prop:twisted-path}(b), and
Conjecture~\ref{conj:chamber}. Those that use (G$_3$) are: the
three-block clause of Proposition~\ref{prop:dual-geometric} for cubic
threefolds, Corollary~\ref{cor:threefold-reduction},
Proposition~\ref{prop:threefold-reach}, Remark~\ref{rem:threefold-reach}
and Conjecture~\ref{conj:threefold}.
The threefold cases of Proposition~\ref{prop:dual-geometric} and of the
first fact in Remark~\ref{rem:centroid} hold unconditionally, in the
two-block form given there, by Theorem~\ref{thm:G3} below. That theorem
gives a geometric condition glued, as in \cite{CP}, from a
Serre-invariant condition on $\mathrm{Ku}(Y)$ and one on
$\langle\mathcal{O},\mathcal{O}(1)\rangle$ with heart
$\langle\Omega_{\PP^4}(1)|_Y[1],\mathcal{O}\rangle_{\mathrm{ext}}$,
which is not of the form required in (G$_3$); but (G$_3$) holds
whenever the inequality \eqref{eq:G3-inequality} holds for one
$(\alpha,\beta)$ (Remark~\ref{rem:G3}). Hypothesis~(G$_4$) remains
open: Proposition~\ref{prop:fourfold-obstruction} excludes one
normalisation, and Question~\ref{ques:G4} gives a sufficient condition for (G$_4$) in
terms of three bounds on Harder--Narasimhan phases.
\end{Remark}

For the cubic threefold we construct a geometric glued condition whose
exceptional part carries a heart not generated by shifts of
$\mathcal{O}$ and $\mathcal{O}(1)$. Let
$\mathcal{D}=\langle\mathcal{T},\mathcal{N}\rangle$ be a semiorthogonal
decomposition, with triangles $\rho E\to E\to\lambda E$,
$\rho E\in\mathcal{N}$, $\lambda E\in\mathcal{T}$. A stability condition
$\sigma=(Z,\mathcal{A})$ is glued from $\sigma_{\mathcal{T}}=
(V,\mathcal{A}_{\mathcal{T}})$ and $\sigma_{\mathcal{N}}=(W,\mathcal{B})$
\cite{CP} if $\Hom^{\le0}(\mathcal{A}_{\mathcal{T}},\mathcal{B})=0$,
$\mathcal{A}=\{E:\lambda E\in\mathcal{A}_{\mathcal{T}},\ \rho E\in
\mathcal{B}\}$ and $Z=V\circ\lambda+W\circ\rho$.

\begin{Lemma}\label{lem:glued-geometric}
Let $\sigma$ be glued from $\sigma_{\mathcal{T}}$ and
$\sigma_{\mathcal{N}}$ as above, and let $F\in\mathcal{A}$. Assume:
\begin{enumerate}
\item[(i)] $\lambda F\neq0$ is $\sigma_{\mathcal{T}}$-semistable of phase
$\varphi_T$, and $\rho F\neq0$ with $W(\rho F)\in\RR_{>0}e^{i\pi\varphi_N}$,
$\varphi_N<\varphi_T$;
\item[(ii)] $\Hom(\mathcal{A}_{\mathcal{T}},F)=0$ and
$\Hom(F,\mathcal{B})=0$;
\item[(iii)] every nonzero proper quotient of $\rho F$ in $\mathcal{B}$
has $W$-phase larger than $\varphi_\sigma(F)$.
\end{enumerate}
Then $F$ is $\sigma$-stable.
\end{Lemma}

\begin{proof}
The functors $\lambda$ and $\rho$ are t-exact \cite[Lemma~2.1]{CP}, so
they send short exact sequences in $\mathcal{A}$ to short exact
sequences in $\mathcal{A}_{\mathcal{T}}$ and $\mathcal{B}$. Since
$Z(F)=W(\rho F)+V(\lambda F)$, $\varphi_N<\varphi(F)<\varphi_T$. Let
$0\neq G\subsetneq F$ with quotient $Q$. If $\rho G=0$ then
$G\in\mathcal{A}_{\mathcal{T}}$ maps nontrivially to $F$, and if
$\lambda Q=0$ then $Q\in\mathcal{B}$ is a nonzero quotient of $F$; both
are excluded by (ii). Thus $\lambda Q\neq0$ is a quotient of the
semistable object $\lambda F$, with $\sigma_{\mathcal{T}}$-phases in
$[\varphi_T,1]$, and $\rho Q$ is zero or a proper nonzero quotient of
$\rho F$, of $W$-phase in $(\varphi(F),1]$ by (iii). Hence
$Z(Q)=W(\rho Q)+V(\lambda Q)$ has argument in $(\pi\varphi(F),\pi]$,
that is, $\varphi(Q)>\varphi(F)$.
\end{proof}

\begin{Theorem}[A geometric two-block gluing]\label{thm:G3}
Let $Y\subset\PP^4$ be a smooth cubic threefold,
$\mathcal{N}_Y=\langle\mathcal{O},\mathcal{O}(1)\rangle$, so that
$\Db(Y)=\langle\mathrm{Ku}(Y),\mathcal{N}_Y\rangle$, and let
$E_\Omega=\Omega_{\PP^4}(1)|_Y$. Fix $-\tfrac13<\beta<-\tfrac14$ and
$0<\alpha<-\beta$, and let $\sigma(\alpha,\beta)$ be the
Serre-invariant stability condition on $\mathrm{Ku}(Y)$ of
\cite[Thm.~4.2]{FP} (after \cite{BLMS} and \cite{PY20}). Let
$\mathcal{B}=\langle E_\Omega[1],\mathcal{O}\rangle_{\mathrm{ext}}
\subset\mathcal{N}_Y$, the heart of the Ext-exceptional pair
$(E_\Omega[1],\mathcal{O})$ \cite{Mac07}, and $\sigma_{\mathcal{N}}=
(W,\mathcal{B})$ with $W(E_\Omega[1])=-1$ and
$W(\mathcal{O})=r\,e^{i\pi\varepsilon}$, where $0<\varepsilon<1$ and $r>0$
satisfy $\arg(re^{i\pi\varepsilon}-1)<\pi\varphi_{\sigma(\alpha,\beta)}
(K_y[1])$ for $K_y=\ker(\mathcal{O}^4\to I_y(1))$, whose class does not
depend on $y\in Y$. Then $\sigma(\alpha,\beta)[1]$ and
$\sigma_{\mathcal{N}}$ glue to a stability condition $\sigma$ on
$\Db(Y)$ with the support property, and every skyscraper sheaf
$\mathcal{O}_y$ is $\sigma$-stable of one common phase: $\sigma$ is
geometric.
\end{Theorem}

\begin{proof}
Let $\mathcal{A}^{\alpha,\beta}$ be the double-tilted heart on $\Db(Y)$
\cite{BLMS}, so that the heart of $\sigma(\alpha,\beta)$ is
$\mathcal{A}(\alpha,\beta)=\mathcal{A}^{\alpha,\beta}\cap\mathrm{Ku}(Y)$,
and $\nu_{\alpha,\beta}$ the tilt slope. We write
$(\mathrm{ch}_0,\mathrm{ch}_1H^2/H^3,\mathrm{ch}_2H/H^3)$ for
Chern characters.

\emph{Step 1: $\mathcal{B}\subset\mathcal{A}^{\alpha,\beta}$.} Since
$\mu(\mathcal{O})=0>\beta$, $\nu_{\alpha,\beta}(\mathcal{O})=
(\alpha^2-\beta^2)/2\beta>0$, and line bundles are
$\nu_{\alpha,\beta}$-stable \cite[Prop.~2.14]{BLMS},
$\mathcal{O}\in\mathcal{A}^{\alpha,\beta}$. The bundle $E=E_\Omega$, with
$(R,C,D)=(4,-1,-\tfrac12)$, $\mu(E)=-\tfrac14$ and $\Delta=C^2-2RD=5$,
is $\mu$-stable: if $J\subset E$ has rank $j\in\{1,2,3\}$ and
$c_1(J)\ge0$, then $\det J=\mathcal{O}(c_1(J))$ maps nontrivially to
$\Lambda^jE=\Omega^j_{\PP^4}(j)|_Y$ ($\operatorname{Pic}Y=\ZZ H$), so
$H^0(\Omega^j_{\PP^4}(j)|_Y)\neq0$, contradicting Bott's formula and
the restriction sequence; hence $\mu(J)\le-1/j\le-\tfrac13$. So
$E\in\operatorname{Coh}^\beta(Y)$, and
$\nu_{\alpha,\beta}(E)=(2\beta^2+\beta-\tfrac12-2\alpha^2)/(-1-4\beta)<0$.
We claim that $E$ is $\nu_{\alpha,\beta}$-semistable, so that
$E[1]\in\mathcal{A}^{\alpha,\beta}$. It is $\nu_{\alpha,\beta}$-stable
for $\alpha\gg0$ \cite[Lemma~2.7]{BMS16}, and its numerical walls are
nested semicircles \cite[Thm.~2.8]{FP}. Otherwise there is an actual
wall through some $(\alpha_1,\beta)$, $\alpha_1\ge\alpha$, induced by
$0\to F\to E\to G\to0$ in $\operatorname{Coh}^\beta(Y)$. Here $F$ is a
sheaf, and the image $J\neq0$ of $F\to E$ has $\mu(J)>\beta>-\tfrac13$,
so $\operatorname{rk}J=4$. If $\operatorname{rk}F\le4$, then $F=J$ and
$E/F$ is torsion: either $c_1(E/F)\neq0$, which forces
$\mu(F)\le-\tfrac12<\beta$, or $\nu_{\alpha_1,\beta}(E/F)=+\infty$; both
are impossible on a wall. Hence $r=\mathrm{ch}_0(F)\ge5$, and
\cite[Lemma~2.4]{MS20} bounds the radius $\rho$ of the wall by
$\rho^2\le\Delta/(4r(r-R))\le\tfrac14$ (this follows from
$\mathrm{ch}_1^{b_+}(F)\ge0$ and $\mathrm{ch}_1^{b_-}(G)\ge0$ at the ends
$b_-<b_+$ of the wall). But the numerical wall for $E$ through
$(\alpha_1,\beta)$ has centre $x=(\beta^2+\alpha_1^2+\tfrac14)/
(2\beta+\tfrac12)$, which is $<-1$ as $(\beta+1)^2+\alpha_1^2>\tfrac14$,
and radius $\rho^2=(x+\tfrac14)^2-\tfrac5{16}>\tfrac14$. This proves the
claim.

\emph{Step 2: gluing.} Since $\mathcal{B}\subset
\mathcal{A}^{\alpha,\beta}$ and $\mathcal{A}(\alpha,\beta)[1]\subset
\mathcal{A}^{\alpha,\beta}[1]$,
$\Hom^{\le0}(\mathcal{A}(\alpha,\beta)[1],\mathcal{B})=0$. For
$0<a<\varepsilon$, $\mathcal{P}_{\mathcal{N}}(a,a+1]=\mathcal{B}$, so
condition (2) of \cite[Thm.~3.6]{CP} holds by the remark after it, and
\cite[Thm.~3.6]{CP} gives a glued stability condition $\sigma$. It has
the support property. Let $V$ be the central charge of
$\sigma(\alpha,\beta)[1]$. By the proof of \cite[Thm.~3.6]{CP}, (3.4),
for a $\sigma$-semistable $E$ all Harder--Narasimhan phases of
$\lambda E$ and $\rho E$ lie in $(a,1]$ or all in $(0,a]$, so
$V(\lambda E)$ and $W(\rho E)$ lie in a sector of opening
$\pi\max(a,1-a)<\pi$ and $|Z(E)|\ge\cos(\tfrac\pi2\max(a,1-a))\,
(|V(\lambda E)|+|W(\rho E)|)$; as $V$ and $W$ are injective on
$K_{\mathrm{num}}(\mathrm{Ku}(Y))_{\RR}$ and
$K_{\mathrm{num}}(\mathcal{N}_Y)_{\RR}$ (for $V$ by the positivity of
$3\alpha^2+3\beta^2+3\beta+2$, Lemma~\ref{lem:zero-sector}), this bounds
$\|v(E)\|$ by a multiple of $|Z(E)|$.

\emph{Step 3: $\mathcal{O}_y\in\mathcal{A}$.} One has
$\lambda(\mathcal{O}_y)=K_y[2]$ and
$\rho(\mathcal{O}_y)=N_y=[\mathcal{O}^4\to\mathcal{O}(1)]$. The object
$K_y$, with $\mathrm{ch}=(3,-1,-\tfrac12)$, is
$\sigma(\alpha,\beta)$-stable \cite[Thm.~1.1]{BBFHMRS}, and
$\operatorname{Im}Z(\alpha,\beta)(K_y[1])=H^3\bigl(\tfrac12-\beta
-\tfrac32(\beta^2-\alpha^2)\bigr)>0$; as $\mathcal{A}^{\alpha,\beta}$
consists of complexes with cohomology in degrees $-2,-1,0$,
$K_y[1]\in\mathcal{A}(\alpha,\beta)$. In $\mathcal{B}$ there is a
non-split exact sequence $0\to\mathcal{O}\to N_y\to E_\Omega[1]\to0$,
and $\Hom(E_\Omega[1],N_y)=\Hom(E_\Omega[1],\mathcal{O}_y)=0$, so
$\mathcal{O}$ is the only nonzero proper subobject of $N_y$.

\emph{Step 4: stability.} We apply Lemma~\ref{lem:glued-geometric} to
$F=\mathcal{O}_y$. By the choice of $W$, the phase of
$W(N_y)=re^{i\pi\varepsilon}-1$ is smaller than
$\varphi_T=\varphi_{\sigma(\alpha,\beta)}(K_y[1])$, and the only proper
quotient $E_\Omega[1]$ of $N_y$ has phase $1>\varphi_T$. Further,
$\Hom(\mathcal{A}(\alpha,\beta)[1],\mathcal{O}_y)=0$ because
$\mathcal{O}_y\in\mathcal{A}^{\alpha,\beta}$, and
$\Hom(\mathcal{O}_y,\mathcal{B})=0$ because
$\Ext^{\le2}(\mathcal{O}_y,V)=0$ for vector bundles $V$ on a threefold.
All $\mathcal{O}_y$ have the same class and lie in $\mathcal{A}$, hence
have the same phase.
\end{proof}

\begin{Remark}\label{rem:G3}
The condition of Theorem~\ref{thm:G3} is also glued along
$\langle\mathrm{Ku}(Y),\langle E_\Omega\rangle,\langle\mathcal{O}\rangle
\rangle$, and $\mathcal{O}$, $\mathcal{O}(1)$ are $\sigma$-stable with
$\varphi(\mathcal{O})<\varphi(\mathcal{O}(1))<\varphi(\mathcal{O})+1$.
Its exceptional heart contains $\mathcal{O}$ and $\mathcal{O}(1)$ and
is not the extension closure of shifts of them, so it does not satisfy
Hypothesis~(G$_3$). Lemma~\ref{lem:glued-geometric} also shows that a
geometric condition glued from a condition with heart
$\mathcal{P}_{\sigma(\alpha,\beta)}(s,s+1]$ and one with heart
$\langle\mathcal{O}(1),\mathcal{O}[1]\rangle_{\mathrm{ext}}$ (for
$s\in[1,\varphi_{\sigma(\alpha,\beta)}(K_y[1])+1)$ with
$s\geq\varphi^+_{\sigma(\alpha,\beta)}(\iota^!\mathcal{O})+1$, the bound
for $\iota^!\mathcal{O}(1)$ being automatic since
$\mathcal{O}(1)\in\mathcal{A}^{\alpha,\beta}$, and $W$ with
$W(\mathcal{O}(1))$ of small phase and $W(\mathcal{O}[1])$ of phase
close to $1$), and hence (G$_3$), exists as soon as
\begin{equation}\label{eq:G3-inequality}
  \varphi^+_{\sigma(\alpha,\beta)}(\iota^!\mathcal{O})<
  \varphi_{\sigma(\alpha,\beta)}(K_y[1])
\end{equation}
for one $(\alpha,\beta)$ as in Theorem~\ref{thm:G3}; here $\iota^!$ is
the right adjoint of the inclusion of $\mathrm{Ku}(Y)$, and
$\iota^!\mathcal{O}$ is an extension of $\mathcal{O}$ by
$T_{\PP^4}(-2)|_Y[1]$.
\end{Remark}

For the cubic fourfold the analogous normalisation fails for the
conditions of \cite{LPZ}. For $x\in X$ let $N_x\to\mathcal{O}_x\to K^x$
be the triangle of \eqref{eq:kuzSOD}, $K^x\in\AX$, and $\Phi$ as in
Remark~\ref{rem:centroid}.

\begin{Lemma}[The resolution of $N_x$]\label{lem:Nx-resolution}
Let $V'\subset H^0(\mathcal{O}_X(1))$ be the five-dimensional space of linear forms vanishing at $x$. Then
\[
  N_x\;\cong\;\bigl[\Lambda^2V'\otimes\mathcal{O}\to V'\otimes\mathcal{O}(1)\to
  \mathcal{O}(2)\bigr],
\]
the truncation of the Koszul complex of $V'$, twisted by $\mathcal{O}(2)$, in degrees
$-2,-1,0$, with the augmentation $\mathcal{O}(2)\to\mathcal{O}_x$. So
$N_x\in\langle\mathcal{O}^{10}[2],\mathcal{O}(1)^5[1],\mathcal{O}(2)\rangle_{\mathrm{ext}}$,
$[N_x]=10[\mathcal{O}]-5[\mathcal{O}(1)]+[\mathcal{O}(2)]$, and
$\RHom(N_x,\mathcal{O})\cong\Lambda^2V'^\vee[-2]$. The extension closure
$\langle\mathcal{O}[k_0],\mathcal{O}(1)[k_1],\mathcal{O}(2)[k_2]\rangle$ is a heart containing
$N_x$ only for $(k_0,k_1,k_2)=(2,1,0)$.
\end{Lemma}

\begin{proof}
Write $N'$ for the complex. It lies in $\langle\mathcal{O},\mathcal{O}(1),\mathcal{O}(2)\rangle$,
so by the uniqueness of the projection triangle it suffices that
$K'=\mathrm{cone}(N'\to\mathcal{O}_x)\in\AX$, that is, that
$\RHom(\mathcal{O}(i),N')\to\RHom(\mathcal{O}(i),\mathcal{O}_x)=\CC$ is an isomorphism for
$i=0,1,2$. The terms of $N'(-i)$ are sums of $\mathcal{O}_X(k)$ with $-2\le k\le2$, whose
cohomology is $H^0(\mathcal{O}_X(k))=S_k$ (with $S=\operatorname{Sym}H^0(\mathcal{O}_{\PP^5}(1))$;
$H^0(\mathcal{O}_{\PP^5}(k-3))=0=H^1(\mathcal{O}_{\PP^5}(k-3))$) in degree $0$, so
$\RHom(\mathcal{O}(i),N')$ is the complex
$\Lambda^2V'\otimes S_{-i}\to V'\otimes S_{1-i}\to S_{2-i}$. This is the strand of degree
$d=2-i\le2$ of the Koszul complex of the regular sequence $V'$ in $S$, all of whose nonzero
terms it contains; it is exact except in degree $0$, where its cohomology is
$S_d/(V')_d=\CC$, mapped isomorphically to $\CC$ by evaluation at $x$. This proves the
first claims; the class follows, and the dual complex
$\mathcal{O}(-2)\to V'^\vee\otimes\mathcal{O}(-1)\to\Lambda^2V'^\vee\otimes\mathcal{O}$ in
degrees $0,1,2$ gives $\RHom(N_x,\mathcal{O})$, as
$H^\bullet(\mathcal{O}_X(-1))=H^\bullet(\mathcal{O}_X(-2))=0$.

For the heart, let $F$ be in the closure. As $\RHom(\mathcal{O}(j),\mathcal{O}(i))=0$ for
$j>i$, induction on a filtration with factors $\mathcal{O}[k_0]$, $\mathcal{O}(1)[k_1]$,
$\mathcal{O}(2)[k_2]$ shows that $\RHom(\mathcal{O}(2)[k_2],F)$ and
$\RHom(F,\mathcal{O}[k_0])$ are concentrated in degree $0$. For $F=N_x$ they are
$\CC[-k_2]$ and $\Lambda^2V'^\vee[k_0-2]$, so $k_2=0$ and $k_0=2$. Morphisms of negative
degree between objects of a heart vanish, and
$\Hom^\bullet(\mathcal{O}(i),\mathcal{O}(i+1))$ is nonzero in degree $0$, so
$k_0\ge k_1\ge k_2$. Finally, $[F]=m_0(-1)^{k_0}[\mathcal{O}]+m_1(-1)^{k_1}[\mathcal{O}(1)]+
m_2(-1)^{k_2}[\mathcal{O}(2)]$ with $m_i\ge0$, and comparison with $[N_x]$ makes $k_1$ odd.
So $k_1=1$. Conversely $\mathcal{O}[2],\mathcal{O}(1)[1],\mathcal{O}(2)$ is an
Ext-exceptional collection, so its closure is a heart \cite{Mac07}, and it contains $N_x$ by
the stupid filtration of $N'$.
\end{proof}

\begin{Proposition}\label{prop:fourfold-obstruction}
Let $X$ be a smooth cubic fourfold containing no plane, let $\tau$ be a
stability condition in the $\widetilde{GL}{}^+_2(\RR)$-orbit of
$\Phi^*\sigma_\alpha$, where $\sigma_\alpha$ $(0<\alpha<\tfrac14)$ is the
condition of \cite[\S2.2]{LPZ}, constructed in \cite{BLMS}, and let
$\mathcal{A}=\mathcal{P}_\tau(s-1,s]$ with $s=\varphi_\tau(K^x)$. Then
for a line $L\subset X$ the object $F_L=\ker(\mathcal{O}^4\to
I_L(1))\in\AX$ satisfies $F_L[2]\in\mathcal{A}$ and
$\Hom(F_L[2],\mathcal{O}[2])\cong\CC^4$. Consequently no stability
condition on $\Db(X)$ has heart $\{E:\lambda E\in\mathcal{A},\ \rho E\in
\mathcal{B}\}$ for a heart $\mathcal{B}$ of
$\langle\mathcal{O},\mathcal{O}(1),\mathcal{O}(2)\rangle$ containing
$\mathcal{O}[2]$; this applies to
$\langle\mathcal{O}[2],\mathcal{O}(1)[1],\mathcal{O}(2)\rangle$, the
only heart of the form $\langle\mathcal{O}[k_0],\mathcal{O}(1)[k_1],
\mathcal{O}(2)[k_2]\rangle$ containing $N_x$ (Lemma~\ref{lem:Nx-resolution}).
\end{Proposition}

\begin{proof}
Let $\Pi=\mathrm{R}_{\mathcal{O}(-1)}\mathrm{L}_{\mathcal{O}}\mathrm{L}_{\mathcal{O}(1)}$,
the projection to $\AX$ for
$\Db(X)=\langle\mathcal{O}(-1),\AX,\mathcal{O},\mathcal{O}(1)\rangle$. Since
$K^x=\mathrm{L}_{\mathcal{O}}\mathrm{L}_{\mathcal{O}(1)}\mathrm{L}_{\mathcal{O}(2)}\mathcal{O}_x$,
$\mathrm{R}_{\mathcal{O}}\mathrm{L}_{\mathcal{O}}=\mathrm{R}_{\mathcal{O}}$ and mutations commute
with twists, $\Phi(K^x)=\Pi(\mathcal{O}_x)$. For a non-CM twisted cubic $C$ with embedded
point $x$, on a cubic surface $S\subset X$, the argument of \cite[proof of
Prop.~5.7]{LPZ} gives $\Pi(\mathcal{O}_x)\cong\Pi(I_{C/X}(2))[1]$ and
$\Pi(I_{C/X}(2))\cong\Pi(I_{C/S}(2))$, as $\Pi$ kills $I_{C_0/X}(2)$, with $C_0$ the plane
cubic underlying $C$, and $I_{S/X}(2)$.
With $F_C=\ker(H^0(I_{C/S}(2))\otimes\mathcal{O}\to I_{C/S}(2))$ and
$F'_C=\mathrm{R}_{\mathcal{O}(-1)}F_C=\Pi(F_C)$ \cite[\S2.3]{LPZ}, the latter because
$\mathrm{L}_{\mathcal{O}}\mathrm{L}_{\mathcal{O}(1)}$ fixes $F_C$, as
$H^\bullet(I_{C/S}(1))=0$ and $H^\bullet(F_C)=0$, the triangle
$F_C\to H^0(I_{C/S}(2))\otimes\mathcal{O}\to I_{C/S}(2)$ and $\Pi(\mathcal{O})=0$ give
$\Pi(I_{C/S}(2))\cong F'_C[1]$; so $\Pi(\mathcal{O}_x)\cong F'_C[2]$. (In \cite[proof of
Prop.~5.7]{LPZ} the last two identifications are written without the shift $[1]$; the shift
does not affect stability.) By \cite[Prop.~3.5, Thm.~3.8]{LPZ}, the image $E'_C$ of $F'_C$ in
$\Db(\PP^3,\mathcal{B}_0)$ is $\sigma_{\alpha,-1}$-stable, and
$\mathrm{ch}^{-1}_{\mathcal{B}_0,\le2}(E'_C)=(0,6,0)$ \cite[\S2.3]{LPZ}, so
$Z_{\alpha,-1}(E'_C)=6i$, $\mu_{\alpha,-1}(E'_C)=0$, $E'_C[1]$ lies in the tilted heart of
\cite[\S2.2]{LPZ}, and $F'_C[1]$ is $\sigma_\alpha$-stable with central charge
$-iZ_{\alpha,-1}=-6$, of phase $1$. So $K^x$ has $\Phi^*\sigma_\alpha$-phase $2$.

Next, from $0\to F_L\to\mathcal{O}^4\to I_L(1)\to0$ and
$\RHom(I_L(1),\mathcal{O})\cong H^{4-\bullet}(I_L(-2))^\vee=\CC[-2]$ (from
$0\to I_L(-2)\to\mathcal{O}(-2)\to\mathcal{O}_L(-2)\to0$), one gets
$\RHom(F_L,\mathcal{O})=\CC^4\oplus\CC[-1]$, with
$\Ext^1(F_L,\mathcal{O})\cong\Ext^2(I_L(1),\mathcal{O})$; and
$H^\bullet(F_L(-i))=0$ for $i=0,1,2$, so $F_L\in\AX$. Hence
$\mathrm{R}_{\mathcal{O}}F_L=G[-1]$ with $G=\mathrm{cone}(F_L\to\mathcal{O}^4\oplus\mathcal{O}[1])$,
and the octahedral axiom for $F_L\to\mathcal{O}^4\oplus\mathcal{O}[1]\to\mathcal{O}^4$ gives a
triangle $\mathcal{O}[1]\to G\to I_L(1)$ whose class in $\Ext^2(I_L(1),\mathcal{O})=\CC$
is nonzero: otherwise $\mathcal{O}$ would be a summand of $\mathrm{R}_{\mathcal{O}}F_L$, which
lies in ${}^\perp\mathcal{O}$. Twisting by $\mathcal{O}(-1)$,
$G(-1)$ is the nontrivial extension $\mathcal{O}(-1)[1]\to P_L\to I_L$ of \cite[\S4]{LPZ},
so $\Phi(F_L)\cong P_L[-1]$. By \cite[Thm.~1.1]{LPZ}, $P_L$ is $\sigma_\alpha$-stable, with
$\mathrm{ch}^{-1}_{\mathcal{B}_0,\le2}=(-4,3,\frac78)$ \cite[\S4]{LPZ}, so of central
charge $-iZ_{\alpha,-1}=3+i(2\alpha^2+\tfrac78)$ in the open first quadrant. Hence
$F_L[2]$ has $\Phi^*\sigma_\alpha$-phase in $(1,\tfrac32)$. The order of phases is
invariant under $\widetilde{GL}{}^+_2(\RR)$, so $s-1<\varphi_\tau(F_L[2])<s$, that is,
$F_L[2]\in\mathcal{A}$; and $\Hom(F_L[2],\mathcal{O}[2])=\Hom(F_L,\mathcal{O})=\CC^4$. A
nonzero morphism $f$ from an object of $\mathcal{A}$ to an object of $\mathcal{B}$ prevents
the glued category from being a heart: $\ker f$ and $\operatorname{coker}f$ would lie in it,
and applying $\lambda$, $\rho$ to the triangle
$\ker f[1]\to\mathrm{cone}(f)\to\operatorname{coker}f$ forces $f=0$. The uniqueness of the
heart is Lemma~\ref{lem:Nx-resolution}.
\end{proof}

\subsection{The wall structure}

\begin{Conjecture}[Wall structure for the cubic fourfold]
\label{conj:chamber}
Let $X$ be a smooth cubic fourfold satisfying
Hypothesis~\textup{(G$_4$)} through a condition $\tau_**\nu$ of the
form in Proposition~\ref{prop:twisted-path}(b), and let $(\sigma_t)$ be the twisted glued
path given there, which is geometric at one end and, by
Theorem~\ref{thm:entry}, sectorial past a finite time. Then:
\begin{enumerate}
\item \textup{(Walls)} Along the path, the boundary of the selection
region is contained in the failure locus of finitely many gluing
inequalities --- one for each forward morphism complex between
consecutive sectors, with thresholds bounded by the cohomological
amplitudes of those complexes --- and each entry wall is the strict
semistabilization of binding objects whose classes have the form
$v + w$ with $v \in \Mukai$, $v^2 \geq -2$, and $w$ in the lattice
spanned by the $[\mathcal{O}(i)]$; on the wall their
Jordan--H\"older factors are sectorial.
\item \textup{(Natural ordering)} The same holds, in the natural
ordering $\mathbb{D}_\theta$ of Proposition~\ref{prop:natural-sod},
which has $\AX$ in an interior position as Lemma~\ref{lem:centroid}
requires, along a path joining a geometric stability condition to the
tail of a natural glued path; in particular such a path exists.
\end{enumerate}
\end{Conjecture}

\begin{Remark}[What remains open]\label{rem:proof-structure}
Theorem~\ref{thm:entry} settles the tail of the paths. What remains
splits into three parts.

\begin{enumerate}[label=\alph*.]
\item \emph{The wall layer} (Conjecture~\ref{conj:chamber}(1)): under
Hypothesis~(G$_4$), a geometric glued condition of the form in
Proposition~\ref{prop:twisted-path}(b) is joined to a sectorial tail
by the single glued path given there, whose exceptional heart tilts
through discrete shifts. Those tilt times are the candidate walls. The
forward complexes $\RHom(A, \mathcal{O}(i))$ are concentrated in a
bounded range of degrees, so only finitely many tilts occur before
the inequalities of Proposition~\ref{prop:entry-criterion} take
over; at each of them one must identify the binding objects that
cease to be stable and their Jordan--H\"older factors, nonemptiness
of the relevant moduli for $v^2 \geq -2$ following from
\cite{BLMNPS}. The sharp entry time is part of this analysis: the
$\PP^1$ model shows that it can precede the bound of
Theorem~\ref{thm:entry}(3). (The path is quasi-convergent by
\cite[Thm.~3.15]{HLJR}; Theorem~\ref{thm:entry} does not rely on
this.)
\item \emph{The ordering layer}
(Conjecture~\ref{conj:chamber}(2)): the natural quantum charge
produces $\mathbb{D}_\theta$ (Proposition~\ref{prop:natural-sod}),
with $\AX$ interior as Lemma~\ref{lem:centroid} requires, and by
Proposition~\ref{prop:krz-selection} no ray $0<\theta<\pi/6$ makes a natural
glued path end in the glued region of the Kuznetsov ordering. A
geometric endpoint, granted Hypothesis~(G$_4$) through a condition of the
form in Proposition~\ref{prop:twisted-path}(b), is the far end of the
twisted path given there; reconciling the
two is \cite[Conj.~2(C)]{KRZ} for cubics, and whether the glued region of
$\mathbb{D}_\theta$ itself contains geometric conditions is
Question~\ref{ques:krz}.
\item \emph{The deformation layer:} the missing analytic technology
is an isomonodromic deformation of the cubic's quantum connection
over a base with braid-group fundamental group
\cite[Question~4.8]{KRZ}; this lies beyond both Dubrovin's semisimple
theory and the coalescence theory of \cite{CDG}, which presupposes a
semisimple ring. Since the cubic's zero-eigenvalue block is not
semisimple, the natural framework is the $F$-bundle formalism of
\cite{KKPY,HYZZ}.
\end{enumerate}
\end{Remark}

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{The coupled case: $A_2$, the deformed cubic oscillator, and
Painlev\'e I}\label{sec:A2}

The Fano models of \S\S\ref{sec:P1}--\ref{sec:epsilon} calibrate the
chamber layer of the program; we now develop the complementary test
bed, which calibrates the analytic layer. It is the minimal
\emph{coupled} two-class structure: the $A_2$ quiver category (not the
$A_2$ lattice of $K_{\mathrm{num}}(\AX)$; see
Remark~\ref{rem:coupled-preview}), whose
Riemann--Hilbert problem is solved by the monodromy of the deformed
cubic oscillator \cite{BrMa} and whose tau function is Painlev\'e I.
Everything in this section is explicitly computable, allowing us to
test the analytic dictionary.

\subsection{The $A_2$ BPS structure and its chambers}
\label{subsec:A2bps}

Let $\mathcal{D}$ be the CY3 category of the Ginzburg dg-algebra of
the $A_2$ quiver $\bullet \to \bullet$ --- the finite-dimensional
derived category of the $3$-Calabi--Yau completion of the path
algebra \cite{Kel} --- with simple objects
$S_1, S_2$ satisfying $\Ext^1(S_1, S_2) = \CC$,
$\Ext^1(S_2, S_1) = 0$, charge lattice
$\Gamma = \ZZ\gamma_1 \oplus \ZZ\gamma_2$, $\gamma_i = [S_i]$, and
skew pairing $\langle \gamma_1, \gamma_2\rangle = 1$.

Recall from \cite[\S 2]{BrRH} that a \emph{BPS structure}
$(\Gamma, Z, \Omega)$ consists of a finite-rank free abelian group
$\Gamma$ with a skew-symmetric integral form
$\langle -, - \rangle$, a group homomorphism
$Z \colon \Gamma \to \CC$ (the \emph{central charge}), and a map
$\Omega \colon \Gamma \to \QQ$ (the \emph{BPS invariants})
satisfying the symmetry $\Omega(-\gamma) = \Omega(\gamma)$ and the
support property: for some norm $\|\cdot\|$ on
$\Gamma \otimes \RR$ there is $C > 0$ with
$|Z(\gamma)| > C\, \|\gamma\|$ whenever $\Omega(\gamma) \neq 0$.
The data of this subsection assembles into the family of $A_2$ BPS
structures over the unfolding space: the lattice and pairing above,
the period central charge \eqref{eq:periods}, and the
chamber-dependent invariants recorded below.

The quotient of
$\Stab(\mathcal{D})$ by spherical twists is identified with the
unfolding space of the $A_2$ singularity \cite{Sut,BS}: quadratic
differentials
\begin{equation}\label{eq:Q0}
  Q_0(x)\, dx^2 = (x^3 + a x + b)\, dx^2, \qquad (a,b) \in \CC^2,
\end{equation}
with central charges the periods of the spectral elliptic curve
$E_{a,b}\colon y^2 = Q_0(x)$,
\begin{equation}\label{eq:periods}
  Z(\gamma_i) = \oint_{\gamma_i} \sqrt{Q_0(x)}\, dx,
\end{equation}
where $\gamma_1, \gamma_2$ are the vanishing cycles at the two
branches of the discriminant locus $\{\Delta = 0\}$, where we
write $\Delta = 4a^3 + 27b^2$ in the normalisation of \cite{BrMa}.

The
$\CC^\times$-weights are fixed by $\mathrm{wt}(x) = 1$: then
$\mathrm{wt}(a) = 2$, $\mathrm{wt}(b) = 3$,
$\mathrm{wt}(Z) = 5/2$, and --- from the oscillator
\eqref{eq:oscillator} below --- $\mathrm{wt}(\hb) = 5/2 =
\mathrm{wt}(Z)$, so that $Z/\hb$ is scale-invariant.

The extension $0 \to S_2 \to E \to S_1 \to 0$, of class
$\gamma_1 + \gamma_2$, is stable precisely when
$\varphi(S_2) < \varphi(S_1)$. There are two chambers: a
\emph{two-state} chamber with stables $\{S_1, S_2\}$ and BPS
invariants $\Omega(\pm\gamma_1) = \Omega(\pm\gamma_2) = 1$, and a
\emph{three-state} chamber with additionally
$\Omega(\pm(\gamma_1{+}\gamma_2)) = 1$, separated by the wall of
marginal stability $\{Z(\gamma_2)/Z(\gamma_1) \in \RR_{>0}\}$, across
which the Kontsevich--Soibelman \emph{pentagon} identity holds
\cite{KS}. Here $\mathbb{U}_\gamma$ is the automorphism
$x_\beta \mapsto x_\beta(1 - x_\gamma)^{\langle\gamma,\beta\rangle}$
of the twisted torus algebra,
$x_\alpha x_\beta = (-1)^{\langle\alpha,\beta\rangle}x_{\alpha+\beta}$
\cite{BrRH} (eq.~\eqref{eq:jump} below with $\Omega = 1$), and products
are compositions of automorphisms:
\begin{equation}\label{eq:pentagon}
  \mathbb{U}_{\gamma_1}\,\mathbb{U}_{\gamma_2}
  \;=\;
  \mathbb{U}_{\gamma_2}\,\mathbb{U}_{\gamma_1+\gamma_2}\,
  \mathbb{U}_{\gamma_1}.
\end{equation}
The binding object $E$ is the exact CY3 analogue of the skyscraper
sheaves of \S\ref{sec:P1} --- a stable state existing on one side of
a phase-alignment wall --- with one decisive structural difference
recorded in \S\ref{subsec:coupled-uncoupled}.

We record one explicit landmark, both as a benchmark for the numerics
of \S\ref{subsec:det} and to caution against a tempting but false
analogy. On the $\ZZ_2$-symmetric slice $b = 0$, $a < 0$ real, the
turning points are $\{-s, 0, s\}$ with $s = \sqrt{-a}$, and a direct
computation of \eqref{eq:periods} gives: $Z(\gamma_1)$ (the cycle
over $[-s,0]$) is real, $Z(\gamma_2)$ (over $[0,s]$) is purely
imaginary, with common modulus
\begin{equation}\label{eq:beta-period}
  |Z(\gamma_1)| = |Z(\gamma_2)|
  = 2\int_0^{s} \sqrt{x\,(s^2 - x^2)}\; dx
  = s^{5/2}\, B\!\left(\tfrac34, \tfrac32\right)
  = s^{5/2}\,
  \frac{\Gamma(\tfrac34)\,\Gamma(\tfrac32)}{\Gamma(\tfrac{9}{4})}
  \approx 0.958512\; s^{5/2}.
\end{equation}
Thus the symmetric slice is a \emph{mass} resonance with
\emph{orthogonal} phases, lying in the interior of a chamber ---
equidistant from the wall, not on it. In particular the deformation
parameter $b$ is \emph{not} the analogue of the resonance-breaking
$\varepsilon$ of \S\ref{sec:epsilon}; the correct relation between
the two models is the coupled/uncoupled dichotomy of
\S\ref{subsec:coupled-uncoupled} and
Remark~\ref{rem:coupled-preview}.

\subsection{Exact WKB and the pentagon}\label{subsec:wkb}

The Schr\"odinger operator
\begin{equation}\label{eq:oscillator-bare}
  \hb^2\, y''(x) = Q_0(x)\, y(x)
\end{equation}
has five Stokes sectors at infinity (solutions $\sim
\exp(\pm\tfrac{2}{5}x^{5/2}/\hb)$), one subdominant solution per
sector, and a two-dimensional manifold of Stokes data --- matching
$\operatorname{rk}\Gamma = 2$. The Voros symbols $V_\gamma(\hb)$ --- exponentials of the
all-orders WKB periods along the cycles $\gamma$ --- carry
asymptotics with leading behavior $e^{-Z(\gamma)/\hb}$; their Stokes
automorphisms across saddle-connection phases are governed by the
Delabaere--Dillinger--Pham formula \cite{DDP}.

For the $A_2$ quiver the Stokes automorphisms of the exact WKB
solutions of the cubic oscillator satisfy the pentagon identity
\eqref{eq:pentagon}. This is the Delabaere--Dillinger--Pham formula
\cite{DDP}, interpreted as a wall-crossing identity in
\cite{GMN13,KS} and as a cluster mutation in \cite{IN14}; see
\cite{BrMa} for the Riemann--Hilbert problem. Through the theorem of
\cite{BrMa} recalled in \S\ref{subsec:BM}, and the cluster form of
\cite{IN14}, the analytic wall-crossing of the oscillator thus computes
the categorical wall-crossing of $\mathcal{D}$, which is the reason
$A_2$ is the right model on the analytic side.

For \S\ref{subsec:det} we note the classical fact \cite{Sib}
that the Stokes multipliers of such operators are themselves values
of spectral determinants of rotated problems.

\subsection{The Bridgeland--Masoero deformation}\label{subsec:BM}

The Riemann--Hilbert problem of \cite{BrRH} attached to the $A_2$ BPS
structure asks for functions $x_\gamma(\hb)$ on half-planes, jumping
across each BPS ray $\ell_\gamma = \RR_{>0}Z(\gamma)$ by the
birational transformation
\begin{equation}\label{eq:jump}
  x_\beta \;\longmapsto\; x_\beta\,
  (1 - x_\gamma)^{\Omega(\gamma)\langle \gamma, \beta\rangle},
\end{equation}
with prescribed asymptotics
$x_\gamma(\hb)\, e^{Z(\gamma)/\hb} \to \xi_\gamma$ as $\hb \to 0$.

When the pairing vanishes on the support of $\Omega$ (the
\emph{uncoupled} case, e.g.\ the resolved conifold), the problem
factorizes and is solved by Barnes-type special functions
\cite{BrRH,BrCon}. The $A_2$ structure, with
$\langle\gamma_1,\gamma_2\rangle = 1$, is instead the minimal \emph{coupled}
case, and requires a new transcendental: Painlev\'e I
\cite{BrMa}.

The mechanism of \cite{BrMa} is the deformed cubic oscillator
\begin{equation}\label{eq:oscillator}
  y''(x) \;=\; Q(x,\hb)\, y(x), \qquad
  Q(x,\hb) \;=\; \hb^{-2} Q_0(x) + \hb^{-1} Q_1(x) + Q_2(x),
\end{equation}
with potentials \cite[Eq.~(2)]{BrMa}
\begin{equation}\label{eq:BMpotentials}
  Q_0(x) = x^3 + a x + b, \qquad
  Q_1(x) = \frac{p}{x-q} + r, \qquad
  Q_2(x) = \frac{3}{4(x-q)^2} + \frac{r}{2p(x-q)} + \frac{r^2}{4p^2},
\end{equation}
where the coefficient $\tfrac34$ fixes the indicial exponents at
$x = q$ to $\{-\tfrac12, \tfrac32\}$ and the singularity is required
to be \emph{apparent}: no logarithmic term, so that the local
monodromy is $-I$, \ie\ projectively trivial ($p \neq 0$); $r$ is an
auxiliary parameter. The following characterisation of the apparent
singularity is \cite[\S2.1]{BrMa}; we include the short computation
because it exhibits $(q,p)\in E_{a,b}$ directly.

\begin{Lemma}\label{lem:apparent}
For the potentials \eqref{eq:BMpotentials}, the point $x = q$ is an
apparent singularity of \eqref{eq:oscillator} if and only if
\[
  p^2 \;=\; Q_0(q) \;=\; q^3 + a q + b,
\]
identically in $\hb$ and in $r$: the deformation datum $(q,p)$ is a
point of the spectral elliptic curve $E_{a,b}$ whose periods are the
central charges \eqref{eq:periods}.
\end{Lemma}

\begin{proof}
Multiply \eqref{eq:oscillator} by $\hb^2$, set $t = x - q$ and
$y = t^{-1/2} u(t)$ with $u = \sum_{k \geq 0} c_k t^k$, $c_0 = 1$.
The double pole cancels, and with pole coefficient
$\hb p + \hb^2 \tfrac{r}{2p}$ at $t^{-1}$ and regular part
$Q_0(q) + \hb r + \hb^2 \tfrac{r^2}{4p^2} + O(t)$, the recursion
reads $\hb^2 k(k-2) c_k = \bigl(\hb p + \hb^2\tfrac{r}{2p}\bigr)
c_{k-1} + (\text{regular})\cdot(\text{lower } c)$. At $k=1$:
$c_1 = -\bigl(\tfrac{p}{\hb} + \tfrac{r}{2p}\bigr)$. At $k = 2$ ---
the resonance of the exponents, where the logarithm would appear ---
the left side vanishes identically and the right side must too:
\begin{align*}
  0 &= \Bigl(\hb p + \hb^2\tfrac{r}{2p}\Bigr)
  \Bigl(-\tfrac{p}{\hb} - \tfrac{r}{2p}\Bigr)
  + Q_0(q) + \hb r + \hb^2\tfrac{r^2}{4p^2} \\
  &= -\Bigl(p^2 + \hb r + \hb^2\tfrac{r^2}{4p^2}\Bigr)
  + Q_0(q) + \hb r + \hb^2\tfrac{r^2}{4p^2}
  \;=\; Q_0(q) - p^2 :
\end{align*}
all $r$- and $\hb$-dependent terms cancel exactly.
\end{proof}

We recall the theorem of \cite{BrMa}: the framed Stokes data
$x_1(\hb), x_2(\hb)$ of \eqref{eq:oscillator} solve the $A_2$
Riemann--Hilbert problem for the BPS structure with central charge
$Z_{a,b}$; variation of $(a,b)$ at fixed monodromy is an
isomonodromic flow equivalent, after the weight-$(2,3)$ scaling of
\S\ref{subsec:A2bps}, to \emph{Painlev\'e I}, with $q$ as the
Painlev\'e transcendent along the flow: explicitly, in the
normalisation of \cite{BrMa} with the auxiliary parameter $r = 0$,
\begin{equation}\label{eq:PIflow}
  \dot a = 1, \qquad \dot b = -q, \qquad
  \dot q = -\frac{2p}{\hb}, \qquad
  \dot p = -\frac{3q^2 + a}{\hb},
\end{equation}
which preserves the apparency locus $p^2 = Q_0(q)$ of
Lemma~\ref{lem:apparent} and reduces to
$\hb^2\, \ddot q = 6 q^2 + 2a$, Painlev\'e~I with $a$ as the
time; and the tau function of the
family equals the Painlev\'e I tau function up to explicit elementary
factors.

Zeros of $\tau$ then correspond to poles of the transcendent ---
the apparent singularity escaping to infinity, the operator
degenerating to \eqref{eq:oscillator-bare} --- by the
pole/oscillator correspondence of Masoero \cite{Mas}.

\subsection{The dictionary}\label{subsec:dictionary}

We summarize the identifications of the two pictures, with the references given above, as follows; the last row is the heuristic reading of \S\ref{subsec:DW}:

\begin{center}
\footnotesize
\begin{tabular}{|l|l|}
\hline
categorical side & $A_2$ / oscillator side \\
\hline
class $\gamma \in \Gamma$ & cycle on $E_{a,b}\colon y^2 = x^3+ax+b$ \\
central charge $Z(\gamma)$ & WKB period
  $\oint_\gamma \sqrt{Q_0}\,dx$ \\
stable object & saddle trajectory of $Q_0\,dx^2$ \\
binding object (\S\ref{sec:P1}: $\mathcal{O}_x$;
  \S\ref{sec:product}: $\mathcal{O}_D$) &
  the extension $E$, class $\gamma_1+\gamma_2$ \\
chamber wall / entry wall & saddle connections of $\gamma_1, \gamma_2$,
  $Z_2/Z_1 \in \RR_{>0}$ \\
KS jump; pentagon \eqref{eq:pentagon} & DDP Stokes automorphism \\
DT invariants $\Omega = 1$ & simple jumps of framed Stokes data \\
stability direction & $(a,b)$: isomonodromic; flow $=$ PI \\
spectral direction & $\hb$: jumps across BPS rays \eqref{eq:jump} \\
RH solution $x_\gamma(\hb)$ & Stokes multipliers \\
$\tau$ & $\tau_{\mathrm{PI}}$, up to elementary factors \\
zeros of $\tau$ & poles of PI; apparent singularity at $\infty$
  \cite{Mas} \\
``partition function of a D-brane sector'' (\S\ref{subsec:DW}) &
  long-distance expansions of $\tau_{\mathrm{PI}}$ via \\
 & \quad $H_0 = (A_1,A_2)$ AD partition functions \\
\hline
\end{tabular}
\end{center}

\smallskip

The last row deserves emphasis as it closes the loop with the physical
reading proposed in \S\ref{subsec:DW}. The analytic index realized as
the partition function of a D-brane sector is an example
where the identification of the tau function with gauge-theory
partition functions is available at the level of established
expansions in the Painlev\'e--gauge correspondence \cite{BLMST}.

\subsection{Decoupled directions}\label{subsec:decoupled}

The $A_2$ setting cleanly separates two directions that the Fano
setting conflates. Here the stability direction $(a,b)$ and the
spectral direction $\hb$ are independent: the Riemann--Hilbert
problem lives at fixed $(a,b)$ with variable $\hb$, and
$(a,b)$-variation is isomonodromic --- which is precisely \emph{why}
a tau function exists as a function on the stability space. In the
Fano models the single parameter $t$ does double duty: through the
$F$-bundle, the base of the quantum connection is simultaneously the
spectral plane and, via the lifted path, a direction in $\Stab$. The
correct comparison is therefore two-layered, matching
Remark~\ref{rem:layers}: our entry walls in $t$ correspond to the
$A_2$ chamber walls in $(a,b)$ (chamber layer), while the Stokes rays
of the quantum connection at fixed $t$ correspond to the $\hb$-rays
at fixed $(a,b)$ (spectral layer). Any analytic formulation for the
Fano case must take care to properly address these two roles.

\subsection{The determinant program at $A_2$}\label{subsec:det}

The proposal of \S\ref{subsec:DW}, in the sharpened form suggested by
the present framework --- recover $\log\tau$ from a zeta-regularised
determinant of the operator family, with the JLO Chern character
\cite{JLO,GS} acting fiberwise through the superconnection formalism
--- decomposes at $A_2$ into three steps, of which the first is
classical:

\begin{enumerate}
\item \emph{Stokes data are determinants (classical).} By \cite{Sib},
each Stokes multiplier of \eqref{eq:oscillator-bare} and
\eqref{eq:oscillator} is a value of a spectral determinant of a
rotated problem. The Riemann--Hilbert solution of \cite{BrMa} is
therefore already assembled from determinants; what is missing is
only the assembly at the level of $\tau$.
\item \emph{Assembly (the open content).} Express the tau function of
the family --- defined through the $(a,b)$-variation of the
$x_\gamma$ --- as a zeta-regularised determinant of the family
\eqref{eq:oscillator} over $(a,b)$, with the Quillen metric supplying
the determinant line and its connection, whose curvature should
reproduce the symplectic structure on the $(a,b)$-space underlying
the Joyce structure \cite{BrTau}. Two sharp consistency checks are
forced: (i) the small-$\hb$ asymptotics of $\log\det$ must reproduce
the periods \eqref{eq:periods} (WKB of the determinant $=$ Agmon
actions) --- \emph{checked at leading order for $|D|$ in
Appendix~\ref{app:det}, by two independent routes (the second heuristic), proved to
all orders on the positive symmetric slice in Appendix~\ref{app:det-lg}, and continued
perturbatively in \S\ref{sec:detline}}; (ii)
the zero divisor of the assembled determinant must be compatible with
the pole/oscillator correspondence of \cite{Mas}. Since every
$(a,b) \in \CC^2$ is the pole datum of some Painlev\'e~I solution, the
pole data do not form a divisor, and (ii) takes the form established
in \S\ref{subsec:det-divisor}: the zero set of a skip Stokes
multiplier is the union of the pole data of the tronqu\'ee solutions
with that multiplier vanishing; on $b = 0$ the zeros of $D$ are poles
of such solutions.
\item \emph{Comparison.} Independent representations of
$\tau_{\mathrm{PI}}$ from the Painlev\'e--gauge correspondence
\cite{BLMST} supply a second target, and a numerical verification at
a single generic $(a,b)$ is entirely feasible: Stokes data of
\eqref{eq:oscillator} by standard collocation, the pentagon
\eqref{eq:pentagon} as the internal check, and the explicit period
\eqref{eq:beta-period} at $b = 0$ as the benchmark for the
asymptotic check (i).
\end{enumerate}

If step (2) succeeds, the JLO formulation of \S\ref{subsec:DW} acquires its
first theorem: the cyclic-cohomological Chern character data of an
operator family assembles to a Donaldson--Thomas tau function in the
minimal coupled case.

\subsection{Coupled versus uncoupled: the two minimal models}
\label{subsec:coupled-uncoupled}

We can now state precisely how the two sides considered in this work
relate, and why both are needed.

First, \emph{no glued region exists on the $A_2$ side, and its wall
is two-sided.} By Lemma~\ref{lem:CY-indec} (whose Serre-duality
argument requires only $S \cong [n]$, and whose $\HH^0$-hypothesis
can here be bypassed via $\Ext^1(S_1,S_2) \neq 0$), the category
$\mathcal{D}$ admits no nontrivial semiorthogonal decomposition:
hence no glued region, no selection region, no terminality. The
pentagon wall is crossed freely in both directions, and the
invariance statement is the wall-crossing formula
\eqref{eq:pentagon}, not a chamber theorem. The $A_2$ case therefore
calibrates the \emph{analytic} dictionary only; the \emph{chamber}
dictionary is calibrated by the Fano models of
\S\S\ref{sec:P1}--\ref{sec:epsilon}, where semiorthogonal
decompositions exist and the flow terminates in a sectorial regime.

Second, the correct classification of the two-class local models is
by the skew (Euler) pairing, as anticipated in
Remark~\ref{rem:coupled-preview}. The middle block of the resonant
product is the minimal \emph{uncoupled} degeneracy:
$\langle\cdot,\cdot\rangle = 0$ between the middle classes, no wall,
no binding morphism, region picture phenomena only, exact
phase-locking --- and, on the Riemann--Hilbert side, Barnes-level
solvability. The $A_2$ structure is the minimal \emph{coupled} pair:
$\langle\gamma_1,\gamma_2\rangle = 1$, a genuine two-sided wall, the
pentagon, and Painlev\'e-level transcendence. Together these are
the two minimal local models of a two-class interaction (pairing $0$
and $\pm1$; the pairing-$2$ pair on $\PP^1$ is Bessel-solvable), and they sit on
opposite sides of the same dichotomy that separates the solvable from
the transcendental Riemann--Hilbert problems. (The computation
\eqref{eq:beta-period} shows the $\ZZ_2$-symmetric slice of the
$A_2$ family is a mass resonance with orthogonal phases in the
interior of a chamber --- so the deformation $b$ is \emph{not} an
analogue of the $\varepsilon$ of \S\ref{sec:epsilon}; the analogy
runs through the pairing, not through the unfolding parameters.)

Lastly, \emph{massless loci sit at finite distance.} The
conifold-type points $\Delta = 0$, where some $Z(\gamma) \to 0$ and a
stable object goes massless, are interior degenerations of the
$(a,b)$-space reached at finite parameter values, in contrast to
the Fano paths, along which the block goes massless only in the
$t \to \infty$ limit, on the augmented boundary
(Remark~\ref{rem:massless}). The heat-kernel counterpart, where the
well's localization weight collapses, can be studied
at finite parameters on the $A_2$ side, which is
a practical advantage for the
analytic side of the investigation.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{The determinant line at $A_2$: corrections, divisor, and
normalisation}\label{sec:detline}

The consistency requirements of the determinant program of
\S\ref{subsec:det}, step (2), begin with the identification of the
small-$\hb$ growth of the spectral determinant with the period data.
This is carried out at leading order in Appendix~\ref{app:det}, by
two independent routes (the second heuristic) --- zero-counting and the analytic
continuation of the periods --- with the result
\begin{equation}\label{eq:det-dict}
\begin{aligned}
  \log |D(a,b;\hb)| &\;=\; \frac{1}{2\hb}
  \sum_{\gamma \in V(D)} \Re Z(\gamma)(a,b) \;+\; O(\log\hb^{-1}),
  \qquad b = 0,\ a > 0,\\
  \log D(a,b;\hb) &\;=\; \frac{1}{\hb}\,
  Z(\gamma_{\mathrm{vis}})(a,b) \;+\; O(\log\hb^{-1}),
\end{aligned}
\end{equation}
where $V(D)$ is the set of vanishing cycles adjacent to the
determinant's boundary sectors, continued along the parameter ray, and
$\gamma_{\mathrm{vis}}$ is the single visible cycle ($\gamma_-$ on the
positive symmetric slice). The first form, for the modulus on the
positive symmetric slice, is
what the two routes support (the second heuristically). In general
the expected form of the modulus has weight one per visible cycle,
$\log|D| = \hb^{-1}\sum_{\gamma\ \mathrm{visible}}\Re Z(\gamma)
+ O(\log\hb^{-1})$, consistently with \eqref{eq:det-singlecycle},
Lemma~\ref{lem:det-tworay} and Conjecture~\ref{conj:jumps}. The second, complex form is established on
the positive symmetric slice numerically
(\eqref{eq:det-singlecycle} in \S\ref{subsec:det-numerics}) and,
to all orders, by Theorem~\ref{thm:det-lg}(ii) and the rescaling after
\eqref{eq:det-dict2}; off the slice it holds wherever the WKB triangulation
contains the diagonal joining $S_0$ and $S_2$ (Theorem~\ref{thm:det-lg-b},
Lemma~\ref{lem:det-R}), and elsewhere it is the expected form.
The a priori $O(\log \hb^{-1})$ term is argued in
Appendix~\ref{app:det} to vanish (on the positive symmetric slice this
follows, in the normalisation of \eqref{eq:det-dict2}, from
Theorem~\ref{thm:det-lg} and the rescaling there), and
the symplectic constant of the family geometry,
$dZ(\gamma_1) \wedge dZ(\gamma_2) = \pm\, 2\pi i\, da \wedge db$
\eqref{eq:app-symp}, is computed by residue. This section continues
the calculation into the perturbative regime: the $\hb$-corrections
to \eqref{eq:det-dict}, recalled in closed form
(\S\ref{subsec:det-qp}); the exactness of all perturbative
corrections, and the Poincar\'e--Lelong current of the zero divisor
(\S\ref{subsec:det-flat}); and the reduction of the
elementary-factor ambiguities of the two normalisations to a single
constant (\S\ref{subsec:det-elem}). It closes with numerical checks on
the symmetric slice, the structure of the zero divisor there, and an
isomonodromy check of the Painlev\'e~I dictionary along a trajectory
(\S\S\ref{subsec:det-numerics}--\ref{subsec:det-divisor}).

\paragraph{WKB asymptotics on the slice.} On the positive symmetric slice the
WKB asymptotics of $D$ is a theorem to all orders: by
Theorem~\ref{thm:det-lg}, at $\hb = 1$ and for every $N \ge 1$,
$\log D = \sum_{k<N} Z_{2k}(\gamma_-) + \log 2 + \tfrac{i\pi}{10}
+ O(|a|^{5/4-5N/2})$,
uniformly for $|\arg a| < \tfrac{2\pi}{5}$ and $|a|$ large, every term
of the quantum period $Z(\gamma_-, \hb)$ being a pure power
$a^{5/4 - 5k/2}$. By Cauchy's estimate the expansion may be
differentiated in $a$ on closed subsectors, as the Mellin dictionary of
\S\ref{subsec:det-elem} requires. The proof combines the order-$n$
Liouville--Green expansions of exponential form of \cite{Dun}, along
one trajectory of the strip $\Sigma$ of Lemma~\ref{lem:det-strip}, with
Sibuya's normalisation at its two ends. It gives \eqref{eq:det-dict2}
to all orders, the pole set of $\zeta_D$
(\S\ref{subsec:det-elem}) and Corollary~\ref{cor:det-flat} on the
slice. The statement is asymptotic: it uses no Borel summation and
says nothing about exponentially small terms
(Remark~\ref{rem:det-lg-allorders}), the subject of
Conjecture~\ref{conj:jumps}. By a theorem of Nemes \cite{Nem} the expansion is moreover
Borel summable in the large parameter $a^{5/4}/\hb$, along the direction $0$ of its
Borel plane and in a strip about it, its Borel sum being
$\log D - Z_0(\gamma_-) - \log 2 - \tfrac{i\pi}{10}$ exactly
(Proposition~\ref{prop:det-borel}); this is not a lateral sum on the Stokes ray. With the reflection
(Lemma~\ref{lem:det-reflection}) and a functional equation of $D$, the
$A_2$ $T$-system, Theorem~\ref{thm:det-lg} nevertheless determines $D$ to every power of $a$
near and beyond the wall $\arg a = \tfrac{3\pi}{5}$, where the second
exponential $e^{Z(\gamma_+)}$ is no longer small: the two-term formula
\eqref{eq:det-twoterm} and the Bohr--Sommerfeld rule for the zeros
(Theorem~\ref{thm:det-twoterm}, Corollary~\ref{cor:det-bs}). The fits
of \S\ref{subsec:det-numerics} confirm it numerically. With the same functional equation
the Borel transform is determined on its first sheet, and the lateral sums on the Stokes ray
differ by $\log(1 + e^{Z(\gamma_+)})$, with Stokes constant $1$
(Theorem~\ref{thm:det-stokes}).

\subsection{Quantum periods and the first $\hb$-correction}\label{subsec:det-qp}

With $y = \exp(\hb^{-1}\!\int P\,dx)$ and
$P = \sum_k \hb^k s_k$, the Riccati recursion
$Q_0 = \hb P' + P^2$ gives $s_0 = \sqrt{Q_0}$,
$s_1 = -Q_0'/4Q_0$, and
\[
  s_2 \;=\; \frac{Q_0''}{8\,Q_0^{3/2}}
  \;-\; \frac{5\,Q_0'^2}{32\,Q_0^{5/2}}.
\]
The odd-order terms are exact, so the periods of $P$ define the
quantum periods
$Z(\gamma, \hb) = Z_0(\gamma) + \hb^2 Z_2(\gamma) + O(\hb^4)$ with
$Z_2(\gamma) = \oint_\gamma s_2\, dx$; this is the undeformed
specialisation of the Voros data of \cite[App.]{BrMa}. On $E_{a,b}$
the form $s_2\,dx$ is anti-invariant under the elliptic involution
and of the second kind: at each ramification point (including
$\infty$, local coordinate $x^{-1/2}$) anti-invariance forces even
powers in the local expansion, so all residues vanish.
The quantum periods of the cubic curve are known in closed form: by
\cite[App.~A.2, (A.17)--(A.21)]{IMS} (see also \cite{CM18,FKN}, and
\cite[\S\S3, 5, 7.2]{Mey} for the Griffiths--Dwork method), every
$Z_{2k}$ is a $\gamma$-independent first-order differential operator
applied to $Z_0$. In the basis $A(\gamma) = \oint_\gamma dx/y$,
$B(\gamma) = \oint_\gamma x\,dx/y$, and in the present conventions
($u_1=-a$, $u_2=-b$ in those of \cite{IMS}), the first correction
reads
\begin{equation}\label{eq:det-Z2red}
  Z_2(\gamma) \;=\; \frac{a^2}{4\Delta}\, A(\gamma)
  \;-\; \frac{9b}{8\Delta}\, B(\gamma),
\end{equation}
which we have also checked by contour integration at generic $(a,b)$.
Since $A = 2\,\partial_b Z_0$ and $B = 2\,\partial_a Z_0$, this is a
$\gamma$-\emph{independent} first-order operator acting on $Z_0$. The
Griffiths--Dwork identities behind \eqref{eq:det-Z2red} and behind the
reduction of $Z_4$ in \S\ref{subsec:det-numerics} --- exact polynomial
identities writing $\Delta\, s_2$ and $\Delta^3 s_4$ as combinations
of $dx/y$ and $x\,dx/y$ plus exact forms --- are machine-checked, as
are the Riccati recursion through $s_4$ and the uniqueness of the
coefficients, and the following (\S\ref{sec:intro}). On the real locus
with three real roots $e_1<e_2<e_3$, there are explicit branches of
$y$ and cycles around $[e_1,e_2]$ and $[e_2,e_3]$ whose periods are $A=2\int_{e_1}^{e_2}dx/\sqrt{Q_0}$,
$B=2\int_{e_1}^{e_2}x\,dx/\sqrt{Q_0}$ and
$A=2i\int_{e_2}^{e_3}dx/\sqrt{-Q_0}$,
$B=2i\int_{e_2}^{e_3}x\,dx/\sqrt{-Q_0}$, and
\eqref{eq:det-Z2red} holds on these cycles. Also,
$A=2\,\partial_b Z_0$ and $B=2\,\partial_a Z_0$ for every closed path,
and for every $(a,b)$ with $\Delta\neq0$ explicit circles around two
pairs of roots satisfy \eqref{eq:app-symp}. That these cycles form a
basis of the homology of $E_{a,b}$ is classical and not formalized.

\begin{Remark}[Poisson form]\label{rem:det-poisson}
With the bracket
$\{f, g\} := \partial_a f\,\partial_b g - \partial_b f\,\partial_a g$,
\eqref{eq:det-Z2red} can be written
\begin{equation}\label{eq:det-Z2}
  Z_2 \;=\; \frac{1}{24}\,\bigl\{\log\Delta,\; Z_0\bigr\}:
\end{equation}
the first quantum correction of the periods is the Hamiltonian
vector field of $\tfrac{1}{24}\log\Delta$ --- for the symplectic
form $da\wedge db$, that is $(\pm2\pi i)^{-1}dZ_1\wedge dZ_2$ by
\eqref{eq:app-symp} --- acting on the classical periods. Through the Legendre relation, \eqref{eq:det-Z2}
corresponds to the known genus-one Nekrasov--Shatashvili free energy
$F_1=-\tfrac1{24}\log\Delta$ of the cubic \cite[\S3.1]{CM18}; we did
not find the bracket form itself printed elsewhere.
\end{Remark}

On the positive symmetric slice ($b = 0$, $a > 0$) the dictionary
\eqref{eq:det-dict} extends to all orders,
\begin{equation}\label{eq:det-dict2}
  \log D \;\sim\; \frac{1}{\hb}\, Z(\gamma_{\mathrm{vis}}, \hb)
  + \kappa_0
  \;=\; \frac{1}{\hb}\, Z_0(\gamma_{\mathrm{vis}}) \;+\; \kappa_0
  \;+\; \hb\, Z_2(\gamma_{\mathrm{vis}}) \;+\; O(\hb^3),
\end{equation}
with $\gamma_{\mathrm{vis}} = \gamma_-$ and the constant
$\kappa_0 = \log 2 + i\pi/10$ of Proposition~\ref{prop:det-log2}. At
$\hb = 1$ this is Theorem~\ref{thm:det-lg}(ii), an expansion in the
powers $a^{5/4-5k/2}$. For $\hb \ne 1$ the rescaling
$x \mapsto \hb^{2/5}x$ turns $\hb^2y'' = (x^3 + ax)y$ into the case
$\hb = 1$ with $a$ replaced by $\hb^{-4/5}a$. We
normalise $y_0 \sim (\hb^{-2}Q_0)^{-1/4}e^{-E/\hb}$, the
Liouville--Green normalisation of \eqref{eq:oscillator}; the adjacent
Wronskians are then independent of $\hb$, and
$D(a;\hb) = D(\hb^{-4/5}a; 1)$. (With $y_0 \sim x^{-3/4}e^{-E/\hb}$
instead, $D$ acquires the factor $\hb^{-1}$.) As $Z_{2k}(\gamma_-)(\hb^{-4/5}a) =
\hb^{2k-1}Z_{2k}(\gamma_-)(a)$ by weighted homogeneity,
\eqref{eq:det-dict2} then holds to every order as $\hb \to 0$,
uniformly for $a$ in compact subsets of $|\arg a| < \tfrac{2\pi}{5}$.
For general $(a,b)$ the same form holds as $\hb \to 0$, with the visible cycle of
the corresponding strip, wherever the WKB triangulation contains the diagonal joining
$S_0$ and $S_2$ (Theorem~\ref{thm:det-lg-b}); near the slice this region is explicit
(Lemma~\ref{lem:det-R}).

On the symmetric slice $b = 0$, \eqref{eq:det-Z2red} collapses to
$Z_2(\gamma) = A(\gamma)/16a$. On the eigenvalue axis this gives
$|Z_2(\gamma_2)| = B(\tfrac14, \tfrac12)\,|a|^{-5/4}/16$, which is
the $k = 1$ term of the all-orders refinement of the mean counting
function of the resonance family. We normalise it so that the $n$-th
eigenvalue $\lambda_n = -a_n$ satisfies
$\bar N(\lambda_n) = n + \tfrac12$, $n \geq 0$:
\begin{equation}\label{eq:det-counting}
  \bar N(\lambda) \;=\; \frac{\beta}{2\pi\hb}\,\lambda^{5/4}
  \;+\; \sum_{k \geq 1} c_k\, \hb^{2k-1} \lambda^{5/4 - 5k/2}.
\end{equation}
The Maslov shift sits in the quantisation condition, and $\bar N$ has
no constant term.
Continued to $a > 0$ along the path of Route~$\beta$ of
Appendix~\ref{app:det},
$Z_2(\gamma_\pm) = e^{\pm i\pi/4}\,
(B(\tfrac14,\tfrac12)/16)\, a^{-5/4}$, and the two routes agree
again at order $\hb$: on the cycle side,
$\tfrac\hb2 (Z_2^+ + Z_2^-) =
\hb \cos\tfrac\pi4 \cdot (B(\tfrac14,\tfrac12)/16)\, a^{-5/4}$; on
the counting side, the correction term of \eqref{eq:det-counting}
has exponent $\rho - \tfrac52 = -\tfrac54$ and Lindel\"of factor
$\pi/\sin(-\tfrac{5\pi}{4}) = \pi\sqrt2$, giving the same
\begin{equation}\label{eq:det-hbcorr}
  \frac{\hb}{2}\sum_{V(D)} Z_2
  \;=\; \frac{B(\tfrac14, \tfrac12)}{16\sqrt2}\cdot
  \frac{\hb}{a^{5/4}}
  \;\approx\; 0.231759\;\frac{\hb}{a^{5/4}},
  \qquad a \to +\infty, \; b = 0.
\end{equation}
The sign flip of $\sin\pi\rho$ under $\rho \mapsto \rho - \tfrac52$
is exactly the rotation $e^{3i\pi/4} \mapsto e^{i\pi/4}$ of the
continued cycle phases: the order-$\hb$ agreement is the same
monodromy statement as the leading one, one weight lower.
(Both displays concern the modulus $|D|$, for which the conjugate
pair $\{\gamma_+, \gamma_-\}$ with weight $\tfrac12$ and the single
cycle $\gamma_-$ give the same real parts; the modulus statements, and
the coefficient of \eqref{eq:det-hbcorr}, are confirmed numerically in
\S\ref{subsec:det-numerics}, where the phase analysis identifies the
complex single-cycle form \eqref{eq:det-singlecycle}.)

\begin{Remark}\label{rem:det-joyce}
The coefficients $(2a^2, 9b)/4\Delta$ computed in the proof of
\cite[Prop.~4.4]{BrMa} are $\tfrac1{24}\nabla\log\Delta$. That proof
computes the linear term of the Joyce function at the zero-section:
$(2\pi i)^{-1}\partial J/\partial\theta_a|_0 = 2a^2\!/4\Delta$ and
$(2\pi i)^{-1}\partial J/\partial\theta_b|_0 = 9b/4\Delta$. Writing
\eqref{eq:det-Z2red} through the periods and quasi-periods,
$Z_2(\gamma_i) = \bigl(\tfrac{a^2}{2}\omega_i +
\tfrac{9b}{4}\eta_i\bigr)/\Delta$ with
$\omega_i = \tfrac12 A(\gamma_i) = \partial_b Z_0(\gamma_i)$ and
$\eta_i = -\tfrac12 B(\gamma_i) = -\partial_a Z_0(\gamma_i)$, one finds the same coefficient
pair, and in the conventions of \cite[(49)--(50)]{BrMa}, with
$\langle\gamma_1, \gamma_2\rangle = 1$,
\[
  Z_2(\gamma_i) \;=\; \sum_j \langle \gamma_i, \gamma_j \rangle\,
  \frac{\partial J}{\partial \theta_j}\Big|_{\theta = 0}.
\]
The first $\hb$-correction of the determinant's growth is the
Hamiltonian generator of the Joyce function along the zero-section:
the growth of the determinant sees the Joyce structure already at
order $\hb$.
\end{Remark}

\subsection{All orders: exactness of the corrections and the divisor
current}\label{subsec:det-flat}

\begin{Proposition}\label{prop:det-allorders}
For every $k \geq 1$ there are weighted-homogeneous
$\alpha_k, \beta_k \in \mathbb{Q}[a,b][\Delta^{-1}]$, of weights $3 - 5k$
and $2 - 5k$ and independent of $\gamma$, such that
$Z_{2k}(\gamma) = \alpha_k A(\gamma) + \beta_k B(\gamma)$ for every
$\gamma \in H_1(E_{a,b}, \ZZ)$. Equivalently
$Z_{2k} = \mathsf{D}_k Z_0$ with
$\mathsf{D}_k = 2\beta_k \partial_a + 2\alpha_k \partial_b$ a
first-order operator regular away from $\Delta = 0$.
\end{Proposition}

\begin{proof}[Proof sketch]
This is \cite[App.~A.2, (A.17)--(A.18)]{IMS}; see also \cite{FKN}
and \cite[\S5]{Mey}. We sketch the argument in the present notation.
Each $s_{2k}\,dx$ is anti-invariant under the elliptic involution,
so the parity argument above kills every residue and the form is of
the second kind; the Griffiths--Dwork reduction then terminates in
the span of $dx/y$ and $x\,dx/y$ modulo exact forms, with
coefficients rational in $(a,b)$ and poles only on $\Delta$ by the
extended-gcd construction; $\gamma$-independence holds because the
reduction is an identity of forms. (Residue-freeness for the
deformed corrections $\alpha_k$ of the full Voros data is
\cite[Cor.~A.12]{BrMa}.)
\end{proof}

\begin{Corollary}[exactness of the coefficients]\label{cor:det-flat}
On any simply connected region with $\Delta \neq 0$, every coefficient
of the formal series
\[
  d\,\frac{1}{\hb}Z(\gamma_{\mathrm{vis}},\hb) \;=\; \sum_{k \geq 0}
  \hb^{2k-1}\, dZ_{2k}(\gamma_{\mathrm{vis}})
  \;=\; \sum_{k\ge0}\hb^{2k-1}\, d\bigl(\mathsf{D}_k Z_0(\gamma_{\mathrm{vis}})\bigr)
\]
($\mathsf{D}_0 = \mathrm{id}$) is an exact form, the differential of a
first-order operator applied to the classical period, with poles only
on the discriminant.
\end{Corollary}

(That the coefficients of an expansion of $d\log D$ are exact is by
itself only $d(d\log D) = 0$; the content of
Corollary~\ref{cor:det-flat} is the explicit operator form of
Proposition~\ref{prop:det-allorders}. By Theorem~\ref{thm:det-lg}(ii)
it applies to the expansion \eqref{eq:det-dict2} of $\log D$ on the
positive symmetric slice, an asymptotic expansion.)

The exact statement sits behind the expansion. At fixed $\hb$, by
the Poincar\'e--Lelong formula (standard),
\begin{equation}\label{eq:det-PL}
  \frac{i}{\pi}\,\partial\bar\partial \log |D| \;=\; [\,\mathrm{div}\, D\,]
\end{equation}
as currents on $\CC^2_{(a,b)}$: the curvature of the determinant
line, computed from its canonical holomorphic section, is
the divisor current $[\mathrm{div}\,D]$, a current supported on the
zero divisor with no smooth part. Semiclassically
the divisor is the union of sheets
$\{Z(\gamma_{\mathrm{act}}, \hb) \in 2\pi i \hb (\ZZ + \tfrac12)\}$
in each ray region; the sheets accumulate on the anti-Stokes wall
$\{\Re Z(\gamma_{\mathrm{act}}) = 0\}$ with transverse spacing
$2\pi\hb$ in $\Im Z$, so at the level of densities
$\hb\,[\mathrm{div}\,D] \rightharpoonup \frac{1}{2\pi}\,
[\Re Z(\gamma_{\mathrm{act}}) = 0] \wedge d\Im Z(\gamma_{\mathrm{act}})
= \frac{i}{4\pi}\,\delta(\Re Z)\, dZ\wedge d\bar Z$, with
$Z = Z(\gamma_{\mathrm{act}})$ (heuristic), a real positive
$(1,1)$-current.

The remaining analytic question is the transfer from the singular to
the smooth picture. We expect the Chern connection of the Quillen
metric (holomorphic-section curvature plus the $\partial\bar\partial$
of the zeta anomaly) to reproduce this density as a smooth form; the
perturbative corrections, being exact by
Corollary~\ref{cor:det-flat}, do not contribute to it, and the smooth
Quillen curvature would then be a purely non-perturbative object, the
semiclassical average of \eqref{eq:det-PL}. We do not prove this.

\subsection{The elementary factors}\label{subsec:det-elem}

Both normalisation ambiguities of the assembly step live in an
explicitly describable finite-dimensional space, and this can be
established before the assembled object is constructed.

By
\cite{Sib}, $D(a,b;\hb)$ is entire on $\CC^2$ of finite order in
each variable; the Lindel\"of computation of
Appendix~\ref{app:det} gives order $\tfrac54$ in $a$, and the
$b$-direction analogue order $\tfrac56$ (Sibuya's classical
orders).

\begin{Lemma}\label{lem:det-ambiguity}
Let $F, G \not\equiv 0$ be entire functions on $\CC^2_{(a,b)}$ with
the same zero divisor, each of order $\leq \tfrac54$ in $a$ at fixed
$b$ and of order $\leq \tfrac56$ in $b$ at fixed $a$. Then
\[
  F/G \;=\; \exp\bigl(c_0 + c_1 a\bigr),
  \qquad c_0, c_1 \in \CC.
\]
\end{Lemma}

\begin{proof}
The quotient $F/G$ is entire and zero-free. Fix $b$ outside the
discrete set where $F(\cdot,b)\equiv0$. By Hadamard's theorem
$F(\cdot,b)$ and $G(\cdot,b)$, of order $<2$ with the same zeros,
share their genus-one canonical product, so
$F/G = e^{c_0(b)+c_1(b)a}$; here $c_1 = \partial_a(F/G)/(F/G)$ is
entire in $b$, and so is $c_0$ up to $2\pi i\ZZ$. Fix $a$, again off a
discrete set: of order $<1$ in $b$ with the same zeros, $F(a,\cdot)$
and $G(a,\cdot)$ share their genus-zero canonical product, so $F/G$ is
constant in $b$; taking two values of $a$, $c_0$ and $c_1$ are
constant.
\end{proof}

\emph{The zeta side.} Fix $b = 0$, let $\{\rho\}$ be the zero divisor
of $D(\,\cdot\,; \hb)$ on the slice, put $\lambda_\rho = -\rho$, and
set
\[
  \zeta_D(s) \;=\; \sum_\rho \lambda_\rho^{-s}
\]
(principal branch), convergent for $\Re s > \tfrac54$. The divisor
contains the resonance family $a_n$ of \eqref{eq:det-counting} but is
not exhausted by it; its structure is determined in
\S\ref{subsec:det-wallmap}, and nothing in the present subsection
depends on that structure. Along the positive axis, which is free of
zeros \cite[Prop.~5.1]{Nis}, Theorem~\ref{thm:det-lg} gives, at
$\hb = 1$,
$\log D = Z_0(\gamma_-) + \log 2 + \tfrac{i\pi}{10} + O(|a|^{-5/4})$
uniformly in the sector $|\arg a| < \tfrac{2\pi}{5}$, with no positive
integer power of $a$ and no logarithm ($\kappa_{\log} = 0$; compare
Appendix~\ref{app:det}). By Lemma~\ref{lem:det-mellin}, which replaces
the Mellin-transform dictionary between such expansions and the
singularities of the zeta function \cite{Vor87,Vor},
\cite[Prop.~2.1]{FJS}, $\zeta_D$ continues meromorphically to
$\Re s > -\tfrac54$ with a single pole, at $s = \tfrac54$; it is
regular at $s = 1$ and $s = 0$, and
\begin{equation}\label{eq:det-zeta0}
  \zeta_D(0) \;=\; 0
\end{equation}
(Proposition~\ref{prop:det-log2}; by the covariance below, at every
$\hb > 0$). In Voros's dictionary $\zeta_D(0)$ is the coefficient of
$\log a$ in the canonical large-$a$ expansion of the zeta-regularised
determinant. By Theorem~\ref{thm:det-lg}(ii) the expansion continues
in the powers $a^{\nu_k}$, $\nu_k = \tfrac54 - \tfrac52 k$, $k \geq 0$,
with coefficients $K_{2k}$ (\S\ref{subsec:det-numerics}), and
Lemma~\ref{lem:det-mellin} with $N$ terms, for every $N$, shows that
$\zeta_D$ is meromorphic on $\CC$, with at most simple poles, at the
$s = \nu_k$, of residues $\nu_k\sin(\pi\nu_k)K_{2k}/\pi$. No $\nu_k$ is
an integer, so the pole at $\nu_k$ is present exactly when
$K_{2k} \ne 0$, as for $k \le 4$. Numerically \eqref{eq:det-zeta0} is
confirmed as far as it can be tested. The zeros are exactly the two
families of \S\ref{subsec:det-wallmap} (Theorem~\ref{thm:det-census},
computer-assisted); for $3 \le n \le 79$ they obey the
Bohr--Sommerfeld condition with Maslov constant $\tfrac12$ to
$4\times10^{-11}$, so their counting function has no constant term
(for large $|a|$ this is proved in Corollary~\ref{cor:det-bs}); and on
$20\le a\le200$ the quantum period truncated after $Z_{16}$, plus
$\log 2 + i\pi/10$, reproduces $\log D$ to $3.2\times10^{-15}$ by a
computer-assisted bound, consistent with the vanishing of the $\log a$
coefficient, which by the Mellin dictionary is $\zeta_D(0)$. A finite computation of $\log D$ alone cannot do more: one
further zero $\lambda_*$ beyond the computed range adds $1$ to
$\zeta_D(0)$ but changes $\log D$ on $[0,a]$ only by
$O((a/|\lambda_*|)^2)$. The zeta-normalised determinant is then fixed by the classical
identity \cite{Vor87,Vor99}
\begin{equation}\label{eq:det-zetanorm}
  \Delta_\zeta(a) \;=\; e^{-\zeta_D'(0) \,+\, a\,\zeta_D(1)}
  \prod_\rho \Bigl(1 + \frac{a}{\lambda_\rho}\Bigr)
  e^{-a/\lambda_\rho}
  \;=\; \exp\Bigl(-\partial_s\big|_{s=0}
  \sum_\rho (\lambda_\rho + a)^{-s}\Bigr),
\end{equation}
valid precisely because $\zeta_D$ is regular at $s = 0, 1$. (The
sign of the $a\,\zeta_D(1)$ term follows from
$\partial_a\log\Delta_\zeta|_{a=0} = \zeta_D(1)$; for a finite
spectrum the identity is machine-checked.) By the
argument of Lemma~\ref{lem:det-ambiguity} in the variable $a$,
\begin{equation}\label{eq:det-kappa}
  D(a) \;=\; e^{\kappa_0 + \kappa_1 a}\, \Delta_\zeta(a),
  \qquad \kappa_0, \kappa_1 \in \CC :
\end{equation}
the discrepancy between Sibuya's normalisation and
\eqref{eq:det-zetanorm} is exhausted by the pair
$(\kappa_0, \kappa_1)$, with
$\kappa_0 = \log D(0) + \zeta_D'(0)$ and
$\kappa_1 = D'(0)/D(0) - \zeta_D(1)$. Weighted covariance pins the
$\hb$-dependence: on the symmetric slice the zeros scale as
$\rho(\hb) = \hb^{4/5} \rho(1)$, so
$\zeta_{D,\hb}(s) = \hb^{-4s/5}\zeta_{D,1}(s)$ and, by
\eqref{eq:det-zeta0},
\begin{equation}\label{eq:det-anomaly}
  -\zeta_{D,\hb}'(0) \;=\; c_0^{0}
  + \tfrac{4}{5}\,\zeta_{D,1}(0)\,\log\hb \;=\; c_0^{0},
  \qquad
  \zeta_{D,\hb}(1) \;=\; c_1^{0}\, \hb^{-4/5},
\end{equation}
with $c_0^0 = -\zeta_{D,1}'(0)$, $c_1^0 = \zeta_{D,1}(1)$ pure
numbers: the scaling anomaly of the zeta normalisation,
$\tfrac45\,\zeta_D(0)\log\hb$, vanishes with $\zeta_D(0)$. (For
$b \neq 0$ the same covariance makes the constants weight-zero
functions of $b\,\hb^{-6/5}$, constant along each weighted ray.) The
only weight-zero monomial that survives is $\hb^{-4/5} a$ --- the
ambiguity is as small as scaling allows.

\emph{The tau side.} In the Joyce-structure formulation the
$\tau$-function is fixed by choices of symplectic potentials, and
with the choices of \cite[\S 8]{BrTau} it coincides, up to a
multiplicative constant, with the extension of
$\tau_{\mathrm{PI}}$ as a function of monodromy constructed by
Lisovyy--Roussillon \cite{LR}. The residual elementary freedom is
the finite list of potential shifts of \cite[\S 6.3]{BrTau}; on the
sector of elementary $(a,b)$-dependence it is generated by the
cotangent-structure shift
$\tfrac12 i_E(\lambda) = \tfrac25\, ab$, entering the $\hb$-graded
formula with the prefactor $\hb^{-2}$ --- the unique weight-$5$
monomial --- together with overall constants. Thus the two
ambiguity spaces are
\[
  \text{zeta side: } \exp\bigl[c_0^0
  + c_1^0\, \hb^{-4/5} a \bigr],
  \qquad
  \text{tau side: } \exp\bigl[c_0' + c'\, \hb^{-2}\, ab\bigr],
\]
which intersect only in the constants.

\emph{The cancellation mechanism.} The five Stokes sectors are
permuted by $\mu_5$, acting on parameters by
$(a, b) \mapsto (\lambda^4 a, \lambda^6 b)$, $\lambda^5 = 1$, with
$\hb$ fixed (the integer weights $(4,6,5)$ of
\cite[Rmk.~3.5]{BrMa}).

\begin{Proposition}\label{prop:det-elem}
In any $\mu_5$-equivariant assembly of the rotated zeta-determinants,
the $a$-linear normalisers of \eqref{eq:det-anomaly} cancel
identically, since $\sum_{\lambda \in \mu_5} \lambda^4 = 0$, and no
power of $\hb$ is generated, since $\zeta_D(0) = 0$
by \eqref{eq:det-zeta0}. The
elementary-factor matching against the \cite[\S 8]{BrTau}
normalisation of $\tau_{\mathrm{PI}}$ therefore reduces to: (i) a
single numerical constant, built from $\zeta_{D,1}'(0)$; and (ii) the
selection of the symplectic potential
$\Theta_0 \in \{\Theta_0^{\mathrm{L}}, \Theta_0,
\Theta_0^{\mathrm{H}}\}$ of \cite[\S 6.3]{BrTau} --- since the zeta
ambiguity contains no $ab$-term, at most one member of the family is
consistent.
\end{Proposition}

\begin{proof}
Immediate from Lemma~\ref{lem:det-ambiguity},
\eqref{eq:det-anomaly}, and the fifth-root-of-unity sum.
\end{proof}

Both residues are numerically accessible: (i) as the fitted $O(1)$
constant of the collocation; (ii) as the $ab$-coefficient of the
assembled log-determinant against $d\log\tau_{\mathrm{LR}}$. The
constant $\zeta_{D,1}'(0)$ is evaluated in \S\ref{subsec:det-zeta}; a
closed form for $\zeta_{D,1}(1)$ may be within reach of the ODE/IM
representation of the cubic spectral sums, but is not needed for the
matching.

\subsection{Numerical verification on the symmetric slice}
\label{subsec:det-numerics}

The computations of this section and of
\S\S\ref{subsec:det-wallmap} and~\ref{subsec:det-divisor} can be
reproduced with the Python code supplied in the ancillary files with
this paper (NumPy and Numba for the integrations, SymPy for the
symbolic reductions, mpmath for the high-precision checks). It
computes the Sibuya solutions and the lateral determinant --- the
complex $\log D$, with an error estimate from two independent
integration paths, accurate to $2\times10^{-10}$ for $|a|\le 300$ ---,
the coefficients of the quantum periods on $b = 0$, the zeros of $D$
and the wall map of \S\ref{subsec:det-wallmap}, the reduction
\eqref{eq:det-Z2red} symbolically and by contour integration, and the
$40$-digit Painlev\'e~I check of \S\ref{subsec:det-divisor}. For the exact
algebraic identities marked below as machine-checked, see
\S\ref{sec:intro}.

The Sibuya solution $y_0(x, a)$ is computed by exponent-stripped
integration along rays in $S_0$, seeded at large radius with the odd
Voros data through $s_6$ and the exact even part
$P_{\mathrm{odd}}^{-1/2}$; all $y_k$ follow from
$y_k(x, a) = y_0(\omega^{-k} x,\, \omega^{-2k} a)$,
$\omega = e^{2\pi i/5}$. The implementation is validated to
$10^{-12}$ against the closed form at $a = 0$
($y_0(0) = \Gamma(\tfrac15)\, 5^{1/5}/\sqrt{5\pi}$,
$y_0'(0) = \Gamma(-\tfrac15)\, 5^{-1/5}/\sqrt{5\pi}$, from
$y_0 \propto x^{1/2} K_{1/5}(\tfrac25 x^{5/2})$) and against the
constancy of Sibuya's Wronskian
$W[y_0, y_1] = 2i e^{-i\pi/5}$ along the real $a$-axis.

The numerics identifies the lateral determinant. The Wronskians of the two
conjugate-symmetric pairs of sectors, $(S_{-1},S_1)$ and $(S_{-2},S_2)$, have no zeros on the negative real axis,
numerically, while $D(a) = W[y_0, y_2]$ carries the
spectrum: its zeros sit just below the negative real axis with
widths $O(e^{-\beta|a_n|^{5/4}/\hb})$, as expected of a resonance
problem. At $\hb = 1$, Newton iteration gives
\begin{center}
\begin{tabular}{r@{\qquad}l@{\qquad}l@{\qquad}l}
$n$ & $\Re\, a_n$ & $-\Im\, a_n$ & $a_n^{\mathrm{BS}}$ \\[2pt]
0 & $-2.506957$ & $1.78\times 10^{-2}$ & $-2.51660$ \\
1 & $-6.206794$ & $2.29\times 10^{-5}$ & $-6.20731$ \\
2 & $-9.357730$ & $3.75\times 10^{-8}$ & $-9.35782$ \\
3 & $-12.254435$ & $6.46\times 10^{-11}$ & $-12.25446$ \\
4 & $-14.986451$ & $1.14\times 10^{-13}$ & $-14.98646$ \\
5 & $-17.598041$ & $<10^{-13}$ & $-17.59805$
\end{tabular}
\end{center}
where $a_n^{\mathrm{BS}}$ is the negative root of the corrected
Bohr--Sommerfeld condition
\[
  \beta\,|a|^{5/4} + \frac{B(\tfrac14,\tfrac12)}{16}\,|a|^{-5/4}
  \;=\; 2\pi\bigl(n + \tfrac12\bigr).
\]
The residuals $\Re\, a_n - a_n^{\mathrm{BS}}$ decay as
$|a_n|^{-4}$, consistent with the first neglected order of the action,
$\propto|a|^{-15/4}$, divided by $\partial_{|a|}(\beta|a|^{5/4})$.
With the quantum period of the oscillatory cycle truncated after
$Z_{16}$, the zeros satisfy
$|Z(\gamma_2,\hb)|(|a_n|) = 2\pi(n+\mu_n)$ with
$|\mu_n-\tfrac12|\le 4\times10^{-11}$ for $3\le n\le 79$; more
precisely $\mu_3-\tfrac12 = -3.5962\times10^{-11}$ and
$|\mu_n-\tfrac12| < 1.1\times10^{-14}$ for $5\le n\le 79$. The
enclosure of $\mu_3-\tfrac12$ has radius $3.6\times10^{-17}$, so the
deviation at $n = 3$ is not rounding; it is of the size expected of
the omitted tail (the terms still decrease at $Z_{16}$) and of
exponentially small corrections ($-\Im a_3 \approx 6\times10^{-11}$),
and the computation does not separate the two. These bounds are
computer-assisted. $D$ and $D'$ are enclosed in ball arithmetic
\cite{Arb} by Taylor integration from a WKB seed at large $x$, whose
error is bounded rigorously by a Volterra estimate. Krawczyk's test
\cite{Kra} shows that $a_n$ is simple and the only zero in an explicit
square of half-width between $1.5\times10^{-16}$ and
$1.3\times10^{-15}$, and encloses it in a square of half-width at most
$1.6\times10^{-16}$; $\mu_n$ is evaluated on that enclosure with the
exact constants of $Z_{2k}(\gamma_2)$, $k\le 8$, from the
Griffiths--Dwork reduction of \S\ref{subsec:det-qp}. The computation
assumes Sibuya's normalisation of $y_0$ and the correctness of Arb; the
exact WKB residual it uses is the identity of Lemma~\ref{lem:ev-residual}. By the
computer-assisted Theorem~\ref{thm:det-census}, the square labelled $n$
holds the $(n{+}1)$th zero of this resonance family, counted by
increasing $|a|$. The code is in the ancillary files. For large $n$,
Corollary~\ref{cor:det-bs} proves $\mu_n\to\tfrac12$: with the action
truncated after $Z_{2N-2}$, $\mu_n-\tfrac12 = O(n^{1-2N})$, so
$O(n^{-17})$ for the truncation after $Z_{16}$ used here, with the
labelling by half the number of zeros of smaller modulus; its threshold
is not explicit, so the certified range $3\le n\le79$ is not covered
by it. For every $n \ge 1$, Theorem~\ref{thm:det-census} gives the
explicit but weaker bound
$|\beta|a_n|^{5/4} - (2n+1)\pi| < \eta_n \approx 1/(5(2n+1))$ for the
leading action. The widths follow the leading Gamow estimate
$-\Im a_n \approx e^{-\beta|a_n|^{5/4}}/(2\,\partial_{|a|}\beta|a|^{5/4})$,
which they exceed by $10.6\%$, $3.7\%$, $2.1\%$ and $1.5\%$ for
$n = 0, \dots, 3$, numerically. This confirms, on the eigenvalue side:
the period constant $\beta = B(\tfrac34, \tfrac32)$ of
\eqref{eq:beta-period} to five digits; the closed form
\eqref{eq:det-Z2red} through its $b = 0$ specialisation, with
coefficient $B(\tfrac14,\tfrac12)/16$ confirmed to four digits; and
the \emph{sign} of the $\hb^2$ term --- the correction \emph{adds}
to the classical action, $|Z(\gamma_2, \hb)| = \beta|a|^{5/4} +
\hb^2 B(\tfrac14,\tfrac12)\,|a|^{-5/4}/16 + O(\hb^4)$, confirming
the sign of \eqref{eq:det-Z2red} at $b = 0$.

On the growth side, $\log D(a)$ on the grid
$a \in [12, 100]$ (24 points, all with cancellation health
$\approx 0.87$) fitted against
$c_{\mathrm{lead}}\, a^{5/4} + c_0 + c_{\log}\log a + c_1 a^{-5/4}
+ c_2 a^{-15/4}$ gives, with rms residual $4\times 10^{-8}$:
\begin{align*}
  c_{\mathrm{lead}} &= -0.6777706
  &&\bigl[-\beta/\sqrt2 = -0.6777705\bigr], \\
  c_{\log} &= 6\times 10^{-5} &&[0], \\
  c_1 &= +0.2317591
  &&\bigl[B(\tfrac14,\tfrac12)/16\sqrt2 = 0.2317593\bigr], \\
  c_0 &= +0.693147182
  &&\bigl[\log 2 = 0.693147181\bigr], \\
  c_2 &= +0.535757
  &&\bigl[\tfrac{1617}{5120}\, B(\tfrac34,\tfrac12)/\sqrt2
    = 0.535134\bigr],
\end{align*}
where $c_0, c_1, c_2$ quote the refit including the $a^{-25/4}$
truncation term (rms $4.5\times 10^{-10}$; the three-term fit gives
the same values at lower precision).
The leading constant confirms Route~$\beta$'s modulus
$\beta/\sqrt2$ to seven digits (the phase analysis below refines
the visible cycle content to the single full cycle $\gamma_-$); the
smallness of $c_{\log}$ is consistent with $\kappa_{\log} = 0$, which
Theorem~\ref{thm:det-lg} proves;
and $c_1$ confirms the order-$\hb$ dictionary \eqref{eq:det-hbcorr},
hence the closed form \eqref{eq:det-Z2red}, on the growth side as well.
The constant $c_0$ agrees with $\log 2$ to eight digits (the level
of the fit residual): in the documented Sibuya normalisation the
matching constant of Proposition~\ref{prop:det-elem} is
\[
  c_0 \;=\; \log 2 ,
\]
evidently the modulus of the nonvanishing adjacent Wronskians
($|W[y_k, y_{k+1}]| = 2$), so that the elementary-factor matching
between the Wronskian and zeta normalisations carries \emph{no}
further transcendental constant in this convention. The $c_2$ entry
closes the loop with the closed form of $Z_4$ \cite[(A.21)]{IMS}, which
in the present conventions reads
$\Delta^3 \alpha_4 = -\tfrac{63}{640}\, ab\,(788 a^3 - 2457 b^2)$
and
$\Delta^3 \beta_4 = -\tfrac{21}{320}\, a^2 (308 a^3 - 5697 b^2)$%
\footnote{This agrees with \cite[(A.21)]{IMS} after the substitution
$u_1=-a$, $u_2=-b$, except that the coefficient printed there as $2467$
must read $2457$. The two differ by $63ab^3/(64\Delta^3)\cdot A$, which
vanishes at $b=0$. We checked $2457$ by an independent
Griffiths--Dwork reduction (\S\ref{subsec:det-qp}) and by contour
integration at generic $(a,b)$. It is also machine-checked: for $\Delta\neq0$
the coefficients of the reduction are unique, $2457$ is the only value
for which the reduction certificate exists, and none exists with
$2467$ when $ab\neq0$.};
so on the symmetric slice
$Z_4(\gamma) = -\tfrac{1617}{5120}\, a^{-4} B(\gamma)$ (machine-checked,
as is the slice formula $Z_2 = A/16a$) and the predicted coefficient
$\Re Z_4(\gamma_-) = \tfrac{1617}{5120}\, B(\tfrac34, \tfrac12)/
\sqrt2 = 0.535134$ agrees with the fitted $c_2$ to $0.12\%$. The
next fitted coefficient, $c_3 \approx -7.69$, absorbs the higher
orders.

\paragraph{Higher orders.}
The constants of $Z_{2k}(\gamma_-)(a) = K_{2k}\,a^{5/4-5k/2}$ on $b=0$
follow from the Riccati recursion by contour integration; besides
$K_2$ and $K_4$, which are fixed by \eqref{eq:det-Z2red} and the
closed form of $Z_4$ above, one finds
$K_6 = -7.03472675\,(1-i)$ and $K_8 = -228.026647\,(1+i)$. The series
is Gevrey-$1$, with the large-order behaviour of Corollary~\ref{cor:sr-largeorder}.
We truncate it at its least available term: of
$Z_0, \dots, Z_{16}$ we keep the terms up to the first one that is
smaller than its successor, and write $Z(\gamma_-,\hb)|_{\mathrm{lt}}$
for the sum. The terms decrease for $|a| > 8.28$, so there this is the
sum through $Z_{16}$; for smaller $|a|$ it stops at the least term, an
optimal truncation. Truncated in this way, the series reproduces the
WKB-normalised logarithm $L$ of $D$ (Appendix~\ref{app:det-lg}) on
$20\le a\le 200$ to $3.2\times10^{-15}$:
\[
  \Bigl|L(a) - Z(\gamma_-,\hb)(a)\big|_{\mathrm{lt}} - \log 2
  - \tfrac{i\pi}{10}\Bigr| \;\le\; 3.2\times10^{-15},
  \qquad 20\le a\le 200 .
\]
This bound is computer-assisted. On $[20,200]$ all nine terms decrease, so
the truncation is the sum through $Z_{16}$, with the exact constants
$K_{2k}$, $k \le 8$, of the Griffiths--Dwork reduction of
\S\ref{subsec:det-qp}. On each of $2880$ subintervals of length
$\tfrac1{16}$, jets of $D$ at the midpoint and over the subinterval,
enclosed with the evaluator used for $\mu_n$ above, give a Taylor model of
$D\,e^{-Z(\gamma_-,\hb)|_{\mathrm{lt}}}$ of order $20$ with a rigorous
remainder. Lemma~\ref{lem:det-lg-eff} fixes the branch of the logarithm at
$a = 20$; the enclosure of the argument of $D$ on $[0,20]$ described after
Corollary~\ref{cor:det-golden} fixes it independently. As for $\mu_n$, the
bound assumes Sibuya's normalisation of $y_0$ and the correctness of Arb
\cite{Arb}, with the residual of Lemma~\ref{lem:ev-residual}; the code, the certificate and a
checker are in the ancillary files. The bound is reached near $a = 20$,
where the left side equals $|(2.53 - 1.75\,i)\times10^{-15}| =
3.07\times10^{-15}$ up to $1.5\times10^{-16}$: the size of the first
omitted term $Z_{18}(\gamma_-)(20)$, which is about $3.1\times10^{-15}$,
numerically, by extrapolating the ratios $|K_{2k+2}/K_{2k}|$. For
$a \ge 22$ the bound is $1.1\times10^{-15}$, the precision of the
computation. Truncated after $Z_4$, the residual equals $Z_6(\gamma_-)$ to
$0.05\%$ at $a=20$, numerically (log-slope $-6.23$ against
$-\tfrac{25}{4}$). Theorem~\ref{thm:det-lg}(ii) gives the expansion to
every order, but with constants $C_N$ that we have not evaluated, so it
does not imply this bound. Conversely, a bound on a finite interval does
not determine the coefficient of $\log a$ in the expansion, which vanishes
by Theorem~\ref{thm:det-lg}. For large $a$, $L - Z_0(\gamma_-) - \log 2 -
\tfrac{i\pi}{10}$ is also the Borel sum of the remaining series
(Proposition~\ref{prop:det-borel}), with a threshold that is not explicit;
the bound compares the truncated series with $L$ itself, on a compact
interval, and is not a Gevrey remainder estimate
(Remark~\ref{rem:sr-scope}).

\paragraph{The phase.}
The imaginary part carries finer information. Fitting the
continuously unwrapped $\arg D(a)$ on $a \in [5, 40]$ against
$\{1, a, a^{5/4}, a^{-5/4}\}$ gives linear coefficient
$3 \times 10^{-4}$ (consistent with zero), constant
$0.3119 \approx \pi/10$, and $a^{5/4}$-coefficient
$-0.67787 \approx -\beta/\sqrt2$. Combined with the modulus fit,
this is the single-cycle form
\begin{equation}\label{eq:det-singlecycle}
  \log D(a) \;=\; Z(\gamma_-, \hb) \;+\; \log 2 \;+\;
  \frac{i\pi}{10}, \qquad |\arg a| < \tfrac{2\pi}{5},
  \qquad Z_0(\gamma_-) = -\beta\, e^{i\pi/4} a^{5/4},
\end{equation}
which Theorem~\ref{thm:det-lg} proves to all orders, at power rate, and which the fits
confirm at $\hb = 1$, numerically. It carries
the full quantum period of the \emph{single} cycle $\gamma_-$: the
phase distinguishes what the modulus cannot, since
$\{\gamma_+, \gamma_-\}$ with weight $\tfrac12$ and
$\{\gamma_-\}$ with weight $1$ have equal real parts. (The
$a^{-5/4}$ phase coefficient $-0.220$ is consistent with
$\Im\, \hb^2 Z_2(\gamma_-) = -B(\tfrac14,\tfrac12)/16\sqrt2
= -0.232$ at the truncation level of the phase fit.)

The single-cycle form holds, with the same constant, on the whole
sector $-\pi<\arg a<\tfrac{3\pi}{5}$ up to exponentially small terms
(at power rate this is proved on closed subsectors, Remark~\ref{rem:det-twoterm-scope}),
and the exponentially small term is itself determined. On the ray
$\arg a=\tfrac{\pi}{5}$, where $Z(\gamma_+)$ is real and negative,
$\log D$ has a Stokes jump: writing
$E = \log D - Z(\gamma_-,\hb)|_{\mathrm{lt}}-\kappa_0$, with
$\kappa_0 = \log 2 + i\pi/10$, we measure $E/e^{Z(\gamma_+,\hb)} = 0$
for $|\arg a|<\tfrac{\pi}{5}$, real part $\tfrac12$ on the ray (to
$10^{-4}$; the imaginary part is $\approx0.1$ at integer $|a|$, but ranges from
$0.037$ to $0.43$ over $3 \le |a| \le 9$, see below) and $1$ beyond (to $3\times10^{-5}$ at
$\arg a=\tfrac{\pi}{2}$). Accordingly, numerically at $\hb = 1$,
\begin{equation}\label{eq:det-twoterm}
  \log D(a) \;=\; Z(\gamma_-,\hb) + \kappa_0
  + \log\bigl(1 + e^{Z(\gamma_+,\hb)}\bigr),
  \qquad \tfrac{\pi}{5} < \arg a \le 0.8\pi ,
\end{equation}
which we verified to $3\times10^{-10}$ for $15\le|a|\le150$ on the rays
$0.25\pi\le\arg a\le0.8\pi$, across the wall $\arg a=\tfrac{3\pi}{5}$
(beyond $0.8\pi$ it holds only for increasingly large $|a|$, and closer to
$\arg a=\pi$ a third exponential enters). Here
$Z_{2k}(\gamma_+)(a) = -i(-1)^kK_{2k}a^{5/4-5k/2}$.
Near and beyond the wall $\arg a=\tfrac{3\pi}{5}$, where $e^{Z(\gamma_+)}$ is not beyond every
power of $a$, \eqref{eq:det-twoterm} is a theorem
(Theorem~\ref{thm:det-twoterm}, Appendix~\ref{app:det-lg}). With the
quantum periods truncated after any number of terms, it holds with
power-rate errors in the exponent and in the coefficient of
$e^{Z(\gamma_+)}$, uniformly for $0\le\arg a\le\tfrac{4\pi}{5}$ and on
closed subsectors of $-\tfrac\pi5<\arg a<\pi$; near $\arg a=\pi$ the
third exponential is $e^{Z(\gamma_+)}$ itself. The proof rests on the
functional equation
$D(a)D(\omega^{-2}a) = 4e^{i\pi/5} + 2e^{i\pi/10}D(\omega^{-1}a)$
(Lemma~\ref{lem:det-tsystem}), the Pl\"ucker relation among the
Wronskians of $y_0,\dots,y_3$, which expresses $D$ beyond the wall
through two values in the sector of Theorem~\ref{thm:det-lg} and its
mirror image. It proves the coefficient $1$ near and beyond the wall
$\arg a=\tfrac{3\pi}{5}$, where $e^{Z(\gamma_+)}$ is visible; on
$\tfrac\pi5\le\arg a<\tfrac{3\pi}{5}$ the term lies beyond every power
of $a$, and its coefficients there are statements about Borel sums,
proved in Appendix~\ref{app:det-lg}: across the Stokes ray the Borel
sums of the series jump by $\log(1 + e^{Z(\gamma_+)})$, with Stokes
constant $1$ (Theorem~\ref{thm:det-stokes}), and on the ray the real
part of the remainder is exactly $\tfrac12\log(1 + e^{Z(\gamma_+)})$, with
$e^{Z(\gamma_+)}$ Borel summed, for every truncation
(Corollary~\ref{cor:sr-median}). The imaginary part on
the ray is determined asymptotically (Theorem~\ref{thm:lt-ray}): at the
least of the terms with index $k \ge \beta|a|^{5/4}/4$ (Theorem~\ref{thm:lt-ray}(iv); it is the least
term overall if all the coefficients $\mathsf a_k$ of Remark~\ref{rem:lt-positivity} are positive)
it is $(\rho - \tfrac16)/\sqrt{2\pi\beta|a|^{5/4}}$ times
$e^{Z(\gamma_+)}$, up to a relative error $O(|a|^{-5/4})$, where, for the
truncation after $Z_{2N-2}$, $\rho = 2N - 2 - \beta|a|^{5/4}$ lies in
$(\tfrac12, \tfrac52]$ up to $O(|a|^{-5/4})$: a saw-tooth in $|a|$, which
explains the measured values (Remark~\ref{rem:lt-measured}). The comparison of
least-term truncation with the Borel sums off the ray remains numerical,
except within an angle $O(|a|^{-5/8})$ of it, where the coefficient of
$e^{Z(\gamma_+)}$ follows Berry's error function
(Corollary~\ref{cor:lt-berry}). The zeros near the wall are exactly the
solutions of $e^{\mathcal Z_+}=-1$, where
$\mathcal Z_+(a) = \log D(\omega^{-1}a) - \kappa_0$ has the asymptotic
expansion $Z(\gamma_+,\hb)$ (Corollary~\ref{cor:det-bs}).

\subsection{The zero divisor on the symmetric slice}
\label{subsec:det-wallmap}

The zeros located in \S\ref{subsec:det-numerics} lie along the
negative real axis. They are not the whole zero divisor of $D$ on the
slice, and the growth of $D$ along the positive axis cannot detect
the rest. This subsection determines the divisor at the level of
densities.

The zeros of the Stokes multipliers of $y''=(x^3+ax+b)y$ have been
studied since Sibuya \cite[\S\S23, 29]{Sib}: at $a=0$ they are real,
for large $|b|$ by \cite[\S4.2]{Tri05} and for all $b$ by the reality
of the spectrum of the PT-symmetric cubic oscillator \cite{Shin02},
as remarked in \cite[\S4.2]{Tri05}; and on $b=0$ they lie in two explicit sectors
\cite[Prop.~3.1]{Nis}, which contain the two families found below.
In Sibuya's normalisation $C_0(a,b) = W[y_0,y_2]/W[y_1,y_2]$, so that
$C_0(a,0) = D(a)/W[y_1,y_2]$; $C_0$, hence $D$, has no zero at real
$(a,b)$ \cite[Prop.~5.1]{Nis}. The reflection symmetry of
Lemma~\ref{lem:det-reflection} is the conjugation symmetry of the
Stokes multipliers \cite[Prop.~3]{Tri06}, \cite[Lemma~5.2]{Nis}.

\begin{Lemma}[Reflection {\cite[Prop.~3]{Tri06}, cf.\ \cite[Lemma~5.2]{Nis}}]\label{lem:det-reflection}
Let $b = 0$ and $\hb > 0$. For all $a \in \CC$,
\begin{equation}\label{eq:det-reflection}
  D(\omega^{-1}\bar a) \;=\; -\,\omega^{3}\; \overline{D(a)} .
\end{equation}
Consequently the zero divisor of $D$ is invariant under
$\iota \colon a \mapsto \omega^{-1}\bar a$, the reflection in the
line $\arg a \equiv \tfrac{4\pi}{5} \pmod\pi$. Moreover
$\arg D(0) \equiv \tfrac{\pi}{10} \pmod\pi$ and
$D'(0)/D(0) \in e^{i\pi/5}\,\RR$.
\end{Lemma}

\begin{proof}
The equation has real coefficients for real $a$, and $y_0$ is
real-normalised on the positive axis, so
$\overline{y_0(\bar x, \bar a)} = y_0(x, a)$; from
$y_k(x, a) = y_0(\omega^{-k}x, \omega^{-2k}a)$ it follows that
$\overline{y_k(\bar x, \bar a)} = y_{-k}(x, a)$, and hence
$W[y_0, y_{-2}](a) = \overline{D(\bar a)}$. On the other hand
$y_{k+2}(x, a) = y_2(\omega^{-k}x, \omega^{-2k}a)$ gives
$W[y_k, y_{k+2}](a) = \omega^{-k} D(\omega^{-2k}a)$. Taking $k = 3$,
where $y_3 = y_{-2}$ and $y_5 = y_0$, yields
$-W[y_0, y_{-2}](a) = \omega^{-3} D(\omega^{-1}a)$. Combining the two
and replacing $a$ by $\bar a$ gives \eqref{eq:det-reflection}. The
statements at $a = 0$ follow by evaluating
\eqref{eq:det-reflection} and its derivative along the real axis
there: $D(0) = -\omega^3\, \overline{D(0)}$ and
$\omega^{-1} D'(0) = -\omega^3\, \overline{D'(0)}$, with
$-\omega^3 = e^{i\pi/5}$.
\end{proof}

Both statements at $a = 0$ are confirmed by the exact value
\eqref{eq:det-D0} and by the measured $D'(0)/D(0)$
(\S\ref{subsec:det-zeta}). The reflection carries the resonance
family $\{a_n\}$ to the family $\{\omega^{-1}\bar a_n\}$, which lies
along the ray $\arg a = \tfrac{3\pi}{5}$ and has the same counting
function.

\begin{Lemma}[Two-ray indicator]\label{lem:det-tworay}
Let $\rho = \tfrac54$ and let $P$ be a canonical product of genus one
whose zeros lie on the two rays $\arg a = \pi$ and
$\arg a = \tfrac{3\pi}{5}$, with counting function
$n(r) = c\, r^{\rho}(1 + o(1))$ on each. Put $\beta = 2\pi c$. Then
$P$ has completely regular growth, with indicator
\begin{equation}\label{eq:det-threearc}
  h(\theta) \;=\;
  \begin{cases}
    A(\theta), & 0 \le \theta \le \tfrac{3\pi}{5},\\[2pt]
    A(\theta) + C(\theta), & \tfrac{3\pi}{5} \le \theta \le \pi,\\[2pt]
    C(\theta), & \pi \le \theta \le 2\pi,
  \end{cases}
  \qquad
  \begin{aligned}
    A(\theta) &= \beta \cos\bigl(\tfrac54\theta - \tfrac{3\pi}{4}\bigr),\\
    C(\theta) &= \beta \cos\bigl(\tfrac54\theta - \tfrac{5\pi}{4}\bigr).
  \end{aligned}
\end{equation}
In particular $h(0) = -\beta/\sqrt2$ and $h(\pi) = \beta$.
\end{Lemma}

\begin{proof}
For zeros of density $c\,r^\rho$ on the single ray $\arg a = \psi$,
with $\rho$ not an integer, the indicator is
\cite[Ch.~II]{Lev}
\[
  h_\psi(\theta) \;=\; \frac{\pi c}{\sin \pi\rho}\,
  \cos\rho\,(\theta - \psi - \pi),
  \qquad \psi \le \theta \le \psi + 2\pi ,
\]
and indicators of products with zeros on distinct rays add. For
$\rho = \tfrac54$ the prefactor is $-\beta/\sqrt2$. Writing
$u = \tfrac54\theta$, one finds on the three arcs of
\eqref{eq:det-threearc}, in order,
\begin{align*}
  0 \le \theta \le \tfrac{3\pi}{5}: &\qquad
  h_\pi = -\tfrac{\beta}{\sqrt2}\cos u, &
  h_{3\pi/5} &= \phantom{-}\tfrac{\beta}{\sqrt2}\sin u, \\
  \tfrac{3\pi}{5} \le \theta \le \pi: &\qquad
  h_\pi = -\tfrac{\beta}{\sqrt2}\cos u, &
  h_{3\pi/5} &= -\tfrac{\beta}{\sqrt2}\cos u, \\
  \pi \le \theta \le 2\pi: &\qquad
  h_\pi = -\tfrac{\beta}{\sqrt2}\sin u, &
  h_{3\pi/5} &= -\tfrac{\beta}{\sqrt2}\cos u,
\end{align*}
and the sums are $A$, $A + C$ and $C$ respectively.
\end{proof}

\begin{Remark}\label{rem:det-oneray}
The resonance family alone has indicator $h_\pi$, with
$h_\pi(0) = -\beta/\sqrt2$ and $h_\pi(\pi) = \beta/2$. The reflected
family contributes $h_{3\pi/5}(0) = 0$ and
$h_{3\pi/5}(\pi) = \beta/2$. Thus the growth along the positive axis
is the same with or without the second family, which is why the
one-ray computation of Appendix~\ref{app:det} (Route~$\alpha$)
returns the correct constant; the growth along the zero ray is not,
and the measured corner height $h(\pi) = \beta$ below is twice the
one-ray value.
\end{Remark}

The measurements that follow show that the divisor of $D$ realises
the indicator \eqref{eq:det-threearc} with
$\beta = B(\tfrac34, \tfrac32)$. For large $|a|$ this is now proved:
Corollary~\ref{cor:det-bs} places all zeros of large modulus near the two
rays, with counting function $(\beta/2\pi)r^{5/4} + O(1)$ on each, and
derives the indicator of $D$ directly; the measurements test it at
finite radius.
The indicator of $D$ was measured, numerically, on the annuli
$14\le|a|\le22$ and $10\le|a|\le30$ (argument-principle counts on 24
sectors with adaptive boundary sampling; 2400 angular points for $h$;
completely-regular-growth collapse consistent with the finite-radius
$\log 2$ term plus $O(R^{-5/2})$). At $R=30$ it is captured to
$1.4\times10^{-4}$ (rms $6\times10^{-5}$) away from the two walls, and
to $3\times10^{-3}$ within $0.05$ of them, where the corner is smoothed
over an angle $\sim(\rho\beta R^{5/4})^{-1}$, by the three-arc closed
form
\[
  h_R(\theta) \;=\; \frac{\log 2}{R^{5/4}} \;+\;
  \begin{cases}
    A(\theta), & 0 \le \theta \le \tfrac{3\pi}{5},\\[2pt]
    A(\theta) + C(\theta), & \tfrac{3\pi}{5} < \theta < \pi,\\[2pt]
    C(\theta), & \pi \le \theta < 2\pi,
  \end{cases}
  \qquad
  \begin{aligned}
    A(\theta) &= \beta \cos\bigl(\tfrac54\theta - \tfrac{3\pi}{4}\bigr),\\
    C(\theta) &= \beta \cos\bigl(\tfrac54\theta - \tfrac{5\pi}{4}\bigr),
  \end{aligned}
\]
with $A = \Re\, Z(\gamma_-)$ (anchored at $\theta = 0$ by
\eqref{eq:det-singlecycle}, $Z(\gamma_-) = \beta e^{5i\pi/4}
a^{5/4}$) and $C = \Re\, Z(\gamma_+)$,
$Z(\gamma_+) = \beta e^{3i\pi/4} a^{5/4}$ --- the conjugate
vanishing cycle on the turning-point pair $\{0, +i\sqrt a\}$, the
monodromy image of $\gamma_-$ around $a = 0$ --- including the
finite-radius constant of Proposition~\ref{prop:det-log2}. The two
charges are everywhere perpendicular,
$Z(\gamma_+)/Z(\gamma_-) = e^{-i\pi/2}$: a property of the
symmetric slice which makes the visibility transition of one cycle
($\Re Z$ crossing zero) fall exactly on the BPS ray of the other.
Exactly two walls appear, at $\theta = \tfrac{3\pi}{5}$ (where
$\Re Z(\gamma_+)$ crosses zero, equivalently
$Z(\gamma_-) \in \RR_{>0}$; the branch $C$ enters) and
$\theta = \pi$ (the mirror statement; $A$ exits), carrying three
zeros each on the inner annulus and eight each on the wider one ---
the latter matching the predicted count
$(\beta/2\pi)(R_2^{\rho} - R_1^{\rho}) = 7.998$.

On the two-cycle arc the data is the
transseries \eqref{eq:det-twoterm},
$\log D = Z(\gamma_-,\hb) + \kappa_0 + \log(1 + \sigma\,
e^{Z(\gamma_+,\hb)})$ with Stokes constant $\sigma = 1$, measured
numerically at $\hb = 1$, proved near the wall at power rate
(Theorem~\ref{thm:det-twoterm}) and, with Borel sums, beyond the Stokes ray
(Theorem~\ref{thm:det-stokes}): the zeros sit on the ray where the relative symbol
oscillates, quantised by $e^{Z(\gamma_+,\hb)} = -1$ --- whence the
measured spacing coefficient $\beta$ (Corollary~\ref{cor:det-bs}).

The density law is proved for large $|a|$ by Corollary~\ref{cor:det-bs}, and for every zero
by the census of Theorem~\ref{thm:det-census} below; numerically it is checked as follows. Sector counts
give the jump $2\pi\rho N/(R_2^\rho-R_1^\rho) = 1.146$ and $1.198$ on
the two annuli; the spacing of the located zeros gives
$\rho\,d_c = 1.1979$ on both walls; one-sided slope fits give $1.22$
(fit-window limited); all against
$\rho\beta = \tfrac54 B(\tfrac34, \tfrac32) = 1.19814$. The independently located zeros of the second family are the
reflections $\omega^{-1}\bar a_n$ of the resonance zeros to
$6\times10^{-14}$, as Lemma~\ref{lem:det-reflection} requires, and
both families approach their rays exponentially fast in $n$. More
strongly, for every $n \ge 0$ the disc $|a| < \rho_n$,
$\beta\rho_n^{5/4} = 2\pi(n+1)$, contains exactly $2(n+1)$ zeros, all
simple and all in the two families, and the zero set of $D(\cdot,0)$ is
$\{a_n\} \cup \{\omega^{-1}\bar a_n\}$ (Theorem~\ref{thm:det-census},
computer-assisted): the effective Liouville--Green bound of
Lemma~\ref{lem:det-lg-eff} and the $T$-system locate every zero with
$|a| \ge \rho_0 = 4.5006$ in a disc of radius at most $0.117$,
decreasing like $|a|^{-3/2}$, around a Bohr--Sommerfeld point, and a
certified argument-principle count on one polygon settles
$|a| < \rho_0$. The zeros lie in the sectors
$\pi\le\arg a\le\tfrac{19\pi}{15}$ and
$\tfrac\pi3\le\arg a\le\tfrac{3\pi}{5}$ to which \cite[Prop.~3.1]{Nis}
confines them, on the inner edge of each. Figure~\ref{fig:zeros}
shows both families, the rays and the sectors. The outer slopes vanish at both walls, the wall-defining branch
being extremal on its ray. A polished zero on the complex wall,
$a = -6.21603 + 19.13098\,i$ (argument $\tfrac{3\pi}{5}$ to
$5 \times 10^{-5}$), has modulus $20.11550$, matching the
resonance-ray quantisation
$\beta |a|^{5/4} + \hb^2 B(\tfrac14,\tfrac12)|a|^{-5/4}/16
= 2\pi(n + \tfrac12)$ at $n = 6$ ($20.11551$) to six digits: the
rotated family carries the identical Bohr--Sommerfeld constants,
including the $\hb^2$ term, as the $\mu_5$ covariance requires. The ray $\theta = \tfrac{9\pi}{5}$, where $Z(\gamma_+)$ is real
\emph{negative} --- the relative symbol maximally suppressed ---
shows a smooth minimum $h = -\beta$ and \emph{no} zeros: the class
of that ray is $-\gamma_+$, the negative of the visible cycle itself,
so the pairing $\langle \gamma_{\mathrm{vis}}, \gamma\rangle$ of
Conjecture~\ref{conj:jumps} vanishes and no jump is predicted, as
seen directly in the data. The
composite structure --- the visible set changing by exactly the
added branch at its BPS ray --- is the indicator-level shadow of
Conjecture~\ref{conj:jumps}, and the verified density law
$N_{\mathrm{ray}}(R) = (R^{\rho}/2\pi\rho)\,
[h'(\theta^+) - h'(\theta^-)]$ is the Levin/Poincar\'e--Lelong
transfer statement on the slice.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{fig-zeros.pdf}
\caption{Zeros of $D(a)=D(a,0)$ on the symmetric slice $b=0$,
computed numerically (\S\ref{subsec:det-wallmap}). Filled circles: the resonance
zeros $a_n$; open triangles: the independently located reflected zeros
$\omega^{-1}\bar a_n$; $n=0,\dots,78$, that is, all $158$ zeros in
$|a|<\rho_{78}\approx148.4$ (dotted circle); by
Theorem~\ref{thm:det-census} these are all zeros in that disc. Solid rays: $\arg a=\pi$ and the wall $\arg a=\tfrac{3\pi}{5}$;
dashed: the Stokes ray $\arg a=\tfrac{\pi}{5}$ of $\log D$
\eqref{eq:det-singlecycle}, \eqref{eq:det-twoterm}. Shaded: the sectors
$S_1=\{\pi\le\arg a\le\tfrac{19\pi}{15}\}$ and
$S_2=\{\tfrac\pi3\le\arg a\le\tfrac{3\pi}{5}\}$ of \cite[Prop.~3.1]{Nis};
the zeros lie on their inner edges. Panel~(b) enlarges the box in~(a).
Data: the zero list of \S\ref{subsec:det-numerics}, in the ancillary
files.}
\label{fig:zeros}
\end{figure}

\subsection{Consequences for the zeta normalisation}
\label{subsec:det-zeta}

At $a = 0$ the two boundary solutions are the same Bessel solution
($y_0 \propto x^{1/2} K_{1/5}(\tfrac25 x^{5/2})$), so the lateral
determinant is exactly computable:
\begin{equation}\label{eq:det-D0}
  D(0) \;=\; (\omega^{-2} - 1)\, y_0(0)\, y_0'(0)
  \;=\; \frac{1 - \omega^{-2}}{\sin(\pi/5)}
  \;=\; 4\cos(\tfrac\pi5)\, e^{i\pi/10},
  \qquad |D(0)| = 1 + \sqrt5
\end{equation}
(a certified enclosure of $D(0)$, of relative radius $4\times10^{-25}$,
contains this value; note $\Im D(0) = 1$ exactly, the identity
$4\cos\tfrac\pi5 \sin\tfrac\pi{10} = 1$). From the
$\Gamma$-closed forms of $y_0(0)$ and $y_0'(0)$ in
\S\ref{subsec:det-numerics}, $y_0(0)\,y_0'(0) = -1/\sin(\pi/5)$ and
the identities \eqref{eq:det-D0} are machine-checked. This is a classical
value: $D(0)=C_0(0,0)\,W[y_1,y_2](0)$ with $W[y_1,y_2](0) =
2e^{-i\pi/10}$ and $C_0(0,0)=1+\omega$ \cite[Thm.~23.1]{Sib}, as
quoted in \cite{Nis}; compare the Bessel-function evaluations in
\cite{Vor99}.

The divisor entering $\zeta_D$ is larger than the eigenvalue ray. By
Lemma~\ref{lem:det-reflection} it contains, with the resonance family
$\{a_n\}$, the reflected family $\{\omega^{-1}\bar a_n\}$ on the ray
$\arg a = \tfrac{3\pi}{5}$, and these two families account for all
zeros (Theorem~\ref{thm:det-census}, computer-assisted). On $b=0$ each zero $a_n$ is the
pole $t^*=2^{1/5}a_n$, $h=0$, of a tronqu\'ee Painlev\'e~I solution
(\S\ref{subsec:det-divisor}).

The reflection symmetry gives $\zeta_D$ one further property. The
divisor is $\iota$-invariant and
$-\iota(\rho) = \omega^{-1}\,\overline{\lambda_\rho}$, so, with
$\omega^s = e^{2\pi i s/5}$,
\begin{equation}\label{eq:det-zeta-refl}
  \zeta_D(s) \;=\; \omega^{s}\; \overline{\zeta_D(\bar s)} ,
\end{equation}
first for $\Re s > \tfrac54$ and then by continuation, to any
connected, conjugation-invariant domain containing that half-plane on
which $\zeta_D$ is holomorphic. By Proposition~\ref{prop:det-log2}
below, such a domain is $\{\Re s > -\tfrac54\}\setminus\{\tfrac54\}$,
which contains $0$ and $1$; by Theorem~\ref{thm:det-lg}(ii) it extends
to the complement in $\CC$ of the real poles $s = \tfrac54 - \tfrac52 k$
(\S\ref{subsec:det-elem}). The principal branches are respected: for
$\lambda \ne 0$ the identity
$(\omega^{-1}\bar\lambda)^{-s} = \omega^{s}\,\overline{\lambda^{-\bar s}}$
holds whenever $\arg\lambda < \tfrac{3\pi}{5}$, and by the sectors of
\cite[Prop.~3.1]{Nis} every $\lambda_\rho$ has
$\arg\lambda_\rho \in [-\tfrac{2\pi}{3}, -\tfrac{2\pi}{5}] \cup
[0, \tfrac{4\pi}{15}]$, inside that range; numerically, the
$\lambda_\rho$ lie on the rays $\arg\lambda = 0$ and
$\arg\lambda = -\tfrac{2\pi}{5}$, up to exponentially small widths.
Differentiating
\eqref{eq:det-zeta-refl} at $s = 0$ with \eqref{eq:det-zeta0}, and
evaluating it at $s = 1$, gives
\begin{equation}\label{eq:det-zeta-real}
  \zeta_D'(0) \in \RR, \qquad
  \zeta_D(1) \in e^{i\pi/5}\,\RR .
\end{equation}
Finally, by Theorem~\ref{thm:det-lg} and the exact formula for
$\log\Delta_\zeta$ in the proof of Lemma~\ref{lem:det-mellin}, the
zeta-normalised determinant $\Delta_\zeta$ of \eqref{eq:det-zetanorm}
carries no $\log a$, $a^0$ or $a^1$ term in its large-$a$ expansion.

\begin{Lemma}[The strip between $S_0$ and $S_2$]\label{lem:det-strip}
Let $b = 0$, $a > 0$ and $\hb > 0$. The quadratic differential
$Q_0\,dx^2$, $Q_0 = x^3 + ax$, has no saddle connection of phase
zero, and the Stokes curves issuing from its turning points end in
the sectors
\[
  0 \colon\; S_0,\, S_2,\, S_3; \qquad
  i\sqrt a \colon\; S_0,\, S_1,\, S_2; \qquad
  -i\sqrt a \colon\; S_3,\, S_4,\, S_0 .
\]
In particular there is a strip domain $\Sigma$ of trajectories
joining $S_0$ to $S_2$, bounded by the Stokes curves from $0$ and
from $i\sqrt a$ to these two sectors; it is the only strip domain
joining $S_0$ to $S_2$. On $\Sigma$, and for both
signs, the hypotheses of the existence theorem
\cite[arXiv v2, Thm.~5.2]{Nik} for exact WKB solutions are satisfied.
\end{Lemma}

\begin{proof}
Between $0$ and $\pm i\sqrt a$ the values of $\int\!\sqrt{Q_0}\,dx$
along all paths are $\pm e^{\pm 3i\pi/4}\beta a^{5/4}/2$ plus periods
$mZ(\gamma_+) + nZ(\gamma_-)$ (Appendix~\ref{app:det}), whose
imaginary parts are $\tfrac{\beta a^{5/4}}{\sqrt2}(\pm\tfrac12 + k)$,
never zero; so no saddle connection ends at $0$. A saddle connection
between $i\sqrt a$ and $-i\sqrt a$ would therefore cross the real axis
away from $0$, and not on the positive axis, which is a trajectory.
But no trajectory of phase zero from $i\sqrt a$ meets the negative
axis: for $x_0 < 0$, continuing through the upper half-plane,
$\Im \int_{i\sqrt a}^{x_0}\sqrt{Q_0}\,dx
= \mp\bigl(\tfrac{\beta a^{5/4}}{2\sqrt2}
+ \int_{x_0}^{0}\sqrt{|Q_0|}\,dx\bigr) \neq 0$, and by conjugation
the same holds from $-i\sqrt a$. So there is no saddle connection. The positive real axis, on which $Q_0 > 0$, is
the Stokes curve from $0$ into $S_0$. The configuration is invariant
under complex conjugation, and no Stokes curve meets the real axis
away from $0$: it cannot cross the positive axis, which is a
trajectory, and a trajectory crossing the negative axis, where
$Q_0 < 0$, is its own conjugate, so that a Stokes curve doing so
would be a saddle connection. A saddle-free polynomial differential
of degree three has five half-plane domains, one for each pair of
adjacent sectors and each bounded by two Stokes curves from a single
turning point, and two strip domains, each bounded on either side by
two Stokes curves from a single turning point \cite{BS}. If the
Stokes curve leaving $0$ into the upper half-plane ended in $S_1$,
the two non-real curves from $0$ would bound one side of a strip
joining $S_1$ to $S_4$, whose other side would be a single turning
point sending curves into both half-planes, which is excluded. So it
ends in $S_2$; with the positive axis it bounds one side of a strip
joining the non-adjacent sectors $S_0$ and $S_2$, whose other side
can only be $i\sqrt a$, and the third curve from $i\sqrt a$ ends in
$S_1$. The remaining assertions follow by conjugation. The other
strip domain is the complex conjugate of $\Sigma$, which joins $S_0$
to $S_3$, so $\Sigma$ is the only strip domain joining $S_0$ to
$S_2$. (A numerical
trace of the nine curves confirms the configuration.)

For the last statement, the equation has $p = 0$ and
$q = -Q_0$ independent of $\hb$, so the leading discriminant of
\cite{Nik} is $D_0 = 4Q_0$. The strip $\Sigma$ is simply connected
and free of turning points, and the rays of either sign from its
points are complete, tending to infinity in $S_0$ or in $S_2$.
Condition~(1) of \cite[arXiv v2, Thm.~5.2]{Nik} asks that
$D_0^{-1/2}\,\partial_x \log D_0 = Q_0'/2Q_0^{3/2}$ be bounded
on the tails of these rays; it is $O(|x|^{-5/2})$ at infinity and
the tails stay away from the turning points. Condition~(2) is vacuous
for coefficients independent of $\hb$ \cite[arXiv v2, Example~5.5]{Nik}. This is
the situation of Koike--Sch\"afke: the Borel summability of WKB
solutions on the Stokes regions of a polynomial potential is shown in
\cite[arXiv v2, Cor.~5.29, Rem.~5.37, Prop.~5.38]{Nik} to follow from
that theorem, the pole at infinity being admitted as an infinite
critical point. This last statement is not used in
Theorem~\ref{thm:det-lg}, which needs only the strip $\Sigma$.
\end{proof}

\begin{Proposition}[The elementary-factor constant]
\label{prop:det-log2}
Let $b = 0$ and $\hb = 1$. Then $\zeta_D$ is meromorphic on
$\Re s > -\tfrac54$, with a single simple pole at $s = \tfrac54$ of
residue $\tfrac{5\sqrt2}{8\pi}\beta e^{i\pi/4}$. It is regular at
$s = 0, 1$, and $\zeta_D(0) = 0$. For the WKB-normalised logarithm $L$
of Appendix~\ref{app:det-lg},
$L = \log 2 + \tfrac{i\pi}{10} + \log\Delta_\zeta$ on $[0,\infty)$, so
$D = 2e^{i\pi/10}\Delta_\zeta$. In particular $\kappa_1 = 0$,
$\zeta_D(1) = D'(0)/D(0)$, $e^{\kappa_0} = 2e^{i\pi/10}$, and
$|D(a)| = 2\,|\Delta_\zeta(a)|$.
\end{Proposition}

\begin{proof}
$D$ is entire of order $\tfrac54$ \cite{Sib} and zero-free on
$[0,\infty)$ \cite[Prop.~5.1]{Nis}. Theorem~\ref{thm:det-lg} gives the
hypothesis of Lemma~\ref{lem:det-mellin} with $N = 1$,
$\nu_0 = \delta = \tfrac54$, $c_0 = -\beta e^{i\pi/4}$,
$\kappa = \log 2 + \tfrac{i\pi}{10}$, $\theta_* = \tfrac{2\pi}{5}$ and
$A = (5V)^{4/5}$. The residue is
$\tfrac{\sin(5\pi/4)}{\pi(-1/4)}c_0'$ with $c_0' = -\tfrac5{16}c_0$. It
agrees with the counting functions $(\beta/2\pi)r^{5/4}$ of the two
families of \S\ref{subsec:det-wallmap}.
\end{proof}

The proof uses neither exact WKB solutions nor the numerics: the
cycle $\gamma_-$ and the phase $e^{i\pi/10}$ are derived in the proof
of Theorem~\ref{thm:det-lg}, not read off from
\eqref{eq:det-singlecycle}. By Lemma~\ref{lem:det-reflection},
$\zeta_D(1) = D'(0)/D(0)$ lies on the line $e^{i\pi/5}\RR$. By the
weighted covariance $\zeta_{D,\hb}(s) = \hb^{-4s/5}\zeta_{D,1}(s)$ of
\S\ref{subsec:det-elem}, the statements about $\zeta_D$ hold at every
$\hb > 0$, and $\zeta_D'(0)$ does not depend on $\hb$.

\begin{Corollary}[Golden ratio]\label{cor:det-golden}
Let $b = 0$, $\hb = 1$ and $\varphi = \tfrac{1+\sqrt5}{2}$.
\begin{enumerate}[label=(\roman*)]
\item $e^{-\zeta_D'(0)} = \varphi$; that is,
$\Re\zeta_D'(0) = -\log\varphi$ and
$\zeta_D'(0) = -\log\varphi - 2\pi i n$, where $n \in \ZZ$ is defined
by $L(0) = \log(2\varphi) + \tfrac{i\pi}{10} + 2\pi i n$.
\item $n = 0$, so that
\begin{equation}\label{eq:det-golden}
  \zeta_D'(0) \;=\; -\log\frac{1 + \sqrt5}{2}
  \;\approx\; -0.4812118251 ,
  \qquad
  \kappa_0 \;=\; \log 2 + \frac{i\pi}{10} \pmod{2\pi i},
\end{equation}
the second half being Proposition~\ref{prop:det-log2}. Each of the
following implies $n = 0$, and (Z) holds by \cite[Prop.~3.1]{Nis}
and, independently, by the computer-assisted
Theorem~\ref{thm:det-census}:
\begin{itemize}
\item[(Z)] $D$ has no zeros with $-\tfrac{2\pi}{5} \le \arg a \le 0$. By
Lemma~\ref{lem:det-reflection} and Theorem~\ref{thm:det-lg} this is
equivalent to the absence of zeros in the compact set
$\{0 < |a| \le a_*,\ -\tfrac\pi5 \le \arg a \le 0\}$,
$a_*^{5/4} = V/\log\tfrac32$;
\item[(W)] for some $a_1$ with $a_1^{5/4} > 5V$, the continuous
argument $\vartheta$ of $D$ on $[0, a_1]$ with
$\vartheta(0) = \tfrac{\pi}{10}$ satisfies
$|\vartheta(a_1) - \Im Z_0(\gamma_-)(a_1) - \tfrac{\pi}{10}| < \pi - 5Va_1^{-5/4}$.
\end{itemize}
\end{enumerate}
Under (Z), moreover, \eqref{eq:det-zeta-refl} holds on
$\{\Re s > -\tfrac54\}\setminus\{\tfrac54\}$.
\end{Corollary}

\begin{proof}
(i) At $a = 0$,
$-\zeta_D'(0) = \log\Delta_\zeta(0) = L(0) - \log 2 - \tfrac{i\pi}{10}$
by Proposition~\ref{prop:det-log2}, and
$D(0) = 2\varphi e^{i\pi/10}$ by \eqref{eq:det-D0}.
(ii) Under (Z), $\arg\lambda_\rho < \tfrac{3\pi}{5}$ for all $\rho$.
This is the hypothesis of the principal-branch identity behind
\eqref{eq:det-zeta-refl}, which therefore continues to the connected,
conjugation-invariant domain of Proposition~\ref{prop:det-log2}. At
$s = 0$, with $\zeta_D(0) = 0$, it gives
$\zeta_D'(0) = \overline{\zeta_D'(0)}$, so $n = 0$; at $s = 1$ it gives
$\zeta_D(1) = \omega\overline{\zeta_D(1)}$. The reflection $\iota$
preserves $|a|$ and maps $\{-\tfrac\pi5 \le \arg a \le 0\}$ onto
$\{-\tfrac{2\pi}5 \le \arg a \le -\tfrac\pi5\}$, and
Theorem~\ref{thm:det-lg} excludes zeros with $|a| > a_*$ and
$|\arg a| < \tfrac{2\pi}{5}$; this gives the reduction. The sectors
$\tfrac\pi3 \le \arg a \le \tfrac{3\pi}5$ and
$\pi \le \arg a \le \tfrac{19\pi}{15}$ of \cite[Prop.~3.1]{Nis} miss
$\{-\tfrac{2\pi}5 \le \arg a \le 0\}$, so (Z) holds. Under (W),
$\Im L = \vartheta + 2\pi n$ on $[0, a_1]$, while
$|\Im L(a_1) - \Im Z_0(\gamma_-)(a_1) - \tfrac{\pi}{10}| \le 5Va_1^{-5/4}$
by \eqref{eq:lg-log}. So $2\pi|n| < \pi$.
\end{proof}

Each of (Z) and (W) is also a finite computation: an argument-principle
count on the boundary of a compact set, or an enclosure of $\arg D$ on
a compact interval. With validated numerics either one would give a
computer-assisted proof of $n = 0$ independent of \cite{Nis}. For
(Z) this is now done: by the computer-assisted
Theorem~\ref{thm:det-census} every zero lies at $a_0$, $\iota a_0$ or in
one of the discs $U_n$, $\iota U_n$ near the rays
$\arg a = \tfrac{3\pi}{5}$ and $\pi$, none of them in
$-\tfrac{2\pi}{5} \le \arg a \le 0$. The same theorem shows that $D$ has no
zeros on $[0,\infty)$, the input \cite[Prop.~5.1]{Nis} of
Proposition~\ref{prop:det-log2}, so this proof of $n = 0$ uses
\cite{Nis} nowhere. For (W) this is done as well, computer-assisted,
with $a_1 = 20$. A certified enclosure of the continuous argument of $D$ on
$[0, 20]$, by Taylor models on $80$ subintervals, on each of which the
values of $D$ lie in a disc that excludes $0$, gives
$|\vartheta(20) - \Im Z_0(\gamma_-)(20) - \tfrac{\pi}{10}| \le 0.01$. Since
$V \le \bar V$ and $20^{5/4} > 5\bar V$ (Lemma~\ref{lem:det-lg-eff}), the
right side of (W) is at least $\pi - 5\bar V\,20^{-5/4} > 2.64$. With
Lemma~\ref{lem:det-lg-eff}, which excludes zeros with $a \ge 2.372$, the
enclosure also shows that $D$ has no zeros on $[0,\infty)$. This is a
second proof of $n = 0$, independent of Theorem~\ref{thm:det-census} and
of \cite{Nis}. It rests on the certified bound on $V$ of
Lemma~\ref{lem:det-lg-eff}, on the evaluator of
\S\ref{subsec:det-numerics} and on Arb \cite{Arb}; the code, the
certificate and a checker are in the ancillary files.

As the two families exhaust the divisor
(Theorem~\ref{thm:det-census}),
$\zeta_D(s) = \zeta_{\mathrm{res}}(s) +
\omega^s\, \overline{\zeta_{\mathrm{res}}(\bar s)}$ with
$\zeta_{\mathrm{res}}(s) = \sum_n (-a_n)^{-s}$ the zeta function of
the resonance family, first for $\Re s > \tfrac54$. If $\zeta_{\mathrm{res}}$ continues to a
neighbourhood of $s = 0$, then $\Re\zeta_{\mathrm{res}}(0) = 0$ by \eqref{eq:det-zeta0}, and
\eqref{eq:det-golden} reads
$2\Re\, \zeta_{\mathrm{res}}'(0) + \tfrac{2\pi}{5}\Im\zeta_{\mathrm{res}}(0) = -\log\tfrac{1+\sqrt5}{2}$.

By the computer-assisted bound of \S\ref{subsec:det-numerics},
$L(a) - Z(\gamma_-,\hb)(a)|_{\mathrm{lt}}$ equals $\log 2 + i\pi/10$ to
$3.2\times10^{-15}$ on $20 \le a \le 200$, consistent with the Proposition
and the Corollary. The remaining datum of the normalisation is
\[
  \zeta_D(1) = \frac{D'(0)}{D(0)}
  = -0.942613348945294690 - 0.684848685474313781\,i ,
\]
where the first equality is $\kappa_1 = 0$ and the digits are certified: a
second-order jet of $D$ at $a = 0$, computed in ball arithmetic with the
evaluator of \S\ref{subsec:det-numerics}, encloses $\zeta_D(1)$ with
radius below $10^{-22}$; the code, the certificate and a checker are in the
ancillary files. By Lemma~\ref{lem:det-reflection}, $\zeta_D(1)$ lies on the
line $e^{i\pi/5}\,\RR$. The enclosure is consistent with this: the
imaginary part of $e^{-i\pi/5}\zeta_D(1)$ is within $3\times10^{-23}$ of
$0$, and the ratio of the imaginary and real parts of $\zeta_D(1)$ is
$0.7265425280\ldots = \tan\tfrac\pi5$ to $20$ digits. Hence
$\zeta_D(1) = -1.16513417579511393118\, e^{i\pi/5}$. For the assembly step
$\kappa_1$ plays no role ($\kappa_1 = 0$ only normalises
$\zeta_D(1)$): in the $\mu_5$-assembly
$\prod_{k \in \ZZ_5} D(\omega^{-2k} a)$ of Sibuya-normalised
determinants the linear terms cancel identically, whatever $\kappa_1$
($\sum_k \omega^{-2k} = 0$, the mechanism of
Proposition~\ref{prop:det-elem}), so, by
Proposition~\ref{prop:det-log2}, the
assembled determinant is canonically normalised with constant
$5\kappa_0 = \log 32 + i\pi/2$ modulo $2\pi i$ (to the accuracy
quoted above).

\subsection{The Painlev\'e~I dictionary along a trajectory}
\label{subsec:det-divisor}

This subsection recalls the dictionary between \PI\ poles and cubic
oscillators, with each step proved or cited, and identifies the zeros of $D$ on the
symmetric slice. We write \PI\ as $q'' = 6q^2 + t$, with Hamiltonian
$H = \tfrac12 q'^2 - 2q^3 - tq$, so that $H' = -q$ along solutions; this is
the normalisation of \cite[(2.2)]{Kap04}, whose $x$ is our $t$, and
\cite{Mas} uses $y'' = 6y^2 - z$, $y(z) = q(t)$, $z = -t$. At a pole $t^*$ of a \PI\ solution,
with $s = t - t^*$,
$q = s^{-2} - \tfrac{t^*}{10}s^2 - \tfrac16 s^3
+ h\,s^4 + \cdots$; the lower coefficients are forced, $h$ is
free (which is machine-checked for the expansion truncated after the
$h$ term), and every $(t^*,h) \in \CC^2$ is the \emph{pole datum} of exactly one
solution: this is Painlev\'e's theorem in the form of \cite[Lemma~3]{Mas}, transported by
$z = -t$. At the pole the apparent singularity of the SL-form Lax
operator escapes to infinity and the operator degenerates to an
undeformed cubic. Its finite part is that of $H$: integrating $H' = -q$
termwise gives $H = s^{-1} + H_0 + O(s^3)$, and in
$H = \tfrac12 q'^2 - 2q^3 - (t^* + s)q$ the coefficient of $s^0$ is
$\tfrac12\cdot 2\cdot(-2)(4h) = -8h$ from $\tfrac12q'^2$, $-2\cdot 3h = -6h$
from $-2q^3$ (the only nonzero product of three terms of total degree $0$
is $s^{-2}\cdot s^{-2}\cdot hs^4$), and $0$ from $-(t^*+s)q$, as $q$ has no
$s^0$ or $s^{-1}$ term; so $H_0 = -14h$, and the limit potential is
$4x^3 + 2t^*x - 28h$, i.e.\
\begin{equation}\label{eq:det-dict-PI}
  a = 2^{-1/5}\, t^*, \qquad b = -28 \cdot 2^{-4/5}\, h
\end{equation}
in our normalisation.

By \cite[Thm.~2(ii)--(iv)]{Mas}, transported by $z = -t$, the oscillator
at $(a,b)$ of \eqref{eq:det-dict-PI} carries the monodromy data of the solution
with pole datum $(t^*,h)$: the limits $\Psi_k$ at the pole of the second
components of the solutions of the Lax pair, normalised as there, are entire
solutions of the limit equation, subdominant on $\arg\lambda = \tfrac{2\pi k}{5}$ in
its variable $\lambda = 2^{-2/5}x$, with
$\Psi_{k-1} = \Psi_{k+1} + s_k\Psi_k$, where $s_k$ are the Stokes multipliers of the
solution \cite[(2.5)]{Kap04} (Masoero's $\sigma_k$). These do not depend on $t$
\cite[Lemma~2(i)]{Mas}, so the oscillators
attached to the poles of one \PI\ solution have the same
multipliers $s_k$. We use Sibuya's normalisation,
\[
  C_k(a,b) = \frac{W[y_k,y_{k+2}]}{W[y_{k+1},y_{k+2}]},\qquad
  y_k = C_k\,y_{k+1} + c\,y_{k+2},
\]
so that $C_k(a,b) = C_0(\omega^{-2k}a,\omega^{-3k}b)$ and
$C_0(a,0) = D(a)/W[y_1,y_2]$ \cite{Sib,Nis}; the adjacent Wronskians
$W[y_k,y_{k+1}] = 2i\,\omega^{-k}e^{-i\pi/5}$ do not depend on $(a,b)$.
A zero $a_n$ of $D$ is therefore a point where $C_0$ vanishes, and the
\PI\ solution with pole datum $(t^*,h) = (2^{1/5}a_n, 0)$ has $C_0=0$ at
every pole: a solution with a vanishing Stokes multiplier is
tronqu\'ee, with algebraic asymptotics in the two closed sectors
adjacent to the corresponding ray. In the notation of \cite{Kap04},
for the same equation $q'' = 6q^2 + t$, his $x$ being our $t$, the
multiplier $s_k$ belongs
to the ray $\arg\lambda = \tfrac{2\pi k}{5}$ of the spectral plane, and
$C_k$ corresponds to $s_{k+1}$. Indeed, the ray $\arg\lambda = \tfrac{2\pi k}{5}$ is the
centre of $S_k$, and subdominant solutions are unique up to a factor, so
$y_k(x) = c_k\Psi_k(2^{-2/5}x)$ with $c_k \ne 0$. The relation of the $\Psi_k$ then
gives $y_k = (c_k/c_{k+1})\,s_{k+1}\,y_{k+1} + (c_k/c_{k+2})\,y_{k+2}$, and as
$y_{k+1}$, $y_{k+2}$ are independent, comparison with $y_k = C_k\,y_{k+1} + c\,y_{k+2}$ gives
$C_k = (c_k/c_{k+1})\,s_{k+1}$. So $C_k = 0$ if and only if $s_{k+1} = 0$, at every
pole datum of the solution. \cite[Thms.~2.2, 2.3]{Kap04} prove the
tronqu\'ee property for $s_0 = 0$, in the sectors
$\tfrac{3\pi}{5}\le\arg t\le\pi$ and $\pi\le\arg t\le\tfrac{7\pi}{5}$,
and the rotation symmetry \cite[(2.16b), Rem.~2.4]{Kap04} carries it
to $s_1 = 0$, that is to $C_0 = 0$, in the sectors
$-\tfrac{3\pi}{5}\le\arg t\le-\tfrac{\pi}{5}$ and
$-\tfrac{\pi}{5}\le\arg t\le\tfrac{\pi}{5}$. The poles, in particular
the points $2^{1/5}a_n$, lie asymptotically in
$\tfrac{\pi}{5} < \arg t < \tfrac{7\pi}{5}$. Consequently the curve
$\{C_0 = 0\}\subset\CC^2_{(a,b)}$ is the union of the pole data of the
one-parameter family of tronqu\'ee solutions with $C_0 = 0$, and
\emph{the zeros of $D$ on $b=0$ are the poles with $h=0$ of these
tronqu\'ee solutions}.

We checked this numerically at $40$ digits. From the pole datum of
$a_1$ the neighbouring poles and the multipliers there are
\begin{center}
\begin{tabular}{r@{\quad}r@{\quad}r@{\quad}r@{\quad}r@{\quad}c}
$j$ & $t^*_j$ & $h_j$ & $a_j$ & $b_j$ & $|C_0|$ \\[2pt]
$-3$ & $-12.26172$ & $+0.40216$ & $-10.67445$ & $-6.46744$ & $1\times10^{-23}$\\
$-2$ & $-10.64736$ & $+0.25947$ & $-9.26906$ & $-4.17268$ & $1\times10^{-24}$\\
$-1$ & $-8.94939$ & $+0.12457$ & $-7.79090$ & $-2.00325$ & $2\times10^{-26}$\\
$0$ & $-7.12973$ & $0$ & $-6.20679$ & $0$ & $1\times10^{-36}$\\
$+1$ & $-5.09337$ & $-0.10837$ & $-4.43404$ & $+1.74277$ & $2\times10^{-26}$
\end{tabular}
\end{center}
(the $t^*_j$ carry imaginary parts $\approx -2.5\times10^{-5}$, the $h_j$
parts $\lesssim 2\times10^{-7}$), while at all five poles
$C_1 = -0.8090868-0.5878360\,i$, $C_2=C_3=\omega^{-2}$ and
$C_4 = (6.982499+5.072619\,i)\times10^{-5}$ to $10^{-23}$. The same
holds for the pole data of $a_0$, $a_2$ and $\omega^{-1}\bar a_1$, with
$|C_4| = 0.053$ and $1.6\times10^{-7}$ for $n=0,2$, and with $C_1$ and
$C_4$ exchanged for the reflected zero. (Beyond the long pole-free
stretch of the tronqu\'ee solution, $t\gtrsim -5$ along the real
direction, $40$ digits do not suffice to stay on the same solution, and
those poles are not reported.) The real seed $(2^{1/5}\Re a_1, 0)$,
used in an earlier version of this paper, gives a different solution,
with $|C_0|=0.500$ and $|C_4| = 8.63\times10^{-5}$ at all seven poles
reached ($j = -3, \dots, +3$; the poles at $j = +2, +3$ are
$t^* = 2.71827$ and $5.93656$): it is near-tronqu\'ee, not
tronqu\'ee, which explains the small values observed there; it does not
verify a divisor identity. The pole data of a generic \PI\ solution do
not lie on the zero divisor of $D$: for instance
$C_0(0,0) = 1+\omega \neq 0$, \ie\
$D(0,0) = 4\cos(\pi/5)e^{i\pi/10} \neq 0$, although $(0,0)$ is a pole
datum. All values in this paragraph are numerical; their reading
rests on the dictionary above.

\subsection{Summary and remaining steps}\label{subsec:det-status}

Appendix~\ref{app:det} supports the leading dictionary
\eqref{eq:det-dict} (two routes, three data points), the symplectic
constant \eqref{eq:app-symp} (residue and Legendre; the Legendre route
machine-checked), and
$\kappa_{\log} = 0$; on the positive symmetric slice,
Appendix~\ref{app:det-lg} proves the complex form to all orders
(Theorem~\ref{thm:det-lg}). This section adds the following.
\begin{itemize}
\item The quantum periods recalled from \cite{IMS} in the form
\eqref{eq:det-Z2red}, with the coefficient of $Z_4$ corrected, the
Poisson form \eqref{eq:det-Z2} (Remark~\ref{rem:det-poisson}), the
coefficient identified with the linear term of the Joyce function
(Remark~\ref{rem:det-joyce}), and the all-orders dictionary
\eqref{eq:det-dict2} on the slice; the modulus version
\eqref{eq:det-hbcorr} agrees by two routes.
\item Exactness of the perturbative corrections: every $Z_{2k}$ is a
first-order operator applied to $Z_0$
(Proposition~\ref{prop:det-allorders},
Corollary~\ref{cor:det-flat}), and the divisor current
\eqref{eq:det-PL} with its heuristic semiclassical density.
\item The elementary-factor analysis: by Theorem~\ref{thm:det-lg}
and the Mellin lemma (Lemma~\ref{lem:det-mellin}),
$\zeta_D$ is meromorphic on $\CC$ with at most simple poles, at
$s = \tfrac54 - \tfrac52 k$, and $\zeta_D(0) = 0$, so the zeta
normalisation has no logarithmic anomaly; the $a$-linear ambiguities cancel by $\mu_5$-equivariance;
and the matching reduces to a single constant plus a
$\Theta_0$-selection (Proposition~\ref{prop:det-elem}).
\item Numerical verification on the symmetric slice of the period
constants, of the $Z_2$ and $Z_4$ coefficients and of the
single-cycle and two-term asymptotics \eqref{eq:det-singlecycle},
\eqref{eq:det-twoterm}, and a computer-assisted bound, $3.2\times10^{-15}$
on $20 \le a \le 200$, for the quantum period truncated after $Z_{16}$
(\S\ref{subsec:det-numerics}).
\item The $A_2$ $T$-system of $D$ (Lemma~\ref{lem:det-tsystem}) and from
it, with Theorem~\ref{thm:det-lg} and the reflection, the two-term
formula \eqref{eq:det-twoterm} near and beyond the wall
$\arg a = \tfrac{3\pi}{5}$ and the single-cycle form on
$-\pi < \arg a < \tfrac{3\pi}{5}$, at power rate
(Theorem~\ref{thm:det-twoterm}).
\item The structure of the zero divisor on the slice: the reflection
identity (Lemma~\ref{lem:det-reflection}), the two-ray indicator
(Lemma~\ref{lem:det-tworay}) and the density law; for large $|a|$, the
two families, the Bohr--Sommerfeld rule with Maslov constant
$\tfrac12$ to every order, the exact zero count and the indicator of
$D$ (Corollary~\ref{cor:det-bs}); and, computer-assisted, the complete
census of the zeros: exactly the two families, all simple, in explicit
discs, with $2(n+1)$ zeros in $|a|<\rho_n$ for every $n$, from an
explicit Liouville--Green bound (Lemma~\ref{lem:det-lg-eff},
Proposition~\ref{prop:det-zeros-eff}, Theorem~\ref{thm:det-census}).
\item The matching constant
$\kappa_0 = \log 2 + i\pi/10$ of the Sibuya normalisation
(Proposition~\ref{prop:det-log2}), the value
$\zeta_D'(0) = -\log\tfrac{1+\sqrt5}{2}$
(Corollary~\ref{cor:det-golden}, with the zero sectors of
\cite[Prop.~3.1]{Nis}, or independently with
Theorem~\ref{thm:det-census}), and the canonical normalisation of
the $\mu_5$-assembly, with constant $\log 32 + i\pi/2$
(\S\ref{subsec:det-zeta}); all four constants are also confirmed
numerically.
\item The zeros of $D$ on $b=0$ as the poles with $h = 0$ of tronqu\'ee
\PI\ solutions, from \cite{Mas,Kap04}, with the finite part $-14h$ and the
correspondence $C_k \leftrightarrow s_{k+1}$ proved, checked at 40
digits (\S\ref{subsec:det-divisor}).
\end{itemize}
The expansion is Borel summable in the large parameter $a^{5/4}/\hb$, along the
direction $0$ of its Borel plane and in a strip about it
(Proposition~\ref{prop:det-borel}), and, with the $T$-system, in every direction
off the Stokes ray and its mirror image; across the Stokes ray the Borel sums jump
by $\log(1 + e^{Z(\gamma_+)})$, with Stokes constant $1$, and on it the weight of
$e^{Z(\gamma_+)}$ is exactly $\tfrac12$ (\S\ref{subsec:lg-stokesray}:
Theorem~\ref{thm:det-stokes}, Corollary~\ref{cor:sr-median}), which settles
the coefficients $\tfrac12$ and $1$ of $e^{Z(\gamma_+)}$ on
$\tfrac\pi5 \le \arg a < \tfrac{3\pi}{5}$ in the Borel-sum sense. For least-term
truncation the imaginary part of the remainder on the ray is a positive saw-tooth of
order $e^{Z(\gamma_+)}|a|^{-5/8}$, and near the ray the coefficient of
$e^{Z(\gamma_+)}$ follows Berry's error function (\S\ref{subsec:lg-leastterm}:
Theorem~\ref{thm:lt-ray}, Corollary~\ref{cor:lt-berry}). Off
the slice, the all-orders asymptotics hold on the explicitly defined region
$\mathcal R$ of Definition~\ref{def:det-R}, with its description near the slice valid on the
disc of Lemma~\ref{lem:det-disc}, and the expansion is Borel summable at every point with
$\Delta \ne 0$, in the direction of every admissible phase, with $\hb$ on the universal cover of $\CC^\times$ (for $\hb > 0$ itself, on $\mathcal R$)
(\S\ref{subsec:lg-offslice}: Theorem~\ref{thm:det-lg-b}, Lemma~\ref{lem:det-phase},
Proposition~\ref{prop:det-borel-b}). Remaining, as directions for a sequel: on the slice,
the singularities of the Borel transform at $nt_0$, $n \ge 2$, its higher sheets and
the full resurgent structure, at the wall
$\arg a = \tfrac{3\pi}{5}$ and its images a description at the level of Borel sums
(at power rate it is Theorem~\ref{thm:det-twoterm}), the comparison of truncation with the Borel
sum away from the ray, the positivity of the coefficients on the ray between
$k = 120$ and the large-order threshold, and effective constants for the least-term remainder (Remarks~\ref{rem:sr-scope},
\ref{rem:lt-positivity} and~\ref{rem:lt-scope}); off it, the chamber atlas of
two- and three-term formulas, the walls of marginal stability and the census of the
zeros beyond $\mathcal R$ (Remark~\ref{rem:det-b-scope}); and, for the assembly
step of \S\ref{subsec:det}, the singular-to-smooth transfer that would
identify the Quillen (Chern) curvature with the semiclassical average
of the divisor current \eqref{eq:det-PL}. For reference, with
$\beta = B(\tfrac34,\tfrac32) \approx 0.958512$, the verified
asymptotics at $\hb = 1$ on the symmetric slice reads
\[
  \log |D(a)| \;=\; -\frac{\beta}{\sqrt2}\, a^{5/4} \;+\; \log 2
  \;+\; \frac{B(\tfrac14,\tfrac12)}{16\sqrt2}\, a^{-5/4}
  \;+\; O(a^{-15/4}),
  \qquad a \to +\infty,
\]
proved in Theorem~\ref{thm:det-lg}(ii), with $N = 2$; with the terms
through $Z_{16}$ the expansion reproduces $\log D$ on $20 \le a \le 200$
to $3.2\times10^{-15}$ by a computer-assisted bound
(\S\ref{subsec:det-numerics}).

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\section{Outlook}\label{sec:outlook}

The paper has mapped two programs onto explicitly solvable models,
and we close by listing their next steps in order.

\emph{The chamber program.} Theorem~\ref{thm:entry} establishes the
finite-time statement along the glued quantum paths of
\S\ref{subsec:entry}, including the natural glued path of
Proposition~\ref{prop:natural-tail}, which lifts the quantum central
charge itself: past a finite time, given by the entry criterion
of Proposition~\ref{prop:entry-criterion}, the stability conditions are split
sectorial and the stable spectrum is constant for all later times
(Theorem~\ref{thm:entry}(1), (2)). With Propositions~\ref{prop:terminality}
and~\ref{prop:fourfold-single-scale}, which exclude a refinement of the limiting
decomposition within $\AX$, this
makes the dynamical protection of the $K3$ atom a theorem along those paths.
The outstanding content is recorded in
Conjecture~\ref{conj:chamber} and
Remark~\ref{rem:proof-structure}: the wall layer, that is, the
interpretation of the discrete heart-tilts between the geometric end
and the sectorial tail as walls, with the binding-object decays and
their Jordan--H\"older factors and the sharp entry time;\footnote{For
$\PP^1$, this is the difference between tracking exceptional objects
and the binding objects of Proposition~\ref{prop:P1-entry}.} the reconciliation of the natural and the
Kuznetsov orderings; and, on the quantum side, the non-semisimple
isomonodromic deformation asked for in \cite[Question~4.8]{KRZ}.
The reconciliation contains the question raised in
\cite[\S4.4]{KRZ}, which we state here for the natural
decomposition of Proposition~\ref{prop:natural-sod}.

\begin{Question}\label{ques:krz}
Does the glued region of the natural decomposition
\[
  \mathbb{D}_\theta = \bigl\langle \mathcal{O}(-1),\, \AX,\,
  \mathcal{O},\, \mathcal{O}(1)\bigr\rangle
  = \bigl\langle S(\mathcal{O}(2)),\, \AX,\,
  \mathcal{O},\, \mathcal{O}(1)\bigr\rangle
\]
of a cubic fourfold (Proposition~\ref{prop:natural-sod}),
or of $\langle \mathcal{O}(1), \mathrm{Ku}(Y)(2), \mathcal{O}(2)\rangle$
of a cubic threefold (Remark~\ref{rem:natural-sod-threefold}), contain geometric
stability conditions?
\end{Question}
By Proposition~\ref{prop:krz-selection}, such conditions must lie
outside the selection region, that is, with
$\Ext^1(\mathcal{A}_i, \mathcal{A}_j) \neq 0$ for some $i < j$ between the factor hearts. For
the fourfold and the threefold, Corollaries~\ref{cor:fourfold-reduction}
and~\ref{cor:threefold-reduction} reduce the coarsened question to the
stability of $\mathcal{O}(-1)$ for one geometric condition glued from
the Kuznetsov ordering, whose existence is Hypothesis~(G$_4$),
respectively (G$_3$). Whether these hypotheses hold is a prior
question for this program (Remark~\ref{rem:G-status}): the reductions
above, the geometric end of the wall layer, and
Conjectures~\ref{conj:threefold} and~\ref{conj:chamber} depend on it.
A positive
answer would show that the obstacle in \cite[\S4.4]{KRZ} is
technical. A negative answer would make the Kuznetsov ordering
geometrically distinguished among the interior orderings. The blow-ups
of $X$, and the hypotheses, questions and wall structures of this
paragraph for the cubics themselves, will be treated separately.

For the threefold, (G$_3$) holds if \eqref{eq:G3-inequality} holds for
one $(\alpha,\beta)$ (Remark~\ref{rem:G3}). For the fourfold, let $\iota^!$ be the right
adjoint of the inclusion of $\AX$, and $K^x$, $N_x$, $\Phi$,
$\sigma_\alpha$ as in Proposition~\ref{prop:fourfold-obstruction}.

\begin{Question}\label{ques:G4}
Let $X$ be a smooth cubic fourfold containing no plane and $\tau$ in the
$\widetilde{GL}{}^+_2(\RR)$-orbit of $\Phi^*\sigma_\alpha$, normalised
so that $K^x$ has phase $2$. Is
$\varphi^+_\tau(\iota^!\mathcal{O})<0$,
$\varphi^+_\tau(\iota^!\mathcal{O}(1))<1$ and
$\varphi^+_\tau(\iota^!\mathcal{O}(2))<2$?
\end{Question}
These bounds hold exactly when $\iota^!\mathcal{B}\subset
\mathcal{P}_\tau(\le s)$ for some $s\in[1,2)$, where
$\mathcal{B}=\langle\mathcal{O}[2],\mathcal{O}(1)[1],\mathcal{O}(2)
\rangle$, and the condition does not depend on the point of the orbit.
In that case $\tau$, with heart $\mathcal{P}_\tau(s,s+1]\ni K^x$,
glues with the condition on $\langle\mathcal{O},\mathcal{O}(1),
\mathcal{O}(2)\rangle$ with heart $\mathcal{B}$ and
$W(\mathcal{O}(1)[1])=W(\mathcal{O}[2])=-1$,
$W(\mathcal{O}(2))=re^{i\pi\varepsilon}$, $r\gg0$; by
Lemma~\ref{lem:glued-geometric} the glued condition is geometric, so a
positive answer would supply Hypothesis~(G$_4$). These phases violate
the strict inequalities \eqref{eq:nu-phases}, but they can be moved
without changing the heart $\mathcal{B}$, hence the gluing, and the same
argument applies as long as the phase of $\mathcal{O}(2)$ stays below the
other two and below $2-s$, and $|W(\mathcal{O}(2))|\gg0$, which does not
change the phases: with $\theta\in(0,\pi/6)$ fixed, choose
$b=\varphi(\mathcal{O}(2))<2-s$ first, then $a+1$ and $c+2$ as in
\eqref{eq:nu-phases}. So a positive answer would supply (G$_4$) through a
condition of the form required in Proposition~\ref{prop:twisted-path}(b).
For another heart
$\mathcal{B}\ni N_x$ with $\Hom(\mathcal{O}_x,\mathcal{B})=0$, the same
argument needs in addition a stability function on $\mathcal{B}$ in
which $N_x$ is stable, of phase less than that of $K^x$, with proper
quotients of phase larger than that of $\mathcal{O}_x$.

\emph{The analytic program.} The models prescribe an ordered sequence
of calculations. First, the chamber layer needs to be
made spectral: for the two-well operator of the $\PP^1$ mirror
($W = x + q/x$), the entry wall of
Proposition~\ref{prop:P1-entry} should appear as a spectral flow.
The delocalization of the low-lying solitonic modes of $D_W^2$ in the
$tt^*$ geometry \cite{CV} needs to be examined
as the ray parameter passes $t_0$. Second,
the regional picture needs to be made asymptotic: the mass table of
\S\ref{sec:product} prescribes that the heat kernel of the resonant
product weight the two degenerate wells at polynomial order against
the exponential weights of the isolated wells, with the crossover
$t_1 \sim 1/\varepsilon$ of \S\ref{sec:epsilon} appearing as the
scale at which the two nearby wells resolve.
The nested-scale
structure of the augmented boundary can then be read
off from heat-kernel asymptotics
in the theta-summable framework of \cite{GS}. Third, the
tau/determinant identification of \S\ref{subsec:det} should be
carried out, with the $A_2$ case as the theorem to attempt. On the
symmetric slice its perturbative layer is now under analytic control
(\S\ref{sec:detline}, Appendix~\ref{app:det-lg}): the WKB asymptotics
to all orders, the constants $\log 2$ and
$\zeta_D'(0) = -\log\tfrac{1+\sqrt5}{2}$ (Corollary~\ref{cor:det-golden},
with the zero sectors of \cite[Prop.~3.1]{Nis}, or with the
computer-assisted Theorem~\ref{thm:det-census}, which gives the
zero-free sector it needs independently of \cite{Nis}), the two-term
formula and the Bohr--Sommerfeld rule through the $T$-system, the
census of the zeros, the first sheet of the Borel plane, with the jump
of Conjecture~\ref{conj:jumps} on the slice, Stokes constant $1$, across
the Stokes ray $\arg a = \tfrac\pi5$ and the median weight exactly
$\tfrac12$ on it (Theorem~\ref{thm:det-stokes},
Corollary~\ref{cor:sr-median}), and the imaginary part of the
least-term remainder on that ray, a positive saw-tooth of order
$e^{Z(\gamma_+)}|a|^{-5/8}$ (Theorem~\ref{thm:lt-ray}; the value of about
$0.1\,e^{Z(\gamma_+)}$ seen in \S\ref{subsec:det-numerics} reflects the
sampling at integer $|a|$, Remark~\ref{rem:lt-measured}). Off the slice,
the all-orders asymptotics hold on the explicitly defined region
$\mathcal R$, which contains a conic neighbourhood of every closed subsector
of the slice sector $-\pi < \arg a < \tfrac{3\pi}{5}$, with its description
near the slice valid on the disc of Lemma~\ref{lem:det-disc}
(Theorem~\ref{thm:det-lg-b}), and the
expansion is Borel summable at every point with $\Delta \ne 0$, in the
direction of every admissible phase, with $\hb$ on the universal cover of $\CC^\times$ (for $\hb > 0$ itself, on $\mathcal R$) (Lemma~\ref{lem:det-phase},
Proposition~\ref{prop:det-borel-b}).
Three problems remain, as directions for a sequel. The first lies beyond
every power of $a$ (Remarks~\ref{rem:sr-scope} and~\ref{rem:lt-scope}):
the singularities of the Borel transform at $nt_0$, $n \ge 2$, its higher
sheets and the full resurgent structure; at the wall
$\arg a = \tfrac{3\pi}{5}$ and its images, where
Theorem~\ref{thm:det-twoterm} gives the two-term formula at power rate, a
description at the level of Borel sums; the comparison of
truncation with the Borel sum off the ray, carried out only within an
angle $O(|a|^{-5/8})$ of it (Corollary~\ref{cor:lt-berry}); beyond that
angle the numerics of \S\ref{subsec:det-numerics} support the coefficient
$1$ to $3\times10^{-10}$; the positivity
of the coefficients $\mathsf a_k$ on the ray for $120 < k < k_0$
(Remark~\ref{rem:lt-positivity}); and effective constants for the
least-term bound. The second is the case $b \ne 0$ beyond $\mathcal R$:
the chamber atlas of two- and three-term formulas, the walls of marginal
stability, and the census and Bohr--Sommerfeld rule of the zeros over
the $(a,b)$-plane (Remark~\ref{rem:det-b-scope}). The third is
the identification of the smooth Quillen curvature with the
semiclassical divisor current (see below).
Further off-slice analysis, and parts of the first problem, will appear separately.
The proposed calculations are independent and
self-contained. Together, they would constitute the analytic
half of a dictionary whose categorical half is studied in
\S\S\ref{sec:P1}--\ref{sec:cubic}; the bridge between the two halves
remains exploratory. On the formal side, part~(ii) of Theorem~\ref{thm:det-lg} is
formalized at every order in release 4.0.0, with Dunster's
theorem and Lemma~\ref{lem:det-lg-coeff} as hypotheses. These, the analytic steps of
part~(i) not yet covered by the Lean (the strip, its trajectory and the limits at its ends,
the contour deformation and Sibuya's asymptotics along the trajectory), and the analytic
parts of the later results of Appendix~\ref{app:det-lg} remain to be formalized.

Beyond the perturbative layer, the numerics of
\S\ref{subsec:det-numerics} makes the nonperturbative structure of
the determinant directly visible: the zeros acquire widths
$\Im a_n = O(e^{-\beta|a_n|^{5/4}/\hb})$ exactly on the active ray
where the real cycle $\gamma_1$ supports a saddle connection. We
record the expected interpretation as a conjecture.

\begin{Conjecture}[Nonperturbative jumps of the determinant line]
\label{conj:jumps}
Fix $\hb > 0$ and let $D^{+}$ and $D^{-}$ denote the lateral Borel
resummations, just anticlockwise and just clockwise of the active ray
$\ell_\gamma = \RR_{>0}\, Z(\gamma)$ of a BPS class $\gamma$ of the
$A_2$ structure, at a point where $\gamma$ is the only active class on
$\ell_\gamma$, of the all-orders determinant--period dictionary
$\log D \sim \hb^{-1} Z(\gamma_{\mathrm{vis}}, \hb) + \kappa_0$
of \S\S\ref{subsec:det-qp}--\ref{subsec:det-flat}, with
$\gamma_{\mathrm{vis}}$ the visible cycle at the ray. Then the
discontinuity is the Delabaere--Dillinger--Pham automorphism
attached to $\gamma$ with the Kontsevich--Soibelman weighting of
the $A_2$ BPS spectrum ($\Omega(\gamma) = 1$ on the active
classes):
\[
  \log D^{+} - \log D^{-}
  \;=\; \Omega(\gamma)\,
  \langle \gamma_{\mathrm{vis}}, \gamma \rangle\,
  \log\!\bigl(1 + e^{-\mathcal V_\gamma}\bigr),
\]
where $\mathcal V_\gamma = \hb^{-1} Z(\gamma, \hb) = Z(\gamma)/\hb
+ O(\hb)$ is the resummed WKB period of $\gamma$, so that
$e^{-\mathcal V_\gamma}$ is the Voros symbol $V_\gamma(\hb)$ of
\S\ref{subsec:wkb}, exponentially small on $\ell_\gamma$. On a wall of
marginal stability, where several classes are active on the same ray,
the jump is expected to be the composition of these automorphisms in the
order of the rays of an adjacent chamber, either chamber giving the same
map by the pentagon identity, and not the sum of the single-class terms
with the Voros symbols taken on one side of the ray. The displayed formula is the Delabaere--Dillinger--Pham form of the jump; in the
twisted-torus variables of \eqref{eq:jump} the same factor reads
$1 - x_\gamma$, the sign being absorbed by the twisted torus
\cite{BrRH}. On the positive symmetric slice at
$\arg a = \tfrac{\pi}{5}$ one has $\gamma = -\gamma_+$,
$\gamma_{\mathrm{vis}} = \gamma_-$ and
$\langle \gamma_-, -\gamma_+ \rangle = \langle \gamma_1, \gamma_2
\rangle = 1$ (continuation to $\arg a = \pi$ carries
$\gamma_+, \gamma_-$ to $\gamma_1, \gamma_2$), and at $\hb = 1$,
where \eqref{eq:det-twoterm} is stated, the display is the jump
recorded there; this case is proved (Theorem~\ref{thm:det-stokes}(iii)).
Moreover, the nonperturbative
completion of the determinant line is the Riemann--Hilbert problem
of the Joyce structure of \cite{BrMa}, with (i) the linearisation
in $\hb$ of the jump given by the Joyce-function identity of
Remark~\ref{rem:det-joyce}; (ii) the leading instanton on the
eigenvalue ray reproducing the resonance widths
$\Im a_n = O(e^{-\beta |a_n|^{5/4}/\hb})$ measured in
\S\ref{subsec:det-numerics}; and (iii) the composition of the
jumps around a generic point given by the pentagon identity, the
$A_2$ wall-crossing formula.
\end{Conjecture}

Proving the conjecture would close the loop between the two halves of the
$A_2$ dictionary: the determinant line, constructed from spectral
data alone, would carry precisely the Stokes automorphisms that
define the Riemann--Hilbert side, making the tau/determinant
identification an equivalence of resurgent structures rather than
an equality of functions. With the identification of the determinant line with
the JLO cochain, it is the target of a sequel. On the symmetric slice the two-term formula
\eqref{eq:det-twoterm}, with Stokes constant $1$, is the trace of the
conjectured jump across $\arg a = \tfrac{\pi}{5}$: measured from the ray
on, and proved near and beyond the wall $\arg a = \tfrac{3\pi}{5}$
(Theorem~\ref{thm:det-twoterm}), where the term is no longer
exponentially small; in the Borel plane, the jump itself is proved on the
Stokes ray, with Stokes constant $1$ (Theorem~\ref{thm:det-stokes},
Remark~\ref{rem:sr-scope}). For the
two-parameter Painlev\'e~I tau function via topological recursion and
the exact WKB Stokes data of the cubic oscillator see \cite{Iwa20}; for
Joyce structures and poles of Painlev\'e equations, including the role
of the zero-section, see \cite{BrDM}.

\paragraph{The Quillen transfer.}
By the weight quasi-homogeneity, the $\hb \to 0$ concentration of
the divisor current $[\operatorname{div} D]$ on
anti-Stokes walls is equivalent, at $\hb = 1$, to \emph{radial}
equidistribution of the zeros of the entire function $D$ on the
symmetric slice.  This is Levin's completely-regular-growth
density law: zeros concentrate on the rays where the indicator
$h(\theta)$ has corners, with counting
$N_{\mathrm{ray}}(R) = (R^{5/4}/2\pi\rho)\,[h'(\theta^+) -
  h'(\theta^-)]$, with $\rho=\tfrac54$.

On the symmetric slice this density law is proved for large $|a|$
(Corollary~\ref{cor:det-bs}) and verified in
\S\ref{subsec:det-wallmap}: the sector counts, the one-sided slopes of
the indicator, and the spacings of the zeros on both walls agree with
the jump law, and the indicator is the two-ray form of
Lemma~\ref{lem:det-tworay}. What remains is the statement off the
slice, and the smooth form of the curvature.

The proposed route is then through classical technology:
Levin--Pfluger equidistribution driven by coefficient-uniform upper
bounds of Sibuya type, with Jensen-lower-bound no-mass-loss
supplied by the resonance lattice itself.

The points requiring
care are the wall junctions -- the image of the discriminant
$\Delta = 0$ (parabolic-cylinder local model) and the $\mu_5$ fixed
point -- and the smooth $\partial\bar\partial$-anomaly of the zeta metric, a
one-dimensional computation of Burghelea--Friedlander--Kappeler
type whose first input is the first-kind derivative identity
$\partial_b z_i = \omega_i$, with $z_i = Z(\gamma_i)$ and $\omega_i$
as in Remark~\ref{rem:det-joyce}.

The multi-ray divisor structure established
in \S\ref{subsec:det-wallmap} and the single-cycle weights of
\eqref{eq:det-singlecycle} caution that wall multiplicities must
be assigned per escape sector.

Both approaches converge on the same picture.
The rigidity of the $K3$
atom over moduli and the dynamical protection of its spectrum are one
fact seen from the regional and the chamber perspectives respectively
(Remark~\ref{rem:rigidity}); the analytic program, if completed,
would exhibit the same fact as the stability of the
localized heat-kernel data of the degenerate critical locus.

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%

%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%%
\appendix
\section{The resonant product in detail}\label{app:product}

This appendix carries out, in full, the computations underlying
\S\S\ref{sec:product}--\ref{sec:epsilon}. Throughout,
$X = \PP^1\times\PP^1$ with mirror superpotential
$W(x,y) = x + q_1/x + y + q_2/y$ on $(\CC^\times)^2$, and we write
$m = \sqrt{q}$ for a fixed branch at the resonance $q_1 = q_2 = q$.

\subsection{Critical points and Hessians}\label{app:hess}

In the logarithmic coordinates $\xi = \log x$, $\eta = \log y$, in which
the holomorphic volume form $\frac{dx}{x}\wedge\frac{dy}{y} = d\xi
\wedge d\eta$ is translation-invariant,
\[
  W = e^\xi + q_1 e^{-\xi} + e^\eta + q_2 e^{-\eta}, \qquad
  \partial_\xi W = e^\xi - q_1 e^{-\xi}, \qquad
  \partial_\xi^2 W = e^\xi + q_1 e^{-\xi},
\]
and similarly in $\eta$; the mixed derivative vanishes. Critical points
are $e^\xi = s_1\sqrt{q_1}$, $e^\eta = s_2\sqrt{q_2}$ with
$s_i \in \{\pm\}$. At the resonance,
\[
  \partial_\xi^2 W\big|_{x = s_1 m} = s_1 m + q\,(s_1 m)^{-1}
  = 2 s_1 m,
\]
so at the vacuum labeled $(s_1, s_2)$,
\begin{equation}\label{eq:app-hess}
  u_{(s_1,s_2)} = 2m(s_1 + s_2), \qquad
  \det \operatorname{Hess}_{\log} W = (2s_1 m)(2 s_2 m)
  = 4\, s_1 s_2\, m^2 ,
\end{equation}
reproducing the table of \S\ref{sec:product}: outer vacua
$(\pm,\pm)$ with $u = \pm 4m$ and positive Hessian determinant
$4m^2$; middle vacua $(\mp,\pm)$ with $u = 0$ and
\emph{negative} determinant $-4m^2$. The middle critical points are
nondegenerate --- only the critical \emph{values} coincide.

\subsection{Saddle asymptotics and the mass/phase table}
\label{app:saddle}

For the thimble $\Gamma$ through a nondegenerate critical point
$p$ with value $u$, stationary phase in the coordinates
$(\xi,\eta)$ gives, along the ray \eqref{eq:ray},
\begin{equation}\label{eq:app-saddle}
  Z_t = \int_\Gamma e^{-W/z}\, d\xi\wedge d\eta
  \;=\; (2\pi z)\,
  \bigl(\det\operatorname{Hess}_{\log}W(p)\bigr)^{-1/2}
  e^{-u t e^{-i\theta}}\bigl(1 + O(1/t)\bigr),
\end{equation}
the factor $(2\pi z)^{n/2}$ of \eqref{eq:saddle} appearing with
$n = 2$. With $|z| = 1/t$:
\begin{itemize}
\item Outer vacua: $|(2\pi z)(4m^2)^{-1/2}| = \pi/(mt)$, so
$|Z_t| = (\pi/mt)\, e^{\mp 4mt\cos\theta}$ for
$u = \pm 4m$, and lifted phase
$\pi\varphi_t = \arg(\text{prefactor}) - t\,
\mathrm{Im}(u e^{-i\theta}) = \pm 4mt\sin\theta + O(1)$.
\item Middle vacua: by \eqref{eq:prodZ},
$Z_t = 2K_0(we^{-i\pi})\,2K_0(w) = i\pi z/m \cdot (1 + O(1/t))$, which
fixes the branch of $(-4m^2)^{-1/2}$ in \eqref{eq:app-saddle} as
$+i/(2m)$: modulus $\pi/(mt)$, decaying \emph{polynomially}, with
phase constant up to $O(1/t)$.
\end{itemize}
This is the three-scale mass table of \S\ref{sec:product}:
exponentially light, polynomially massless, exponentially heavy, with
phase slopes $+4m\sin\theta/\pi$, $0$, $-4m\sin\theta/\pi$.

\subsection{The swap symmetry and the degenerate class}
\label{app:swap}

The swap $\tau(x,y) = (y,x)$ is an automorphism of
$\PP^1\times\PP^1$ with $\tau^*\mathcal{O}(1,0) = \mathcal{O}(0,1)$,
and it exchanges the quantum parameters $(q_1, q_2)$. At
$q_1 = q_2$ it preserves the small quantum product (Gromov--Witten
invariants are functorial under automorphisms), hence the quantum
connection, its fundamental solutions, and the
$\widehat{\Gamma}$-integral structure; therefore
\[
  Z_t(\mathcal{O}(0,1)) = Z_t(\tau^*\mathcal{O}(1,0))
  = Z_t(\mathcal{O}(1,0)) \qquad \text{identically in } t.
\]
(Directly: by \eqref{eq:prodZ} the two sides are
$Z^{(1)}_t(\mathcal{O}(1))Z^{(2)}_t(\mathcal{O})$ and
$Z^{(1)}_t(\mathcal{O})Z^{(2)}_t(\mathcal{O}(1))$, equal at
$q_1=q_2$.) Consequently
$Z_t(\delta) \equiv 0$ for
$\delta = [\mathcal{O}(1,0)] - [\mathcal{O}(0,1)]$, and the central
charge factors through $K_0/\langle\delta\rangle$. The support
property then forbids semistable objects of class
$k\delta \neq 0$; the obvious object
$\mathcal{O}(1,0)\oplus\mathcal{O}(0,1)[1]$ of class $\delta$ has
summands of phases $\varphi$ and $\varphi + 1$ and indeed is never
semistable.

\subsection{The K\"unneth tables}\label{app:kunneth}

By K\"unneth,
$\RHom(\mathcal{O}(a,b), \mathcal{O}(c,d)) \cong
H^\bullet(\PP^1, \mathcal{O}(c-a)) \otimes
H^\bullet(\PP^1, \mathcal{O}(d-b))$, and
$H^\bullet(\PP^1, \mathcal{O}(-1)) = 0$. The forward morphisms
(concentrated in degree $0$) and the vanishing backward twists are:
\begin{center}
\footnotesize
\begin{tabular}{llll}
\hline
pair (from, to) & twist & $\RHom$ & \\
\hline
$\mathcal{O} \to \mathcal{O}(1,0)$, $\mathcal{O} \to \mathcal{O}(0,1)$
  & $(1,0)$, $(0,1)$ & $\CC^2$ (deg $0$) & forward \\
$\mathcal{O}(1,0) \to \mathcal{O}(1,1)$,
$\mathcal{O}(0,1) \to \mathcal{O}(1,1)$
  & $(0,1)$, $(1,0)$ & $\CC^2$ (deg $0$) & forward \\
$\mathcal{O} \to \mathcal{O}(1,1)$ & $(1,1)$ & $\CC^4$ (deg $0$) &
  forward \\
$\mathcal{O}(1,0) \leftrightarrow \mathcal{O}(0,1)$
  & $(-1,1)$, $(1,-1)$ & $0$ & orthogonal \\
$\mathcal{O}(1,0) \to \mathcal{O}$, $\mathcal{O}(0,1) \to \mathcal{O}$
  & $(-1,0)$, $(0,-1)$ & $0$ & backward \\
$\mathcal{O}(1,1) \to \mathcal{O}(1,0)$,
$\mathcal{O}(1,1) \to \mathcal{O}(0,1)$
  & $(0,-1)$, $(-1,0)$ & $0$ & backward \\
$\mathcal{O}(1,1) \to \mathcal{O}$ & $(-1,-1)$ & $0$ & backward \\
\hline
\end{tabular}
\end{center}
Every backward or orthogonal twist has a factor $\mathcal{O}(-1)$ in
one tensor slot, hence vanishing $\RHom$; this proves
Lemma~\ref{lem:ext} in tabulated form. In particular
$B = \langle \mathcal{O}(1,0)\rangle \oplus
\langle\mathcal{O}(0,1)\rangle$ is a completely orthogonal pair. (The
tables and these consequences are machine-checked, given
$H^\bullet(\PP^1, \mathcal{O}(n))$ and the K\"unneth formula.)

\subsection{Gluing inequalities and the entry time}\label{app:entry}

Since the collection is strong, its shifts
$\mathcal{O}[n_0], \mathcal{O}(1,0)[n_1], \mathcal{O}(0,1)[n_1],
\mathcal{O}(1,1)[n_2]$ form an Ext-exceptional collection precisely
when the shift decreases by at least one across each forward
morphism (\S\ref{subsec:background}):
$n_0 - n_1 \geq 1$ and $n_1 - n_2 \geq 1$, the middle pair imposing
no condition by orthogonality and the skip pair
$\mathcal{O} \to \mathcal{O}(1,1)$ being implied. Normalising the
heart to $\mathcal{P}((0,1])$, the simples sit at in-heart phases in
$(0,1]$, so the lifted phases satisfy
\[
  \gamma_1(t) = \varphi_t(B) - \varphi_t(\mathcal{O}) \in
  (n_0 - n_1 - 1,\; n_0 - n_1 + 1), \qquad
  \gamma_2(t) \in (n_1 - n_2 - 1,\; n_1 - n_2 + 1),
\]
so the Ext-exceptional (equivalently, Collins--Polishchuk) condition
holds, for a suitable rotation of the heart, on the resonant diagonal
$\gamma_1(t) = \gamma_2(t) = g$ as soon as $g > \tfrac12$; it
does not force $\gamma_i(t) > 1$. The inequalities
$\gamma_1(t) > 1$, $\gamma_2(t) > 1$ define the region of
Lemma~\ref{lem:prod-extent}, past which the path is sectorial.

More precisely, for the four-term collection with phases $0$, $g_1$,
$g_2$, $g_1 + g_2$ relative to $\mathcal{O}$ (away from resonance the
middle pair has gaps $g_1 \neq g_2$), write $n_{\mathcal{O}}$,
$n_{10}$, $n_{01}$, $n_{11}$ for the shifts. The Ext-exceptional
condition is $n_{\mathcal{O}} - n_{10},\ n_{\mathcal{O}} - n_{01},\
n_{10} - n_{11},\ n_{01} - n_{11} \geq 1$, and gluing requires the four
shifted phases to lie in one half-open window of length one. If
$g_1, g_2 < 1$ this forces the shifts $(2,1,1,0)$ up to translation and
the condition $2 - g_1 - g_2 < 1$; if $g_1, g_2 \geq 1$ the shifts
$n_{\mathcal{O}} - n_{10} = \lfloor g_1 \rfloor$,
$n_{\mathcal{O}} - n_{01} = \lfloor g_2 \rfloor$ and
$n_{\mathcal{O}} - n_{11} = \lfloor g_1 \rfloor + \lfloor g_2 \rfloor$
or $\lfloor g_1 \rfloor + \lfloor g_2 \rfloor + 1$, according as
$\{g_1\} + \{g_2\} < 1$ or not, always work; and if
$g_a \geq 1 > g_b$ a window exists exactly when $\{g_a\} < g_b$ or
$\{g_a\} > 1 - g_b$. This is the glued set of
Lemma~\ref{lem:prod-path}(3) (we also confirmed it by enumerating
shifts on a grid of $(g_1, g_2)$). On the diagonal it is
$\{g > \tfrac12\}$.

By \eqref{eq:prodZ}, $\gamma_1 \equiv \gamma_2 \equiv g$, the $\PP^1$
gap, with $g\to0^+$ as $t\to0$ and $g = st+\frac12+O(1/t)$
(Lemma~\ref{lem:gap-monotone}); the entry time of
Proposition~\ref{prop:prod-entry} is the unique $t_0$ with
$g(t_0)=1$.

\subsection{The walls and their Jordan--H\"older data}
\label{app:walls}

\emph{Channel $\mathcal{O} \leftrightarrow B$.} A section of
$\mathcal{O}(1,0)$ vanishes on a divisor $D_1 \in |h_1|$, a vertical
line $\{p\}\times\PP^1$, giving
$0 \to \mathcal{O} \to \mathcal{O}(1,0) \to
\mathcal{O}(1,0)|_{D_1} \to 0$; since $h_1 \cdot h_1 = 0$ the
restriction has degree zero, so the cokernel is
$\mathcal{O}_{D_1}$, of class $[\mathcal{O}(1,0)] - [\mathcal{O}]$
and Chern character $h_1$. Rotating gives the triangle
$\mathcal{O}(1,0) \to \mathcal{O}_{D_1} \to \mathcal{O}[1]$. At the
wall $\gamma_1 = 1$ the phases of $\mathcal{O}(1,0)$ and
$\mathcal{O}[1]$ align, $Z(\mathcal{O}_{D_1}) = Z(\mathcal{O}(1,0))
+ Z(\mathcal{O}[1])$ with equal arguments, and $\mathcal{O}_{D_1}$
is strictly semistable with JH factors
$\{\mathcal{O}(1,0), \mathcal{O}[1]\}$. The horizontal line sheaves
$\mathcal{O}_{D_2}$, $D_2 \in |h_2|$, of class
$[\mathcal{O}(0,1)] - [\mathcal{O}]$, satisfy the mirror-image
statement; by the exact locking of Appendix~\ref{app:swap} their
phases coincide with those of the $\mathcal{O}_{D_1}$ \emph{for all}
$t$, so both families die at the same wall: multiplicity two.

\emph{Channel $B \leftrightarrow \mathcal{O}(1,1)$.} A section of
$\mathcal{O}(0,1)$ vanishes on $D' \in |h_2|$, giving
$0 \to \mathcal{O}(1,0) \to \mathcal{O}(1,1) \to
\mathcal{O}(1,1)|_{D'} \to 0$ with restriction of degree
$h_1 \cdot h_2 = 1$: the cokernel is $\mathcal{O}_{D'}(1)$, of class
$[\mathcal{O}(1,1)] - [\mathcal{O}(1,0)]$, dying at
$\gamma_2 = 1$ with JH factors
$\{\mathcal{O}(1,1), \mathcal{O}(1,0)[1]\}$; again doubled by the
locking. Since $\gamma_1 \equiv \gamma_2$ at resonance, both channels
close at the same time $t_0$, the single wall of
Proposition~\ref{prop:prod-entry}, where the central charge has real
rank one.

\subsection{The deformation: exact splitting, two clocks, wall
splitting}\label{app:eps}

Set $q_1 = q e^{i\varepsilon}$, $q_2 = q$. The critical values
become $u_{(s_1,s_2)} = 2m(s_1 e^{i\varepsilon/2} + s_2)$
exactly, so the middle splitting is
\[
  \Delta u_B = u(\mathcal{O}(0,1)) -
  u(\mathcal{O}(1,0)) = 4m\bigl(e^{i\varepsilon/2} - 1\bigr)
  = 2im\varepsilon - \tfrac12 m\varepsilon^2 -
  \tfrac{i}{12} m\varepsilon^3 + O(\varepsilon^4),
\]
reproducing \eqref{eq:splitting}. (The cubic Taylor polynomial, with a
remainder bound $\tfrac{5}{384}|m|\varepsilon^4$ for
$|\varepsilon| \leq 2$, is machine-checked.) Projecting onto the ray:
\begin{align*}
  \mathrm{Im}\bigl(\Delta u_B\, e^{-i\theta}\bigr)
  &= 2m\varepsilon\cos\theta + \tfrac12 m\varepsilon^2\sin\theta
  + O(\varepsilon^3)
  && \Rightarrow \quad s_f = \tfrac{1}{\pi}\,
  \bigl|2m\varepsilon\cos\theta +
  \tfrac12 m\varepsilon^2\sin\theta\bigr|, \\
  \mathrm{Re}\bigl(\Delta u_B\, e^{-i\theta}\bigr)
  &= 2m\varepsilon\sin\theta - \tfrac12 m\varepsilon^2\cos\theta
  + O(\varepsilon^3),
\end{align*}
the phase clock \eqref{eq:phaseclock} and (twice) the mass clock
\eqref{eq:massclock}: individually, the middle values
$u \approx \pm i m\varepsilon$ give per-object mass rates
$\mathrm{Re}(\pm im\varepsilon\, e^{-i\theta}) = \pm
m\varepsilon\sin\theta$, so the two middle masses separate at
relative exponential rate $2m\varepsilon|\sin\theta|$ while each
drifts at $r_f = m\varepsilon|\sin\theta|$, the convention of
\eqref{eq:massclock}. Exactly,
$\operatorname{Im}(\Delta u_B e^{-i\theta})=4m(\sin\psi_1-\sin\psi_2)$
with $\psi_1=\psi+\varepsilon/2$, $\psi_2=\psi$, $\psi=-\theta$.

\emph{The crossover time.} Write
$\widehat g=g-\tfrac2\pi\operatorname{Im}w-\tfrac12$ for the deviation of the
$\PP^1$ gap from its asymptote, as a function of $w=\tau e^{i\psi}$ on the closed
upper half-plane $\overline H$ minus $0$. Then, with $\tau=2mt$, exactly
\[
  g_B(t)=\tfrac{4mt}{\pi}\,(\sin\psi_1-\sin\psi_2)
  +\widehat g(\tau e^{i\psi_1})-\widehat g(\tau e^{i\psi_2}),
\]
and the remainder is at most $\delta=|\varepsilon|/(4\pi s_{\min})$,
$s_{\min}=\min(\sin\psi_1,\sin\psi_2)$, for every $t>0$. Indeed
$\widehat g$ is harmonic on $H$, being the imaginary part of
$\tfrac1\pi\log\rho-\tfrac2\pi w$ up to a constant; it is continuous on
$\overline H\setminus\{0\}$ and bounded, as it tends to $-\tfrac12$ at $0$
and to $0$ at $\infty$ uniformly (both proofs of
Lemma~\ref{lem:gap-monotone}). So it is the Poisson integral of its
boundary values \cite[Ch.~7]{ABR}, which are $g(x)-\tfrac12\in(-\tfrac12,0)$
at $\pm x$, $x>0$, with $g(x)=\tfrac1\pi\arg(1+i\pi I_0(x)/K_0(x))$, the value at
$-x$ by the symmetry $F(-\bar w)=\overline{F(w)}$ of the function $F$ of that
proof. For the Poisson kernel
$P_w$ of $H$ and a unit vector $e$, $\partial_eP_w(t)=\tfrac1\pi\operatorname{Im}
\tfrac{e}{(t-w)^2}$, so $\int_\RR\partial_eP_w\,dt=0$ and
$\int_\RR|\partial_eP_w|\,dt=2/(\pi\operatorname{Im}w)$; as the boundary values
of $\widehat g+\tfrac14$ have modulus at most $\tfrac14$, differentiating under
the integral gives $|\partial_e\widehat g(w)|\le1/(2\pi\operatorname{Im}w)$, hence
$|\partial_\psi\widehat g(\tau e^{i\psi})|\le1/(2\pi\sin\psi)$. The mean value
theorem on $[\psi_2,\psi_1]$, where $\sin\ge s_{\min}$ by concavity on
$[0,\pi]$, gives the bound. Hence, if the exact clock
$\tfrac{4m}{\pi}|\sin\psi_1-\sin\psi_2|$, of which $s_f$ is the expansion, is
positive and $\delta<1$, the first time $t_1$ with $|g_B(t_1)|=1$ lies
within the factors $1\pm\delta$ of its reciprocal; as $\delta=O(\varepsilon)$
for fixed $\theta$, the internal gap reaches $1$ at
\[
  t_1 = \frac{\pi}{2m\varepsilon|\cos\theta|}
  \bigl(1 + O(\varepsilon)\bigr) \quad (\cos\theta \neq 0),
  \qquad
  t_1 = \frac{2\pi}{m\varepsilon^2|\sin\theta|}
  \bigl(1 + O(\varepsilon)\bigr) \quad (\cos\theta = 0),
\]
the second case because the leading imaginary part of
$\Delta u_B$ drops out of the phase projection at
$\cos\theta = 0$ and the $O(\varepsilon^2)$ real part takes over ---
formula \eqref{eq:t1}. \emph{Wall splitting:} by \eqref{eq:prodZ}
the channel-$1$ gaps are $\gamma(\mathcal{O}_{D_1}) = g(\psi_1)$ and
$\gamma(\mathcal{O}_{D_2}) = g(\psi_2)$, and the channel-$2$ gaps are
$g(\psi_2)$ for the class $[\mathcal{O}(1,1)] - [\mathcal{O}(1,0)]$ and
$g(\psi_1)$ for $[\mathcal{O}(1,1)] - [\mathcal{O}(0,1)]$, with
$\psi_1 = \psi + \varepsilon/2$, $\psi_2 = \psi$. By
Lemma~\ref{lem:gap-monotone} the walls therefore fall at exactly two
times, $2mt = \tau_0(\psi_1)$ and $2mt = \tau_0(\psi_2)$, each carrying
one channel-$1$ and one channel-$2$ destabilization: the single wall
of the resonance unfolds into two double walls, not four simple ones.
(An argument from $g_B(t_0) = s_f t_0 + O(\varepsilon)$ cannot decide
this, since $s_f = O(\varepsilon)$ as well.) The separation
$\tau_0(\psi_1) - \tau_0(\psi_2)$ is $O(\varepsilon)$, nonzero for
small $\varepsilon \neq 0$ by analyticity, $\tau_0$ being nonconstant
(\S\ref{sec:epsilon}), and $O(\varepsilon^2)$ at
$\cos\theta = 0$, where $\tau_0$ is stationary. (These two orders are
machine-checked given the smoothness of $\tau_0$; the nonvanishing
is not.)
\emph{Flicker times:} objects of mixed
middle class are direct sums $E_1[j] \oplus E_2[k]$ with $E_i$ in the
two orthogonal summands; such a sum is semistable for some $j,k$
exactly when the phases align up to shift, i.e.\ at the discrete times
$\{t : g_B(t) \in \ZZ\}$, asymptotically spaced $1/s_f$ apart, and is
never stable --- the content of Proposition~\ref{prop:not-a-wall}.

\section{The determinant--period check at leading order}\label{app:det}

We verify the consistency check (i) of \S\ref{subsec:det}, step (2),
at leading order in $\hb$, on the symmetric slice of
\S\ref{subsec:A2bps}. Fix $b = 0$ and treat $a$ as the spectral
parameter of the lateral problem for
$\hb^2 y'' = (x^3 + ax)\,y$, with boundary conditions subdominant
along the positive real axis (the sector $S_0$, reached through the
barrier $(s,\infty)$) and in the sector $S_2$ reached across the
finite barrier (the conjugate choice $S_{-2}$ yields the conjugate
determinant): a resonance-type problem. By \cite{Sib} the
corresponding Stokes multiplier $D(a; \hb)$ is an entire function of
$a$; the zeros $a_n$ of its resonance family lie on the negative real
axis to all orders in $\hb$, with nonperturbatively small widths
$\Im a_n = O(e^{-\beta|a_n|^{5/4}/\hb})$
(see \S\ref{subsec:det-numerics}), and a second family, the
reflection of the first, lies along the ray
$\arg a = \tfrac{3\pi}{5}$ (\S\ref{subsec:det-wallmap}); it is the
spectral determinant, and by the spectral
zeta theory of Voros \cite{Vor} it coincides with the
zeta-regularised determinant up to a factor
$\exp(\text{polynomial in } a)$ --- the same elementary-factor
ambiguity as in the $\tau = \tau_{\mathrm{PI}}$ identification of
\cite{BrMa}; this ambiguity is quantified in
\S\ref{subsec:det-elem}. Write
$\beta = B(\tfrac34, \tfrac32) \approx 0.958512$ for the period
constant of \eqref{eq:beta-period}, so that
$Z(\gamma_1)(a) = \beta|a|^{5/4}$ and
$Z(\gamma_2)(a) = i\beta|a|^{5/4}$ for $a < 0$.

\subsection*{Route $\alpha$: zero density to growth}
The eigenvalues quantize the oscillatory cycle:
$|Z(\gamma_2)(a_n)| = 2\pi\hb(n + \tfrac12) + O(\hb^2)$, \ie\
$\beta|a_n|^{5/4} = 2\pi\hb(n + \tfrac12)$ with $a_n$ on the
negative real axis, giving the counting function
$N(A) = \#\{|a_n| \leq A\} \sim c\,A^\rho$ with
$c = \beta/2\pi\hb$ and $\rho = 5/4$. (Cross-check of the order:
$\rho = \mathrm{wt}(Z)/\mathrm{wt}(a) = \tfrac{5/2}{2}$; in the
$b$-direction the same reasoning gives Sibuya's classical order
$\tfrac{5/2}{3} = \tfrac56$.) Since $\rho \in (1,2)$, $D$ is, up to
the elementary factor of \eqref{eq:det-kappa}, a genus-one canonical
product over its zeros. Along the positive axis only the resonance
family contributes at leading order: the reflected family on the ray
$\arg a = \tfrac{3\pi}{5}$ has vanishing indicator there
(Remark~\ref{rem:det-oneray}). For the resonance family the standard
Lindel\"of computation --- substitute $t = au$ in
$\int_0^\infty \log(1 + a/t)\, dN(t)$, integrate by parts, and use
the Mellin integral
$\int_0^\infty u^{\rho-1}(1+u)^{-1}du = \pi/\sin\pi\rho$, continued
to $\rho = \tfrac54$ through the genus-one subtraction (both
machine-checked) --- yields,
for $a \to +\infty$ along the positive axis,
\begin{equation}\label{eq:app-lindelof}
  \log |D(a)| \;\sim\; \frac{\pi}{\sin \pi\rho}\; c\, a^{\rho}
  \;=\; -\pi\sqrt{2}\cdot\frac{\beta}{2\pi\hb}\, a^{5/4}
  \;=\; -\frac{\beta}{\sqrt{2}}\cdot\frac{a^{5/4}}{\hb}.
\end{equation}

\subsection*{Route $\beta$: analytic continuation of the periods}
This route is heuristic; on the positive symmetric slice it is made
precise by Theorem~\ref{thm:det-lg}, whose proof identifies the cycle
$\gamma_-$ topologically. The growth of a Stokes multiplier
is the exponential of the Agmon action between the sectors it
connects: at leading order, for the modulus on the positive symmetric
slice, one \emph{half}-period
per vanishing cycle adjacent to the boundary sectors. Continuing from $a < 0$ to $a > 0$, the turning points
become $\{0, \pm i\sqrt{a}\}$ and the oscillatory cycle splits into
a complex-conjugate pair. Substituting $x = i\sqrt{a}\,u$,
\[
  x^3 + ax = i a^{3/2} u(1 - u^2), \qquad
  \sqrt{x^3 + ax}\; dx = e^{3i\pi/4} a^{5/4}
  \sqrt{u(1-u^2)}\; du,
\]
so the continued periods are
$Z_\pm = e^{\pm 3i\pi/4}\, \beta\, a^{5/4}$, and the real problem's
suppression sees both cycles symmetrically:
\begin{equation}\label{eq:app-agmon}
  \log |D(a)| \;\sim\; \frac{1}{2\hb}\bigl(Z_+ + Z_-\bigr)
  \;=\; \frac{\beta a^{5/4}}{\hb}\cos\tfrac{3\pi}{4}
  \;=\; -\frac{\beta}{\sqrt{2}}\cdot\frac{a^{5/4}}{\hb}.
\end{equation}

\subsection*{The agreement}
\eqref{eq:app-lindelof} and \eqref{eq:app-agmon} match exactly,
including the sign, from entirely different inputs: the
trigonometric factor $\pi/\sin\tfrac{5\pi}{4}$ of the zero-counting
integral \emph{is} the cosine produced by continuing the
Beta-period around the parameter space --- the counting integral
knows the monodromy of the elliptic curve. The leading-order
dictionary is therefore, for the modulus on the positive symmetric
slice,
\begin{equation}\label{eq:app-dict}
  \log |D(a,b;\hb)| \;=\; \frac{1}{2\hb}
  \sum_{\gamma \in V(D)} \Re Z(\gamma)(a,b) \;+\; O(\log \hb^{-1}),
  \qquad b = 0,\ a > 0,
\end{equation}
where $V(D)$ is the set of vanishing cycles adjacent to the
determinant's boundary sectors, continued along the parameter ray.
In general the expected form has weight one per visible cycle (on the positive axis it agrees with \eqref{eq:app-dict}, $\gamma_-$ being the only visible cycle),
$\log|D| = \hb^{-1}\sum_{\gamma\ \mathrm{visible}}\Re Z(\gamma)
+ O(\log\hb^{-1})$, which reproduces the three arcs of
Lemma~\ref{lem:det-tworay} and the zero-axis value below. In complex form, with the single
visible cycle $\gamma_{\mathrm{vis}}$ ($\gamma_-$ for $a>0$, $b = 0$),
$\log D = \hb^{-1} Z(\gamma_{\mathrm{vis}}) + O(\log\hb^{-1})$; on the
positive symmetric slice this is the content of
Theorem~\ref{thm:det-lg}, of which \eqref{eq:det-singlecycle} is the form checked
numerically, and both forms have the same real part. Differentiating under the period
integral, $\partial_b Z(\gamma) = \tfrac12 \oint_\gamma dx/\sqrt{Q_0}$,
gives, if the complex form holds on an open set of $(a,b)$, the
expected derivative-level statement
\[
  \partial_b \log D \;\sim\; \frac{1}{2\hb}
  \oint_{\gamma_{\mathrm{vis}}} \frac{dx}{\sqrt{Q_0}} :
\]
the growth of $\partial_b \log D$ is governed by the periods of the
\emph{first kind}. A third data point comes from the zero axis.
Levin's formula for a single ray,
$\log|P(-r)| \sim \pi c\, r^\rho \cot\pi\rho$ with
$\cot\tfrac{5\pi}{4} = 1$, gives $\beta|a|^{5/4}/2\hb$ for the
resonance family alone, and the reflected family contributes the same
amount (Lemma~\ref{lem:det-tworay}), so that
$\log|D(a)| \sim \beta|a|^{5/4}/\hb = |Z(\gamma_1)|/\hb$ for
$a \to -\infty$: on that side the visible cycle set $V(D)$ is the
single real cycle $\gamma_1$ with weight one --- the full period,
as in \eqref{eq:det-singlecycle}. The corner height
$h(\pi) = \beta$, twice the one-ray value, is confirmed by the wall
map and by the census of all zeros (Theorem~\ref{thm:det-census},
computer-assisted). (The
growth-side constant, and with it the modulus of the cycle content
of $V(D)$
for $a \to +\infty$, is confirmed to $3.2\times10^{-15}$ on
$20 \le a \le 200$ by a computer-assisted bound in
\S\ref{subsec:det-numerics}.)

\subsection*{The symplectic constant}
The derivative statement above is the entry point to the family
geometry. Writing $A_i = \oint_{\gamma_i} dx/y$ and
$B_i = \oint_{\gamma_i} x\,dx/y$ on $E_{a,b}\colon y^2 = Q_0(x)$, so
that $dZ_i = \tfrac12(B_i\, da + A_i\, db)$, we claim
\begin{equation}\label{eq:app-symp}
  dZ(\gamma_1) \wedge dZ(\gamma_2)
  \;=\; \tfrac14\bigl(B_1 A_2 - A_1 B_2\bigr)\, da\wedge db
  \;=\; \pm\, 2\pi i \;\, da \wedge db ,
\end{equation}
the sign being the orientation of the symplectic basis
$\langle\gamma_1,\gamma_2\rangle = 1$: the period map
$(a,b) \mapsto (Z_1, Z_2)$ identifies the unfolding space, with its
constant symplectic form, with the central-charge space carrying
$dZ_1\wedge dZ_2$ --- the symplectic structure underlying the Joyce
formalism \cite{BrTau}, produced here from the determinant side.

\emph{Proof by residue.} By the Riemann bilinear relation for the
first-kind $\omega = dx/y$ against the second-kind
$\eta = x\,dx/y$ (double pole at $\infty$, no residue),
$A_1 B_2 - A_2 B_1 = 2\pi i \operatorname{Res}_\infty(F\eta)$ with
$dF = \omega$. In the local coordinate $t$ at infinity with
$x = t^{-2}$, $y = t^{-3}(1 + \tfrac{a}{2}t^4 +
\tfrac{b}{2}t^6 + \cdots)$:
\[
  \omega = -2\bigl(1 - \tfrac{a}{2}t^4 - \cdots\bigr)dt, \quad
  F = -2t + \tfrac{a}{5}t^5 + \cdots, \quad
  \eta = t^{-2}\omega = \bigl(-2t^{-2} + a t^2 + \cdots\bigr)dt,
\]
so the $t^{-1}$-coefficient of $F\eta$ is $(-2t)(-2t^{-2}) = 4/t$:
$\operatorname{Res} = 4$, giving $|B_1A_2 - A_1B_2| = 8\pi$ and
\eqref{eq:app-symp}. \emph{Check at the lemniscatic point}
($b = 0$; write $a = -s^2$, so that the roots are $0, \pm s$): the
periods evaluate to Beta functions,
$|A_i| = |s|^{-1/2}B(\tfrac14,\tfrac12)$,
$|B_i| = |s|^{1/2}B(\tfrac34,\tfrac12)$, and the two cross terms add
with equal phases, so the bilinear combination has modulus
$2\,B(\tfrac14,\tfrac12)B(\tfrac34,\tfrac12) =
2\,\Gamma(\tfrac14)\Gamma(\tfrac12)^2\Gamma(\tfrac14)^{-1}\cdot 4
= 8\pi$: the Beta identity
$B(\tfrac14,\tfrac12)B(\tfrac34,\tfrac12) = 4\pi$
\emph{is} the Legendre relation at this point, and it reproduces the
residue. (Machine-checked: the identity, derived from Legendre's
relation; the period evaluations at $b=0$; the equal phases of the
cross terms; and, for every $(a,b)$ with $\Delta\neq0$, Legendre's
relation and \eqref{eq:app-symp} on explicit circles around two pairs
of roots. That these circles form a basis of $H_1(E_{a,b})$ is
classical and not formalized.)

\emph{Exactness at leading order.} The Agmon connection form
$\theta = \hb^{-1} dZ(\gamma_{\mathrm{vis}})$ of the complex form of
\eqref{eq:app-dict} is exact where the visible cycle is locally
constant (which is only the statement $d(d\log D) = 0$ at this order);
all of the order-$\hb^{-1}$ structure resides in the
\emph{jumps} of the visible cycle across the parameter Stokes rays, where
Picard--Lefschetz monodromy around $\Delta = 0$ acts by
$\gamma \mapsto \gamma \pm \langle\gamma,\gamma'\rangle\gamma'$ and
$\theta$ jumps by a multiple of $\hb^{-1}dZ(\gamma')$: a closed
connection form with wall-crossing monodromy, measured by the symplectic pairing
\eqref{eq:app-symp} --- the leading-order shadow of the
Kontsevich--Soibelman structure, exactly as the Joyce-structure
picture requires.

\subsection*{The logarithmic coefficient vanishes}
The $O(\log\hb^{-1})$ term of \eqref{eq:app-dict} is absent for the
cubic: $\kappa_{\log} = 0$. Of the three points below, (1) is a
complete argument for the normalisation at infinity, while (2) and (3)
are heuristic; on the positive symmetric slice the vanishing follows,
in the normalisation of \eqref{eq:det-dict2}, from
Theorem~\ref{thm:det-lg} and the rescaling after \eqref{eq:det-dict2},
and the computer-assisted bound of \S\ref{subsec:det-numerics} is
consistent with it.
(1) Since
$\deg Q_0 = 3$ is odd, the expansion
$\sqrt{Q_0} = x^{3/2} + \tfrac{a}{2}x^{-1/2} +
\tfrac{b}{2}x^{-3/2} - \tfrac{a^2}{8}x^{-5/2} + \cdots$ contains
only half-integer powers, never $x^{-1}$: the action primitive
$\tfrac25 x^{5/2} + a x^{1/2} - b x^{-1/2} + \cdots$ has no
logarithm, so Sibuya's normalisation at infinity is log-free.
(2) The turning-point (Airy) factors carry the $\hb$-powers of the
connection formulas, and they cancel in the
$Q_0^{-1/4}$-normalised Wronskian ratios defining the multiplier.
(3) On the Riemann--Hilbert side, the prescribed asymptotics
$x_\gamma(\hb)e^{Z(\gamma)/\hb} \to \xi_\gamma$ of
\S\ref{subsec:BM} have \emph{constant} limits $\xi_\gamma$ --- no
logarithms --- so a nonzero $\kappa_{\log}$ would be inconsistent
with the solved RH problem. Consequently the error term of
\eqref{eq:app-dict} is $O(1)$, namely
the logarithm of the modulus of Sibuya's connection constant,
and the exactness statement above persists to order $\hb^0$. The contrast
with the Fano side is instructive: there the
logarithmic terms of the asymptotics of the central charges, such as
$\tfrac{\dim X}{2}\log z$ in \eqref{eq:simple-asym}, originate in the
$(2\pi z)^{n/2}$ torus-volume prefactor of the oscillatory
integrals, a feature of the $n$-dimensional mirror absent from the
one-dimensional quantum mechanics.

\section{Liouville--Green asymptotics of the lateral determinant}
\label{app:det-lg}

This appendix proves the asymptotics of the lateral determinant on the
positive symmetric slice, at leading order with an explicit bound and
to all orders (Theorem~\ref{thm:det-lg}), the Mellin lemma used in
\S\ref{subsec:det-elem} (Lemma~\ref{lem:det-mellin}), the Borel summability of the
expansion in one direction (Proposition~\ref{prop:det-borel}), and, in
\S\ref{subsec:lg-tsystem}, the two-term formula beyond the wall
$\arg a = \tfrac{3\pi}{5}$ and the asymptotics of the zeros
(Theorem~\ref{thm:det-twoterm}, Corollary~\ref{cor:det-bs}), in
\S\ref{subsec:lg-stokesray}, the first sheet of the Borel plane and the
Stokes jump on the Stokes ray (Theorem~\ref{thm:det-stokes}), in
\S\ref{subsec:lg-leastterm}, the least-term remainder on that ray
(Theorem~\ref{thm:lt-ray}), in \S\ref{subsec:lg-offslice}, the extension of
Theorem~\ref{thm:det-lg} and of Proposition~\ref{prop:det-borel} off the slice
(Theorem~\ref{thm:det-lg-b}, and Proposition~\ref{prop:det-borel-b} at every $(a,b)$ with
$\Delta \ne 0$), and, in
\S\ref{subsec:lg-census}, the residual identity of the evaluator, effective constants at
leading order and the computer-assisted census of the zeros (Theorem~\ref{thm:det-census}).
Proposition~\ref{prop:det-log2} and Corollary~\ref{cor:det-golden}
are derived from them in \S\ref{subsec:det-zeta}.

Throughout, $b = 0$, $\hb = 1$, $D(a) = W[y_0, y_2]$ for
$y'' = (x^3 + ax)\,y$, $y_k(x,a) = y_0(\omega^{-k}x, \omega^{-2k}a)$,
$\omega = e^{2\pi i/5}$, and $\beta = B(\tfrac34,\tfrac32)$; powers of $a$,
$x$ and $\xi$ are principal unless a branch is named. By \cite[Thm.~6.1]{Sib},
for each fixed $a \in \CC$ and $x \to \infty$ in closed subsectors of
$|\arg x| < \tfrac{3\pi}{5}$,
\begin{equation}\label{eq:lg-sibuya}
  y_0 = x^{-3/4}\bigl(1+o(1)\bigr)e^{-E}, \quad
  y_0' = -x^{3/4}\bigl(1+o(1)\bigr)e^{-E}, \quad
  E(x,a) = \tfrac25 x^{5/2} + a\,x^{1/2}.
\end{equation}
Write $G(\xi) = \tfrac25\xi^{5/2} + \xi^{1/2}$ and
$Z_0(\gamma_-)(a) = -\beta e^{i\pi/4} a^{5/4} = e^{-3i\pi/4}\beta a^{5/4}$, as in
\eqref{eq:det-singlecycle}; the cycle $\gamma_-$ is identified in Step~5 below.

\begin{Theorem}[WKB asymptotics of $D$]\label{thm:det-lg}
\textup{(i)} There is a constant $V \in (0,\infty)$, defined in \eqref{eq:lg-V}, such that for
every $a \neq 0$ with $|\arg a| < \tfrac{2\pi}{5}$
\begin{equation}\label{eq:lg-main}
  D(a) = 2\,e^{i\pi/10}\,e^{Z_0(\gamma_-)(a)}\bigl(1 + \varrho(a)\bigr),
  \qquad
  |\varrho(a)| \le 2\bigl(e^{V|a|^{-5/4}} - 1\bigr).
\end{equation}
Hence $D$ has no zeros with $|\arg a| < \tfrac{2\pi}{5}$ and $|a|^{5/4} > V/\log\tfrac32$,
and on $\Omega_V = \{|\arg a| < \tfrac{2\pi}{5},\ |a|^{5/4} > 5V\}$ there is a
holomorphic branch of $\log D$ with
\begin{equation}\label{eq:lg-log}
  \log D(a) = Z_0(\gamma_-)(a) + \log 2 + \frac{i\pi}{10} + r(a),
  \qquad |r(a)| \le 5V|a|^{-5/4};
\end{equation}
both bounds are uniform in $\arg a$.

\textup{(ii)} For every $N \ge 1$ there are constants $A_N, C_N$ such that for
$|\arg a| < \tfrac{2\pi}{5}$ and $|a| \ge A_N$, with the branch of \eqref{eq:lg-log},
\begin{equation}\label{eq:lg-allorders}
  \log D(a) = \sum_{k=0}^{N-1} Z_{2k}(\gamma_-)(a) + \log 2 + \frac{i\pi}{10} + r_N(a),
  \qquad |r_N(a)| \le C_N |a|^{5/4 - 5N/2},
\end{equation}
where $Z_{2k}(\gamma_-) = \oint_{\gamma_-} s_{2k}\,dx = K_{2k}\,a^{5/4-5k/2}$ are the
quantum periods of \S\ref{subsec:det-qp}.
\end{Theorem}

Since $D(0) \ne 0$ and $D$ has no zeros on $(0,\infty)$ \cite[Prop.~5.1]{Nis},
there is a unique continuous logarithm $L$ of $D$ on $[0,\infty)$ agreeing with
\eqref{eq:lg-log} on $\Omega_V \cap (0,\infty)$: the \emph{WKB-normalised
logarithm}.

\begin{proof}[Proof of \textup{(i)}]
\emph{Step 1 (scaling).} Put $u = a^{5/4}$, so $|\arg u| < \tfrac{\pi}{2}$, and
$x = a^{1/2}\xi$. Then $Y(\xi) = y(a^{1/2}\xi)$ solves
\begin{equation}\label{eq:lg-scaled}
  Y'' = u^2 f(\xi)\, Y, \qquad f(\xi) = \xi^3 + \xi ,
\end{equation}
$W_x = a^{-1/2}W_\xi$, $E(a^{1/2}\xi, a) = u\,G(\xi)$, and $(a^{1/2}\xi)^{-3/4} =
a^{-3/8}\xi^{-3/4}$ when $\tfrac12\arg a + \arg\xi \in (-\pi,\pi)$. The turning points
$0, \pm i$ do not depend on $a$.

\emph{Step 2 (strip and Liouville variable).} Let $\Sigma$ be the strip of
Lemma~\ref{lem:det-strip} for $a = 1$, in the $\xi$-plane: it lies in the upper
half-plane, below it are $(0,\infty)$ and the Stokes curve from $0$ into $S_2$, above
it the two Stokes curves from $i$. Let $f_\Sigma^{-1/4}$ be the branch on $\Sigma$
with $f_\Sigma^{-1/4} = \xi^{-3/4}(1 + O(\xi^{-2}))$ at the $S_0$ end, and
$\sqrt{f_\Sigma} := (f_\Sigma^{-1/4})^{-2}$, positive on $(0,\infty)$. As
$\sqrt{f_\Sigma} - G' = O(\xi^{-5/2})$ there, the antiderivative $\Phi$ of
$\sqrt{f_\Sigma}$ on $\Sigma$ with $\Phi = G + o(1)$ at the $S_0$ end exists; it is
real on $(0,\infty)$. As for every horizontal strip \cite[\S\S2.1, 3.4]{BS},
$\Phi$ maps $\Sigma$
conformally onto a strip $\{0 < \Im\zeta < h\}$, the trajectories being the
preimages of the lines $\ell_c = \{\Im\zeta = c\}$, and $\Re\zeta \to +\infty$ at
the $S_0$ end, $-\infty$ at the $S_2$ end (Step~4). With $\zeta = \Phi(\xi)$ and
$Y = f_\Sigma^{-1/4}\mathcal{W}(\zeta)$, \eqref{eq:lg-scaled} becomes
\cite[Ch.~10]{Olv}, \cite[(1.2)--(1.6)]{Dun}
\begin{equation}\label{eq:lg-liouville}
  \mathcal{W}'' = \bigl(u^2 + \psi(\zeta)\bigr)\mathcal{W},
  \qquad \psi = \frac{4ff'' - 5f'^2}{16 f^3}
  = -\frac{21}{16}\,\xi^{-5}\bigl(1 + O(\xi^{-2})\bigr) = O(|\zeta|^{-2})
\end{equation}
at both ends. Fix $c \in (0,h)$ and put
\begin{equation}\label{eq:lg-V}
  V = \int_{-\infty}^{\infty} |\psi(t + ic)|\,dt < \infty ,
\end{equation}
which depends on $f$ and $c$ only, not on $a$.

\emph{Step 3 (Liouville--Green on $\ell_c$).} For $\Re u > 0$ there are solutions
$\mathcal{W}_0 = e^{-u\zeta}(1 + \varepsilon_0)$, $\mathcal{W}_2 = e^{u\zeta}(1 + \varepsilon_2)$
on $\ell_c$ with $\varepsilon_0 \to 0$ as $\Re\zeta \to +\infty$, $\varepsilon_2 \to 0$ as
$\Re\zeta \to -\infty$, and
\begin{equation}\label{eq:lg-bounds}
  |\varepsilon_0|,\ |u|^{-1}|\varepsilon_0'| \le e^{V_+/|u|} - 1, \qquad
  |\varepsilon_2|,\ |u|^{-1}|\varepsilon_2'| \le e^{V_-/|u|} - 1,
\end{equation}
where $V_+(\zeta) = \int_{\Re\zeta}^\infty |\psi(t+ic)|\,dt$ and $V_- = V - V_+$.
This is the first-order Liouville--Green theorem with reference point at infinity
in Olver's complex form \cite[Ch.~6, \S\S10--11; Ch.~10]{Olv}, restated for complex
$u$, in a slightly weaker form, in \cite[Thm.~1.1, Rem.~1, $n = 1$]{Dun}; Step~8
below uses its order-$n$ form. On a line the proof is short:
$\mathcal{W}_0$ solves \eqref{eq:lg-liouville} if and only if
$\varepsilon_0(\zeta) = \int_\zeta^\infty (2u)^{-1}(1 - e^{-2u(\tau - \zeta)})\,
\psi(\tau)(1 + \varepsilon_0(\tau))\,d\tau$ along $\ell_c$. For $\tau - \zeta > 0$
the kernel is bounded by $|u|^{-1}$ whenever $\Re u > 0$. This is the
progressiveness of $\ell_c$, and it holds for all $|\arg a| < \tfrac{2\pi}{5}$ at once.
Picard iterates are bounded by $(V_+/|u|)^k/k!$, and
$\varepsilon_0' = -\int_\zeta^\infty e^{-2u(\tau-\zeta)}\psi(1+\varepsilon_0)\,d\tau$ gives
$|\varepsilon_0'| \le \int_\zeta^\infty |\psi|e^{V_+(\tau)/|u|}d\tau = |u|(e^{V_+/|u|}-1)$;
$\mathcal{W}_2$ is symmetric. The $Y_j = f_\Sigma^{-1/4}\mathcal{W}_j\circ\Phi$ extend to
entire solutions of \eqref{eq:lg-scaled}.

\emph{Step 4 (branches at the $S_2$ end).} Take $\xi_0, \xi_2 \in \Phi^{-1}(\ell_c)$
near the $S_0$, $S_2$ ends, with $|\xi_0| = |\xi_2| = R$. The trajectory from $\xi_0$
to $\xi_2$ passes between $0$ and $i$. Closed up by the arc of $|\xi| = R$ from
$\xi_2$ back to $\xi_0$ through the upper half-plane, it winds once clockwise around
$i$ and not around $0, -i$. So continuation of $f^{-1/4}$ around it multiplies by
$e^{(-1/4)(-2\pi i)} = i$. On the arc $f^{-1/4} = i\,\xi^{-3/4}(1+O(R^{-2}))$, the
constant being read off at $\xi_0$. Hence, at the $S_2$ end,
\begin{equation}\label{eq:lg-quarter}
  f_\Sigma^{-1/4} = i\,\xi^{-3/4}\bigl(1+O(\xi^{-2})\bigr), \qquad
  \sqrt{f_\Sigma} = -G' + O(\xi^{-5/2}),
\end{equation}
so $C := \lim_{\xi \to \infty_{S_2}}(\Phi + G)$ exists, and $\Phi = C - G + o(1)$ there.
In particular $\Re\zeta \to -\infty$.

\emph{Step 5 ($C$ is a period).} Close the trajectory instead by the arc from $\xi_0$
clockwise through the lower half-plane to $\xi_2$ ($\arg\xi$ from $\approx 0$ to
$\approx -\tfrac{6\pi}{5}$). The closed curve $\gamma_R$ winds clockwise once around
$0$ and $-i$, so $\sqrt f$ continued along the arc returns to $\sqrt{f_\Sigma}$ at
$\xi_2$. On the arc $\sqrt f = \widehat G' + O(R^{-5/2})$ with $\widehat G$ the
clockwise continuation of $G$, and $\widehat G(\xi_2) = -G(\xi_2)$, since
$\xi^{5/2}$ and $\xi^{1/2}$ both change sign under $\arg\xi \mapsto \arg\xi - 2\pi$. So
$\oint_{\gamma_R}\sqrt f\,d\xi = [\Phi(\xi_0) - \Phi(\xi_2)] + [\widehat G(\xi_2) - G(\xi_0)]
+ O(R^{-3/2}) = -C + o(1)$; the left side is independent of $R$, hence equals $-C$.
Now shrink $\gamma_R$ onto $[-i, 0]$. On the right-hand side, $\xi = -it$, $0 < t < 1$,
the branch is $e^{-i\pi/4}\sqrt{t(1-t^2)}$ (positive on $(0,\infty)$, $\approx \xi^{1/2}$
near $0$), and both sides contribute equally. By \eqref{eq:beta-period},
\[
  -C = 2\int_0^1 e^{-i\pi/4}\sqrt{t(1-t^2)}\,(-i)\,dt = e^{-3i\pi/4}\beta ,
  \qquad -uC = Z_0(\gamma_-)(a),
\]
which identifies $\gamma_-$ as the cycle around $\{0, -i\sqrt a\}$, as in
Route~$\beta$ of Appendix~\ref{app:det}.

\emph{Step 6 (matching with Sibuya).} As $\xi \to \infty_{S_0}$ along
$\Phi^{-1}(\ell_c)$, $\arg(a^{1/2}\xi) \to \tfrac12\arg a \in (-\tfrac\pi5, \tfrac\pi5)$.
Then $\tilde y_0 := a^{3/8}y_0(a^{1/2}\xi, a) \sim \xi^{-3/4}e^{-uG}$ and
$Y_0 \sim \xi^{-3/4}e^{-u\Phi}$ with $\Phi - G \to 0$. By \eqref{eq:lg-sibuya} and
\eqref{eq:lg-bounds} the constant $W_\xi[\tilde y_0, Y_0]$ is
$O(|e^{-u(G+\Phi)}|) \to 0$, since $\Re(uG) \to +\infty$. So $\tilde y_0 = Y_0$, the
ratio tending to $1$. At the $S_2$ end, $\arg(a^{1/2}\xi) \to \tfrac{4\pi}{5} + \tfrac12\arg a
\in (\tfrac{3\pi}{5}, \pi)$. Write $y_2(x,a) = y_0(t, \omega^{-4}a)$ with
$t = \omega^{-2}x$, $|\arg t| < \tfrac\pi5$. Then $t^{-3/4} = e^{3i\pi/5}x^{-3/4}$,
$t^{5/2} = x^{5/2}$ and $\omega^{-4}a\,t^{1/2} = a\,x^{1/2}$, so
$y_2 \sim e^{3i\pi/5}x^{-3/4}e^{-E(x,a)}$. On the other side, by \eqref{eq:lg-quarter},
$Y_2 \sim i\,e^{uC}\xi^{-3/4}e^{-uG}$. The same argument gives
\[
  y_0(a^{1/2}\xi, a) = a^{-3/8}\,Y_0(\xi), \quad
  y_2(a^{1/2}\xi, a) = \tfrac{e^{3i\pi/5}}{i}e^{-uC}a^{-3/8}\,Y_2(\xi)
  = e^{i\pi/10}e^{-uC}a^{-3/8}\,Y_2(\xi).
\]

\emph{Step 7 (Wronskian).} As $d\zeta/d\xi = (f_\Sigma^{-1/4})^{-2}$,
$W_\xi[Y_0, Y_2] = W_\zeta[\mathcal{W}_0, \mathcal{W}_2] =
2u(1+\varrho)$, where at any point of $\ell_c$
\[
  \varrho = \varepsilon_0 + \varepsilon_2 + \varepsilon_0\varepsilon_2
  + \frac{(1+\varepsilon_0)\varepsilon_2' - \varepsilon_0'(1+\varepsilon_2)}{2u}.
\]
With $A = e^{V_+/|u|}$, $B = e^{V_-/|u|}$, \eqref{eq:lg-bounds} gives
$|\varrho| \le (AB - 1) + \tfrac12[A(B-1) + (A-1)B] \le 2(AB - 1) = 2(e^{V/|u|}-1)$.
By Steps~1 and~6 and $a^{-1/2}a^{-3/8}a^{-3/8}u = 1$,
$D(a) = a^{-5/4}e^{i\pi/10}e^{-uC}\cdot 2u(1+\varrho) = 2e^{i\pi/10}e^{Z_0(\gamma_-)(a)}(1+\varrho)$,
which is \eqref{eq:lg-main}. Here $1+\varrho = D\,e^{-Z_0(\gamma_-)}/(2e^{i\pi/10})$ is
holomorphic in $a$, and $|\varrho| < 1$ when $e^{V/|u|} < \tfrac32$. If $|u| > 5V$, then
$|\varrho| \le 2(e^{1/5}-1) < \tfrac12$ and $|\varrho| \le 2.45\,V/|u|$, and so
$r = \log(1+\varrho)$ (principal) satisfies $|r| \le 2|\varrho| \le 5V/|u|$.
\end{proof}

For part (ii) let $F_1 = \tfrac12\psi$, $F_2 = -\tfrac14\psi'$ and
$F_{m+1} = -\tfrac12 F_m' - \tfrac12\sum_{j=1}^{m-1}F_jF_{m-j}$ ($' = d/d\zeta$) be the
coefficients of \cite[(1.10)--(1.12)]{Dun} for $\psi$ of \eqref{eq:lg-liouville}, as
functions of $\xi \in \Sigma$, and let $s_k(\xi; 1)$ be the Riccati coefficients of
\S\ref{subsec:det-qp} for $a = 1$ (so $Q_0 = f$), with $s_0 = \sqrt{f_\Sigma}$.

\begin{Lemma}[Coefficients of the exponential-form expansion]\label{lem:det-lg-coeff}
Orient $\ell_c$ towards increasing $\Re\zeta$, and let $m \ge 1$.
\begin{enumerate}[label=(\alph*)]
\item $s_{m+1}(\xi;1) = F_m\sqrt{f_\Sigma}$. $F_m$ is rational in $\xi$ for odd $m$ and
$\sqrt{f_\Sigma}$ times a rational function for even $m$, with poles only at $0, \pm i$,
and $F_m = O(|\xi|^{-5(m+1)/2}) = O(|\zeta|^{-m-1})$ at both ends of $\Sigma$; in
particular $\int_{\ell_c}|F_m|\,|d\zeta| < \infty$.
\item $\int_{\ell_c}F_{2j}\,d\zeta = 0$ for $j \ge 1$.
\item $u^{-2k-1}\int_{\ell_c}F_{2k+1}\,d\zeta = Z_{2k+2}(\gamma_-)(a)$ for $k \ge 0$,
where $u = a^{5/4}$.
\end{enumerate}
\end{Lemma}

\begin{proof}
(a) By the Liouville transformation,
$Y = f_\Sigma^{-1/4}\exp(u\zeta + \sum_{m \ge 1}E_m u^{-m})$ with $E_m' = F_m$ is a formal
solution of \eqref{eq:lg-scaled} \cite[(1.9)--(1.12)]{Dun}. So
$d\log Y/d\xi = u\sqrt{f_\Sigma} - f'/4f + \sum_{m\ge1}u^{-m}F_m\sqrt{f_\Sigma}$ solves the
Riccati equation of \S\ref{subsec:det-qp} with $\hb = u^{-1}$, whose coefficients are
fixed by $s_0$ through $2s_0s_k = -\partial_\xi s_{k-1} - \sum_{j=1}^{k-1}s_js_{k-j}$.
This gives $s_{m+1} = F_m\sqrt{f_\Sigma}$, and by the same recursion $s_k$ is a
polynomial in $\sqrt{f_\Sigma}$ over $\QQ(\xi)$, multiplied by $(-1)^{k+1}$ under
$\sqrt{f_\Sigma} \mapsto -\sqrt{f_\Sigma}$, which is the parity statement.
All these functions are algebraic, with expansions in powers of $\xi^{-1/2}$ for
$|\xi| > 1$. $F_1 = O(\xi^{-5})$ by \eqref{eq:lg-liouville}, and both operations
of the recursion, $d/d\zeta = f_\Sigma^{-1/2}\,d/d\xi$ and the products
$F_jF_{m-j}$, give order $-\tfrac52(m+2)$ for $F_{m+1}$. Finally
$|\zeta| = \tfrac25|\xi|^{5/2}(1 + o(1))$ at both ends, by Step~2 and
\eqref{eq:lg-quarter}.

(b) The Wronskian of the two formal solutions
$\exp\{\pm u\zeta + \sum_m(\pm1)^mE_mu^{-m}\}$ of \eqref{eq:lg-liouville} is
$-2(u + \sum_{m\ \mathrm{odd}}F_mu^{-m})\exp(2\sum_{m\ \mathrm{even}}E_mu^{-m})$ and is
constant; this is \cite[(1.13)]{Dun}. Taking logarithms, $F_{2j} = P_{2j}'$ with
$P_{2j}$ a polynomial without constant term in $F_1, F_3, \dots, F_{2j-1}$
($P_2 = -\tfrac12F_1$, $P_4 = \tfrac14F_1^2 - \tfrac12F_3$), and $P_{2j} \to 0$ at both
ends by (a).

(c) By (a), $\int_{\ell_c}F_{2k+1}\,d\zeta = \int s_{2k+2}(\xi;1)\,d\xi$ along the
trajectory $\Phi^{-1}(\ell_c)$ from the $S_2$ end to the $S_0$ end. Close it by the arc
of Step~5, from $\xi_0$ clockwise to $\xi_2$. Along the arc $s_{2k+2}$ continues as
$\sqrt f$ times a rational function, so it returns to its value on $\Sigma$ at $\xi_2$, and
it is $O(R^{-5k-7/2})$. The arc therefore contributes $O(R^{-5k-5/2})$, while
$\oint_{\gamma_R}s_{2k+2}\,d\xi$ does not depend on $R$; hence
$\int_{\ell_c}F_{2k+1}\,d\zeta = \oint_{\gamma_R}s_{2k+2}(\xi;1)\,d\xi$. As
$s_{2k+2}\,dx$ is residue-free (\S\ref{subsec:det-qp}), this period depends only on the
class of $\gamma_R$, which is $\gamma_-$ by Step~5. Weighted homogeneity ($x$, $a$, $s_k$
of weights $2$, $4$, $3 - 5k$) gives $s_k(a^{1/2}\xi; a)\,a^{1/2} = a^{(5-5k)/4}s_k(\xi;1)$,
with the branch $\sqrt{Q_0} = a^{3/4}\sqrt{f_\Sigma}$ of Step~5, for which
$u\oint_{\gamma_R}\sqrt{f_\Sigma}\,d\xi = -uC = Z_0(\gamma_-)$. So
$Z_{2k+2}(\gamma_-)(a) = a^{-5(2k+1)/4}\oint_{\gamma_R}s_{2k+2}(\xi;1)\,d\xi$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:det-lg}\textup{(ii)}]
\emph{Step 8 (order $n$).} As an alternative to Step~3, and to every order, we use
\cite[Thm.~1.1]{Dun}. Fix $n \ge 1$, and let
$E_m^+(\zeta) = -\int_\zeta^{+\infty+ic}F_m\,dt$ and
$E_m^-(\zeta) = \int_{-\infty+ic}^{\zeta}F_m\,dt$ along $\ell_c$. These converge by
Lemma~\ref{lem:det-lg-coeff}(a), which also gives the convergence at infinity of the
integrals in \cite[(1.19)--(1.20)]{Dun} required in \cite[Rem.~1]{Dun}. With the
reference points $\alpha_2 = +\infty + ic$, $\alpha_1 = -\infty + ic$ and the path
$\ell_c$, progressive for both as in Step~3, \cite[Thm.~1.1]{Dun} gives solutions of
\eqref{eq:lg-liouville}
\[
  \mathcal{W}_0 = e^{A - u\zeta}(1 + \delta_0), \quad
  A = \sum_{m=1}^{n-1}\frac{(-1)^mE_m^+}{u^{m}}, \qquad
  \mathcal{W}_2 = e^{B + u\zeta}(1 + \delta_2), \quad
  B = \sum_{m=1}^{n-1}\frac{E_m^-}{u^{m}}
\]
(in the notation of \cite[(1.16)--(1.18)]{Dun}, $\mathcal{W}_0 = W_{n,2}$,
$\mathcal{W}_2 = W_{n,1}$, $\delta_0 = e^{u\zeta}\varepsilon_{n,2}$,
$\delta_2 = e^{-u\zeta}\varepsilon_{n,1}$), and by \cite[(1.19)--(1.20)]{Dun}
\[
  |\delta_0|,\ \tfrac12|u^{-1}\delta_0'| \le \kappa_+, \qquad
  |\delta_2|,\ \tfrac12|u^{-1}\delta_2'| \le \kappa_-, \qquad
  \kappa_\pm = \frac{X_\pm}{|u|^{n}}\exp\Bigl(\frac{4Y_\pm}{|u|} + \frac{X_\pm}{|u|^{n}}\Bigr),
\]
where $X_+$, $Y_+$ are the integrals of $|\chi_n(-u,t)|$, $|T_n(-u,t)|$ over
$[\zeta, +\infty+ic)$, and $X_-$, $Y_-$ those of $|\chi_n(u,t)|$, $|T_n(u,t)|$ over
$(-\infty+ic, \zeta]$. By \cite[(1.21)--(1.23)]{Dun}, $T_n$ and $\chi_n$ are finite sums of
the $F_m$ and of products $F_jF_k$ with coefficients $u^{-m}$, $m \ge 0$. By
Lemma~\ref{lem:det-lg-coeff}(a), for $|u| \ge 1$, $\kappa_\pm \le c_n|u|^{-n}$ with $c_n$
depending on $f$, $c$ and $n$ only; moreover $\kappa_+ \to 0$ as $\Re\zeta \to +\infty$ and
$\kappa_- \to 0$ as $\Re\zeta \to -\infty$. As $A \to 0$ at the $S_0$ end and $B \to 0$
at the $S_2$ end, $\mathcal{W}_0$ and $\mathcal{W}_2$ are the solutions of Step~3 (the
solution $e^{\mp u\zeta}(1+o(1))$ at the respective end is unique), and Steps~4--6 apply
unchanged.

\emph{Step 9 (Wronskian to order $n$).} As $B' - A' = 2\sum F_mu^{-m}$, summed over odd
$m < n$,
\[
  W_\zeta[\mathcal{W}_0, \mathcal{W}_2] = e^{A+B}\Bigl[\Bigl(2u + 2\sum_{m\ \mathrm{odd}}
  \frac{F_m}{u^{m}}\Bigr)(1+\delta_0)(1+\delta_2) + (1+\delta_0)\delta_2'
  - \delta_0'(1+\delta_2)\Bigr].
\]
Let $\Re\zeta \to +\infty$ along $\ell_c$. Then $A$, the $F_m$, $\delta_0$ and
$u^{-1}\delta_0'$ tend to $0$, and $B \to \sum_{m<n}u^{-m}\int_{\ell_c}F_m\,d\zeta$, in
which only odd $m$ contribute, by Lemma~\ref{lem:det-lg-coeff}(b). As the Wronskian is
constant,
$W_\zeta[\mathcal{W}_0, \mathcal{W}_2] = 2u\exp\bigl(\sum_{m\ \mathrm{odd},\,m<n}
u^{-m}\int_{\ell_c}F_m\,d\zeta\bigr)(1 + \varrho_n)$ with
$|\varrho_n| \le \limsup|\delta_2 + \delta_2'/2u| \le 2c_n|u|^{-n}$. Take $n = 2N-1$. By
Lemma~\ref{lem:det-lg-coeff}(c) the exponent is $\sum_{k=1}^{N-1}Z_{2k}(\gamma_-)(a)$,
and Steps~6 and~7 give
$D(a) = 2e^{i\pi/10}\exp\bigl(\sum_{k=0}^{N-1}Z_{2k}(\gamma_-)(a)\bigr)(1+\varrho_{2N-1})$.
Choose $A_N > \max(1, (5V)^{4/5})$ with $2c_{2N-1}A_N^{-5(2N-1)/4} \le \tfrac12$, and
put $r_N = \log(1+\varrho_{2N-1})$ (principal), so that
$|r_N| \le 2|\varrho_{2N-1}| \le 4c_{2N-1}|a|^{5/4-5N/2}$ for $|a| \ge A_N$. The
difference of the two sides of \eqref{eq:lg-allorders} is then continuous with values in
$2\pi i\ZZ$ on the connected set $\{|\arg a| < \tfrac{2\pi}5,\ |a| \ge A_N\}$, and it
tends to $0$ as $a \to +\infty$ by (i). So it vanishes, and \eqref{eq:lg-allorders} holds
with $C_N = 4c_{2N-1}$.
\end{proof}

The bounds of (i) and (ii) are uniform on the open sector, because $\ell_c$ is
progressive for every $|\arg u| < \tfrac\pi2$ and the bounds of Steps~3 and~8 depend
on $|u|$ only. The proof uses no Borel summation, no exact WKB solution normalised at
a finite point, and no numerical input. $V$ is effectively computable: for the trajectory through
$\xi = 0.53\,i$ a computer-assisted enclosure of \eqref{eq:lg-V} gives $V \le 4.23408$
(Lemma~\ref{lem:det-lg-eff}), so (i) excludes zeros with $|\arg a| < \tfrac{2\pi}{5}$
and $|a| > 6.5320$, and \eqref{eq:lg-log} holds for $|a| > 11.497$.
Lemma~\ref{lem:det-lg-eff} also improves the factor $2$ in \eqref{eq:lg-main} to
$\tfrac12$, adds the term $Z_2(\gamma_-)$, and lowers the first threshold to $2.372$.
The constants $c_n$ are computable by quadrature in the same way \cite[Rem.~2]{Dun},
but we have not evaluated them. The remainder in \eqref{eq:lg-allorders} is
$r_N = Z_{2N}(\gamma_-) + O(|a|^{5/4-5(N+1)/2})$ as $|a| \to \infty$.

\begin{Lemma}[Mellin lemma]\label{lem:det-mellin}
Let $D$ be entire of order $< 2$, zero-free on $[0,\infty)$, with zeros $\rho$,
$\lambda_\rho = -\rho$ and $\zeta_D(s) = \sum_\rho \lambda_\rho^{-s}$ (principal
branch). Let $N \ge 1$, let $\nu_0, \dots, \nu_{N-1} < 2$ be distinct real numbers, none
an integer, and let $\delta > 0$, $0 < \theta_* < \pi$ and $A > 0$. Suppose that on
$S = \{|\arg a| < \theta_*,\ |a| > A\}$ a branch of $\log D$ satisfies
$\log D = \sum_{k<N} c_k\,a^{\nu_k} + \kappa + r(a)$ with $r = O(|a|^{-\delta})$
uniformly. Then $\zeta_D$ continues meromorphically to $\Re s > -\delta$, with at most
simple poles, at the $s = \nu_k$, of residues $\nu_k\sin(\pi\nu_k)\,c_k/\pi$. It is
regular at $s = 0, 1$, and $\zeta_D(0) = 0$. If $L$ is the
continuous logarithm of $D$ on $[0,\infty)$ agreeing with the given branch on
$(A,\infty)$, then for $a \ge 0$ (principal logarithms)
\begin{equation}\label{eq:lg-zetadet}
  L(a) = \kappa + \log\Delta_\zeta(a), \qquad
  \log\Delta_\zeta(a) := -\zeta_D'(0) + a\,\zeta_D(1)
  + \sum_\rho\Bigl[\log\Bigl(1 + \frac{a}{\lambda_\rho}\Bigr) - \frac{a}{\lambda_\rho}\Bigr];
\end{equation}
that is, in \eqref{eq:det-kappa}, $\kappa_1 = 0$ and $e^{\kappa_0} = e^{\kappa}$.
\end{Lemma}

\begin{proof}
Zeros with $|\rho| > A$ have $|\arg\rho| \ge \theta_*$, so all but finitely many satisfy
$|\arg\lambda_\rho| \le \pi - \theta_*$, and all satisfy $|\arg\lambda_\rho| < \pi$. By Hadamard
(genus $\le 1$), $F := -(\log D)'' = \sum_\rho (a + \lambda_\rho)^{-2}$, continuous on
$[0,\infty)$. For $|\arg\lambda| < \pi$ and $0 < \Re s < 2$,
$\int_0^\infty a^{1-s}(a+\lambda)^{-2}da = \Gamma(s)\Gamma(2-s)\lambda^{-s}$. Since
$|a + \lambda| \ge \sin(\theta_*/2)(a + |\lambda|)$ for $|\arg\lambda| \le \pi - \theta_*$,
Tonelli applies for $\max(\nu_0, \dots, \nu_{N-1},\text{order}) < \Re s < 2$, and
\begin{equation}\label{eq:lg-mellin}
  \zeta_D(s) = \frac{\sin\pi s}{\pi(1-s)}\,M(s), \qquad
  M(s) = \int_0^\infty a^{1-s}F(a)\,da .
\end{equation}
Cauchy's estimate on the discs $|b - a| \le \tfrac12 a\sin\theta_*$ gives
$r''(a) = O(a^{-2-\delta})$ as $a \to +\infty$. So
$F = \sum_k c_k'a^{\nu_k-2} + O(a^{-2-\delta})$ there, with $c_k' = -\nu_k(\nu_k-1)c_k$.
Put $R = F - \sum_k c_k'a^{\nu_k-2}\mathbf{1}_{[1,\infty)}$, bounded on $[0,1)$ and
$O(a^{-2-\delta})$ at $\infty$. For $-\delta < \Re s < 2$ the integral
$\int_0^\infty a^{1-s}R\,da$ converges absolutely, and
$M(s) = \int_0^\infty a^{1-s}R\,da + \sum_k c_k'/(s-\nu_k)$ continues $M$. So $\zeta_D$
is meromorphic on $\Re s > -\delta$. The prefactor in \eqref{eq:lg-mellin} is entire,
equals $1$ at $s = 1$, vanishes at $s = 0$ with derivative $1$, and does not vanish at
the non-integers $\nu_k$, where it gives the stated residues. So
$\zeta_D(1) = M(1) = \int_0^\infty R + \sum_k c_k'/(1-\nu_k)$, $\zeta_D(0) = 0$ and
$\zeta_D'(0) = M(0) = \int_0^\infty tR(t)\,dt - \sum_k c_k'/\nu_k$.

The series for $g := \log\Delta_\zeta$ converges locally uniformly on $[0,\infty)$
with two derivatives, so $g(0) = -\zeta_D'(0)$, $g'(0) = \zeta_D(1)$ and $g'' = -F$.
By Taylor's formula and, for $a \ge 1$,
$\int_1^a(a-t)c_k't^{\nu_k-2}dt = -c_ka^{\nu_k} + c_k'a/(1-\nu_k) + c_k'/\nu_k$,
\[
  g(a) = \sum_k c_k\,a^{\nu_k} + a\int_a^\infty R(t)\,dt - \int_a^\infty t\,R(t)\,dt
  = \sum_k c_k\,a^{\nu_k} + O(a^{-\delta}),
\]
exactly, with no $a^0$ and no $a^1$ term. As $L'' = -F = g''$, $L - g$ is affine, and
it is $\kappa + o(1)$ at infinity. So $L - g \equiv \kappa$.
\end{proof}

\begin{Remark}[Scope of part (ii)]\label{rem:det-lg-allorders}
Part (ii) is an asymptotic statement with power-rate remainders. By (ii) for $N+1$,
$r_N = Z_{2N}(\gamma_-) + O(|a|^{5/4-5(N+1)/2})$, so $C_N \ge |K_{2N}|$. The
$|K_{2N}|$ grow factorially: this is observed in \S\ref{subsec:det-numerics}, bounded
above by Proposition~\ref{prop:det-borel} below, which proves Borel summability in one
direction, and made precise in Corollary~\ref{cor:sr-largeorder}. Part (ii) alone does
not resolve $e^{Z(\gamma_+)}$ where it is exponentially small. With the $T$-system,
which extends it to power-rate asymptotics on a sector of opening $2\pi$ in
$a^{5/4}$, it does: Theorem~\ref{thm:det-stokes} below determines the Borel plane on
its first sheet and the Stokes jump on the ray $\arg a = \tfrac\pi5$, hence the
coefficients of \eqref{eq:det-twoterm} on $\tfrac\pi5 \le \arg a < \tfrac{3\pi}{5}$ in
the Borel-sum sense ($\tfrac12$ for the median sum on the Stokes ray, $1$ beyond it,
Corollary~\ref{cor:sr-median}) and Conjecture~\ref{conj:jumps} on the slice at this
ray. Near and beyond the wall $\arg a = \tfrac{3\pi}{5}$, where
$e^{Z(\gamma_+)}$ is not small, part (ii) does determine $D$, through a functional
equation: Theorem~\ref{thm:det-twoterm} below. The proof above is written for $b = 0$. For $\hb \to 0$ at fixed $(a,b)$, $b$ enters
only through $Q_0$, and the proof carries over wherever the strip exists
(Theorem~\ref{thm:det-lg-b}). For $|a| \to \infty$ at $\hb = 1$ and fixed $b$ the
scaling of Step~1 gives $f = \xi^3 + \xi + b\,u^{-6/5}$, which is not of the form
required in \cite[Thm.~1.1]{Dun}; the rescaling to a compact set of parameters in
Theorem~\ref{thm:det-lg-b}(iv) avoids this. For $\hb \ne 1$ on $b = 0$ see \S\ref{subsec:det-qp}.
\end{Remark}

The expansion of Theorem~\ref{thm:det-lg}(ii) is moreover Borel summable in one
direction. This follows from a theorem of Nemes \cite[Thm.~1.1]{Nem}, which
constructs the Liouville--Green solutions of Step~3 as Laplace transforms, in the
large parameter, of functions analytic in a strip of the Borel plane. For $w > 0$ let
$U(w) = \{t \in \CC : \operatorname{dist}(t, [0,\infty)) < w\}$, and let
$h = \beta/(2\sqrt2) \approx 0.339$ be the width of the strip $\Phi(\Sigma)$ of
Step~2: its two boundary lines contain $\Phi(0)$ and $\Phi(i)$, and
$|\Im\int_0^{i}\sqrt{f_\Sigma}\,d\xi| = \beta/(2\sqrt2)$ by the computation in the
proof of Lemma~\ref{lem:det-strip} at $a = 1$.

\begin{Proposition}[Borel summability in one direction]\label{prop:det-borel}
Let $u = a^{5/4}$, so that $\Re u > 0$ if and only if $|\arg a| < \tfrac{2\pi}{5}$,
write $Z_{2k}(\gamma_-)(a) = K_{2k}u^{1-2k}$ as in Theorem~\ref{thm:det-lg}(ii), and let
\begin{equation}\label{eq:lg-borel-transform}
  \widehat B(t) = \sum_{k \ge 1} \frac{K_{2k}}{(2k-2)!}\,t^{2k-2}
\end{equation}
be the Borel transform of the formal series $\sum_{k \ge 1}K_{2k}u^{1-2k}$.
\begin{enumerate}[label=(\roman*)]
\item The series \eqref{eq:lg-borel-transform} has a positive radius of convergence,
and $\widehat B$ continues analytically to $U(h)$. For every $w \in (0,h)$ there are
constants $M_w, \tau_w > 0$ with $|\widehat B(t)| \le M_w\,e^{\tau_w\Re t}$ on $U(w)$.
\item For every $w \in (0,h)$, $D$ has no zeros on the simply connected set
$H_w = \{|\arg a| < \tfrac{2\pi}{5},\ \Re u > \tau_w\}$, and
\begin{equation}\label{eq:lg-borel}
  \log D(a) - Z_0(\gamma_-)(a) - \log 2 - \frac{i\pi}{10}
  = \int_0^\infty e^{-ut}\,\widehat B(t)\,dt , \qquad a \in H_w ,
\end{equation}
for the branch of $\log D$ on $H_w$ that agrees with \eqref{eq:lg-log} on
$H_w \cap \Omega_V$.
\item Let $\hb > 0$, $w \in (0,h)$ and $D(a;\hb) = D(\hb^{-4/5}a;1)$, as in \S\ref{subsec:det-qp}. Fix
$a$ with $|\arg a| < \tfrac{2\pi}{5}$ and put $\theta = \tfrac54\arg a$. If
$\Re(a^{5/4}) > \tau_w\hb$, then, with the branch of \textup{(ii)} at $\hb^{-4/5}a$,
\[
\begin{aligned}
  &\log D(a;\hb) - \frac{Z_0(\gamma_-)(a)}{\hb} - \log 2 - \frac{i\pi}{10}\\
  &\qquad = \int_0^{\infty e^{i\theta}} e^{-s/\hb}\,
  \widehat B\bigl(a^{-5/4}s\bigr)\,\frac{ds}{a^{5/4}} ,
\end{aligned}
\]
that is, the series $\sum_{k \ge 1}\hb^{2k-1}Z_{2k}(\gamma_-)(a)$ is summed by the
Laplace integral in $1/\hb$, in the direction $\theta$, of its Borel transform.
\end{enumerate}
\end{Proposition}

Thus the series $\sum_{k\ge1}K_{2k}u^{1-2k}$ is Borel summable in the variable $u$, in
the direction $\arg t = 0$ of the Borel plane and in the strip sense of (i), and its Borel sum is
$\log D - Z_0(\gamma_-) - \log 2 - \tfrac{i\pi}{10}$ exactly, not only
asymptotically. For fixed $a$ it is Borel summable in $1/\hb$ in the direction
$\tfrac54\arg a$, which is $0$ only for $a > 0$.

\begin{proof}
\emph{Step B1 (the theorem of \cite{Nem}).} Equation \eqref{eq:lg-liouville} is
\cite[(1.3)]{Nem} with $\phi \equiv 0$ and with $\psi$ independent of $u$, on
$G = \Phi(\Sigma) = \{0 < \Im\zeta < h\}$. Fix $w \in (0,h)$, choose $\lambda > 0$ with
$w < h - 4\lambda$, put $d = \tfrac h2 - 2\lambda$, and fix $d_1 \in (\tfrac w2, d)$. Let
$\Delta = \{\lambda < \Im\zeta < h - \lambda\}$ and
$\Gamma = \{|\Im\zeta - \tfrac h2| < \lambda\}$. As $\bar\Delta \subset G$, $\psi$ is
analytic on $\Delta$, continuous on the closed strip $\bar\Delta$, hence bounded on
$\bar\Delta \cap \{|\Re\zeta| \le R\}$ for every $R$, and $\psi = O(|\zeta|^{-2})$ at
both ends by \eqref{eq:lg-liouville}, uniformly in $\Im\zeta$, as $\Im\Phi$ extends continuously
to $\partial\Sigma$ with the values $0$ and $h$, so that $|x| \to \infty$ uniformly as
$|\Re\zeta| \to \infty$ in $\bar\Delta$; so \cite[Condition~1.1]{Nem} holds on $\Delta$
with $\rho = 1$. Every point of $\Gamma$ has distance at least $d$ from $\partial\Delta$,
and $\Gamma$ is invariant under real translations, so $\Gamma$ may serve as both
$\Gamma^+(d)$ and $\Gamma^-(d)$ of \cite[\S1]{Nem}. By \cite[Thm.~1.1]{Nem}, for
$\Re u > 0$ there are solutions $W^\mp = e^{\mp u\zeta}(1 + \eta^\mp)$ of
\eqref{eq:lg-liouville} on $\Gamma$, with $\eta^\mp \to 0$ as $\Re\zeta \to \pm\infty$
and
\[
  \eta^\mp(u,\zeta) = \int_0^\infty e^{-ut}F^\mp(t,\zeta)\,dt ,
\]
where $F^\mp$ is analytic on $U(2d)\times\Gamma$ and, for every $\sigma > 0$, there is
$K(\sigma)$ with $|F^\mp(t,\zeta)| \le K(\sigma)\,e^{\sigma\Re t}$ on
$U(2d_1)\times\Gamma$ \cite[(1.11)]{Nem}.

One point of the proof in \cite[\S3]{Nem} is implicit there: that the continued $F^\mp$
satisfy, on all of $U(2d)\times\Gamma$, the partial differential equation
\cite[(3.1)]{Nem} from which the equation for $\eta^\mp$ follows. It follows from the
identity theorem. By \cite[(3.10)]{Nem}, $F^\mp$ coincides on $B(2d)\times\Gamma$,
$B(2d) = \{|t| < 2d\}$, with the sum of the convergent series of
\cite[Thm.~2.1]{Nem}, which satisfies \cite[(3.1)]{Nem} there; both sides of
\cite[(3.1)]{Nem} are analytic on the connected set $U(2d)\times\Gamma$, so the
equation holds on all of it. For $\phi \equiv 0$ it reads
$F^\mp_{\zeta\zeta} \mp 2F^\mp_{\zeta t} = \psi F^\mp$, with
$\mp 2F^\mp_\zeta(0,\zeta) = \psi(\zeta)$ by \cite[(3.2)]{Nem}. Cauchy's estimates in
$\zeta$, on discs of radius $\tfrac\lambda2$ about the points of
$\Gamma' = \{|\Im\zeta - \tfrac h2| < \tfrac\lambda2\}$, bound $F^\mp_\zeta$ and
$F^\mp_{\zeta\zeta}$ by $2K(\sigma)\lambda^{-1}e^{\sigma\Re t}$ and
$8K(\sigma)\lambda^{-2}e^{\sigma\Re t}$ on $U(2d_1)\times\Gamma'$. So for
$\Re u > \sigma$ the function $\eta^\mp$ may be differentiated twice under the integral
sign, and one integration by parts in $t$ gives
$\eta^\mp_{\zeta\zeta} \mp 2u\,\eta^\mp_\zeta = \psi(1 + \eta^\mp)$, that is, $W^\mp$
solves \eqref{eq:lg-liouville}. As $\sigma > 0$ is arbitrary, this holds for $\Re u > 0$.

\emph{Step B2 (identification).} The solutions $\mathcal{W}_0$, $\mathcal{W}_2$ of
Step~3 are, up to the factors of Step~6, the solutions $y_0$, $y_2$, so they do not
depend on the line $\ell_c$; take $c = \tfrac h2$, so that $\ell_c \subset \Gamma'$. On
$\ell_c$ the Wronskian of $W^-$ and $\mathcal{W}_0$ is
$e^{-2u\zeta}\bigl((1 + \eta^-)\varepsilon_0' - (1 + \varepsilon_0)\eta^-_\zeta\bigr)$.
The bracket is bounded, by \eqref{eq:lg-bounds} and by the Cauchy estimates of Step B1,
which give $|\eta^-_\zeta| \le 2K(\sigma)/(\lambda(\Re u - \sigma))$ for
$0 < \sigma < \Re u$. So the Wronskian, a constant, tends to $0$ as
$\Re\zeta \to +\infty$ and vanishes; $W^-$ is a multiple of $\mathcal{W}_0$, and the
two normalisations at $+\infty$ agree. Likewise for $W^+$ and $\mathcal{W}_2$ at
$-\infty$. Hence $W^- = \mathcal{W}_0$ and $W^+ = \mathcal{W}_2$, that is,
$\varepsilon_0 = \eta^-$ and $\varepsilon_2 = \eta^+$ on $\ell_c$, for every
$\Re u > 0$.

\emph{Step B3 (Laplace representation of $\varepsilon_j$, $\varepsilon_j'$).} Write
$\mathcal{L}g(u) = \int_0^\infty e^{-ut}g(t)\,dt$. Fix $\zeta_* \in \ell_c$ and put
$f_0 = F^-(\cdot,\zeta_*)$, $f_2 = F^+(\cdot,\zeta_*)$,
$g_0 = \partial_\zeta F^-(\cdot,\zeta_*)$ and $g_2 = \partial_\zeta F^+(\cdot,\zeta_*)$.
By Steps B1 and B2, at $\zeta_*$ and for $\Re u > 0$,
$\varepsilon_0 = \mathcal{L}f_0$, $\varepsilon_2 = \mathcal{L}f_2$,
$\varepsilon_0' = \mathcal{L}g_0$ and $\varepsilon_2' = \mathcal{L}g_2$.

\emph{Step B4 (a convolution algebra).} Let $\mathcal{E}$ be the set of functions $g$
analytic on $U(2d_1)$ such that for every $\sigma > 0$ there is $K_g(\sigma)$ with
$|g(t)| \le K_g(\sigma)e^{\sigma\Re t}$ on $U(2d_1)$. It contains the constants and,
by Steps B1 and B3, $f_0, f_2, g_0, g_2$. As $U(2d_1) = [0,\infty) + B(2d_1)$ is convex
and contains $0$, the convolution $(p*q)(t) = \int_0^t p(s)\,q(t-s)\,ds$, along the
segment $[0,t]$, is analytic on $U(2d_1)$. Since $\Re s + \Re(t-s) = \Re t$ on the
segment and $|t| \le \Re t + 4d_1$ on $U(2d_1)$,
\[
  |(p*q)(t)| \le K_p(\sigma)K_q(\sigma)\,|t|\,e^{\sigma\Re t}
  \le K_p(\sigma)K_q(\sigma)\,\sigma^{-1}e^{4\sigma d_1}\,e^{2\sigma\Re t} ,
\]
so $p*q \in \mathcal{E}$. For $p, q \in \mathcal{E}$, $\mathcal{L}p$ is holomorphic on
$\Re u > 0$, and $\mathcal{L}(p*q) = \mathcal{L}p\cdot\mathcal{L}q$ there by Fubini; in
particular $\mathcal{L}(1*p) = u^{-1}\mathcal{L}p$.

\emph{Step B5 (the Wronskian).} By Step~7 at $\zeta_*$, Step B3 and Step B4,
$\varrho = \mathcal{L}R$ for $\Re u > 0$, with
\[
  R = f_0 + f_2 + f_0*f_2
  + \tfrac12\,1*\bigl(g_2 + f_0*g_2 - g_0 - g_0*f_2\bigr) \in \mathcal{E}.
\]

\emph{Step B6 (the logarithm).} Fix $\sigma > 0$ and put $\mu = K_R(\sigma)$. By
induction on $n$, integrating along $[0,t]$,
$|R^{*n}(t)| \le \mu^n|t|^{n-1}e^{\sigma\Re t}/(n-1)!$ on $U(2d_1)$. Hence
$B_w = \sum_{n\ge1}(-1)^{n+1}R^{*n}/n$ converges locally uniformly on $U(2d_1)$, is
analytic there, and $|B_w(t)| \le \mu e^{\mu|t| + \sigma\Re t} \le \mu e^{4\mu d_1}e^{(\sigma+\mu)\Re t}$.
Put $\tau_w = \sigma + \mu$ and $M_w = \mu e^{4\mu d_1}$. For $\Re u > \tau_w$,
$|\varrho| \le \mu/(\Re u - \sigma) < 1$ and
$\sum_n n^{-1}\int_0^\infty|e^{-ut}R^{*n}(t)|\,dt \le \sum_n n^{-1}\bigl(\mu/(\Re u - \sigma)\bigr)^n
< \infty$, so termwise integration gives
$\mathcal{L}B_w = \sum_n(-1)^{n+1}\varrho^n/n = \operatorname{Log}(1 + \varrho)$, the
principal logarithm. By \eqref{eq:lg-main}, $D \ne 0$ on $H_w$, and, $1 + \varrho$ being
holomorphic in $a$ (Step~7), $Z_0(\gamma_-) + \log 2 + \tfrac{i\pi}{10} +
\operatorname{Log}(1 + \varrho)$ is a holomorphic branch of $\log D$ on $H_w$. On the
connected set $H_w \cap \Omega_V$ it is the branch \eqref{eq:lg-log}, whose $r$ is
$\operatorname{Log}(1 + \varrho)$ (Step~7). This is \eqref{eq:lg-borel} with $B_w$ in
place of $\widehat B$.

\emph{Step B7 (the coefficients).} Write $B_w(t) = \sum_{n\ge0}b_nt^n/n!$ on
$B(2d_1)$. By Watson's lemma \cite{Olv}, $\mathcal{L}B_w(u) \sim \sum_{n\ge0}b_nu^{-n-1}$
as $u \to +\infty$. On the other hand, for $a \to +\infty$ and every $N$,
Theorem~\ref{thm:det-lg}(ii) gives $\log D - Z_0(\gamma_-) - \log 2 - \tfrac{i\pi}{10}
= \sum_{k=1}^{N-1}K_{2k}u^{1-2k} + O(u^{1-2N})$. Asymptotic expansions in powers of
$u^{-1}$ are unique, so $b_{2k-2} = K_{2k}$ for $k \ge 1$ and $b_n = 0$ for odd $n$. So
\eqref{eq:lg-borel-transform} converges on $B(2d_1)$, and $B_w$ is its analytic
continuation to the connected set $U(2d_1) \supset U(w)$. These continuations agree for
different $w$, and $U(h) = \bigcup_{w<h}U(w)$; this proves (i) and (ii).

\emph{Step B8 ($\hb$).} For $\hb > 0$, $\hb^{-4/5}a$ has the same argument as $a$,
$(\hb^{-4/5}a)^{5/4} = a^{5/4}/\hb$ and $Z_0(\gamma_-)(\hb^{-4/5}a) =
Z_0(\gamma_-)(a)/\hb$. So (iii) is (ii) at $\hb^{-4/5}a$, after the substitution
$s = a^{5/4}t$; and $K_{2k}(a^{5/4}/\hb)^{1-2k} = \hb^{2k-1}Z_{2k}(\gamma_-)(a)$.
\end{proof}

The proof uses Step~7 at one point of one trajectory and the half-plane $\Re u > 0$ of
\cite[Thm.~1.1]{Nem}, which corresponds to one direction of the Borel plane. So it needs no uniformity in
$\arg a$, no input from the Koike--Sch\"afke theory and no numerical input. The constants in the proof of \cite[Thm.~1.1]{Nem}, in its
estimates (3.14)--(3.16), would make $M_w$ and $\tau_w$ computable; we have not evaluated them. Cauchy's estimate on circles $|t| = w' < w$
gives the Gevrey-$1$ bound
$|K_{2k}| \le M_we^{\tau_ww}\,(2k-2)!\,w^{2-2k}$ for every $w < h$, an upper bound
for the factorial growth seen in \S\ref{subsec:det-numerics}. This proof is the one that
extends to every $(a,b)$ with $\Delta \ne 0$ (Proposition~\ref{prop:det-borel-b}).

What is not claimed: the proposition is a statement in a strip, not in a sector, of
the Borel plane; it says nothing about $\widehat B$ outside $U(h)$. The exponentially
small term $e^{Z(\gamma_+)}$ comes from a singularity of $\widehat B$ at
$t_0 = -Z_0(\gamma_+)(a)/u = \beta e^{-i\pi/4}$, at distance $\beta/\sqrt2 = 2h$ from
$[0,\infty)$, outside $U(h)$ (Theorem~\ref{thm:det-stokes}). The half-plane $\Re u > 0$ contains the Stokes ray
$\arg a = \tfrac\pi5$. There, for $\hb > 0$, (iii) is the Laplace integral in the
direction $\theta = \tfrac\pi4$, while the Stokes direction of the series, that of
$-Z_0(\gamma_+)(a)$, is $\theta = 0$, which corresponds to $\arg t = -\tfrac\pi4$.
So \eqref{eq:lg-borel} at $\arg a = \tfrac\pi5$ is not a lateral Borel sum on the Stokes
ray: identifying it with one would require $\widehat B$ to be analytic, with
exponential bounds, in the sector $-\tfrac\pi4 < \arg t < 0$, which the strip does not
give. In particular Proposition~\ref{prop:det-borel} alone does not determine the
coefficients $\tfrac12$ and $1$ of \eqref{eq:det-twoterm}, which are measured against
least-term truncation; Theorem~\ref{thm:det-stokes} and Corollary~\ref{cor:sr-median}
determine them in the Borel-sum sense.

\begin{Remark}[Beyond one direction]\label{rem:det-borel-scope}
(a) \emph{Symmetry.} By \eqref{eq:lg-Kreal},
$\overline{\widehat B(\bar t)} = i\widehat B(it)$ near $t = 0$, and $\widehat B$ is
even. So $\widehat B$ continues, with the bounds of (i), to $iU(w)$, $-U(w)$ and
$-iU(w)$, and Lemma~\ref{lem:det-reflection} carries \eqref{eq:lg-borel} to the mirror
sector. Inserting both forms into the $T$-system gives a Stokes relation, with
constant $1$, between the Borel sums in the directions $\arg t = 0$ and
$\arg t = -\tfrac\pi2$, across the sector between them, which contains $t_0$.

(b) \emph{The Stokes ray.} \S\ref{subsec:lg-stokesray} localises this relation to the
ray $\arg t = -\tfrac\pi4$ through $t_0$, which for $\arg a = \tfrac\pi5$ and $\hb > 0$
is the Stokes direction $\theta = 0$: $\widehat B$ continues to the plane cut along
$\pm[1,\infty)\,t_0$, with one exponential type, and its lateral sums on the ray differ
by $\log(1 + e^{X})$ (Theorem~\ref{thm:det-stokes}), the form of
Conjecture~\ref{conj:jumps} on this slice with Stokes constant $1$. That proof uses the
$T$-system and Theorem~\ref{thm:det-twoterm} instead of \cite{Nem}, and contains
Proposition~\ref{prop:det-borel}(i)--(ii). What remains open is listed in
Remark~\ref{rem:sr-scope}(c); for $b \ne 0$ see \S\ref{subsec:lg-offslice}.
\end{Remark}

\subsection{The $T$-system and the two-term formula}\label{subsec:lg-tsystem}

Theorem~\ref{thm:det-lg}(ii) gives $D$ to every power of $a$ on
$|\arg a| < \tfrac{2\pi}{5}$, and Lemma~\ref{lem:det-reflection} carries this to the
mirror sector. A functional equation carries both across the wall
$\arg a = \tfrac{3\pi}{5}$, where $e^{Z(\gamma_+)}$ stops being small. Throughout
this subsection $b = 0$, $\hb = 1$, $\kappa_0 = \log 2 + \tfrac{i\pi}{10}$,
$\nu_k = \tfrac54 - \tfrac52 k$, and, for $N \ge 1$,
\begin{equation}\label{eq:lg-ZN}
  Z_N(\gamma_-)(a) = \sum_{k<N} K_{2k}\,a^{\nu_k}, \qquad
  Z_N(\gamma_+)(a) = \sum_{k<N} (-i)(-1)^k K_{2k}\,a^{\nu_k}
\end{equation}
(principal powers): the quantum periods at $\hb = 1$ truncated after $Z_{2N-2}$,
the second with the coefficients of \eqref{eq:det-twoterm}.

\begin{Lemma}[$T$-system]\label{lem:det-tsystem}
For all $a \in \CC$,
\begin{equation}\label{eq:det-tsystem}
  D(a)\,D(\omega^{-2}a) \;=\; 4e^{i\pi/5} \;+\; 2e^{i\pi/10}\,D(\omega^{-1}a).
\end{equation}
Equivalently, $d := e^{-\kappa_0}D$ satisfies
$d(a)\,d(\omega^{-2}a) = 1 + d(\omega^{-1}a)$.
\end{Lemma}

\begin{proof}
Write $[jk] = W[y_j, y_k]$, with indices modulo $5$ ($y_5 = y_0$, as
$\omega^5 = 1$). The Wronskians of four solutions of a second-order equation are
the $2\times2$ minors of their Cauchy data at one point, so they satisfy the
Pl\"ucker relation $[02][13] = [01][23] + [03][12]$. From
$y_{k+j}(x,a) = y_j(\omega^{-k}x, \omega^{-2k}a)$ one has
$[k,k+j](a) = \omega^{-k}[0j](\omega^{-2k}a)$, the factor coming from $d/dx$.
The adjacent Wronskian $w := [01]$ does not depend on $a$: on the common sector
$-\tfrac\pi5 < \arg x < \tfrac{3\pi}{5}$ of \eqref{eq:lg-sibuya} for $y_0$ and for
$y_1(x,a) = y_0(\omega^{-1}x, \omega^{-2}a)$ one has
$E(\omega^{-1}x, \omega^{-2}a) = -E(x,a)$, so
$y_1 \sim \omega^{3/4}x^{-3/4}e^{E}$ and $y_1' \sim -\omega^{-7/4}x^{3/4}e^{E}$, whence
$w = \omega^{3/4} - \omega^{-7/4} = 2\omega^{3/4} = 2ie^{-i\pi/5}$, the value
checked in \S\ref{subsec:det-numerics}. Hence $[01] = w$, $[12] = \omega^{-1}w$,
$[23] = \omega^{-2}w$, $[02] = D(a)$, $[13] = \omega^{-1}D(\omega^{-2}a)$ and
$[03] = -[35] = -\omega^{-3}D(\omega^{-6}a) = -\omega^{-3}D(\omega^{-1}a)$.
Substituting and multiplying by $\omega$ gives
$D(a)D(\omega^{-2}a) = \omega^{-1}w^2 - \omega^{-3}w\,D(\omega^{-1}a)$, with
$\omega^{-1}w^2 = 4\omega^{1/2} = 4e^{i\pi/5}$ and
$-\omega^{-3}w = -2\omega^{-9/4} = 2e^{i\pi/10}$.
\end{proof}

In the variables $x_n = d(\omega^{-n}a)$ the lemma is the recurrence
$x_{n-1}x_{n+1} = 1 + x_n$, the exchange relation of the $A_2$ cluster algebra,
whose period five matches $\omega^5 = 1$; for the Stokes multipliers it is one of
the classical quadratic relations (cf.\ \cite{Sib}; the relations among the five Stokes
multipliers are stated in \cite[\S2]{Mas}). Its constants are
$c_1 = 4e^{i\pi/5} = c_2^2$ and $c_2 = 2e^{i\pi/10} = e^{\kappa_0}$: the functional
equation has unit constants exactly in the normalisation in which
Theorem~\ref{thm:det-lg} reads $\log d \sim Z(\gamma_-)$. As a check, the two sides
of \eqref{eq:det-tsystem}, enclosed in ball arithmetic with the evaluator of
\S\ref{subsec:det-numerics}, overlap at $a = 0$, $3+i$, $-6.25$, $10i$, $-20+5i$ and
$12+7i$, with relative radii below $2\times10^{-15}$.

\begin{Theorem}[Two-term formula]\label{thm:det-twoterm}
Let $N \ge 1$, and let $A_N$, $C_N$ be the constants of Theorem~\ref{thm:det-lg}(ii).
\begin{enumerate}[label=(\roman*)]
\item For $0 \le \arg a \le \tfrac{4\pi}{5}$ and $|a| \ge A_N$,
\begin{equation}\label{eq:lg-twoterm}
  D(a) = e^{\kappa_0}\,e^{Z_N(\gamma_-)(a) + \epsilon_N^-(a)}
  \Bigl(1 + e^{Z_N(\gamma_+)(a) + \epsilon_N^+(a)}\Bigr),
  \qquad |\epsilon_N^\pm(a)| \le C_N\,|a|^{5/4 - 5N/2},
\end{equation}
with $\epsilon_N^\pm$ continuous, and holomorphic for $0 < \arg a < \tfrac{4\pi}{5}$ and
$|a| > A_N$.
That is, \eqref{eq:det-twoterm} holds with power-rate errors in the exponent and in
the coefficient of $e^{Z(\gamma_+)}$, uniformly in $\arg a$.
\item For $\tfrac{2\pi}{5} \le \arg a \le \pi$ and $|a| \ge A_N$,
\begin{equation}\label{eq:lg-threeterm}
\begin{aligned}
  e^{-\kappa_0}D(a) = {}& e^{Z_N(\gamma_-)(a) + \delta_1(a)}
  + e^{Z_N(\gamma_-)(a) + Z_N(\gamma_+)(a) + \delta_2(a)}\\
  &+ e^{Z_N(\gamma_+)(a) + \delta_3(a)},
\end{aligned}
\end{equation}
with $|\delta_j(a)| \le 2C_N\,|a|^{5/4 - 5N/2}$,
the powers on $\arg a = \pi$ being the boundary values from $\Im a > 0$.
\item On every closed subsector of $-\tfrac\pi5 < \arg a < \pi$,
\eqref{eq:lg-twoterm} holds for $|a|$ large with
$|\epsilon_N^\pm(a)| \le C'|a|^{5/4 - 5N/2}$, $C'$ depending on $N$ and the
subsector. On the rays $\arg a = -\tfrac\pi5$ and $\arg a = \pi$ it fails: there
is no representation \eqref{eq:lg-twoterm} with $\epsilon_N^\pm \to 0$ along them.
\end{enumerate}
\end{Theorem}

\begin{proof}
(a) \emph{The mirror sector.} For $-\tfrac{4\pi}{5} < \arg z < 0$ put
$a' = \iota(z) = \omega^{-1}\bar z$, so that $|\arg a'| < \tfrac{2\pi}{5}$ and
$|a'| = |z|$. By Lemma~\ref{lem:det-reflection}, $D(z) = -\omega^3\,\overline{D(a')}$,
and $-\omega^3e^{\bar\kappa_0} = e^{\kappa_0}$. As $\bar a'^{\,\nu} = (\omega z)^{\nu}
= e^{2\pi i\nu/5}z^{\nu}$ for these $z$, Theorem~\ref{thm:det-lg}(ii) at $a'$ gives
$D(z) = e^{\kappa_0}\exp\bigl(\sum_{k<N}\tilde K_{2k}z^{\nu_k} + \overline{r_N(a')}\bigr)$
with $\tilde K_{2k} = \bar K_{2k}e^{2\pi i\nu_k/5}$. On the overlap
$-\tfrac{2\pi}{5} < \arg z < 0$ the two expansions of $\log D$ differ by
$\sum_{k<N}(\tilde K_{2k} - K_{2k})z^{\nu_k} = 2\pi i m + O(|z|^{5/4-5N/2})$ with
$m \in \ZZ$ constant; letting $|z| \to \infty$ along a ray gives, inductively in $k$
($\nu_0 > 0 > \nu_1 > \dots$), $\tilde K_{2k} = K_{2k}$ and $m = 0$. As $N$ is
arbitrary,
\begin{equation}\label{eq:lg-Kreal}
  \bar K_{2k} \;=\; e^{-2\pi i\nu_k/5}K_{2k} \;=\; -i(-1)^kK_{2k},
  \quad\text{that is,}\quad K_{2k} = P_k\,e^{i\pi\nu_k/5},\ P_k \in \RR ,
\end{equation}
for all $k \ge 0$. So $Z_{2k}(\gamma_+)(a) = \overline{Z_{2k}(\gamma_-)(\bar a)}$, the
quantum periods of the conjugate cycle (\S\ref{subsec:det-wallmap}), and the branch of
$\log D$ of Theorem~\ref{thm:det-lg} extends continuously to
$\bar S_N = \{-\tfrac{4\pi}{5} \le \arg z \le \tfrac{2\pi}{5},\ |z| \ge A_N\}$, with
\begin{equation}\label{eq:lg-ext}
  \log D(z) = \kappa_0 + Z_N(\gamma_-)(z) + r_N(z), \qquad
  |r_N(z)| \le C_N\,|z|^{5/4 - 5N/2} ,
\end{equation}
first on the open sector and then, by continuity, on its closure, which avoids the
negative axis ($D$ does not vanish on the boundary rays, as $|e^{-Z_N(\gamma_-)}D|$ is
bounded below on the open sector).

(i) Let $0 \le \arg a \le \tfrac{4\pi}{5}$ and $|a| \ge A_N$. Then $\omega^{-1}a$ and
$\omega^{-2}a$ lie in $\bar S_N$, with $\arg(\omega^{-j}a) = \arg a - \tfrac{2\pi j}{5}$,
so $(\omega^{-j}a)^{\nu} = e^{-2\pi ij\nu/5}a^{\nu}$. As $e^{-2\pi i\nu_k/5} = -i(-1)^k$
and $e^{-4\pi i\nu_k/5} = -1$,
\begin{equation}\label{eq:lg-rot}
  Z_N(\gamma_-)(\omega^{-1}a) = Z_N(\gamma_+)(a), \qquad
  Z_N(\gamma_-)(\omega^{-2}a) = -Z_N(\gamma_-)(a).
\end{equation}
By \eqref{eq:lg-ext}, $d(\omega^{-2}a) = \exp(-Z_N(\gamma_-)(a) + r_N(\omega^{-2}a)) \ne 0$
and $d(\omega^{-1}a) = \exp(Z_N(\gamma_+)(a) + r_N(\omega^{-1}a))$, and
Lemma~\ref{lem:det-tsystem}, $d(a) = (1 + d(\omega^{-1}a))/d(\omega^{-2}a)$, gives
\eqref{eq:lg-twoterm} with $\epsilon_N^- = -r_N(\omega^{-2}a)$ and
$\epsilon_N^+ = r_N(\omega^{-1}a)$.

(ii) Let $\tfrac{2\pi}{5} \le \arg a \le \pi$, $|a| \ge A_N$, and $r_j = r_N(\omega^{-j}a)$.
Then $z = \omega^{-1}a$ has $0 \le \arg z \le \tfrac{3\pi}{5}$, the points $\omega^{-2}a$
and $\omega^{-3}a$ lie in $\bar S_N$, and as in \eqref{eq:lg-rot}
$Z_N(\gamma_-)(z) = Z_N(\gamma_+)(a)$ and $Z_N(\gamma_+)(z) = -Z_N(\gamma_-)(a)$. So (i) at
$z$ gives $d(\omega^{-1}a) = e^{Z_N(\gamma_+)(a) - r_3}\bigl(1 + e^{-Z_N(\gamma_-)(a) + r_2}\bigr)$,
and the $T$-system gives \eqref{eq:lg-threeterm} with $\delta_1 = -r_2$,
$\delta_2 = -r_2 - r_3$ and $\delta_3 = -r_3$.

(iii) Write $\theta = \arg a$. As $Z_0(\gamma_\pm)(a) = \beta e^{\pm3\pi i/4}a^{5/4}$,
$\Re Z_N(\gamma_+)(a) = \beta|a|^{5/4}\cos(\tfrac54\theta + \tfrac{3\pi}{4}) + O(|a|^{-5/4})$
and $\Re Z_N(\gamma_-)(a) = \beta|a|^{5/4}\cos(\tfrac54\theta - \tfrac{3\pi}{4}) + O(|a|^{-5/4})$.
For $0 \le \theta \le \tfrac{4\pi}{5}$ the claim is (i). For
$-\tfrac\pi5 + \eta \le \theta \le 0$, $\Re Z_N(\gamma_+) \le -c_\eta|a|^{5/4}$ and
\eqref{eq:lg-ext} gives \eqref{eq:lg-twoterm} with $\epsilon_N^+ = 0$ and
$\epsilon_N^- = r_N - \log(1 + e^{Z_N(\gamma_+)})$. For
$\tfrac{4\pi}{5} \le \theta \le \pi - \eta$, $\Re Z_N(\gamma_-) \ge c_\eta|a|^{5/4}$ and (ii)
gives it with $\epsilon_N^- = \delta_1$ and
$\epsilon_N^+ = \delta_2 - \delta_1 + \log(1 + e^{\delta_3 - \delta_2 - Z_N(\gamma_-)})$. On
$\theta = \pi$, where $Z_N(\gamma_-)$ is imaginary by \eqref{eq:lg-action} below and
$\Re Z_N(\gamma_+) \to +\infty$, (ii) gives
$e^{-\kappa_0 - Z_N(\gamma_-) - Z_N(\gamma_+)}D = 1 + e^{-Z_N(\gamma_-)} + o(1)$ with
$|e^{-Z_N(\gamma_-)}| = 1$, while the right side of \eqref{eq:lg-twoterm}, divided by
the same factor, is $1 + o(1)$ if $\epsilon_N^\pm \to 0$. On $\theta = -\tfrac\pi5$,
where $Z_N(\gamma_+)$ is imaginary, \eqref{eq:lg-ext} gives
$e^{-\kappa_0 - Z_N(\gamma_-)}D \to 1$, while
$1 + e^{Z_N(\gamma_+) + \epsilon_N^+}$, with $|e^{Z_N(\gamma_+)}| = 1$, does not tend to $1$.
\end{proof}

The proof uses Theorem~\ref{thm:det-lg}(ii), Lemma~\ref{lem:det-reflection},
Sibuya's asymptotics \eqref{eq:lg-sibuya} for the adjacent Wronskian and the
$T$-system; it uses no Borel summation and no numerical input. By the rescaling
$D(a;\hb) = D(\hb^{-4/5}a;1)$ of \S\ref{subsec:det-qp}, the same statements hold as
$\hb \to 0$, with $Z_{2k}$ replaced by $\hb^{2k-1}Z_{2k}$ and the errors by
$O(\hb^{2N-1})$, uniformly for $a$ in compact subsets of the closed sectors minus $0$.

\emph{The constant, alternatively.} The proof of (i) uses $\kappa_0$ only through
$c_1 = c_2^2$, $c_2 = e^{\kappa_0}$. Conversely, Lemmas~\ref{lem:det-tsystem}
and~\ref{lem:det-reflection} fix $e^{\kappa_0}$ up to sign from the form of the
asymptotics alone. Suppose only that $\log D = Z_N(\gamma_-) + \kappa + o(1)$ on
$|\arg a| < \tfrac{2\pi}{5}$ for some constant $\kappa$. Step (a) then gives
$e^{\kappa} = -\omega^3e^{\bar\kappa}$, so $\arg e^{\kappa} \equiv \tfrac{\pi}{10}
\pmod\pi$, and the same expansion, with the same constant, on
$-\tfrac{4\pi}{5} < \arg a < 0$. For $0 < \arg a < \tfrac{2\pi}{5}$ the left side of
\eqref{eq:det-tsystem} is then $e^{2\kappa}(1 + o(1))$, by \eqref{eq:lg-rot}, and its
right side is $4e^{i\pi/5} + O(e^{-c|a|^{5/4}})$, as $\Re Z_0(\gamma_+) < 0$ there. So
$e^{2\kappa} = 4e^{i\pi/5}$: $|e^{\kappa}| = 2$, the modulus in
Proposition~\ref{prop:det-log2}, from Sibuya's adjacent Wronskian alone.

\begin{Remark}[What Theorem~\ref{thm:det-twoterm} proves]\label{rem:det-twoterm-scope}
For $-\tfrac\pi5 < \arg a < \tfrac{3\pi}{5}$, $\Re Z_0(\gamma_+) < 0$, so
$e^{Z_N(\gamma_+)}$ is exponentially small on closed subsectors and (iii) reduces
there to the single-cycle form $\log D = Z_N(\gamma_-) + \kappa_0 +
O(|a|^{5/4-5N/2})$. With \eqref{eq:lg-ext} and Lemma~\ref{lem:det-reflection}, which
maps $-\pi < \arg a \le -\tfrac{4\pi}{5}$ onto
$\tfrac{2\pi}{5} \le \arg a < \tfrac{3\pi}{5}$, this proves
\eqref{eq:det-singlecycle} at power rate on closed subsectors of the whole sector
$-\pi < \arg a < \tfrac{3\pi}{5}$ found numerically in \S\ref{subsec:det-numerics}.
The term $e^{Z(\gamma_+)}$ is visible at power rate only where
$\Re Z(\gamma_+) \ge -(\tfrac52N - \tfrac54)\log|a| + O(1)$, that is, within an angle
$O(|a|^{-5/4}\log|a|)$ of the wall and beyond it. There (i) proves that its
coefficient is $1 + O(|a|^{5/4-5N/2})$: the Stokes constant $1$ of
\eqref{eq:det-twoterm} where the term is visible. Between the Stokes ray
$\arg a = \tfrac\pi5$ and that neighbourhood the term lies beyond every power of
$a$; its coefficients there, $\tfrac12$ on the ray and $1$ beyond, measured in
\S\ref{subsec:det-numerics}, are statements about Borel sums, proved in
Theorem~\ref{thm:det-stokes} and Corollary~\ref{cor:sr-median}; for least-term
truncation the real part on the ray is exact (Corollary~\ref{cor:sr-median}(a)), the
imaginary part on it is determined asymptotically (Theorem~\ref{thm:lt-ray}), and the
rest remains numerical. Part (ii) identifies the third
exponential seen numerically near $\arg a = \pi$: it is $e^{Z(\gamma_+)}$, smaller
than $e^{Z(\gamma_-) + Z(\gamma_+)}$ by the factor $e^{-Z(\gamma_-)}$, exponentially small for
$\arg a < \pi$ and of modulus $1$ on $\arg a = \pi$. On that ray the remaining term
$e^{Z(\gamma_-)}$ is smaller than the other two by $e^{-\beta|a|^{5/4}}$, the factor
in the Gamow estimate of the resonance widths in \S\ref{subsec:det-numerics}; as it
lies below the power-rate errors $\delta_j$, the widths are not proved either.
\end{Remark}

On the wall and on the ray $\arg a = \pi$ the truncated periods are imaginary. With
$P_k$ as in \eqref{eq:lg-Kreal}, $Z_{2k}(\gamma_\mp)(re^{i\theta}) =
P_kr^{\nu_k}e^{i\nu_k(\theta \pm \pi/5)}$, and for $r > 0$
\begin{equation}\label{eq:lg-action}
  Z_N(\gamma_+)(re^{3\pi i/5}) = -i\mathcal A_N(r), \qquad
  Z_N(\gamma_-)(re^{i\pi}) = i\mathcal A_N(r), \qquad
  \mathcal A_N(r) := \sum_{k<N}\mathsf a_k\, r^{\nu_k},
\end{equation}
where $\mathsf a_k = (-1)^{k+1}P_k$, with $\mathsf a_0 = \beta$ and $\mathsf a_1 = B(\tfrac14,\tfrac12)/16$. Thus
$\mathcal A_N$ is the action $|Z(\gamma_2,\hb)|$ of the resonance family in
\S\ref{subsec:det-numerics}, truncated after $Z_{2N-2}$.

\begin{Corollary}[Zeros: Bohr--Sommerfeld rule, Maslov constant, count]\label{cor:det-bs}
Fix $N \ge 1$. There is $A' \ge A_N$ such that the following hold.
\begin{enumerate}[label=(\alph*)]
\item Every zero $a$ of $D$ with $|a| \ge A'$ lies within an angle $O(|a|^{-5N/2})$
of the wall $\arg a = \tfrac{3\pi}{5}$ or of the ray $\arg a = \pi$; those near $\pi$
are the images under $\iota$ of those near $\tfrac{3\pi}{5}$, with the same moduli.
The zeros near $\tfrac{3\pi}{5}$ are simple, and they are exactly the solutions there
of the exact quantisation condition
\begin{equation}\label{eq:lg-bs}
  e^{\mathcal Z_+(a)} = -1, \qquad
  \mathcal Z_+(a) := \log D(\omega^{-1}a) - \kappa_0
  = Z_N(\gamma_+)(a) + O(|a|^{5/4-5N/2}),
\end{equation}
with the branch of \eqref{eq:lg-ext}. Each has $\mathcal Z_+(a) = -(2m+1)\pi i$ for
an integer $m = m(a) \ge 0$, every sufficiently large $m$ occurring exactly once, and
$\mathcal A_N(|a|) = 2\pi(m + \tfrac12) + O(|a|^{5/4-5N/2})$.
\item If $R \to \infty$ with
$\operatorname{dist}(\mathcal A_N(R)/2\pi,\, \ZZ + \tfrac12) \ge \eta$ for a fixed
$\eta > 0$, then for $R$ large the number of zeros of $D$ in $|a| < R$ is
\begin{equation}\label{eq:lg-count}
  n_D(R) \;=\; 2\,\#\bigl\{m \ge 0 : 2\pi(m + \tfrac12) < \mathcal A_N(R)\bigr\}.
\end{equation}
\item Hence $m(a)$ is half the number of zeros of $D$ of modulus less than $|a|$.
Writing $a_n'$ for the zero near $\tfrac{3\pi}{5}$ with $m(a_n') = n$ and
$\mathcal A_N(|a_n'|) = 2\pi(n + \mu_n)$,
\begin{equation}\label{eq:lg-maslov}
  \mu_n \;=\; \frac12 - \frac{\mathsf a_N}{2\pi}\,|a_n'|^{5/4-5N/2}
  + O\bigl(|a_n'|^{5/4-5(N+1)/2}\bigr)
  \;=\; \frac12 + O(n^{1-2N});
\end{equation}
for $N = 1$, $\mu_n = \tfrac12 - \tfrac{B(1/4,1/2)}{32\pi}\,|a_n'|^{-5/4} +
O(|a_n'|^{-15/4})$.
\item $n_D(R) = \tfrac{\beta}{\pi}R^{5/4} + O(1)$, half of the zeros lying near each
ray, and $D$ has the indicator \eqref{eq:det-threearc}:
$\log|D(Re^{i\theta})| = h(\theta)R^{5/4} + \log 2 + o(1)$ uniformly on closed arcs
avoiding $\theta = \tfrac{3\pi}{5}$ and $\theta = \pi$.
\end{enumerate}
\end{Corollary}

\begin{proof}
Write $r = |a|$ and $\phi = \arg a - \tfrac{3\pi}{5}$; recall $\nu_N = \tfrac54 - \tfrac52N$. By
\eqref{eq:lg-action}, $Z_{2k}(\gamma_+)(a) = -i\mathsf a_kr^{\nu_k}e^{i\nu_k\phi}$, so
\begin{equation}\label{eq:lg-rezp}
  \Re Z_N(\gamma_+)(a) = \sum_{k<N}\mathsf a_k r^{\nu_k}\sin(\nu_k\phi)
  = \beta r^{5/4}\sin(\tfrac54\phi) + O(r^{-5/4}|\phi|).
\end{equation}
(a) By \eqref{eq:lg-ext}, $D$ has no zeros in $\bar S_N$. For
$0 \le \arg a \le \tfrac{4\pi}{5}$ the proof of Theorem~\ref{thm:det-twoterm}(i) gives
$e^{-\kappa_0}D(a) = d(\omega^{-2}a)^{-1}\bigl(1 + e^{\mathcal Z_+(a)}\bigr)$ with
$\mathcal Z_+ = Z_N(\gamma_+) + \epsilon_N^+$, so the zeros there are the solutions of
\eqref{eq:lg-bs}. At a zero $\Re\mathcal Z_+ = 0$, so
$|\Re Z_N(\gamma_+)(a)| \le C_Nr^{\nu_N}$, and \eqref{eq:lg-rezp} forces
$|\phi| \le c\,r^{\nu_N - 5/4} = c\,r^{-5N/2}$. The involution $\iota$ preserves $|a|$
and, by Lemma~\ref{lem:det-reflection}, the zero set; it maps
$\{0 \le \arg a \le \tfrac{4\pi}{5}\}$ onto
$\{\tfrac{4\pi}{5} \le \arg a \le \tfrac{8\pi}{5}\}$ and the wall onto $\arg a = \pi$.
This gives the location. Near the wall put $s = a^{5/4}$ and
$K_+ = -iK_0 = \beta e^{3\pi i/4}$. Then $\mathcal Z_+ = K_+s + g(s)$ with
$g = O(|s|^{-1})$ and, by Cauchy's estimate on discs of radius comparable to $|s|$
inside the sector of Theorem~\ref{thm:det-twoterm}(i), $g' = O(|s|^{-2})$. So
$d\mathcal Z_+/ds \ne 0$, and the zeros are simple, since
$D' = -e^{\kappa_0}d(\omega^{-2}a)^{-1}\mathcal Z_+'$ at a zero. A solution of
$\mathcal Z_+ = -(2m+1)\pi i$ has $s - s_m = -g(s)/K_+ = O(|s|^{-1})$,
where $K_+s_m = -(2m+1)\pi i$, that is, $s_m = (2m+1)\tfrac{\pi}{\beta}e^{3\pi i/4}$;
on $|s - s_m| = 1$, $|g| < \beta = |K_+(s - s_m)|$ for large $m$, so by Rouch\'e's
theorem there is exactly one solution. Values $\mathcal Z_+ = -(2m+1)\pi i$ with $m < 0$
do not occur for large $r$, as $\mathcal A_N(r) > 0$. Finally
$Z_N(\gamma_+)(a) = -i\mathcal A_N(r) + O(r^{5/4}|\phi|)$ gives
$\mathcal A_N(r) = 2\pi(m + \tfrac12) + O(r^{\nu_N})$.

(b) By (a), $D \ne 0$ on $|a| = R$. The involution $\iota$ maps this circle to itself,
reversing orientation and fixing the points of argument $-\tfrac\pi5$ and
$\tfrac{4\pi}{5}$, and $\arg D(\iota a) = \tfrac\pi5 - \arg D(a)$ by
Lemma~\ref{lem:det-reflection}. So $\arg D$ changes by the same amount along the
arcs $H_1 = \{-\tfrac\pi5 \le \theta \le \tfrac{4\pi}{5}\}$ and $\iota(H_1)$, both
traversed counterclockwise, and by the argument principle
$n_D(R) = \pi^{-1}\Delta_{H_1}\arg D$. Use \eqref{eq:lg-ext} on
$-\tfrac\pi5 \le \theta \le 0$ and Theorem~\ref{thm:det-twoterm}(i) on
$0 \le \theta \le \tfrac{4\pi}{5}$, and write $t(\theta) = \mathcal Z_+(Re^{i\theta})$,
so that $|e^{t(0)}| \le e^{-cR^{5/4}}$. By \eqref{eq:lg-Kreal},
$Z_N(\gamma_-)(Re^{-i\pi/5}) = \sum_k P_kR^{\nu_k}$ is real, and
$[Z_N(\gamma_-) + Z_N(\gamma_+)](Re^{4\pi i/5}) = \sum_k 2P_kR^{\nu_k}
e^{4\pi i\nu_k/5}\cos\tfrac{\pi\nu_k}{5}$ is real, as $e^{4\pi i\nu_k/5} = -1$. Hence
\[
  \Delta_{H_1}\arg D = \Delta_{[0, 4\pi/5]}\arg\bigl(1 + e^{t}\bigr)
  - \Im t(\tfrac{4\pi}{5}) + O(R^{\nu_N}).
\]
By \eqref{eq:lg-rezp} and Cauchy's estimate for $\epsilon_N^+$, $\Re t$ is increasing
on $|\phi| \le \tfrac{\pi}{10}$ and does not vanish outside it, so $t$ crosses the
imaginary axis once, at $iy_c$ with $y_c = -\mathcal A_N(R) + O(R^{\nu_N})$. Let
$2\pi j$ be the multiple of $2\pi$ nearest to $y_c$; by the choice of $R$,
$|y_c - 2\pi j| \le \pi(1 - 2\eta) + o(1)$. While $\Re t \le 0$,
$\Re(1 + e^t) > 0$, so the continuous $\arg(1 + e^t)$ stays in
$(-\tfrac\pi2, \tfrac\pi2)$; it equals $\tfrac12(y_c - 2\pi j)$ at the crossing.
While $\Re t \ge 0$, $\arg(1 + e^t) - \Im t = \arg(1 + e^{-t})$ stays in
$(-\tfrac\pi2, \tfrac\pi2) - 2\pi j$, the branch it takes at the crossing, and it is
$-2\pi j + o(1)$ at $\theta = \tfrac{4\pi}{5}$. So
$\Delta_{H_1}\arg D = -2\pi j + o(1)$; as $n_D(R)$ is an integer,
$n_D(R) = -2j$, the even integer nearest to $\mathcal A_N(R)/\pi$, which is
\eqref{eq:lg-count}.

(c) For large $m$ take $R_\pm$ with $\mathcal A_N(R_-) = 2\pi m$ and
$\mathcal A_N(R_+) = 2\pi(m+1)$. By (b), $n_D(R_+) - n_D(R_-) = 2$, and by (a) the
zeros with $R_- \le |a| < R_+$ are $a_m'$ and $\iota(a_m')$; so $2m$ zeros have
modulus less than $|a_m'|$. By (a) for $N+1$ (with the same, exact, $m(a)$),
$\mathcal A_{N+1}(|a_n'|) = 2\pi(n + \tfrac12) + O(|a_n'|^{\nu_{N+1}})$, and
$\mathcal A_{N+1} - \mathcal A_N = \mathsf a_N r^{\nu_N}$; with
$\beta|a_n'|^{5/4} = 2\pi n(1 + o(1))$ this is \eqref{eq:lg-maslov}.

(d) The count follows from (b), as $\mathcal A_N(R) = \beta R^{5/4} + O(R^{-5/4})$.
On closed arcs inside $-\pi < \theta < \tfrac{3\pi}{5}$ the single-cycle form of
Remark~\ref{rem:det-twoterm-scope} gives
$\log|D| = \log 2 + \Re Z_0(\gamma_-) + o(1)$, and on closed arcs inside
$\tfrac{3\pi}{5} < \theta < \pi$, Theorem~\ref{thm:det-twoterm}(iii) and
$|e^{-Z_N(\gamma_+)}| \le e^{-cR^{5/4}}$ give
$\log|D| = \log 2 + \Re[Z_0(\gamma_-) + Z_0(\gamma_+)] + o(1)$. Here
$\Re Z_0(\gamma_-) = A(\theta)R^{5/4}$ and $\Re Z_0(\gamma_+) = C(\theta)R^{5/4}$ in the
notation of \eqref{eq:det-threearc}, with $A(\theta - 2\pi) = C(\theta)$ for
$\pi < \theta < 2\pi$. On the two rays the upper limit is the common value of the
adjacent arcs, since $|1 + e^{\mathcal Z_+}| \le 2 + o(1)$ there, with equality along a
sequence of radii, and likewise at $\theta = \pi$ by $\iota$.
\end{proof}

\begin{Remark}\label{rem:det-bs}
Corollary~\ref{cor:det-bs} proves for large $|a|$ what
\S\ref{subsec:det-wallmap} observes numerically for $|a| < 148$: two families of zeros, exchanged
by $\iota$, which approach the rays $\arg a = \tfrac{3\pi}{5}$ and $\pi$ faster than
any power of $|a|$, numerically even exponentially fast, and obey the Bohr--Sommerfeld
condition with Maslov constant $\tfrac12$. The labelling in (c), by half the number of
zeros of smaller modulus, is that of \S\ref{subsec:det-numerics} provided all those
zeros belong to the two families. The threshold $A'$ is not explicit, so the certified
bounds of \S\ref{subsec:det-numerics} for $3 \le n \le 79$ are not implied; at $N = 1$
the computer-assisted Theorem~\ref{thm:det-census} below removes the threshold, except
in the expansion \eqref{eq:lg-maslov}, and it proves the labelling for every $n$ (Remark~\ref{rem:det-census}). Part (c) is the normalisation of \eqref{eq:det-counting} at $\hb = 1$,
with $c_k = \mathsf a_k/2\pi$, to every order; the count \eqref{eq:lg-count} has no
constant term, consistently with $\zeta_D(0) = 0$ (Proposition~\ref{prop:det-log2}).
Part (d) gives the indicator of Lemma~\ref{lem:det-tworay} for $D$ itself, obtained
directly rather than from zeros placed exactly on the two rays, and the count
$(\beta/2\pi)R^{5/4} + O(1)$ near each ray is the density law
$(R^{\rho}/2\pi\rho)[h'(\theta^+) - h'(\theta^-)]$, as $h'(\theta^+) - h'(\theta^-)
= \rho\beta$ at both walls. Alternatively, the resonance family can be treated
directly with Theorem~\ref{thm:det-twoterm}(ii): near $\arg a = \pi$,
$e^{-\kappa_0}D = e^{Z_N(\gamma_+) + \delta_3}\bigl(1 + e^{Z_N(\gamma_-) + \delta_2 -
\delta_3}\bigr) + e^{Z_N(\gamma_-) + \delta_1}$, the last term being smaller by
$e^{-\Re Z_N(\gamma_+)}$, so these zeros satisfy $e^{Z(\gamma_-)} = -1$ with
power-rate corrections, the image of \eqref{eq:lg-bs} under $\iota$.
\end{Remark}

\subsection{The Stokes jump on the ray}\label{subsec:lg-stokesray}

Proposition~\ref{prop:det-borel} is a statement in a strip of the Borel plane. The
power-rate asymptotics of Theorems~\ref{thm:det-lg} and~\ref{thm:det-twoterm}, with the
$T$-system, give the whole first sheet of the Borel plane and the Stokes jump on the
single ray through $t_0 = \beta e^{-i\pi/4}$. No input from \cite{Nem} is needed, and
the argument reproves Proposition~\ref{prop:det-borel}(i)--(ii) with $U(h)$ replaced by
a doubly cut plane.

Throughout, $b = 0$, $\hb = 1$, $\kappa_0 = \log 2 + \tfrac{i\pi}{10}$,
$d = e^{-\kappa_0}D$ as in Lemma~\ref{lem:det-tsystem}, $\mathsf a_k$ is as in
\eqref{eq:lg-action}, and $\mathcal S = \{a \ne 0 : -\pi < \arg a < \tfrac{3\pi}{5}\}$.
For $a \in \mathcal S$ put $u = a^{5/4}$ (principal), so that
$-\tfrac{5\pi}{4} < \arg u < \tfrac{3\pi}{4}$; $u$ is a coordinate on $\mathcal S$, and we
write $g(u)$ for functions of $a \in \mathcal S$. In this coordinate, $\omega^{-j}a$ for
$j = 1, 2$ has $u$-coordinate $e^{-ij\pi/2}u$ whenever $\arg a - \tfrac{2\pi j}{5} > -\pi$.
Let
\begin{equation}\label{eq:sr-g}
  g(u) = \operatorname{Log}\bigl(d(a)\,e^{-Z_0(\gamma_-)(a)}\bigr), \qquad
  Z_0(\gamma_-)(a) = e^{-3i\pi/4}\beta\,u, \quad Z_0(\gamma_+)(a) = e^{3i\pi/4}\beta\,u ,
\end{equation}
for $|u|$ large in the ranges of Lemma~\ref{lem:sr-input}(a), where
$|d\,e^{-Z_0(\gamma_-)} - 1| < 1$. Accordingly $\log D = \kappa_0 + Z_0(\gamma_-) + g$ there:
this is the branch of $\log D$ with $\log D - Z_0(\gamma_-) - \kappa_0 \to 0$, which
continues the branch of \eqref{eq:lg-log}.

\begin{Lemma}[Inputs]\label{lem:sr-input}
\begin{enumerate}[label=(\alph*)]
\item For every $\delta > 0$ there are $R_\delta, C_\delta$ such that for
$-\tfrac{5\pi}{4} + \delta \le \arg u \le \tfrac{3\pi}{4} - \delta$ and $|u| \ge R_\delta$
the function $g$ is defined and holomorphic, and
$|g(u) - K_2u^{-1}| \le C_\delta|u|^{-3}$. Moreover, for every $N$,
$g(u) = \sum_{k=1}^{N-1}K_{2k}u^{1-2k} + O(|u|^{1-2N})$ there.
\item For $-\tfrac{\pi}{4} + \delta \le \arg u \le \tfrac{3\pi}{4} - \delta$ and
$|u| \ge R_\delta$,
\begin{equation}\label{eq:sr-T}
  \exp\bigl(g(u) + g(e^{-i\pi}u)\bigr) = 1 + \exp\bigl(Z_0(\gamma_+)(a) + g(e^{-i\pi/2}u)\bigr).
\end{equation}
\item $K_{2k} = -i\,\mathsf a_k\,e^{-i\pi(1-2k)/4}$ for $k \ge 1$.
\end{enumerate}
\end{Lemma}

\begin{proof}
Put $\eta = \tfrac45\delta$. (a) On $-\tfrac{4\pi}{5} \le \arg a \le \tfrac{2\pi}{5}$ this is \eqref{eq:lg-ext}, for
$N = 2$ and for general $N$. On $0 \le \arg a \le \tfrac{3\pi}{5} - \eta$ it is
Theorem~\ref{thm:det-twoterm}(i): there $\Re Z_N(\gamma_+) \le -c_\eta|a|^{5/4}$, so
$\log(1 + e^{Z_N(\gamma_+) + \epsilon_N^+})$ is exponentially small. On
$-\pi + \eta \le \arg a \le -\tfrac{4\pi}{5}$ apply
Lemma~\ref{lem:det-reflection} at $a' = \omega^{-1}\bar a$, for which
$\tfrac{2\pi}{5} \le \arg a' \le \tfrac{3\pi}{5} - \eta$, and \eqref{eq:lg-Kreal}, as in
step~(a) of the proof of Theorem~\ref{thm:det-twoterm}: $\overline{a'} = \omega a$
has $-\tfrac{3\pi}{5} < \arg(\omega a) \le -\tfrac{2\pi}{5}$, so
$\overline{Z_N(\gamma_-)(a')} = Z_N(\gamma_-)(a)$ with principal powers
(Remark~\ref{rem:det-twoterm-scope}). In each range
$d\,e^{-Z_0(\gamma_-)} = 1 + O(|u|^{-1})$, so the principal logarithm is defined for
$|u| \ge R_\delta$ and agrees with the branches used there.

(b) For these $u$ the points $a$, $\omega^{-1}a$, $\omega^{-2}a$ lie in closed subsectors
of $\mathcal S$, with $u$-coordinates $u$, $e^{-i\pi/2}u$, $e^{-i\pi}u$. Insert
$d = e^{Z_0(\gamma_-) + g}$ into $d(a)d(\omega^{-2}a) = 1 + d(\omega^{-1}a)$
(Lemma~\ref{lem:det-tsystem}), using $Z_0(\gamma_-)(\omega^{-2}a) = -Z_0(\gamma_-)(a)$ and
$Z_0(\gamma_-)(\omega^{-1}a) = Z_0(\gamma_+)(a)$.

(c) This is \eqref{eq:lg-Kreal}: $K_{2k} = P_ke^{i\pi\nu_k/5}$,
$e^{i\pi\nu_k/5} = e^{i\pi/4}(-i)^k$ and $\mathsf a_k = (-1)^{k+1}P_k$.
\end{proof}

It is convenient to rotate the Stokes ray onto the positive axis. Put
\[
  v = e^{-i\pi/4}u, \qquad s = e^{i\pi/4}t, \qquad ut = vs, \qquad
  G_+(v) = g(e^{i\pi/4}v) \quad (-\tfrac{3\pi}{2} < \arg v < \tfrac{\pi}{2}),
\]
and $G_-(v) = -G_+(e^{-i\pi}v)$ for $-\tfrac\pi2 < \arg v < \tfrac{3\pi}{2}$. Then
$Z_0(\gamma_+) = -\beta v$ and $Z_0(\gamma_-) = -i\beta v$; by
Lemma~\ref{lem:sr-input}(a),(c), on closed subsectors and for $|v|$ large,
\begin{equation}\label{eq:sr-Gpm}
  G_\pm(v) = -\frac{i\mathsf a_1}{v} + O(|v|^{-3}), \qquad
  G_\pm(v) \sim -i\sum_{k\ge1}\mathsf a_k\,v^{1-2k},
\end{equation}
and \eqref{eq:sr-T} reads, for $|\arg v| \le \tfrac\pi2 - \delta$ and $|v| \ge R_\delta$,
\begin{equation}\label{eq:sr-Delta}
  G_+(v) - G_-(v) = \operatorname{Log}\bigl(1 + e^{-\beta v}Y(v)\bigr) =: \Delta(v), \qquad
  Y(v) = \exp G_+(e^{-i\pi/2}v) ,
\end{equation}
with the principal logarithm (both sides are small and continuous, and their exponentials
agree). $Y$ is holomorphic and $Y = 1 + O(|v|^{-1})$ on closed subsectors of
$|\arg v| < \pi$. Written out, \eqref{eq:sr-Delta} is
$G_+(v) + G_+(e^{-i\pi}v) = \Delta(v)$: it relates the values
of $G_+$ near the two edges $\arg v = \tfrac\pi2$ and $\arg v = -\tfrac{3\pi}{2}$ of its
sector to its values near $\arg v = -\tfrac\pi2$, in the interior.

\begin{Lemma}[A sectorial inverse Laplace transform]\label{lem:sr-laplace}
Let $\alpha_1 < \alpha_2$ with $\pi < \alpha_2 - \alpha_1 \le 2\pi$, let $R > 0$, and let
$F$ be holomorphic on a neighbourhood of
$\mathcal V = \{|v| \ge R,\ \alpha_1 \le \arg v \le \alpha_2\}$ (on the Riemann surface of the
logarithm) with $|F(v)| \le C|v|^{-2}$ on $\mathcal V$. Let $\Gamma$ be the boundary of
$\mathcal V$, oriented from $\infty e^{i\alpha_1}$ along the ray to $Re^{i\alpha_1}$, along
the arc, and out along the ray $\arg v = \alpha_2$. Then
\[
  \mathcal B F(s) = \frac{1}{2\pi i}\int_\Gamma e^{vs}F(v)\,dv
\]
is holomorphic on the sector
$\Theta = \{\tfrac\pi2 - \alpha_2 < \arg s < -\tfrac{\pi}{2} - \alpha_1\}$, of opening
$\alpha_2 - \alpha_1 - \pi$, with $|\mathcal BF(s)| \le C'e^{R|s|}$ on $\Theta$, and for
every direction $\vartheta$ of\/ $\Theta$ and every $v_0$ with $\Re(v_0e^{i\vartheta}) > R$,
$\int_0^{\infty e^{i\vartheta}}e^{-v_0s}\,\mathcal BF(s)\,ds = F(v_0)$, where $v_0$ is the
point of $\mathcal V$ with $|\arg v_0 + \vartheta| < \tfrac\pi2$.
\end{Lemma}

\begin{proof}
On the ray $\arg v = \alpha_j$, $|e^{vs}| \le 1$ if and only if
$\cos(\alpha_j + \arg s) \le 0$; for $s \in \Theta$ this holds on both rays, with
exponential decay, uniformly on closed subsectors, so the integral converges locally
uniformly, $|\mathcal BF(s)| \le \tfrac{1}{2\pi}\bigl(2C/R + (\alpha_2 - \alpha_1)CR^{-1}e^{R|s|}\bigr)$,
and $\mathcal BF$ is holomorphic. For $\vartheta$ and $v_0$ as stated,
$\Re((v - v_0)e^{i\vartheta}) \le R - \Re(v_0e^{i\vartheta}) < 0$ on $\Gamma$, so by
Fubini
$\int_0^{\infty e^{i\vartheta}}e^{-v_0s}\mathcal BF(s)\,ds
= \tfrac{1}{2\pi i}\int_\Gamma F(v)(v_0 - v)^{-1}dv$. The point $v_0$ lies in the interior of
$\mathcal V$, whose positively oriented boundary is $-\Gamma$ closed by an arc at infinity,
on which $F(v)/(v - v_0) = O(|v|^{-3})$. Cauchy's formula gives $F(v_0)$.
\end{proof}

\begin{Theorem}[The Borel plane on the slice; the Stokes ray]\label{thm:det-stokes}
Let $\widehat B$ be the Borel transform \eqref{eq:lg-borel-transform}, and
$t_0 = \beta e^{-i\pi/4} = -Z_0(\gamma_+)(a)/u$.
\begin{enumerate}[label=(\roman*)]
\item \emph{First sheet.} $\widehat B$ continues analytically to
$\mathcal D_0 = \CC \setminus \{\pm r t_0 : r \ge 1\}$, and its radius of convergence at $0$
is $|t_0| = \beta$. It is even, and there are $M, \tau_0$ with
\begin{equation}\label{eq:sr-bound}
  |\widehat B(t)| \le M\bigl(1 + \operatorname{dist}(t, \RR t_0)^{-1}\bigr)e^{\tau_0|t|},
  \qquad t \notin \RR t_0 .
\end{equation}
The only singular directions are $\arg t = -\tfrac\pi4$ and
$\arg t = \tfrac{3\pi}{4}$; the directions $\arg t = \tfrac\pi4, -\tfrac{3\pi}{4}$ of
$\pm Z_0(\gamma_-)$ are not singular.
\item \emph{Borel sums.} For $-\tfrac\pi4 < \vartheta < \tfrac{3\pi}{4}$ and
$a \in \mathcal S$ with $\Re(e^{i\vartheta}u) > \tau_0$,
\begin{equation}\label{eq:sr-sum}
  \log D(a) - Z_0(\gamma_-)(a) - \kappa_0 = S_\vartheta(u)
  := \int_0^{\infty e^{i\vartheta}}e^{-ut}\,\widehat B(t)\,dt ,
\end{equation}
with the branch of \eqref{eq:sr-g}. So on the whole sector $\mathcal S$, for $|a|$ large in
closed subsectors, $\log D - Z_0(\gamma_-) - \kappa_0$ is the Borel sum of
$\sum_{k\ge1}K_{2k}u^{1-2k}$. For $-\tfrac{5\pi}{4} < \vartheta < -\tfrac\pi4$,
$S_\vartheta(u) = -S_{\vartheta+\pi}(e^{-i\pi}u)$.
\item \emph{The jump.} Let $\Re(e^{-i\pi/4}u) > \tau_0$, that is,
$-\tfrac\pi5 < \arg a < \tfrac{3\pi}{5}$ and $\Re(e^{-i\pi/4}a^{5/4}) > \tau_0$. The
lateral sums $S_{-\pi/4\pm0}(u) = \lim_{\vartheta \to -\pi/4\pm0}S_\vartheta(u)$ exist,
$S_{-\pi/4+0}(u)$ is the left side of \eqref{eq:sr-sum}, and
\begin{equation}\label{eq:sr-jump}
  S_{-\pi/4+0}(u) - S_{-\pi/4-0}(u) = \log\bigl(1 + e^{X(a)}\bigr), \qquad
  X(a) = Z_0(\gamma_+)(a) + S_{\pi/4}(e^{-i\pi/2}u),
\end{equation}
with the principal logarithm and $|e^{X}| \le \tfrac12$.
Here $S_{\pi/4}(e^{-i\pi/2}u) = \log d(\omega^{-1}a) - Z_0(\gamma_+)(a)$, a Laplace integral
along the non-singular direction $\arg t = \tfrac\pi4$, is the Borel sum of
$\sum_{k\ge1}Z_{2k}(\gamma_+)(a)$, so that $e^{X(a)} = d(\omega^{-1}a)$.
\item \emph{The singularity.} Let $\widehat M$ be the Borel transform of the formal series
of $e^{X - Z_0(\gamma_+)} - 1$, namely of
$\exp\bigl(\sum_{k\ge1}K_{2k}(-iu)^{1-2k}\bigr) - 1$. Then $\widehat M$ is analytic on
$\CC \setminus \{\pm i r t_0 : r \ge 1\}$, and
\begin{equation}\label{eq:sr-local}
  \widehat B(t) = -\frac{1}{2\pi i}\Bigl[\frac{1}{t - t_0}
  + \widehat M(t - t_0)\operatorname{Log}\Bigl(1 - \frac{t}{t_0}\Bigr)\Bigr]
  + \text{\textup{(holomorphic)}}, \qquad |t - t_0| < \beta .
\end{equation}
So $t_0$ is a singular point: a simple pole of residue $-\tfrac{1}{2\pi i}$, that is, Stokes
constant $1$, and a logarithmic branch point whose minor is the Borel transform of the
fluctuation of the Voros symbol of $\gamma_+$.
\end{enumerate}
\end{Theorem}

\begin{proof}
We work with $\check b(s) = e^{-i\pi/4}\widehat B(e^{-i\pi/4}s)$, the Borel transform of
$-i\sum\mathsf a_kv^{1-2k}$ in the variable $s$; $\mathbb H_\pm$ are the open upper and
lower half-planes of the $s$-plane, and $\widetilde G_\pm = G_\pm + i\mathsf a_1v^{-1}$.

\emph{Step S1 (a uniform contour).} Fix $\delta_0 \in (0,\tfrac\pi4)$ and $R \ge R_{\delta_0}$
of Lemma~\ref{lem:sr-input}, so large that $|Y(v)| \le 2$ for $|v| \ge R$,
$|\arg v| \le \pi - \delta_0$. Put $\rho_* = \beta^{-1}\log 4$. On
$\{\Re v \ge \rho_*, |v| \ge R\}$, $|e^{-\beta v}Y| \le \tfrac12$, so
$\Delta = \operatorname{Log}(1 + e^{-\beta v}Y)$ is holomorphic there and
$|\Delta| \le 4e^{-\beta\Re v}$. Let
$\mathcal Q_+ = \{\Re v \ge \rho_*,\ \Im v \ge 0,\ |v| \ge R\}$, so that
$0 \le \arg v < \tfrac\pi2$ on $\mathcal Q_+$. There $G_+$ is holomorphic, but
Lemma~\ref{lem:sr-input}(a) bounds it only away from the edge $\arg v = \tfrac\pi2$. The
function $G_-(v) = -G_+(e^{-i\pi}v)$ is holomorphic on $\mathcal Q_+$ and
$-i\mathsf a_1/v + O(|v|^{-3})$ uniformly there, since
$-\pi \le \arg(e^{-i\pi}v) < -\tfrac\pi2$. By \eqref{eq:sr-Delta}, $G_+ = G_- + \Delta$ on
$\mathcal Q_+ \cap \{\arg v \le \tfrac\pi2 - \delta_0\}$, hence on all of $\mathcal Q_+$ by
the identity theorem; so, uniformly up to the edge,
\begin{equation}\label{eq:sr-edge}
  |\widetilde G_+(v)| \le C|v|^{-2} + 4e^{-\beta|\Re v|} .
\end{equation}
In particular $D$ has no zeros there. In the same way, for
$w \in \mathcal Q_- = \{\Re w \ge \rho_*,\ \Im w \le 0,\ |w| \ge R\}$ the identity
$G_+(e^{-i\pi}w) = -G_+(w) + \Delta(w)$ gives \eqref{eq:sr-edge} at the points
$v = e^{-i\pi}w$, $-\tfrac{3\pi}{2} < \arg v \le -\pi$, $\Re v \le -\rho_*$, up to the
other edge.
Let $\Gamma_0$ be the contour that descends the line $\Re v = -\rho_*$ from
$-\rho_* + i\infty$ to the circle $|v| = R$, follows the circle anticlockwise through
$-R$, $-iR$, $R$ to the line $\Re v = \rho_*$, and ascends it to $\rho_* + i\infty$,
$\arg v$ increasing from $-\tfrac{3\pi}{2}$ to $\tfrac\pi2$ along $\Gamma_0$. For
$s \in \mathbb H_+$ put
\begin{equation}\label{eq:sr-bplus}
  \check b_+(s) = -i\mathsf a_1 + \frac{1}{2\pi i}\int_{\Gamma_0}e^{vs}\,\widetilde G_+(v)\,dv .
\end{equation}
On the vertical parts $|e^{vs}| = e^{\pm\rho_*\Re s - \Im v\,\Im s}$, so by
\eqref{eq:sr-edge} the integral converges for $\Im s > 0$, $\check b_+$ is holomorphic on
$\mathbb H_+$, and
\begin{equation}\label{eq:sr-bbound}
  |\check b_+(s)| \le M\bigl(1 + (\Im s)^{-1}\bigr)e^{\tau_0|s|}, \qquad \tau_0 = \max(R, \rho_*).
\end{equation}
By Cauchy's theorem and \eqref{eq:sr-edge}, for $\delta < \arg s < \pi - \delta$ the
contour $\Gamma_0$ may be replaced by the contour $\Gamma$ of Lemma~\ref{lem:sr-laplace}
with $\alpha_1 = -\tfrac{3\pi}{2} + \delta$, $\alpha_2 = \tfrac\pi2 - \delta$ and radius
$R_\delta$: between the two, $e^{vs}$ decays exponentially and $\widetilde G_+$ is
holomorphic and bounded. So $\check b_+ = -i\mathsf a_1 + \mathcal B\widetilde G_+$ there; in
particular $|\check b_+(s)| \le C_\delta'e^{R_\delta|s|}$ for $\delta < \arg s < \pi - \delta$, so
$\check b_+$ is bounded near $0$ in every closed subsector of $\mathbb H_+$. By
Lemma~\ref{lem:sr-laplace} (applied with $\tfrac\delta2$), for
$\delta \le \vartheta \le \pi - \delta$ and $\Re(v_0e^{i\vartheta}) > R_{\delta/2}$,
\begin{equation}\label{eq:sr-Lplus}
  \int_0^{\infty e^{i\vartheta}}e^{-v_0s}\,\check b_+(s)\,ds = G_+(v_0) .
\end{equation}
The left side converges and is holomorphic in $v_0$ on the half-plane
$\Re(v_0e^{i\vartheta}) > \tau_0$: near $s = 0$, $\check b_+$ is bounded on the ray, and for
$|s| \ge 1$, \eqref{eq:sr-bbound} gives $|\check b_+(s)| \le M(1 + (\sin\vartheta)^{-1})e^{\tau_0|s|}$.
This half-plane lies in the domain outside $\Gamma_0$, where $G_+$ is holomorphic; so
\eqref{eq:sr-Lplus} holds for $0 < \vartheta < \pi$ and $\Re(v_0e^{i\vartheta}) > \tau_0$.
(We do not apply Fubini on $\Gamma_0$ itself: on its vertical parts $\widetilde G_+$ is
bounded but does not decay.)
Put $\check b_-(s) = \check b_+(-s)$ on $\mathbb H_-$. The substitution $s \mapsto -s$ in
\eqref{eq:sr-Lplus} gives
$\int_0^{\infty e^{i\vartheta}}e^{-v_0s}\check b_-(s)\,ds = -G_+(e^{-i\pi}v_0) = G_-(v_0)$ for
$-\pi < \vartheta < 0$, $\Re(v_0e^{i\vartheta}) > \tau_0$,
$-\tfrac\pi2 < \arg v_0 < \tfrac{3\pi}{2}$; here $G_-$ is continued to its two edges by
the same identity.

\emph{Step S2 (crossing the ray: a general statement).} Let
$(F_+, F_-)$ be holomorphic on closed subsectors of
$-\tfrac{3\pi}{2} < \arg v < \tfrac\pi2$, respectively
$-\tfrac\pi2 < \arg v < \tfrac{3\pi}{2}$, for $|v|$ larger than a radius depending on the
subsector, and $O(|v|^{-2})$ there; suppose that for some $c > 0$ and every
$\varepsilon \in (0,\tfrac\pi2)$, $|F_+(v) - F_-(v)| \le C_\varepsilon e^{-c\,\Re v}$ for
$|\arg v| \le \tfrac\pi2 - \varepsilon$, $|v| \ge R_\varepsilon$. \emph{Claim:} the functions
$\mathcal BF_+$ on $\mathbb H_+$ and $\mathcal BF_-$ on $\mathbb H_-$ of
Lemma~\ref{lem:sr-laplace} are restrictions of one function holomorphic on
$\mathbb H_+ \cup \mathbb H_- \cup (0,c)$, bounded near $0$ in $|\arg s| \le \delta$ for
small $\delta$.

Fix $\varepsilon \in (0,\tfrac\pi2)$, $\delta \in (0,\varepsilon)$, $R \ge R_\varepsilon$
(larger than the radii for the subsectors used below), and write
$\mathfrak r(\alpha) = \{re^{i\alpha} : r \ge R\}$, oriented outwards, and
$A(\alpha,\alpha')$ for the arc of $|v| = R$ from $\arg v = \alpha$ to $\alpha'$. For
$\varepsilon < \arg s < \pi - \delta$, Lemma~\ref{lem:sr-laplace} with
$\alpha_1 = -\tfrac{3\pi}{2} + \delta$, $\alpha_2 = \tfrac\pi2 - \varepsilon$ gives
$2\pi i\,\mathcal BF_+(s) = \bigl(-\int_{\mathfrak r(\alpha_1)} + \int_{A(\alpha_1,\alpha_2)}
+ \int_{\mathfrak r(\alpha_2)}\bigr)e^{vs}F_+\,dv$. On $\mathfrak r(\alpha_2)$ write
$F_+ = F_- + (F_+ - F_-)$, and rotate the part with $F_-$ to
$\mathfrak r(\tfrac\pi2 + \delta)$; this is allowed, as $e^{vs}$ decays for
$\tfrac\pi2 - \varepsilon \le \arg v \le \tfrac\pi2 + \delta$. Hence
\begin{equation}\label{eq:sr-cross}
\begin{aligned}
  2\pi i\,\mathcal BF_+(s) = {}&\Bigl(-\int_{\mathfrak r(\alpha_1)} + \int_{A(\alpha_1,\alpha_2)}\Bigr)e^{vs}F_+\,dv
  + \Bigl(\int_{A(\alpha_2,\frac\pi2+\delta)} + \int_{\mathfrak r(\frac\pi2+\delta)}\Bigr)e^{vs}F_-\,dv\\
  &+ \int_{\mathfrak r(\frac\pi2-\varepsilon)}e^{vs}(F_+ - F_-)\,dv .
\end{aligned}
\end{equation}
The first two groups are holomorphic for $-\delta < \arg s < \pi - \delta$. In the last
integral $|e^{vs}(F_+ - F_-)| \le C_\varepsilon\exp\{|v|(-\Im(e^{-i\varepsilon}s) - c\sin\varepsilon)\}$,
so it is holomorphic on $\{\Im(e^{-i\varepsilon}s) > -c\sin\varepsilon\}$, the half-plane above
the line through $s = c$ of slope $\tan\varepsilon$. So $\mathcal BF_+$ continues to
$\mathcal U = \{-\delta < \arg s < \pi - \delta,\ \Im(e^{-i\varepsilon}s) > -c\sin\varepsilon\}
\supset (0,c)$, and each term is bounded for $|s| \le \tfrac12c\sin\varepsilon$,
$|\arg s| \le \tfrac\delta2$. The mirror construction (contour for $F_-$ with rays at
$-\tfrac\pi2 + \varepsilon$ and $\tfrac{3\pi}{2} - \delta$, the part with $F_+$ rotated to
$\mathfrak r(-\tfrac\pi2 - \delta)$) continues $\mathcal BF_-$ to a neighbourhood of $(0,c)$
from below. For $|\arg s| < \delta$ and $|s| < c\sin\varepsilon$ the difference of the two
continuations is the sum of three integrals over closed contours at infinity: of
$e^{vs}F_+$ around $\{|v| > R, -\tfrac{3\pi}{2} + \delta < \arg v < -\tfrac\pi2 - \delta\}$
(on the sheet of $F_+$) and of $e^{vs}F_-$ around
$\{|v| > R, \tfrac\pi2 + \delta < \arg v < \tfrac{3\pi}{2} - \delta\}$ (on the sheet of
$F_-$), where $|e^{vs}| \le 1$ and $F_\pm = O(|v|^{-2})$, and of $e^{vs}(F_+ - F_-)$ around
$\{|v| > R, |\arg v| < \tfrac\pi2 - \varepsilon\}$, where
$|e^{vs}(F_+ - F_-)| \le C_\varepsilon e^{-|v|(c\sin\varepsilon - |s|)}$. All three vanish.
By the identity theorem on the convex set $\mathcal U \cap \mathbb H_-$ the continuation of
$\mathcal BF_+$ equals $\mathcal BF_-$ there. This proves the claim.

\emph{Step S3 (first sheet).} Apply Step~S2 to $F_\pm = \widetilde G_\pm$, with $c = \beta$,
by \eqref{eq:sr-Gpm} and \eqref{eq:sr-Delta}:
$|\Delta| \le 2|e^{-\beta v}Y| \le 4e^{-\beta\Re v}$. So $\check b_+$ and $\check b_-$ are restrictions of
one function $\check b$, holomorphic on $\mathbb H_+ \cup \mathbb H_- \cup (0,\beta)$, and, since
$\check b(-s) = \check b(s)$ on $\mathbb H_\pm$, on $\CC \setminus (\{0\} \cup \{\pm r : r \ge \beta\})$.
By Step~S1 on $\tfrac\delta2 \le \arg s \le \pi - \tfrac\delta2$ and Step~S2 on
$|\arg s| \le \tfrac\delta2$, and by evenness, $\check b$ is bounded near $0$, so $0$ is a
removable singularity. By Watson's lemma \cite{Olv}, \eqref{eq:sr-Lplus} and
\eqref{eq:sr-Gpm}, the Taylor coefficients of $\check b$ at $0$ are those of
$-i\sum_k\mathsf a_ks^{2k-2}/(2k-2)!$. Hence
$\widehat B(t) = e^{i\pi/4}\check b(e^{i\pi/4}t)$ near $0$, the series
\eqref{eq:lg-borel-transform} converges for $|t| < \beta$, and $\widehat B$ continues to
$\mathcal D_0$; \eqref{eq:sr-bound} is \eqref{eq:sr-bbound}. That the radius is not larger
follows from (iv). This proves (i), and (ii) is \eqref{eq:sr-Lplus} and its mirror, in
the variables $u$, $t$, $\vartheta - \tfrac\pi4$.

\emph{Step S4 (the jump).} Let $\Re v > \tau_0$. For small $\vartheta > 0$,
$\Re(ve^{\pm i\vartheta}) > \tau_0$, so by Step~S1 the integrals along
$\arg s = \pm\vartheta$ converge and equal $G_\pm(v)$, independently of $\vartheta$; here
$G_\pm(v)$ are the continuations of Step~S1, for which
$G_+ - G_- = \operatorname{Log}(1 + e^{-\beta v}Y)$ on all of
$\{\Re v \ge \rho_*, |v| \ge R\}$: on $\mathcal Q_+$ this is the identity of Step~S1 for
$G_+$, on $\mathcal Q_-$ that for $G_-$. With
$-\beta v = Z_0(\gamma_+)(a)$ and
$\log Y(v) = g(e^{-i\pi/2}u) = \log d(\omega^{-1}a) - Z_0(\gamma_+)(a)$, which is the Borel
sum $S_{\pi/4}(e^{-i\pi/2}u)$ by (ii) (as
$\Re(e^{i\pi/4}e^{-i\pi/2}u) = \Re v > \tau_0$), this is (iii).

\emph{Step S5 (the minor).} By (i), $\check b^\perp(\sigma) := i\,\check b(i\sigma)$ is holomorphic on
$\CC \setminus \{\pm ir : r \ge \beta\}$, of exponential type on closed subsectors of
$\Re\sigma > 0$, and by (ii)
$G_+(e^{-i\pi/2}v) = \int_0^{\infty e^{i\varphi}}e^{-v\sigma}\check b^\perp(\sigma)\,d\sigma$
for $|\varphi| < \tfrac\pi2$. As in Step~B6 of the proof of
Proposition~\ref{prop:det-borel}, $m = \sum_{n\ge1}(\check b^\perp)^{*n}/n!$ converges on
this star-shaped domain, with
$|m(\sigma)| \le \mu e^{(\tau_0+\mu)|\sigma|}$ on $|\arg\sigma| \le \tfrac\pi2 - \varepsilon$
($\mu = \mu_\varepsilon$), and
$Y - 1 = \int_0^{\infty e^{i\varphi}}e^{-v\sigma}m(\sigma)\,d\sigma$.
Its Taylor series is the Borel transform of
$\exp(\sum_k(-1)^{k+1}\mathsf a_kv^{1-2k}) - 1$, and
$\widehat M(t) = e^{i\pi/4}m(e^{i\pi/4}t)$.

\emph{Step S6 (the singularity).} Let $L = \beta + 1$ and
\[
  p(s) = \frac{1}{2\pi i}\Bigl[\frac{1}{\beta - s} + \int_0^{L}\frac{m(\sigma)}{\beta + \sigma - s}\,d\sigma\Bigr],
\]
holomorphic on $\CC \setminus [\beta, \beta + L]$, $O(|s|^{-1})$ at infinity. Its Laplace
transforms $\Pi_\pm(v)$ along directions in $\mathbb H_\pm$ are holomorphic on the sectors
of $G_\pm$ and equal to $p(0)/v + O(|v|^{-2})$ on closed subsectors (integrate by parts
twice), and, collapsing the contour onto the segment,
$\Pi_+(v) - \Pi_-(v) = e^{-\beta v}\bigl(1 + \int_0^Le^{-v\sigma}m(\sigma)\,d\sigma\bigr)$. By
Lemma~\ref{lem:sr-laplace} and the injectivity of the Laplace transform on a ray,
$p = p(0) + \mathcal B(\Pi_\pm - p(0)/v)$ on $\mathbb H_\pm$; the same holds for
$s \mapsto p(-s)$, whose two transforms $\Pi^\vee_\pm$ agree on the right half-plane.
Apply Step~S2 to
$F_\pm = \widetilde G_\pm - \Pi_\pm - \Pi_\pm^{\vee} + (\text{their }v^{-1}\text{ terms})$.
Then
\[
  F_+ - F_- = \bigl[\operatorname{Log}(1 + e^{-\beta v}Y) - e^{-\beta v}Y\bigr]
  + e^{-\beta v}\int_{L}^{L + \infty e^{i\varphi}}e^{-v\sigma}m(\sigma)\,d\sigma ,
\]
with $\varphi = -\arg v$ (Cauchy's theorem in the sector, by the bound of Step~S5). The
first bracket is $O(e^{-2\beta\Re v})$, the second term $O(e^{-(\beta + L)\Re v})$, on
$|\arg v| \le \tfrac\pi2 - \varepsilon$. So Step~S2 applies with $c = 2\beta$:
$\check b(s) - p(s) - p(-s)$ extends holomorphically to
$\mathbb H_+ \cup \mathbb H_- \cup (-2\beta, 2\beta)$. Near $s = \beta$,
$\int_0^Lm(\sigma)(\beta + \sigma - s)^{-1}d\sigma = -m(s - \beta)\operatorname{Log}(1 - s/\beta)
+ \text{(holomorphic)}$ for $|s - \beta| < \beta$, the cut of $\operatorname{Log}(1 - s/\beta)$
lying on $s \ge \beta$. Hence
$\check b(s) = \tfrac{1}{2\pi i}\bigl[(\beta - s)^{-1} - m(s - \beta)\operatorname{Log}(1 - s/\beta)\bigr]
+ \text{(holomorphic)}$ there, which is \eqref{eq:sr-local} in the variable $t$, as
$1 - s/\beta = 1 - t/t_0$.
\end{proof}

In the form \eqref{eq:det-twoterm}: for $\tfrac\pi5 < \arg a < \tfrac{3\pi}{5}$ and
$\Re(e^{-i\pi/4}u) > \tau_0$, the direction $-\arg u$ lies in
$(-\tfrac{3\pi}{4}, -\tfrac\pi4)$, which contains no singular direction, and
$\Re(e^{i\vartheta}u) \ge \Re(e^{-i\pi/4}u)$ for $\vartheta$ between $-\arg u$ and
$-\tfrac\pi4$; so $S_{-\arg u}(u) = S_{-\pi/4-0}(u)$ by Cauchy's theorem and
\eqref{eq:sr-bound}, and \eqref{eq:sr-jump} reads
\[
  \log D(a) = \kappa_0 + Z_0(\gamma_-)(a) + S_{-\arg u}(u) + \log\bigl(1 + e^{X(a)}\bigr):
\]
the Borel sum of the series in its own direction, plus the Borel-summed Voros symbol of
$\gamma_+$ with coefficient $1$. For $-\tfrac\pi5 < \arg a < \tfrac\pi5$ the direction
$-\arg u$ lies in $(-\tfrac\pi4, \tfrac\pi4)$ and there is no such term. On the ray
itself:

\begin{Corollary}[The Stokes ray $\arg a = \tfrac\pi5$: the weight $\tfrac12$]
\label{cor:sr-median}
Let $\arg a = \tfrac\pi5$ and $v = |a|^{5/4}$. Then $Z_{2k}(\gamma_-)(a) = -i\mathsf a_kv^{1-2k}$
is imaginary and $Z_{2k}(\gamma_+)(a) = (-1)^{k+1}\mathsf a_kv^{1-2k}$ is real for every
$k \ge 0$ ($\mathsf a_0 = \beta$).
\begin{enumerate}[label=(\alph*)]
\item $d(\omega^{-1}a)$ is real and $|d(a)|^2 = 1 + d(\omega^{-1}a)$. Hence, wherever
$D(a) \ne 0$, for every truncation of the series and for every branch of $\log D$,
\begin{equation}\label{eq:sr-real}
  \Re\Bigl(\log D(a) - \kappa_0 - \sum_{k=0}^{N-1}Z_{2k}(\gamma_-)(a)\Bigr)
  = \tfrac12\log\bigl(1 + d(\omega^{-1}a)\bigr),
\end{equation}
and for $|a| \ge A_N$ this equals
$\tfrac12e^{Z_N(\gamma_+)(a)}\bigl(1 + O(|a|^{5/4 - 5N/2})\bigr)$.
\item For $v > \tau_0$, with $S_{\mathrm{med}} = \tfrac12(S_{-\pi/4+0} + S_{-\pi/4-0})$,
\begin{equation}\label{eq:sr-median}
  \log D(a) = \kappa_0 + Z_0(\gamma_-)(a) + S_{\mathrm{med}}(u)
  + \tfrac12\log\bigl(1 + e^{X(a)}\bigr), \qquad S_{\mathrm{med}}(u) \in i\RR ,
\end{equation}
and $X(a)$ is real. For $\hb > 0$ the same holds for $D(a;\hb)$, with
$v = |a|^{5/4}/\hb$: the lateral Borel sums in $1/\hb$ of the series
$\sum_{k\ge1}\hb^{2k-1}Z_{2k}(\gamma_-)(a)$ on its Stokes ray exist, with
$\log D^\pm = \kappa_0 + \hb^{-1}Z_0(\gamma_-)(a) + S_{-\pi/4\pm0}(a^{5/4}/\hb)$,
$\log D^+ = \log D(a;\hb)$, and
$\log D^+ - \log D^- = \log(1 + e^{X})$, where $e^{X} = d(\omega^{-1}a;\hb)$ is the
Borel-summed Voros symbol $\exp(\hb^{-1}Z(\gamma_+,\hb))$.
\end{enumerate}
\end{Corollary}

Part (a) uses only Lemmas~\ref{lem:det-reflection} and~\ref{lem:det-tsystem} and, for
the asymptotic form, \eqref{eq:lg-ext}; part (b) uses Theorem~\ref{thm:det-stokes}.

\begin{proof}
The values of $Z_{2k}(\gamma_\mp)$ follow from
$Z_{2k}(\gamma_\mp)(re^{i\theta}) = P_kr^{\nu_k}e^{i\nu_k(\theta \pm \pi/5)}$ and
$\mathsf a_k = (-1)^{k+1}P_k$, as in \eqref{eq:lg-action}.
(a) On this ray $\omega^{-2}a = \iota(a)$, so
$d(\omega^{-2}a) = \overline{d(a)}$ by Lemma~\ref{lem:det-reflection} and
$-\omega^3e^{\bar\kappa_0} = e^{\kappa_0}$; $\iota$ fixes $\omega^{-1}a$, so
$d(\omega^{-1}a)$ is real, and Lemma~\ref{lem:det-tsystem} gives
$|d(a)|^2 = 1 + d(\omega^{-1}a)$. The left side of \eqref{eq:sr-real} is $\log|d(a)|$,
as every $Z_{2k}(\gamma_-)(a)$ is imaginary. Since $\arg(\omega^{-1}a) = -\tfrac\pi5$,
\eqref{eq:lg-ext} and \eqref{eq:lg-rot} give
$d(\omega^{-1}a) = e^{Z_N(\gamma_+)(a) + r_N(\omega^{-1}a)}$ for $|a| \ge A_N$, with
$Z_N(\gamma_+)(a) = -\beta|a|^{5/4} + O(|a|^{-5/4})$, which gives the asymptotic form.
(b) By (a) and Theorem~\ref{thm:det-stokes}(iii), $e^{X} = d(\omega^{-1}a)$ is real; as
$X$ is continuous on the ray and $X - Z_0(\gamma_+)(a) \to 0$, $X$ is real. By Lemma~\ref{lem:sr-input}(c), $i\check b$ is real on $(-\beta,\beta)$, so
$\overline{\check b(\bar s)} = -\check b(s)$ and $S_{-\pi/4-0}(u) = -\overline{S_{-\pi/4+0}(u)}$, as
$ut = vs$ with $v > 0$. Thus $S_{\mathrm{med}} = i\Im S_{-\pi/4+0}$, and \eqref{eq:sr-jump}
is $2\Re S_{-\pi/4+0} = \log(1 + e^{X})$; with
$\log D = \kappa_0 + Z_0(\gamma_-) + S_{-\pi/4+0}$ this is \eqref{eq:sr-median}. The
statement for $\hb$ follows by the scaling of Step~B8.
\end{proof}

\begin{Corollary}[Large orders]\label{cor:sr-largeorder}
With $m$ as in Step~S5 and every $\eta > 0$,
\begin{gather*}
  \frac{\mathsf a_k}{(2k-2)!} = \frac1\pi\Bigl[\beta^{1-2k}
  + \int_0^{\beta+1}m(\sigma)(\beta + \sigma)^{1-2k}\,d\sigma\Bigr] + O\bigl((2\beta - \eta)^{-2k}\bigr),
  \\
  K_{2k} = \frac{(2k-2)!}{\pi i\,t_0^{2k-1}}\Bigl(1 + \frac{\mathsf a_1\beta}{2k-2} + O(k^{-2})\Bigr).
\end{gather*}
More precisely, for every $J$,
$\mathsf a_k = \tfrac1\pi\sum_{j=0}^{J}e_j\,\beta^{j+1-2k}(2k-2-j)! + O\bigl(\beta^{-2k}(2k-3-J)!\bigr)$,
where $1 + \sum_{j\ge1}e_jv^{-j} = \exp\bigl(\sum_{k\ge1}(-1)^{k+1}\mathsf a_kv^{1-2k}\bigr)$
and $e_0 = 1$.
In particular $|K_{2k}| \sim (2k-2)!/(\pi\beta^{2k-1})$: the Gevrey-$1$ growth of
\S\ref{subsec:det-numerics}, with its constant.
\end{Corollary}

\begin{proof}
$\check b - p - p(-\,\cdot\,)$ is holomorphic for $|s| < 2\beta$ (Step~S6), so its Taylor
coefficients are $O((2\beta - \eta)^{-n})$. The coefficient of $s^{2k-2}$ in $p(s) + p(-s)$
is $\tfrac{1}{\pi i}[\beta^{1-2k} + \int_0^Lm(\sigma)(\beta+\sigma)^{1-2k}d\sigma]$, and
$\check b = -i\sum\mathsf a_ks^{2k-2}/(2k-2)!$. Watson's lemma for the integral, with
$m(\sigma) = \sum_{j\ge1}e_j\sigma^{j-1}/(j-1)!$ and
$\int_0^\infty\sigma^{j-1}(\beta+\sigma)^{1-2k}d\sigma = \beta^{j+1-2k}(j-1)!\,(2k-2-j)!/(2k-2)!$,
gives the expansion; $e_1 = \mathsf a_1$.
\end{proof}

\begin{Remark}[Scope]\label{rem:sr-scope}
(a) Theorem~\ref{thm:det-stokes} uses Theorem~\ref{thm:det-lg}(ii) for $N = 2$ (and, for
the identification of the Taylor coefficients, for all $N$), through \eqref{eq:lg-ext},
\eqref{eq:lg-Kreal} and Theorem~\ref{thm:det-twoterm}(i) in Lemma~\ref{lem:sr-input}(a);
Lemmas~\ref{lem:det-reflection} and~\ref{lem:det-tsystem}; and Cauchy's theorem. It does
not use \cite{Nem} or Proposition~\ref{prop:det-borel}, which it contains: $U(h) \subset
\mathcal D_0$, as $\operatorname{dist}(t_0, [0,\infty)) = \beta/\sqrt2 = 2h$. It rests on
Theorems~\ref{thm:det-lg}(ii) and~\ref{thm:det-twoterm} and, like them, is not
formalized. The argument is an instance of the Ramis--Sibuya mechanism
\cite{RaSi}, cf.\ \cite{LoRi}: the two functions $G_\pm$, on sectors of opening
$2\pi > \pi$ covering a neighbourhood of infinity, differ by exponentially small terms on
the two overlaps, and each is therefore the Borel sum of the common series; the proof
above is self-contained. Nemes's theorem on the strips of the rotated quadratic
differentials might give another route to (i)--(ii); it is not needed.

(b) On this slice and this ray, \eqref{eq:sr-jump} and Corollary~\ref{cor:sr-median}(b)
are Conjecture~\ref{conj:jumps}, with Stokes constant $1$, for the active class
$-\gamma_+$: $\langle\gamma_-, -\gamma_+\rangle = 1$, and
$\log D^+ = \kappa_0 + Z_0(\gamma_-) + S_{-\pi/4+0}$ is $\log D$ itself. By \eqref{eq:det-reflection} the ray
$\arg a = -\tfrac{3\pi}{5}$, on which the second singular direction $\arg t = \tfrac{3\pi}{4}$
is the Stokes direction, is its mirror image. Numerically, with Padé--Borel resummation
of the series ($K_{2k}$ for $k \le 80$ from the Riccati recursion), \eqref{eq:sr-jump} and
\eqref{eq:sr-median} hold on $\arg a = \tfrac\pi5$ at $|u| = 3, 4, 6, 8, 10$ to
$6\times10^{-12}$, the accuracy of the evaluator, and the expansion of
Corollary~\ref{cor:sr-largeorder}, truncated at its least term, reproduces $\mathsf a_k$
with relative error of the order of $2^{1-2k}$ ($7\times10^{-13}$ at $k = 20$); the code is in
the ancillary files.

(c) Not proved here. The points $\pm nt_0$, $n \ge 2$, are expected to be singular, with
residues $(-1)^{n}/(2\pi i\,n)$ on the branch continued from above the ray, from the
expansion of $\log(1 + e^{X})$; Step~S6 treats $n = 1$ only. Nothing is said about other
sheets (by \eqref{eq:sr-local} the sheet reached through the cut has further
singularities at $t_0 \pm it_0r$, $r \ge 1$). The imaginary part of the least-term
remainder on the Stokes ray, $S_{\mathrm{med}}$ minus the truncated series, is determined
asymptotically in \S\ref{subsec:lg-leastterm} (Theorem~\ref{thm:lt-ray}). Off the ray, the
comparison of least-term or fixed truncation with the Borel sum, which needs only the standard
Gevrey remainder bound, is not carried out, except within an angle $O(|a|^{-5/8})$ of the
ray (Corollary~\ref{cor:lt-berry}); in the direction $\arg a = 0$, for
$20 \le a \le 200$ only, the computer-assisted bound of \S\ref{subsec:det-numerics}
compares the truncation after $Z_{16}$ with $\log D$ directly. At the wall
$\arg a = \tfrac{3\pi}{5}$ and its images, Theorem~\ref{thm:det-twoterm} describes $D$ uniformly in
$\arg a$ to every power of $a$; what remains open there is the Borel level: the Borel-summed
description across the wall and the comparison of truncation with it. Off the slice the Stokes
jump and the median remain open (Remark~\ref{rem:det-b-scope}).
\end{Remark}

\subsection{The least-term remainder on the ray}\label{subsec:lg-leastterm}

On the ray $\arg a = \tfrac\pi5$, Corollary~\ref{cor:sr-median} fixes the real part of
$\log D - \kappa_0 - \sum_{k<N}Z_{2k}(\gamma_-)$ for every $N$. Its imaginary part depends on
$N$. We determine it, to all orders in $|a|^{-5/4}$ relative to $e^{Z_0(\gamma_+)}$, for every
truncation near the least term, and explain the imaginary part measured in
\S\ref{subsec:det-numerics}.

Throughout, $\arg a = \tfrac\pi5$, $v = |a|^{5/4}$ (so $u = e^{i\pi/4}v$) and
\[
  \Lambda = \beta v = |Z_0(\gamma_+)(a)| = -Z_0(\gamma_+)(a) .
\]
By Corollary~\ref{cor:sr-median}, $Z_{2k}(\gamma_-)(a) = -i\,\mathsf a_kv^{1-2k}$ with
$\mathsf a_k \in \RR$; $\mathsf a_k > 0$ for all large $k$ (Corollary~\ref{cor:sr-largeorder})
and for $k \le 120$ (Remark~\ref{rem:lt-positivity}, where the status of this is stated). Let
$c(s) = i\,\check b(s) = \sum_{k\ge1}\mathsf a_ks^{2k-2}/(2k-2)!$,
with $\check b$ as in the proof of Theorem~\ref{thm:det-stokes}; $c$ is even, real on $(-\beta,\beta)$
and holomorphic on $\CC \setminus \{\pm r : r \ge \beta\}$. For $N \ge 2$ put
\begin{equation}\label{eq:lt-RN}
  R_N(a) = \Im\Bigl(\log D(a) - \kappa_0 - \sum_{k=0}^{N-1}Z_{2k}(\gamma_-)(a)\Bigr), \qquad
  M = 2N - 2, \qquad \rho = M - \Lambda ,
\end{equation}
with the branch of $\log D$ of \eqref{eq:sr-g}, for which $\log D - Z_0(\gamma_-) - \kappa_0 \to 0$
(this $M$ is unrelated to the constant of \eqref{eq:sr-bound}, which is not used by name
below). $Z_{2N}(\gamma_-)$ is the first omitted term and
$s^M$ the first omitted power of $c$. Let $e_j$ be as in Corollary~\ref{cor:sr-largeorder},
so that $e_0 = 1$, $e_1 = \mathsf a_1$ and $\beta e_1 = \tfrac{\pi}{10}$, and let
$m(\sigma) = \sum_{j\ge1}e_j\sigma^{j-1}/(j-1)!$ be the minor of Step~S5, real on $\RR$ and
holomorphic on $\CC \setminus \{\pm ir : r \ge \beta\}$. Finally, for integers $p \ge 0$ and
$\Re z > 0$ let
\begin{equation}\label{eq:lt-V}
  \mathcal T_p(z) = \mathrm{PV}\!\!\int_0^\infty e^{-zq}\,q^p\,\frac{2\,dq}{1 - q^2}
  = \frac12\Bigl(\int_0^{\infty e^{i\theta}} + \int_0^{\infty e^{-i\theta}}\Bigr)
    e^{-zq}\,q^p\,\frac{2\,dq}{1 - q^2}
\end{equation}
($0 < \theta < \tfrac\pi2 - |\arg z|$; the two expressions agree for real $z$, and the second
continues the first). For $z = \Lambda > 0$,
\[
  \mathcal T_p(\Lambda) = e^{-\Lambda}\operatorname{Ei}(\Lambda) - \sum_{n<p}\frac{n!}{\Lambda^{n+1}}
  + (-1)^p\Bigl(e^{\Lambda}E_1(\Lambda) - \sum_{n<p}\frac{(-1)^nn!}{\Lambda^{n+1}}\Bigr) ,
\]
the remainders after $p$ terms of the asymptotic expansions of $e^{-\Lambda}\operatorname{Ei}(\Lambda)$
and $e^{\Lambda}E_1(\Lambda)$; up to elementary factors these are terminants in the sense of
\cite[\S2.11(iii)]{DLMF}.

\begin{Lemma}[Splitting off the first singularity]\label{lem:lt-split}
Let
\[
  c_P(s) = \frac{1}{2\pi}\Bigl[\frac{1}{\beta - s} + \frac{1}{\beta + s}
  + \int_0^\beta m(\sigma)\Bigl(\frac{1}{\beta + \sigma - s} + \frac{1}{\beta + \sigma + s}\Bigr)d\sigma\Bigr].
\]
Then $c^\sharp = c - c_P$ is holomorphic on $\CC \setminus \{\pm r : r \ge 2\beta\}$, even, and
real on $(-2\beta, 2\beta)$, and for every $\theta \in (0,\tfrac\pi2)$ there is $C_\theta$ with
$|c^\sharp(s)| \le C_\theta e^{\tau_0|s|}$ on the rays $\arg s = \pm\theta$.
\end{Lemma}

\begin{proof}
Step~S6 of the proof of Theorem~\ref{thm:det-stokes} holds verbatim with $L = \beta$: the
second term of $F_+ - F_-$ there is then $O(e^{-2\beta\Re v})$, by the bound on $m$ of
Step~S5 along the ray from $\sigma = \beta$ in the direction $-\arg v$. So
$\check b - p - p(-\,\cdot\,)$, with $p$ formed with $L = \beta$, is holomorphic on
$\mathbb H_+ \cup \mathbb H_- \cup (-2\beta, 2\beta)$, and $c_P = i(p + p(-\,\cdot\,))$. Here $p$ is
holomorphic off $[\beta, 2\beta]$, so $c^\sharp$ is holomorphic off $\pm[2\beta,\infty)$. It is
even because $c$ and $c_P$ are. The coefficients $\mathsf a_k$ and $e_j$ are real, so $c$ and $m$
are real on the real axis where holomorphic, $c_P$ is real on $(-\beta,\beta)$, and $c^\sharp$ is
real on $(-\beta,\beta)$, hence, by the identity theorem, satisfies
$c^\sharp(\bar s) = \overline{c^\sharp(s)}$ and is real on $(-2\beta,2\beta)$. The bound follows
from \eqref{eq:sr-bound} for $c$ (which is bounded near $0$) and from the boundedness of
$c_P$ on the rays $\arg s = \pm\theta$, whose distance to $[\beta, 2\beta]$ is at least
$\beta\sin\theta$. (The choice of $L$ is immaterial: any $L \ge \beta$ lets Step~S2 apply with
the constant $2\beta$; the proof of Theorem~\ref{thm:det-stokes} takes $L = \beta + 1$, and
$L = \beta$ is convenient here because then $c_P$ has no cut beyond $2\beta$.)
\end{proof}

\begin{Lemma}[The median transform of the explicit part]\label{lem:lt-median}
Let $v > 0$, $N \ge 2$, and let $c_{P,k}$ be the Taylor coefficients,
$c_P(s) = \sum_{k\ge1}c_{P,k}\,s^{2k-2}/(2k-2)!$. Then
\begin{multline*}
  \frac12\Bigl(\int_0^{\infty e^{i\theta}} + \int_0^{\infty e^{-i\theta}}\Bigr)e^{-vs}c_P(s)\,ds
  - \sum_{k=1}^{N-1}c_{P,k}\,v^{1-2k}\\
  = \frac{1}{2\pi}\Bigl[\mathcal T_M(\beta v) + \int_0^\beta m(\sigma)\,
    \mathcal T_M\bigl((\beta + \sigma)v\bigr)\,d\sigma\Bigr]
\end{multline*}
for every $\theta \in (0, \tfrac\pi2)$. The same holds for complex $v$ with
$|\arg v| < \tfrac\pi2 - \theta$.
\end{Lemma}

\begin{proof}
For $\lambda > 0$ and $M$ even,
$\frac{1}{\lambda - s} + \frac{1}{\lambda + s} - \sum_{n<M,\,n\text{ even}}\frac{2s^n}{\lambda^{n+1}}
= \bigl(\frac{s}{\lambda}\bigr)^M\frac{2\lambda}{\lambda^2 - s^2}$. So the Taylor coefficients of
$c_P$ are the $\sigma$-integrals of those of the integrand, and the left side is
$\frac{1}{2\pi}$ times the half-sum over the two rays of
$\int e^{-vs}(s/\lambda)^M\,2\lambda(\lambda^2 - s^2)^{-1}ds$, integrated against
$\delta_\beta(\lambda) + m(\lambda - \beta)\mathbf 1_{[\beta,2\beta]}(\lambda)\,d\lambda$; Fubini
applies on each ray, where the integrand is bounded by
$\mathrm{const}\cdot e^{-\Re(ve^{\pm i\theta})|s|}(1 + |s|)^M$. Substituting $s = \lambda q$
gives $\mathcal T_M(\lambda v)$ by \eqref{eq:lt-V}.
\end{proof}

\begin{Lemma}[The terminant near its transition]\label{lem:lt-laplace}
Let $\Xi \ge 0$, $K \ge 1$, let $p$ be an integer with $p \ge p_0(\Xi) = \max(64, 1296\Xi^2)$, put
$\varepsilon = p^{-1/2}$, and let $z = p - \mu$ with $|\mu| \le \Xi\sqrt p$ and
$\chi = \mu/\sqrt p$. The constants $C$ below depend only on $\Xi$ (and, in (b), on $K$).
\begin{enumerate}[label=(\alph*)]
\item \emph{(Two terms, complex.)}
$e^{z}\,\mathcal T_p(z) = -\pi\operatorname{erfi}(\chi/\sqrt2)
+ \varepsilon\sqrt{2\pi}\,e^{\chi^2/2}\bigl(\tfrac16 - \tfrac{\chi^2}{3}\bigr) + \mathcal E$, with
$|\mathcal E| \le C\varepsilon^2$.
\item \emph{(All orders, real.)} If $\mu = \tilde\rho \in [-\Xi, \Xi]$, so $z = \Lambda = p - \tilde\rho$,
then $e^{\Lambda}\mathcal T_p(\Lambda) = \sqrt{2\pi}\sum_{i=0}^{K-1}\alpha_i(\tilde\rho)\,\varepsilon^{2i+1} + \mathcal E_K$
with $|\mathcal E_K| \le C\varepsilon^{2K+1}$, where the $\alpha_i$ are polynomials, defined in the
proof, and
$\alpha_0 = \tfrac16 - \tilde\rho$, $\alpha_1 = -\tfrac{\tilde\rho^3}{6} - \tfrac{\tilde\rho^2}{4} + \tfrac{\tilde\rho}{6} - \tfrac{11}{135}$.
Consequently, uniformly for $|p - \Lambda| \le \Xi$, as $\Lambda \to \infty$,
\begin{equation}\label{eq:lt-Vasym}
  -\frac{1}{2\pi}\,\mathcal T_p(\Lambda) = \frac{e^{-\Lambda}}{\sqrt{2\pi\Lambda}}
  \Bigl[\tilde\rho - \frac16 + \frac{\mathfrak p(\tilde\rho)}{\Lambda} + O(\Lambda^{-2})\Bigr],
  \qquad
  \mathfrak p(\tilde\rho) = \frac{\tilde\rho^3}{6} - \frac{\tilde\rho^2}{4} - \frac{\tilde\rho}{12} + \frac{11}{135} .
\end{equation}
\item \emph{(Smooth weights.)} If $f \in C^1[\tfrac12, \infty)$ with $|f|, |f'| \le B$, then
$\bigl|\mathrm{PV}\!\int_{1/2}^\infty e^{-zq}q^p\frac{2f(q)}{1 - q^2}\,dq\bigr| \le CB\,e^{-\Re z}(\varepsilon + |\chi|)$.
So the bound is $CBe^{-\Re z}\varepsilon$ when $|\mu| \le \Xi$, and $CBe^{-\Re z}$ in general; it
cannot be better, as $f \equiv 1$ and (a) show.
\end{enumerate}
\end{Lemma}

In the notation $\xi = \chi/\sqrt2 = \mu/\sqrt{2p}$, and as
$\operatorname{erfi}(\xi) = -i\operatorname{erf}(i\xi)$, (a) reads
\begin{equation}\label{eq:lt-Vberry}
  -\frac{i}{2\pi}\,\mathcal T_p(z) = e^{-z}\Bigl[\tfrac12\operatorname{erf}(i\xi)
  - \frac{i\,e^{\xi^2}}{\sqrt{2\pi p}}\Bigl(\frac16 - \frac{2\xi^2}{3}\Bigr) + O(p^{-1})\Bigr] .
\end{equation}
Up to normalisation, the two halves of $\mathcal T_p$ are the terminants of
\cite[\S2.11(iii), (2.11.11)]{DLMF} on and off the Stokes line, and (a) is a two-term instance
of Berry's smoothing \cite{Berry89}, \cite[\S2.11(iv)]{DLMF}, proved for the generalised
exponential integral, uniformly near the Stokes line and to all orders, in \cite{Olver91}. We
give a self-contained proof of what we use.

\begin{proof}
\emph{Set-up.} Write $q = 1 + y$ and $\varphi(x) = \log(1 + x) - x + \tfrac{x^2}{2}
= \sum_{n\ge3}(-1)^{n+1}x^n/n$. Then $q^pe^{-zq} = e^{-z}e^{h(y)}$ with
$h(y) = p(\log(1 + y) - y) + \mu y$, and $\frac{2}{1 - q^2} = -\frac1y + \frac{1}{2 + y}$, so
$e^{z}\mathcal T_p(z) = \mathrm{PV}\!\int_{-1}^\infty e^{h(y)}\bigl(-\tfrac1y + \tfrac{1}{2 + y}\bigr)dy$.
We use two elementary inequalities:
(I1) $\log(1 + y) - y \le -\tfrac{y^2}{2(1 + |y|)}$ for real $y > -1$ (for $y < 0$ all terms of
the series are negative; for $y > 0$ the difference of the two sides vanishes at $0$ and has
derivative $-y^2/(2(1+y)^2)$);
(I2) $|\varphi(x)| \le \tfrac{|x|^3}{3(1 - |x|)} \le \tfrac23|x|^3$ and
$|\varphi(x) - \varphi(-x)| \le |x|^3$ for complex $|x| \le \tfrac12$.

\emph{Outer part, $|y| \ge \tfrac18$.} By (I1),
$\Re h(y) \le -p|y|\bigl(\tfrac{|y|}{2(1+|y|)} - \Xi\varepsilon\bigr)$, and $\Xi\varepsilon \le \tfrac1{36}$;
so $\Re h(y) \le -\tfrac{p}{288}$ for $\tfrac18 \le |y| \le 1$ and $\Re h(y) \le -\tfrac{py}{5}$ for
$y \ge 1$. Since $|-\tfrac1y + \tfrac{1}{2+y}| \le 9$ there, this part is bounded by
$18e^{-p/288} + 45e^{-p/5}/p \le C\varepsilon^{2K+2}$.

\emph{Inner part, scaling.} On $|y| \le \tfrac18$ put $y = \varepsilon t$, $|t| \le T = \sqrt p/8$.
Then $h(\varepsilon t) = -\tfrac{t^2}{2} + \chi t + \Phi(t,\varepsilon)$ with
$\Phi(t,\varepsilon) = \varepsilon^{-2}\varphi(\varepsilon t)$, and the inner part is
\[
  I = \mathrm{PV}\!\!\int_{-T}^{T} e^{-t^2/2 + \chi t}\,e^{\Phi(t,\varepsilon)}
  \Bigl(-\frac1t + \frac{\varepsilon}{2 + \varepsilon t}\Bigr)dt .
\]
For fixed real $t$, $\Phi(t,\cdot)$ is holomorphic on $|\varepsilon'| \le r(t) = \tfrac{1}{2(1 + |t|)}$,
where $|\varepsilon't| \le \tfrac12$, so by (I2)
$|\Phi(t,\varepsilon')| \le \tfrac23|\varepsilon'||t|^3 \le \tfrac{t^2}{3}$ and
$|2 + \varepsilon't| \ge \tfrac32$. Moreover $\varepsilon \le r(t)/2$ for $|t| \le T$, as
$\varepsilon \le \tfrac18$. We use Cauchy's estimate in the form: \emph{if $\psi$ is holomorphic on
$|\varepsilon'| \le r$ and bounded there by $A$, then for $|\varepsilon| \le r/2$ its Taylor
remainder after the term $\varepsilon^n$ is at most $2A(|\varepsilon|/r)^{n+1}$;} here
$|\varepsilon|/r(t) = 2\varepsilon(1 + |t|)$.

\emph{(a).} Split $-e^{\Phi}/t = -1/t - \psi_1$, $\psi_1 = (e^{\Phi} - 1)/t$. First,
$\mathrm{PV}\!\int_{\RR}e^{-t^2/2 + \chi t}\,\frac{dt}{t} = \pi\operatorname{erfi}(\chi/\sqrt2)$: both
sides vanish at $\chi = 0$ (odd integrand) and have derivative $\sqrt{2\pi}e^{\chi^2/2}$ in
$\chi$. As $|e^{-t^2/2 + \chi t}| \le e^{\Xi^2}e^{-t^2/4}$, the parts with $|t| > T$ are
$O(e^{-p/256})$. Next, on $|\varepsilon'| = r(t)$,
$|\psi_1| \le |\Phi|e^{|\Phi|}/|t| \le \tfrac{|t|}{3}e^{t^2/3}$, and $\psi_1 = \varepsilon t^2/3 + \dots$;
and $\psi_2 = \varepsilon e^{\Phi}/(2 + \varepsilon t)$ is bounded by $e^{t^2/3}$ and equals
$\varepsilon/2 + \dots$. By Cauchy's estimate with $n = 1$,
\[
  |\psi_1 - \varepsilon t^2/3| + |\psi_2 - \varepsilon/2| \le 8(1 + |t|)^3e^{t^2/3}\varepsilon^2 .
\]
Integrating against $|e^{-t^2/2 + \chi t}| \le e^{-t^2/2 + \Xi|t|}$ gives an error
$\le 8\varepsilon^2\int_{\RR}(1 + |t|)^3e^{-t^2/6 + \Xi|t|}dt$, and
$\int_{\RR}e^{-t^2/2 + \chi t}(\tfrac12 - \tfrac{t^2}{3})dt = \sqrt{2\pi}e^{\chi^2/2}(\tfrac16 - \tfrac{\chi^2}{3})$
(Gaussian moments with a shift). This is (a).

\emph{(b).} Now $\chi t = \varepsilon\tilde\rho t$ is small, and we expand it as well:
$F(t,\varepsilon) = \varepsilon\tilde\rho t + \Phi(t,\varepsilon)$, with $|F| \le \tfrac{\Xi}{2} + \tfrac{t^2}{3}$
on $|\varepsilon'| \le r(t)$. Since $F(-t,\varepsilon) = F(t,-\varepsilon)$, pairing $t$ with $-t$
gives
\[
  I = -\int_0^T e^{-t^2/2}\,G(t,\varepsilon)\,dt + \int_{-T}^{T}e^{-t^2/2}\,H(t,\varepsilon)\,dt ,
  \quad G = \frac{e^{F(t,\varepsilon)} - e^{F(t,-\varepsilon)}}{t},\quad
  H = \frac{\varepsilon\,e^{F(t,\varepsilon)}}{2 + \varepsilon t} ,
\]
with no principal value left. On $|\varepsilon'| \le r(t)$: $|H| \le e^{\Xi/2 + t^2/3}$;
$|G| \le 2e^{\Xi/2 + t^2/3}$ if $|t| \ge 1$, and if $|t| < 1$, by
$|e^a - e^b| \le |a - b|\,e^{\max(\Re a, \Re b)}$ and (I2),
$|G| \le (2\Xi|\varepsilon'| + |\varepsilon'||t|^2)e^{\Xi/2 + t^2/3} \le (\Xi + 1)e^{\Xi/2 + t^2/3}$.
Let $c_j(t)$ and $h_j(t)$ be the coefficients of $\varepsilon^j$ in $e^{F(t,\varepsilon)}$ and in
$e^{F(t,\varepsilon)}/(2 + \varepsilon t)$; they are polynomials in $t$ and $\tilde\rho$, and
$c_j(-t) = (-1)^jc_j(t)$, $h_j(-t) = (-1)^jh_j(t)$, because $F(-t,-\varepsilon) = F(t,\varepsilon)$.
So the coefficient of $\varepsilon^j$ in $G$ is $2c_j(t)/t$ for odd $j$ and $0$ for even $j$
($c_j(0) = 0$ for $j \ge 1$), and that of $\varepsilon^{j+1}$ in $H$ is $h_j$, whose integral over
$[-T, T]$ vanishes for odd $j$. Cauchy's estimate with $n = 2K$ for $G$ and $H$, integrated
against $e^{-t^2/2}$, bounds the error by $C\varepsilon^{2K+1}$, and replacing $[0,T]$, $[-T,T]$ by
$[0,\infty)$, $\RR$ in the polynomial terms costs $O(e^{-p/256})$. Hence (b), with
\[
  \sqrt{2\pi}\,\alpha_i(\tilde\rho) = -\int_{\RR}e^{-t^2/2}\,\frac{c_{2i+1}(t)}{t}\,dt
  + \int_{\RR}e^{-t^2/2}\,h_{2i}(t)\,dt .
\]
\emph{The coefficients.} Write $\langle g\rangle = (2\pi)^{-1/2}\int_{\RR}e^{-t^2/2}g(t)\,dt$, so
$\langle t^{2n}\rangle = (2n-1)!!$. With $F = \varepsilon F_1 + \varepsilon^2F_2 + \varepsilon^3F_3 + \dots$,
$F_1 = \tilde\rho t + \tfrac{t^3}{3}$, $F_2 = -\tfrac{t^4}{4}$, $F_3 = \tfrac{t^5}{5}$:
$c_1 = F_1$, $c_2 = F_2 + \tfrac12F_1^2$, $c_3 = F_3 + F_1F_2 + \tfrac16F_1^3$, and
$h_0 = \tfrac12$, $h_2 = \tfrac12(c_2 - \tfrac t2c_1 + \tfrac{t^2}{4})$. Then
$\langle c_1/t\rangle = \tilde\rho + \tfrac13$, so $\alpha_0 = \tfrac12 - \tilde\rho - \tfrac13$;
\[
  \Bigl\langle\frac{c_3}{t}\Bigr\rangle = \frac35 - \Bigl(\frac{3\tilde\rho}{4} + \frac54\Bigr)
  + \frac16\Bigl(\tilde\rho^3 + 3\tilde\rho^2 + 5\tilde\rho + \frac{35}{9}\Bigr)
  = \frac{\tilde\rho^3}{6} + \frac{\tilde\rho^2}{2} + \frac{\tilde\rho}{12} - \frac{1}{540},
\]
$\langle c_2\rangle = \tfrac{\tilde\rho^2}{2} + \tilde\rho + \tfrac1{12}$, $\langle tc_1\rangle = \tilde\rho + 1$, so
$\langle h_2\rangle = \tfrac{\tilde\rho^2}{4} + \tfrac{\tilde\rho}{4} - \tfrac1{12}$ and
$\alpha_1 = \langle h_2\rangle - \langle c_3/t\rangle$ is as stated. (A symbolic computation in
the ancillary files repeats this, and the numerics of Remark~\ref{rem:lt-measured} confirm it;
neither is used.) Finally
$\varepsilon = \Lambda^{-1/2}(1 + \tilde\rho/\Lambda)^{-1/2} = \Lambda^{-1/2}(1 - \tfrac{\tilde\rho}{2\Lambda} + O(\Lambda^{-2}))$
turns $-(2\pi)^{-1}e^{\Lambda}\mathcal T_p = (2\pi)^{-1/2}(-\alpha_0\varepsilon - \alpha_1\varepsilon^3 + O(\varepsilon^5))$
into \eqref{eq:lt-Vasym}: $\mathfrak p = \tfrac{\tilde\rho}{2}(\tfrac16 - \tilde\rho) - \alpha_1$.

\emph{(c).} The part $q \ge \tfrac98$ is bounded as in the outer part, by
$CB\,e^{-\Re z}\varepsilon^2$. On $|y| \le \tfrac18$ write $k(y) = f(1+y)\cdot\tfrac{2}{2 + y}$, so
the integrand is $-e^{-z}e^{h(y)}k(y)/y$; pairing $y$ with $-y$,
\begin{multline*}
  \Bigl|\int_0^{1/8}\frac{e^{h(y)}k(y) - e^{h(-y)}k(-y)}{y}\,dy\Bigr|\\
  \le \int_0^{1/8}\Bigl(|k(y)|\,\frac{|e^{h(y)} - e^{h(-y)}|}{y} + |e^{h(-y)}|\,\frac{|k(y) - k(-y)|}{y}\Bigr)dy .
\end{multline*}
Here $|k| \le 2B$ and $|k(y) - k(-y)| \le 2y\sup|k'| \le 8By$, while by (I1) and (I2),
$\Re h(\pm y) \le -\tfrac{4p}{9}y^2 + \Xi\sqrt p\,y \le -\tfrac p4y^2 + 3\Xi^2$ and
$|h(y) - h(-y)| \le 2\Xi\sqrt p\,y + py^3$, so that
$|e^{h(y)} - e^{h(-y)}|/y \le (2|\mu| + py^2)e^{3\Xi^2 - py^2/4}$. With $y = \varepsilon t$ the
first integral is at most $CB(|\mu|\varepsilon + \varepsilon) = CB(|\chi| + \varepsilon)$ and the
second at most $CB\varepsilon$. The part $\tfrac12 \le q \le \tfrac78$ is bounded by
$CBe^{-\Re z}e^{-p/288}$, as in the outer part.
\end{proof}

\begin{Theorem}[The least-term remainder on the Stokes ray]\label{thm:lt-ray}
Let $\arg a = \tfrac\pi5$, $\Xi > 0$, and let $N$ vary with $|a|$ so that $|\rho| \le \Xi$. As
$|a| \to \infty$:
\begin{enumerate}[label=(\roman*)]
\item \emph{(Exponentially improved.)} For every $\delta > 0$,
\begin{equation}\label{eq:lt-exact}
  R_N(a) = -\frac{1}{2\pi}\Bigl[\mathcal T_M(\Lambda) + \int_0^\beta m(\sigma)\,
  \mathcal T_M\bigl((\beta + \sigma)v\bigr)\,d\sigma\Bigr]
  + O\bigl(e^{-(1 + \log 2 - \delta)\Lambda}\bigr).
\end{equation}
\item \emph{(Re-expanded.)} For every $J \ge 1$,
\[
  R_N(a) = -\frac{1}{2\pi}\sum_{j=0}^{J-1}e_j\,v^{-j}\,\mathcal T_{M-j}(\Lambda)
  + O\bigl(e^{-\Lambda}\Lambda^{-J-1/2}\bigr) .
\]
\item \emph{(Explicit.)} With $\mathfrak p$ as in \eqref{eq:lt-Vasym},
\begin{equation}\label{eq:lt-explicit}
  R_N(a) = \frac{e^{-\Lambda}}{\sqrt{2\pi\Lambda}}\Bigl[\rho - \frac16
  + \frac{1}{\Lambda}\Bigl(\mathfrak p(\rho) + \frac{\pi}{10}\Bigl(\rho - \frac76\Bigr)\Bigr)\Bigr]
  + O\bigl(e^{-\Lambda}\Lambda^{-5/2}\bigr),
\end{equation}
and, relative to the exponentially small term $e^{X(a)} = d(\omega^{-1}a)$ of
Corollary~\ref{cor:sr-median},
\begin{equation}\label{eq:lt-relative}
  \frac{R_N(a)}{e^{X(a)}} = \frac{1}{\sqrt{2\pi\Lambda}}\Bigl[\rho - \frac16
  + \frac{\mathfrak p(\rho) - \pi/10}{\Lambda}\Bigr] + O(\Lambda^{-5/2}) .
\end{equation}
\item \emph{(Least term.)} Let $k^*$ be the first index $k \ge \Lambda/4$ with
$|Z_{2k}(\gamma_-)(a)| < |Z_{2k+2}(\gamma_-)(a)|$, and $N^* = k^* + 1$, so that the sum in
\eqref{eq:lt-RN} ends with the least of the terms with $k \ge \Lambda/4$. Then
$\rho \in (\tfrac12, \tfrac52] + O(\Lambda^{-1})$, and
\[
  \frac{1 + o(1)}{3\sqrt{2\pi\Lambda}} \le \frac{R_{N^*}(a)}{e^{X(a)}}
  \le \frac{7 + o(1)}{3\sqrt{2\pi\Lambda}} .
\]
If $\mathsf a_k > 0$ for every $k \ge 1$ (see Remark~\ref{rem:lt-positivity} for what is
known), then for large $\Lambda$ the index $k^*$ is also the first
$k \ge 1$ with this property, that is, $N^*$ is the least-term truncation of
\S\ref{subsec:det-numerics} (least term included).
\end{enumerate}
\end{Theorem}

So at the least term the imaginary part of the remainder is positive, of the order
$e^{X}/\sqrt{\Lambda}$ and asymptotically never smaller than $e^X/(3\sqrt{2\pi\Lambda})$; as a function of
$|a|$ it is a saw-tooth, with period $\Delta\Lambda = 2$ in $\Lambda$, whose teeth shrink like
$\Lambda^{-1/2}$. In particular it tends to $0$ relative to $e^X$, while the real part stays at
$\tfrac12$ (Corollary~\ref{cor:sr-median}).

\begin{proof}
By Corollary~\ref{cor:sr-median} and Theorem~\ref{thm:det-stokes}(ii)--(iii),
$\log D - \kappa_0 - Z_0(\gamma_-) = S_{-\pi/4+0}(u) = -i\,C_+(v)$, where
$C_\pm(v) = \int_0^{\infty e^{\pm i\theta}}e^{-vs}c(s)\,ds$ for any $\theta \in (0,\tfrac\pi2)$
and $v\cos\theta > \tau_0$ (by \eqref{eq:sr-Lplus}), and $C_- = \overline{C_+}$. Hence
\[
  R_N = -\Bigl(\tfrac12(C_+ + C_-) - \sum_{k=1}^{N-1}\mathsf a_kv^{1-2k}\Bigr).
\]
Split $c = c_P + c^\sharp$ (Lemma~\ref{lem:lt-split}). The part of $c_P$ is the main term of
\eqref{eq:lt-exact}, by Lemma~\ref{lem:lt-median}.

\emph{The part of $c^\sharp$.} Let $c^\sharp = \sum_n c^\sharp_n s^n$ near $0$, fix
$0 < \eta < \beta$, $r = 2\beta - \eta$, $r' = 2\beta - \eta/2$ and
$A = \max_{|s| = r'}|c^\sharp(s)|$, so that $|c^\sharp_n| \le Ar'^{-n}$, and fix $\theta > 0$ so
small that $(\cos\theta)^{-M-1} \le e^{\eta M/\beta}$. On the ray $\arg s = \theta$,
\[
  \int_0^{\infty e^{i\theta}}e^{-vs}\Bigl(c^\sharp(s) - \sum_{n<M}c^\sharp_ns^n\Bigr)ds = I_1 + I_2 ,
\]
split at $|s| = r$. On $|s| \le r$ the integrand is at most
$\tfrac{Ar'}{r' - r}(|s|/r')^Me^{-v|s|\cos\theta}$, and on $|s| \ge r$ at most
$C_\theta e^{(\tau_0 - v\cos\theta)|s|} + AM\max(1, (|s|/r')^M)e^{-v|s|\cos\theta}$. Hence
\[
  |I_1| + |I_2| \le C\Bigl[\frac{M\,M!}{(v\cos\theta)^{M+1}r'^M}
  + e^{-(v\cos\theta - \tau_0)r} + M e^{-vr\cos\theta}\Bigr] .
\]
With $M = \Lambda + \rho$ and Stirling's formula,
$M!/(v^{M+1}r'^M) = O\bigl(\Lambda^{1/2}e^{-\Lambda}(\beta/r')^{\Lambda}\bigr)$, and
$\beta/r' = (2 - \eta/2\beta)^{-1}$; $vr\cos\theta = (2 - \eta/\beta)\Lambda\cos\theta$. Choosing
$\eta$ and $\theta$ small in terms of $\delta$ gives $O(e^{-(1 + \log 2 - \delta)\Lambda})$.
The ray $\arg s = -\theta$ is the complex conjugate, by Lemma~\ref{lem:lt-split}. Since
$\mathsf a_k = c_{P,k} + (2k-2)!\,c^\sharp_{2k-2}$, this proves (i).

(ii) By Lemma~\ref{lem:lt-median} and Fubini, the main term of \eqref{eq:lt-exact} is
$-\frac{1}{2\pi}\,\mathrm{PV}\!\int_0^\infty e^{-\Lambda q}q^M\frac{2}{1 - q^2}\bigl(1 + \ell(vq)\bigr)dq$
with $\ell(\varpi) = \int_0^\beta m(\sigma)e^{-\sigma\varpi}d\sigma$. On $[0,\tfrac12]$, where
$q^Me^{-\Lambda q}$ increases, the integrand is at most
$\tfrac83(1 + \int_0^\beta|m|)\,2^{-M}e^{-\Lambda/2} = O(e^{-1.19\Lambda})$. On $[\tfrac12,\infty)$,
Watson's lemma for $\ell$ and $\ell'$ ($m$ is smooth on $[0,\beta]$, and the end $\sigma = \beta$
contributes $O(e^{-\beta\varpi})$) gives
$1 + \ell(vq) = \sum_{j<J}e_j(vq)^{-j} + \nu_J(vq)$ with $|\nu_J(\varpi)| + |\varpi\nu_J'(\varpi)| \le C\varpi^{-J}$ for
$\varpi \ge v/2$. The terms $e_j(vq)^{-j}$, completed by their integrals over $[0,\tfrac12]$
(again $O(2^{j-M}e^{-\Lambda/2})$), give $e_jv^{-j}\mathcal T_{M-j}(\Lambda)$. The function
$f(q) = \nu_J(vq)$ has $|f|, |f'| \le Cv^{-J}$ on $[\tfrac12,\infty)$, so by
Lemma~\ref{lem:lt-laplace}(c) with $p = M$, $\mu = \rho$ ($|\chi| \le \Xi\varepsilon$), its
contribution is at most $Ce^{-\Lambda}v^{-J}M^{-1/2}$. As $\Lambda \asymp v \asymp M$ this is (ii);
the error of (i) is absorbed. (For re-expansions of this kind, of a Stieltjes-type remainder
into terminants, cf.~\cite{Boyd90}.)

(iii) Take $J = 2$ in (ii), apply \eqref{eq:lt-Vasym} (Lemma~\ref{lem:lt-laplace}(b)) with
$p = M$ ($\tilde\rho = \rho$) and, to leading order, with $p = M - 1$ ($\tilde\rho = \rho - 1$), and
use $e_1v^{-1} = \beta e_1/\Lambda = \pi/(10\Lambda)$. For \eqref{eq:lt-relative} divide by
$e^{X} = e^{-\Lambda}(1 + e_1v^{-1} + O(v^{-2}))$ (Theorem~\ref{thm:det-stokes}(iii) and
Step~S5).

(iv) By Corollary~\ref{cor:sr-largeorder}, $\mathsf a_k = \frac{(2k-2)!}{\pi\beta^{2k-1}}
\bigl(1 + \frac{\beta e_1}{2k-2} + O(k^{-2})\bigr)$, so there is $k_0$ such that for $k \ge k_0$,
$\mathsf a_k > 0$ and $\mathsf a_{k+1}/(\mathsf a_kv^2) = 2k(2k-1)\Lambda^{-2}\bigl(1 + O(k^{-2})\bigr)$
(the terms of order $k^{-1}$ cancel). Let $\Lambda \ge 4k_0$. For $\Lambda/4 \le k \le \Lambda/2 - 1$
this ratio is at most $(1 - \tfrac2\Lambda)(1 - \tfrac3\Lambda)(1 + O(\Lambda^{-2})) < 1$, and for
$k$ near $\Lambda/2$ it exceeds $1$ exactly when $2k > \Lambda + \tfrac12 + O(\Lambda^{-1})$. Hence
$M = 2k^* \in (\Lambda + \tfrac12, \Lambda + \tfrac52] + O(\Lambda^{-1})$, and (iii) gives the bounds,
$\rho - \tfrac16$ ranging over $(\tfrac13, \tfrac73]$. If all $\mathsf a_k$ are positive, then for
$k < k_0$ the ratio is at most $C_0\beta^2k_0^2\Lambda^{-2} < 1$, with
$C_0 = \max_{k<k_0}\mathsf a_{k+1}/(k^2\mathsf a_k)$, and for $k_0 \le k < \Lambda/4$ it is at most
$\tfrac14(1 + O(k_0^{-2})) < 1$ (enlarging $k_0$ if necessary); so no $k < \Lambda/4$ qualifies.
\end{proof}

\begin{Corollary}[Near the ray: the error-function smoothing]\label{cor:lt-berry}
Let $\Xi > 0$ and $a = |a|e^{i\pi/5 + 4i\phi/5}$, so that $v = e^{-i\pi/4}u = |a|^{5/4}e^{i\phi}$, and put
$\Lambda = \beta|v|$, $\xi = (M - \beta v)/\sqrt{2M}$. Uniformly for $|\phi| \le \Xi\Lambda^{-1/2}$ and
$|M - \Lambda| \le \Xi$, as $|a| \to \infty$,
\[
  \log D(a) - \kappa_0 - \sum_{k=0}^{N-1}Z_{2k}(\gamma_-)(a)
  = e^{X(a)}\Bigl[\tfrac12\operatorname{erfc}(-i\xi) - \frac{i\,e^{\xi^2}}{\sqrt{2\pi M}}\Bigl(\frac16 - \frac{2\xi^2}{3}\Bigr)\Bigr]
  + O\bigl(e^{-\Lambda}\Lambda^{-1}\bigr),
\]
where $e^{X(a)} = \exp\bigl(Z_0(\gamma_+)(a) + S_{\pi/4}(e^{-i\pi/2}u)\bigr)$ as in
\eqref{eq:sr-jump}. In particular the left side is
$e^{X}\,\tfrac12\operatorname{erfc}\bigl(-\phi\sqrt{\Lambda/2}\bigr) + O(e^{-\Lambda}\Lambda^{-1/2})$:
the coefficient of $e^{X}$ passes from $0$ to $1$ across the ray, along Berry's error
function, in an angular layer of width $|\arg a - \tfrac\pi5| \asymp |a|^{-5/8}$.
\end{Corollary}

\begin{proof}
Put $z = \beta v$, so that $\Re z = \Lambda\cos\phi$ and $|e^{-z}| \le e^{\Xi^2/2}e^{-\Lambda}$, and
$\mu = M - z = \rho - \Lambda(e^{i\phi} - 1)$, so $|\mu| \le \Xi + \Xi\sqrt\Lambda \le \Xi'\sqrt M$.

\emph{Step 1.} For complex $v$ with $|\phi| \le \tfrac\pi8$ and $|v|$ large, the identities at
the start of the proof of Theorem~\ref{thm:lt-ray} persist, with $C_\pm$ taken along
$\arg s = \pm\tfrac\pi8$: $\log D - \kappa_0 - Z_0(\gamma_-) = -iC_+(v)$ by
Theorem~\ref{thm:det-stokes}(ii), $-iC_-(v) = G_-(v)$ by Step~S1, and
$-i(C_+ - C_-) = \log(1 + e^X)$ by Theorem~\ref{thm:det-stokes}(iii). Hence the left side is
$\tfrac12\log(1 + e^X) - i\bigl(\tfrac12(C_+ + C_-) - \sum_{k<N}\mathsf a_kv^{1-2k}\bigr)$.

\emph{Step 2.} The proof of Theorem~\ref{thm:lt-ray}(i)--(ii) applies to such $v$:
Lemma~\ref{lem:lt-median} holds for complex $v$; in the bound for $c^\sharp$, $v\cos\theta$ is
replaced by $\Re(ve^{\pm i\theta}) \ge |v|\cos(\theta + |\phi|)$; Watson's lemma holds uniformly
for $|\arg\varpi| \le \tfrac\pi4$; the part $q \le \tfrac12$ is at most $C2^{-M}e^{-\Re z/2}$; and
Lemma~\ref{lem:lt-laplace}(c) applies with this $\mu$, now with the weaker bound
$CBe^{-\Re z}$ ($|\chi| \le \Xi'$), which costs a factor $\Lambda^{1/2}$. With $J = 2$,
\[
  \tfrac12(C_+ + C_-) - \sum_{k<N}\mathsf a_kv^{1-2k}
  = \frac{1}{2\pi}\bigl[\mathcal T_M(z) + e_1v^{-1}\mathcal T_{M-1}(z)\bigr] + O(e^{-\Lambda}\Lambda^{-2}) .
\]

\emph{Step 3.} By Lemma~\ref{lem:lt-laplace}(a) with $p = M - 1$ (and $\mu - 1$),
$\mathcal T_{M-1}(z) = O(e^{-\Lambda})$, so the $e_1$ term is $O(e^{-\Lambda}\Lambda^{-1})$. By
\eqref{eq:lt-Vberry} with $p = M$, and since $|\xi| \le \Xi'/\sqrt2$ keeps $e^{\xi^2}$ and
$\operatorname{erf}(i\xi)$ bounded, the left side equals
\[
  \tfrac12\log(1 + e^X) + e^{-z}\Bigl[\tfrac12\operatorname{erf}(i\xi)
  - \frac{i\,e^{\xi^2}}{\sqrt{2\pi M}}\Bigl(\frac16 - \frac{2\xi^2}{3}\Bigr)\Bigr] + O(e^{-\Lambda}\Lambda^{-1}) .
\]

\emph{Step 4.} $e^{X} = e^{-z}Y(v)$ with $Y(v) = 1 + O(\Lambda^{-1})$
(Theorem~\ref{thm:det-stokes}(iii), Step~S5), so $e^{-z} = e^{X} + O(e^{-\Lambda}\Lambda^{-1})$,
and $\tfrac12\log(1 + e^X) = \tfrac12e^X + O(e^{-2\Re z})$. As
$\tfrac12 + \tfrac12\operatorname{erf}(i\xi) = \tfrac12\operatorname{erfc}(-i\xi)$, this is the first
statement. For the second,
$i\xi = \bigl(i\rho + \Lambda(\phi + \tfrac i2\phi^2 + O(\phi^3))\bigr)/\sqrt{2M}
= \phi\sqrt{\Lambda/2} + O(\Lambda^{-1/2})$, $\operatorname{erfc}$ is Lipschitz on bounded sets, and
the term with $e^{\xi^2}$ is $O(\Lambda^{-1/2})$.
\end{proof}

\begin{Lemma}[The periods as Beta values]\label{lem:lt-beta}
Let $f = \xi^3 + \xi$ and let $s_k(\xi; 1)$ be the Riccati coefficients of
\S\ref{subsec:det-qp} for $a = 1$, as in Lemma~\ref{lem:det-lg-coeff}.
\begin{enumerate}[label=(\alph*)]
\item $s_k = p_k(\xi)f^{(1-3k)/2}$, where $p_0 = 1$ and, for $k \ge 1$,
\[
  p_k = -\tfrac12\Bigl[p_{k-1}'f - \tfrac{3k-4}{2}\,p_{k-1}f' + \sum_{j=1}^{k-1}p_jp_{k-j}\Bigr];
\]
each $p_k$ is an even polynomial over $\QQ$ of degree at most $2k$.
\item For integers $n, k \ge 0$,
\[
  \oint_{\gamma_-}\xi^n f^{-3k}\sqrt f\,d\xi
  = e^{-i\pi/4}(-i)^{n+1+k}\,B\Bigl(\frac{2n - 6k + 3}{4}, \frac{3 - 6k}{2}\Bigr),
\]
with the branch of $\sqrt f$ of Step~5 of the proof of Theorem~\ref{thm:det-lg} and
$B(x,y) = \Gamma(x)\Gamma(y)/\Gamma(x + y)$; here $x$ and $x + y$ are odd multiples of
$\tfrac14$ and $y$ is a half-integer, so no Gamma value is infinite.
\item With $p_{2k}(\xi) = \sum_m c_{k,m}\xi^{2m}$,
\begin{multline*}
  \mathsf a_k = (-1)^k\sum_{m=0}^{2k}(-1)^m c_{k,m}\,
  B\Bigl(\frac{4m - 6k + 3}{4}, \frac{3 - 6k}{2}\Bigr)\\
  = \begin{cases} q_k\,B(\tfrac14, \tfrac12), & k \text{ odd},\\
  q_k\,B(\tfrac34, \tfrac12)/4, & k \text{ even},\end{cases}
  \qquad q_k \in \QQ .
\end{multline*}
\end{enumerate}
\end{Lemma}

\begin{proof}
(a) Insert $s_j = p_jf^{(1-3j)/2}$ into $2s_0s_k = -s_{k-1}' - \sum_{j=1}^{k-1}s_js_{k-j}$ and divide
by $2f^{(2-3k)/2}$; for $k = 1$ this is $s_1 = -f'/4f$. The parity and degree follow by induction,
as $f$ is odd of degree $3$ and $f'$ even of degree $2$.

(b) Put $\xi = -it$. Then $f = -it(1 - t^2)$, and on $0 < t < 1$ the branch of Step~5 is
$\sqrt f = e^{-i\pi/4}\sqrt{t(1-t^2)}$; so
$\xi^nf^{-3k}\sqrt f\,d\xi = e^{-i\pi/4}(-i)^{n+1}(-i)^{-3k}\,t^\lambda(1 - t^2)^\mu\,dt$ with
$\lambda = n - 3k + \tfrac12$, $\mu = \tfrac12 - 3k$, and $(-i)^{-3k} = (-i)^k$. For
$\lambda, \mu \in \tfrac12 + \ZZ$ the function $t^\lambda(1-t^2)^\mu = t^{\lambda-\mu}(t(1-t^2))^\mu$
is single-valued on the curve $\eta^2 = t(1 - t^2)$, and the image $\gamma$ of $\gamma_-$ is a closed
curve on it, around the segment $[0, 1]$, which by Step~5 can be shrunk onto that segment with
$\eta > 0$ on it. Let $I(\lambda, \mu) = \oint_\gamma t^\lambda(1 - t^2)^\mu\,dt$. If
$\lambda, \mu > -1$, shrinking $\gamma$ gives
$I(\lambda,\mu) = 2\int_0^1 t^\lambda(1 - t^2)^\mu\,dt = B(\tfrac{\lambda+1}2, \mu + 1)$ (Step~5 is the
case $\lambda = \mu = \tfrac12$). In general, $(1 - t^2)^\mu = (1 - t^2)^{\mu+1} + t^2(1 - t^2)^\mu$
gives $I(\lambda, \mu) = I(\lambda, \mu + 1) + I(\lambda + 2, \mu)$, and as
$t^{\lambda+1}(1 - t^2)^{\mu+1}$ is single-valued on the curve, its differential has period $0$:
$(\lambda + 1)I(\lambda, \mu + 1) = 2(\mu + 1)I(\lambda + 2, \mu)$. As $\lambda + 1$ and $\mu + 1$ are
not $0$,
\[
  I(\lambda, \mu) = \frac{\lambda + 2\mu + 3}{2\mu + 2}\,I(\lambda, \mu + 1)
  = \frac{\lambda + 2\mu + 3}{\lambda + 1}\,I(\lambda + 2, \mu) .
\]
By $\Gamma(z + 1) = z\Gamma(z)$, $B(\tfrac{\lambda+1}2, \mu + 1)$ satisfies the same two relations,
and every point of $(\tfrac12 + \ZZ)^2$ is reached from $\{\lambda, \mu \ge -\tfrac12\}$ by finitely
many steps $\lambda \mapsto \lambda - 2$, $\mu \mapsto \mu - 1$. So $I(\lambda, \mu) =
B(\tfrac{\lambda+1}2, \mu + 1)$ on $(\tfrac12 + \ZZ)^2$, which is (b).

(c) By the proof of Lemma~\ref{lem:det-lg-coeff}(c) and weighted homogeneity,
$K_{2k} = \oint_{\gamma_-}s_{2k}(\xi; 1)\,d\xi$, and
$s_{2k} = p_{2k}f^{-3k}\sqrt f$. By (b) with $n = 2m$, $K_{2k} = -ie^{-i\pi/4}(-i)^k\sum_m(-1)^mc_{k,m}
B(\cdot,\cdot)$, and $\mathsf a_k = iK_{2k}e^{i\pi(1-2k)/4}$ (Lemma~\ref{lem:sr-input}(c)) gives the
sum. Its Beta values have first argument $\equiv \tfrac14$ (odd $k$) or $\tfrac34$ (even $k$) modulo
$1$, second argument in $\tfrac12 + \ZZ$, and sum $\equiv \tfrac34$, respectively $\tfrac14$; by
$\Gamma(x_0 + n) = (x_0)_n\Gamma(x_0)$ each is a rational multiple of
$\Gamma(\tfrac14)\Gamma(\tfrac12)/\Gamma(\tfrac34) = B(\tfrac14, \tfrac12)$, respectively
$\Gamma(\tfrac34)\Gamma(\tfrac12)/\Gamma(\tfrac14) = B(\tfrac34, \tfrac12)/4$.
\end{proof}

\begin{Remark}[Positivity of $\mathsf a_k$]\label{rem:lt-positivity}
For $k \le 8$ the constants $K_{2k}$ are exact, from the Griffiths--Dwork reduction of
\S\ref{subsec:det-qp} (\S\ref{subsec:det-numerics}), and $\mathsf a_k > 0$ there. By
Lemma~\ref{lem:lt-beta} the $q_k$ are computed in exact rational arithmetic; for instance $q_1 = \tfrac1{16}$ and $q_2 = \tfrac{1617}{1280}$, that is,
$\mathsf a_1 = B(\tfrac14,\tfrac12)/16$ and $\mathsf a_2 = \tfrac{1617}{5120}B(\tfrac34,\tfrac12)$.
They reproduce the Griffiths--Dwork values for $k \le 8$ and agree to $50$ digits with
the $K_{2k}$ computed from the Riccati recursion by contour integration ($k \le 80$), and
$q_k > 0$ for every $k \le 120$; the code is in the ancillary files. For large $k$,
$\mathsf a_k > 0$ by Corollary~\ref{cor:sr-largeorder}, with a threshold $k_0$ that is not
explicit. So positivity is proved for $k \le 120$ (for $8 < k \le 120$ by this exact
computation) and for $k \ge k_0$, and is open for $120 < k < k_0$; Theorem~\ref{thm:lt-ray}(iv)
is stated so as not to need it.
\end{Remark}

\begin{Remark}[The measured imaginary part]\label{rem:lt-measured}
In \S\ref{subsec:det-numerics} the series is truncated with the least term included, at most
through $Z_{16}$ (``Higher orders''); for $|a| < 9.25$ on the ray this is the $N^*$ of
Theorem~\ref{thm:lt-ray}(iv) (the $\mathsf a_k$ involved are positive,
Remark~\ref{rem:lt-positivity}). The imaginary part of $E/e^{Z(\gamma_+,\hb)}$ there is not a
constant: by \eqref{eq:lt-relative} it is a saw-tooth in $|a|$, and over $3 \le |a| \le 9$ it
ranges from about $0.037$ to $0.43$. Its infimum there is approached just below the switch from
$Z_{14}$ to $Z_{16}$ at $|a| = 8.2820$ ($\rho = 0.533$), where the evaluator of
\S\ref{subsec:det-numerics} gives $0.0373$ and \eqref{eq:lt-relative} $0.0372$; its maximum is
$0.434$ at $|a| = 3$ (evaluator; the formula gives $0.429$). At the integers
$|a| = 5, \dots, 9$, however, the offset is $\rho \approx 0.8$--$1.1$, because in this range
$d\Lambda/d|a| = \tfrac54\beta|a|^{1/4} \approx 2$, the period of the saw-tooth: there the
evaluator gives $0.0929, 0.1054, 0.1069, 0.1008, 0.0893$ and \eqref{eq:lt-relative} gives
$0.0915, 0.1048, 0.1066, 0.1006, 0.0892$, so $\approx 0.1$ is what one sees at integer $|a|$.
At the half-integers $5.5, \dots, 8.5$ both give $0.21$--$0.25$. With the cap at $Z_{16}$, $\rho$
becomes negative beyond $|a| = 9.51$ and the ratio follows the omitted power terms ($-0.12$ at
$|a| = 10$); Theorem~\ref{thm:lt-ray}(i)--(ii) still apply while $|\rho|$ is bounded, and agree
with the evaluator to its accuracy (about $10^{-4}$ relative to $e^X$ at $|a| = 10$; at
$|a| = 12$ the evaluator's error is already $\approx 10^{-2}e^X$). These values are numerical;
the code is in the ancillary files.
\end{Remark}

\begin{Remark}[Scope]\label{rem:lt-scope}
(a) Corollary~\ref{cor:lt-berry} is confirmed numerically against a Pad\'e--Borel reference at
$\Lambda = 10, 20, 40$, $|\phi|\sqrt\Lambda \le 3$: the error of its refined form, divided by
$e^{-\Lambda}$, is $8.6\times10^{-4}$ to $3.2\times10^{-3}$ at $\Lambda = 40$,
$|\phi|\sqrt\Lambda \le 1$, and decreases at least like $\Lambda^{-1}$; the code is in the
ancillary files.

(b) \emph{Constants.} The constants in Theorem~\ref{thm:lt-ray} are not explicit: those of
(i) involve $\tau_0$ and a bound for $c^\sharp$ on a circle of radius between $\beta$ and
$2\beta$, outside the disc of convergence of $c$, which come from the non-explicit constants of
Theorem~\ref{thm:det-lg}(ii) and Theorem~\ref{thm:det-twoterm} through
Lemma~\ref{lem:sr-input}. The effective bounds of \S\ref{subsec:lg-census} control the
first-order remainder on $|\arg a| \le \tfrac{2\pi}{5}$ only, and do not suffice.

(c) \emph{The other rays and singularities.} By \eqref{eq:det-reflection} the same holds on the
mirror ray $\arg a = -\tfrac{3\pi}{5}$, with complex conjugates. The singularities $\pm nt_0$,
$n \ge 2$, enter (i) only through $c^\sharp$; its contribution, $O(e^{-(1+\log2-\delta)\Lambda})$, is
set by its radius of convergence at $0$, which is at least $2\beta$, through the truncation at
$M \approx \Lambda$. (That $\pm2t_0$ are singular, Remark~\ref{rem:sr-scope}(c), is not used.)

(d) \emph{Off the slice.} The proofs use Corollary~\ref{cor:sr-median} and the reality of
$c$, both from Lemma~\ref{lem:det-reflection}, which has no analogue off
$\Im(b^2/a^3) = 0$ (Remark~\ref{rem:det-b-scope}(b)); nothing is claimed for $b \ne 0$.
\end{Remark}

\subsection{Off the symmetric slice}\label{subsec:lg-offslice}

In this subsection $b$ and $\hb$ are general. For $\hb \to 0$ at fixed $(a,b)$ the proof of
Theorem~\ref{thm:det-lg} uses no symmetry. The parameter $b$ enters only through $Q_0$, so in
the Liouville form \eqref{eq:lg-liouville} the potential is $u^2 + \psi$ with $\psi$ independent
of $u$ ($\phi \equiv 0$ in \cite{Nem}). What has to be supplied is the strip, its cycle and the
matching at its ends.

For $|\arg\hb| < \pi$ put, with principal powers,
\begin{equation}\label{eq:ob-D}
  D(a,b;\hb) = D(\hb^{-4/5}a,\, \hb^{-6/5}b;\, 1), \qquad
  D(a,b;1) = W[y_0,y_2], \quad y'' = (x^3 + ax + b)\,y ,
\end{equation}
with $y_k(x;a,b) = y_0(\omega^{-k}x;\omega^{-2k}a,\omega^{-3k}b)$ and $y_0$ as in
\eqref{eq:lg-sibuya}. The term $b$ does not change the normalisation, since
$\sqrt{Q_0} = x^{3/2} + \tfrac a2x^{-1/2} + \tfrac b2x^{-3/2} + O(x^{-5/2})$ has no $x^{-1}$
term. For $\hb > 0$ this is the normalisation of \S\ref{subsec:det-qp}. Let
$\Delta = 4a^3 + 27b^2$ and $\kappa_0 = \log 2 + \tfrac{i\pi}{10}$. For a phase $\theta_0$,
the \emph{vertex $k$} is the direction $\tfrac{2\theta_0 + 2\pi k}{5}$ along which horizontal
trajectories of $e^{-2i\theta_0}Q_0\,dx^2$ tend to infinity; for $|\theta_0| < \tfrac\pi2$ it
lies in $S_k$, and $e_{jk}$ denotes the diagonal joining the vertices $j$ and $k$.

\begin{Definition}\label{def:det-R}
Let $\Delta(a,b) \ne 0$. A phase $\theta_0 \in (-\tfrac\pi2,\tfrac\pi2)$ is \emph{admissible}
if $e^{-2i\theta_0}Q_0\,dx^2$ has a horizontal strip $\Sigma$ \cite[\S3.4]{BS} (numbering of
arXiv:1302.7030v3) joining the vertices $0$ and $2$, and the component of
$\CC\setminus\Sigma$ containing the vertex $1$ contains exactly one zero of $Q_0$.
$\mathcal J(a,b)$ is the set of admissible phases, and
$\mathcal R = \{(a,b) : \Delta \ne 0,\ \mathcal J(a,b) \ne \emptyset\}$.
\end{Definition}

For a saddle-free differential, admissibility means that the diagonal $e_{02}$ is an edge of
the WKB triangulation \cite[Lemma~10.1]{BS}. For $\theta_0 \in \mathcal J(a,b)$ let
$\gamma_{\mathrm{vis}}$ be the class of a trajectory of $\Sigma$ closed at infinity through the
vertices $3, 4$, with the branch of $\sqrt{Q_0}$ on $\Sigma$ for which $\int\sqrt{Q_0} - E \to 0$
at the vertex $0$. Put $Z_{2k}(\gamma_{\mathrm{vis}}) = \oint_{\gamma_{\mathrm{vis}}}s_{2k}\,dx$.

\emph{Near the slice.} Continue $\gamma_\pm$ from $(1,0)$, where
$Z_0(\gamma_\pm) = \beta e^{\pm3i\pi/4}$. In the coordinate $\varsigma = b\,a^{-3/2}$ let
$\mathcal M$ be the largest open set that is star-shaped about $0$ and on which
$4 + 27\varsigma^2 \ne 0$ and $Z_0(\gamma_+)(1,\varsigma)/Z_0(\gamma_-)(1,\varsigma) \notin \RR$,
with $\gamma_\pm$ continued along radii. This is a simply connected part of the two-state
chamber of \S\ref{subsec:A2bps}. It is invariant under $\varsigma \mapsto -\varsigma$, since
$x \mapsto -x$ gives $Z_0(\gamma_\pm)(1,-\varsigma) = \mp i\,Z_0(\gamma_\mp)(1,\varsigma)$. Let
$A_\pm$ be the continuous arguments of $Z_0(\gamma_\pm)(1,\cdot)$ on $\mathcal M$ with
$A_\pm(0) = \pm\tfrac{3\pi}{4}$. Every $(a,b)$ with $a \ne 0$ is
$(re^{i\alpha}, r^{3/2}e^{3i\alpha/2}\varsigma)$, with $(\alpha,\varsigma)$ unique up to
$(\alpha,\varsigma) \mapsto (\alpha + 2\pi,-\varsigma)$.

\begin{Lemma}[The region]\label{lem:det-R}
\begin{enumerate}[label=(\alph*)]
\item The set $\mathcal R \cap \{\varsigma \in \mathcal M\}$ consists of the points having a
representation with $\varsigma \in \mathcal M$ and
$-\tfrac\pi2 < \tfrac54\alpha + A_+(\varsigma) < \tfrac{3\pi}{2}$. For such a representation,
with $\gamma_\pm$ continued along it,
$\mathcal J(a,b) = \{\theta_0 : |\theta_0| < \tfrac\pi2,\ \Im(e^{-i\theta_0}Z_0(\gamma_+)(a,b)) > 0\}$.
The strip has saddle class $\gamma_+$ and height $\tfrac12\Im(e^{-i\theta_0}Z_0(\gamma_+))$,
and $\gamma_{\mathrm{vis}} = \gamma_-$.
\item $\mathcal R \cap \{b = 0\} = \{-\pi < \arg a < \tfrac{3\pi}{5}\}$.
\item $A_+(\varsigma) = \tfrac{3\pi}{4} - \tfrac{B(1/4,1/2)}{2\beta}\Re\varsigma + O(|\varsigma|^2)$,
and $|A_+(\varsigma) - \tfrac{3\pi}{4}| \le \eta(r)$ for $|\varsigma| \le r$, with $\eta(r)$ as in
Lemma~\ref{lem:det-disc}(b). So $\mathcal R$ contains, for each $r$ listed there,
\[
  \{(a,b) : |b| \le r|a|^{3/2},\ -\pi + \tfrac45\eta(r) < \arg a < \tfrac{3\pi}{5} - \tfrac45\eta(r)\},
\]
and a conic neighbourhood $\{|b| < \varepsilon|a|^{3/2}\}$ of every closed
subsector of $-\pi < \arg a < \tfrac{3\pi}{5}$. To first order in $b$ the sector is rotated
by $\tfrac{2B(1/4,1/2)}{5\beta}\Re(b\,a^{-3/2}) \approx 2.19\,\Re(b\,a^{-3/2})$.
\end{enumerate}
\end{Lemma}

\begin{proof}
(b) The rotation $x \mapsto e^{i\alpha/2}x$ maps the phase-$\theta$ structure of $(1,0)$ onto
the phase-$(\theta + \tfrac54\alpha)$ structure of $(e^{i\alpha},0)$ with the same labels, so it
suffices to take $a = 1$. There the walls (saddle phases) are $\tfrac\pi4 + \tfrac\pi2\ZZ$,
alternately of class $\gamma_-$ and $\gamma_+$, and at $\theta = 0$ the triangulation is
$\{e_{02},e_{03}\}$ with classes $\gamma_+,\gamma_-$ (Lemma~\ref{lem:det-strip}). A strip
degenerates when the rotated period of its class becomes real, and the edge then flips
\cite[Prop.~10.4(a)]{BS}. A strip born at a $\gamma$-wall has height $0$ there, so its class
is $\pm\gamma$ (the two classes form a basis \cite[Lemma~3.2]{BS}). Since the walls
alternate, the walk on the pentagon never backtracks:
$\{02,03\} \to \{02,24\} \to \{14,24\} \to \{13,14\} \to \{03,13\} \to \{02,03\}$ at
$\tfrac\pi4, \dots, \tfrac{9\pi}{4}$, and the wall $-\tfrac\pi4$ flips $e_{02}$. So $e_{02}$
is an edge exactly for $\theta \in (-\tfrac\pi4,\tfrac{3\pi}{4}) + \tfrac{5\pi}{2}\ZZ$. For
$\alpha \in (-\pi,\pi]$, a translate of
$(\tfrac54\alpha - \tfrac\pi4,\tfrac54\alpha + \tfrac{3\pi}4)$ meets $(-\tfrac\pi2,\tfrac\pi2)$
only for the translate $0$ and $-\pi < \alpha < \tfrac{3\pi}{5}$.

(a) The labelled triangulation is constant on chambers of the saddle-free locus
\cite[\S10.3, Prop.~4.8]{BS}. On $\mathcal M$ the differentials are generic, and the saddle
classes are $\pm\gamma_\pm$ \cite[Thm.~11.6(a)]{BS}. In $\RR_\alpha \times \mathcal M \times
\RR_\theta$ the walls $\theta = \tfrac54\alpha + A_\pm(\varsigma) - k\pi$ are disjoint graphs
over a connected set, so the triangulation on each region between walls equals its value at
$\varsigma = 0$. By (b), $e_{02}$ is an edge on windows bounded by $\gamma_+$-walls and, shifted
by $\tfrac{5\pi}{2}$, on windows bounded by $\gamma_-$-walls. The representation
$(\alpha + 2\pi,-\varsigma)$ turns the latter into windows of the first kind, because
$A_+(-\varsigma) = A_-(\varsigma) + \tfrac{3\pi}{2}$. In a window of the first kind the strip
degenerates at both $\gamma_+$-walls, so its class is $\gamma_+$, and the zeros beyond it are,
by continuity from $\varsigma = 0$, those of $\gamma_-$ (Step~5). At the $\gamma_-$-wall inside
the window only the other edge flips, so that phase is admissible.

(c) $\partial_bZ_0(\gamma_+) = \tfrac12\oint_{\gamma_+}dx/\sqrt{Q_0}
= \tfrac12e^{i\pi/4}B(\tfrac14,\tfrac12)$ at $(1,0)$, by $x = it$, the mirror image of the substitution of Step~5. The window
follows from (a) and Lemma~\ref{lem:det-disc}: $|\varsigma| \le r$ puts $\varsigma$ in
$\mathcal M$, and $|A_+ - \tfrac{3\pi}{4}| \le \eta(r)$ with the bound on $\arg a$ gives
$-\tfrac\pi2 < \tfrac54\alpha + A_+ < \tfrac{3\pi}{2}$. The conic neighbourhoods follow from
continuity.
\end{proof}

\begin{Lemma}[The disc in $\mathcal M$; computer-assisted]\label{lem:det-disc}
Let $\rho_{\mathcal M} = 0.3522$.
\begin{enumerate}[label=(\alph*)]
\item For $|\varsigma| \le \rho_{\mathcal M}$, $Z_0(\gamma_\pm)(1,\varsigma) \ne 0$ and
$\pi < A_+(\varsigma) - A_-(\varsigma) < 2\pi$. So the disc $|\varsigma| < \rho_{\mathcal M}$
lies in $\mathcal M$, and so does the closed disc, the conditions being open. It is nearly the
largest disc about $0$: the continuous argument of $Z_0(\gamma_+)(1,\cdot)$ along
$[0,\varsigma_*]$ equals $\tfrac\pi2$ at some $\varsigma_* \in (0.3522, 0.3523)$, so that
$Z_0(\gamma_+)/Z_0(\gamma_-) = -1$ there and $\varsigma_* \notin \mathcal M$.
\item $|A_+(\varsigma) - \tfrac{3\pi}{4}| \le \eta(r)$ for $|\varsigma| \le r$, with
$\eta(0.05) = 0.1371$, $\eta(0.1) = 0.2757$, $\eta(0.2) = 0.5668$, $\eta(0.3) = 0.9134$ and
$\eta(0.3522) = 1.1694$.
\end{enumerate}
\end{Lemma}

\begin{proof}
\emph{The series.} At $a = 1$ write $Z_0(\gamma_+)(1,\varsigma) = \sum_{n\ge0}z_n\varsigma^n$ for
$|\varsigma| < r_c = 2/\sqrt{27}$, with $z_n = \binom{1/2}{n}\oint_{\gamma_+}(x^3 + x)^{1/2-n}dx$, the
cycle at $\varsigma = 0$ encircling $0$ and $i$. With $x = iu$, $x^3 + x = iu(1 - u^2)$, and the
loop integral is twice the integral over $[0, i]$, for $n \ge 2$ in the sense of the finite
part, that is, of the analytic continuation of the Beta function in its arguments:
\[
  z_n = \tbinom{1/2}{n}e^{i\pi(3/2 - n)/2}\,B\bigl(\tfrac34 - \tfrac n2, \tfrac32 - n\bigr),
\]
the branch being fixed by $z_0 = \beta e^{3\pi i/4} = Z_0(\gamma_+)(1,0)$. Complex conjugation
maps the cycle around $0, i$ to the cycle around $0, -i$, so
$Z_0(\gamma_-)(1,\varsigma) = \overline{Z_0(\gamma_+)(1,\bar\varsigma)} = \sum_n\bar z_n\varsigma^n$.
Shifting $n$ by $2$ changes each Gamma factor of $z_n$ by a rational function, which gives
\begin{equation}\label{eq:det-zn-rec}
  z_{n+2} = -\frac{27}{4}\,\frac{(n - \frac56)(n - \frac16)}{(n + 1)(n + 2)}\,z_n .
\end{equation}
So $w_n = z_nr_c^n$ satisfies $|w_{n+2}| = q_n|w_n|$ with
$0 \le q_n \le (n/(n + 2))^2$ for $n \ge 1$, and hence $|w_n| \le M_N/n^2$ for $n \ge N$,
$M_N = \max(N^2|w_N|, (N + 1)^2|w_{N+1}|)$. With $N = 700$, this bounds every tail by a
geometric series in $|\varsigma|/r_c$. For a disc $\{|\varsigma - c| \le r\}$ with
$|c| + r < r_c$ each series $F$ is enclosed by $F_N(c) + F_N'(c)(\varsigma - c)$, a second-order
remainder bounded by $\tfrac{r^2}{2}\sum_{n<N}n(n - 1)|f_n|(|c| + r)^{n-2}$, and the tail; the
quotients and products of the two periods are formed in ball arithmetic \cite{Arb}.

\emph{The checks.} On the circle $|\varsigma| = \rho_{\mathcal M}$, covered by $2714$ discs
(adaptive bisection in $\arg\varsigma$), the enclosures give: (C1) $Z_0(\gamma_+)/z_0$ avoids
$(-\infty, 0]$; (C2) $\Im\bigl(Z_0(\gamma_+)\overline{Z_0(\gamma_-)}\bigr) < 0$.

\emph{(a).} By (C1) the curve $Z_0(\gamma_+)(1,\rho_{\mathcal M}e^{i\phi})$ does not wind around
$0$, so by the argument principle $Z_0(\gamma_+)(1,\cdot)$ has no zero on the closed disc, and
neither has $Z_0(\gamma_-)(1,\varsigma) = \overline{Z_0(\gamma_+)(1,\bar\varsigma)}$. So
$h = \Im\log(Z_0(\gamma_+)/Z_0(\gamma_-)) - \tfrac{3\pi}{2}$, the branch with $h(0) = 0$, is
harmonic on a neighbourhood of the disc. By (C2), $h(\varsigma) \in (-\tfrac\pi2,\tfrac\pi2) + 2\pi k$
on the circle, with one $k$ by connectedness; the mean value $h(0) = 0$ gives $k = 0$, and the
maximum principle gives $|h| < \tfrac\pi2$ on the disc. Then $Z_0(\gamma_+)/Z_0(\gamma_-) \notin \RR$
there, and $4 + 27\varsigma^2 \ne 0$ as $\rho_{\mathcal M} < r_c$; the open disc is star-shaped,
so it lies in $\mathcal M$, and $h = A_+ - A_- - \tfrac{3\pi}{2}$ on it. For $\varsigma$ real,
$Z_0(\gamma_-) = \overline{Z_0(\gamma_+)}$, and the enclosures give
$\Re Z_0(\gamma_+)(1,0.3522) < 0 < \Re Z_0(\gamma_+)(1,0.3523)$ with $\Im Z_0(\gamma_+) > 0$ on
$[0.3522, 0.3523]$; at a zero $\varsigma_*$ of the real part,
$Z_0(\gamma_+)/Z_0(\gamma_-) = -1$.

\emph{(b).} $A_+ - \tfrac{3\pi}{4}$, a continuous argument of $Z_0(\gamma_+)/z_0$, is harmonic
on the disc, so its modulus on $|\varsigma| \le r$ is bounded by its maximum on the circle
$|\varsigma| = r$. By (C1) on that circle and the mean value $A_+(0) - \tfrac{3\pi}{4} = 0$, as
in (a), this branch is the principal argument of $Z_0(\gamma_+)/z_0$ there, which the same
enclosures, on a finer subdivision of each circle $|\varsigma| = r$, bound by the printed
$\eta(r)$, rounded up.

The computation for (a) on the circle $|\varsigma| = \rho_{\mathcal M}$ takes $13$~s on one core,
and that for each $\eta(r)$ about $25$~s; the code and the certificates are in the ancillary files.
\end{proof}

At $\varsigma = 0.2$, which lies in $\mathcal M$ by Lemma~\ref{lem:det-disc}, numerically
$A_+(0.2) = 0.588994531\ldots\pi$, so by Lemma~\ref{lem:det-R}(a) $\mathcal R$ contains
$-0.8711\pi < \arg a < 0.7288\pi$, beyond the slice wall $\arg a = \tfrac{3\pi}{5}$; the code is
in the ancillary files.

\begin{Theorem}[WKB asymptotics off the slice]\label{thm:det-lg-b}
Let $(a,b) \in \mathcal R$, $\theta_0 \in \mathcal J(a,b)$, and $|\arg\hb - \theta_0| < \tfrac\pi2$.
\begin{enumerate}[label=(\roman*)]
\item There is $V = V(a,b,\theta_0)$ with
$D(a,b;\hb) = 2e^{i\pi/10}e^{Z_0(\gamma_{\mathrm{vis}})/\hb}(1 + \varrho)$ and
$|\varrho| \le 2(e^{V|\hb|} - 1)$.
\item For every $N$, with the branch of (i),
$\log D(a,b;\hb) = \sum_{k<N}\hb^{2k-1}Z_{2k}(\gamma_{\mathrm{vis}})(a,b) + \kappa_0
+ O(|\hb|^{2N-1})$ as $\hb \to 0$.
\item The periods $Z_{2k}(\gamma_{\mathrm{vis}})$ do not depend on $\theta_0 \in \mathcal J(a,b)$.
\item The constants are locally bounded in $(a,b,\theta_0)$ on
$|\arg\hb - \theta_0| \le \tfrac\pi2 - \delta$. Hence, for every closed subsector $S'$ of
$-\pi < \arg a < \tfrac{3\pi}{5}$ there is $\varepsilon > 0$ such that, for $\arg a \in S'$
and $|b| \le \varepsilon|a|^{3/2}$, in particular for every fixed $b$,
\[
  \log D(a,b;1) = \sum_{k<N}Z_{2k}(\gamma_-)(a,b) + \kappa_0 + O(|a|^{5/4-5N/2}),
\]
with $Z_{2k}(\gamma_-)(a,b) = a^{5/4-5k/2}g_k(b\,a^{-3/2})$ and $g_k$ holomorphic on
$\mathcal M$, for the branch that makes the remainder small.
\end{enumerate}
\end{Theorem}

For $b = 0$, (iv) gives the single-cycle form on the whole sector
$-\pi < \arg a < \tfrac{3\pi}{5}$ without Lemma~\ref{lem:det-reflection} or the $T$-system
(cf.\ Remark~\ref{rem:det-twoterm-scope}). For fixed $b \ne 0$ the exponents of $a$ are
$\tfrac54 - \tfrac{5k+3j}{2}$. The leading $b$-term,
$\tfrac12e^{-i\pi/4}B(\tfrac14,\tfrac12)\,b\,a^{-1/4}$, exceeds $Z_2(\gamma_-) = O(|a|^{-5/4})$.

\begin{proof}
Put $f = e^{-2i\theta_0}Q_0$ and $u = e^{i\theta_0}/\hb$, so that $\hb^{-2}Q_0 = u^2f$ and
$\Re u > 0$. By \eqref{eq:ob-D}, $D = W_x[y_0,y_2]$ with
$y_0 \sim \hb^{1/2}x^{-3/4}e^{-E/\hb}$ at the vertex $0$, since the vertex directions lie
within $\tfrac\pi5$ of the centres of Sibuya's sectors rotated by $\tfrac25\arg\hb$. Steps~1--9
then go through with the following changes.
\begin{itemize}
\item Step~1 is void.
\item Step~2: $\psi = e^{2i\theta_0}(4Q_0Q_0'' - 5Q_0'^2)/16Q_0^3 = O(|\zeta|^{-2})$ at both
ends, with $b$ at relative order $x^{-3}$.
\item Steps~3 and~8 are unchanged.
\item Step~4: the loop through the vertex $1$ encloses one zero (Definition~\ref{def:det-R}),
so the factor is again $i$, and $\sqrt{Q_0} = -E' + O(x^{-3/2})$ at the vertex $2$.
\item Step~5: the loop through the vertices $3, 4$ encloses two zeros and defines
$\gamma_{\mathrm{vis}}$; the $b$-term contributes $O(R^{-1/2})$ on the arc.
\item Step~6: $E$ does not contain $b$, so the ratio $e^{3i\pi/5}/i = e^{i\pi/10}$ is
universal.
\item Step~7: $W_x[Y_0,Y_2] = e^{-i\theta_0}\,2u(1+\varrho) = 2\hb^{-1}(1+\varrho)$.
\item Lemma~\ref{lem:det-lg-coeff} holds with $f$, since $s_{2k}\,dx$ is residue-free
whenever $\Delta \ne 0$ and $s_k[\lambda^2Q] = \lambda^{1-k}s_k[Q]$.
\end{itemize}
For (iii), two admissible phases give half-planes containing $\arg\hb = 0$, and asymptotic
expansions are unique.

For (iv), fix $(a_*,b_*,\theta_0)$ and run Steps~3--9 for nearby $(a,b)$ along the fixed
mid-trajectory $\Gamma_*$ of the strip of $(a_*,b_*)$. On $\Gamma_*$,
$Q_0/Q_{0*} = 1 + O(|a - a_*| + |b - b_*|)$ uniformly. So $d\zeta/ds$ stays within $\delta/2$
of $\RR_{>0}$, and $\Gamma_*$ is progressive for $|\arg u| \le \tfrac\pi2 - \delta$ in the sense
of \cite[Thm.~1.1, Rem.~1]{Dun}; $\zeta$ is also injective on a tube around it. The integrands
of $V$ and of the bounds of Step~8 are $O((1 + |x|)^{-5(m+1)/2})$ uniformly, and the loops of
Steps~4--5 enclose the same zeros. Finally write
$D(a,b;1) = D(a/|a|, b/|a|^{3/2}; |a|^{-5/4})$, cover the compact set of rescaled parameters
by finitely many such neighbourhoods inside the region of Lemma~\ref{lem:det-R}(a), and
apply (ii).
\end{proof}

The restriction $|\theta_0| < \tfrac\pi2$ of Definition~\ref{def:det-R} keeps $\hb$ on the
principal sheet. It is a normalisation, and it is removed by homogeneity. For $\phi \in \RR$ put
\[
  \mathsf r_\phi(a,b) = \bigl(e^{-4i\phi/5}a,\ e^{-6i\phi/5}b\bigr),
\]
so that $\mathsf r_\phi\mathsf r_{\phi'} = \mathsf r_{\phi+\phi'}$, $\mathsf r_{5\pi} = \mathrm{id}$ and
$\Delta(\mathsf r_\phi(a,b)) = e^{-12i\phi/5}\Delta(a,b)$. For $h > 0$ and $\phi \in \RR$ put
\[
  D(a,b;he^{i\phi}) = D\bigl(\mathsf r_\phi(a,b);h\bigr),
\]
a holomorphic function of $\hb = he^{i\phi}$ on the universal cover of $\CC^\times$, with
$\arg\hb = \phi$ there. By \eqref{eq:ob-D} it is the function defined there for $|\arg\hb| < \pi$,
and it has period $5\pi$ in $\arg\hb$. A phase $\theta_0 \in \RR$ is \emph{admissible} for $(a,b)$ if
$e^{-2i\theta_0}Q_0\,dx^2$ satisfies the condition of Definition~\ref{def:det-R}, the vertex $k$
being the direction $\tfrac{2\theta_0 + 2\pi k}{5}$. Let $\mathcal J^\sharp(a,b) \subset \RR$ be the
set of admissible phases, so that
$\mathcal J(a,b) = \mathcal J^\sharp(a,b) \cap (-\tfrac\pi2,\tfrac\pi2)$. For
$\theta_0 \in \mathcal J^\sharp(a,b)$ let $h(\theta_0)$ be the height of the strip and
$\gamma_{\mathrm{vis}}(\theta_0)$ the class defined as after Definition~\ref{def:det-R}, with $E$
continued to the vertex $0$ by $\arg x \to \tfrac{2\theta_0}{5}$, and write
$Z_{2k}(\theta_0) = \oint_{\gamma_{\mathrm{vis}}(\theta_0)}s_{2k}\,dx$.

\begin{Lemma}[Rotation of the phase]\label{lem:det-phase}
Let $\Delta(a,b) \ne 0$.
\begin{enumerate}[label=(\alph*)]
\item For $\phi \in \RR$, $\mathcal J^\sharp(\mathsf r_\phi(a,b)) = \mathcal J^\sharp(a,b) - \phi$. For
$\theta_0 \in \mathcal J^\sharp(a,b)$ the strip of $\mathsf r_\phi(a,b)$ at the phase $\theta_0 - \phi$
has the height $h(\theta_0)$, and its periods are $e^{i\phi(2k-1)}Z_{2k}(\theta_0)$. In particular
$\mathcal J^\sharp(a,b) + 5\pi = \mathcal J^\sharp(a,b)$, with
$Z_{2k}(\theta_0 + 5\pi) = -Z_{2k}(\theta_0)$.
\item $\mathcal J^\sharp(a,b)$ is open, and $\gamma_{\mathrm{vis}}(\theta)$, hence every
$Z_{2k}(\theta)$, is constant on each of its components.
\item Theorem~\ref{thm:det-lg-b}(i), (ii) hold for every $\theta_0 \in \mathcal J^\sharp(a,b)$ and
every $\hb$ of the cover with $|\arg\hb - \theta_0| < \tfrac\pi2$, with
$Z_{2k}(\gamma_{\mathrm{vis}}) = Z_{2k}(\theta_0)$; the bounds are uniform on this open half-plane.
\item $\mathcal J^\sharp(a,b) \ne \emptyset$. More precisely, if $\theta$ is a saddle-free phase and
$e_{j,j+2}$ is one of the two diagonals of the WKB triangulation of
$e^{-2i\theta}Q_0\,dx^2$, then $\theta + j\pi \in \mathcal J^\sharp(a,b)$.
\item Let $(a,b) = (re^{i\alpha}, r^{3/2}e^{3i\alpha/2}\varsigma)$ with $\varsigma \in \mathcal M$,
$A = \tfrac54\alpha + A_+(\varsigma)$ and $B = \tfrac54\alpha + A_-(\varsigma)$. Then
\[
  \mathcal J^\sharp(a,b) = \bigcup_{n \in \ZZ}\Bigl((A - \pi, A) \cup (B - 2\pi, B - \pi)\Bigr) + 5\pi n ,
\]
the intervals are the components, and for $\theta \in (A - \pi, A)$, with $\gamma_\pm$ continued
along this representation, $Z_{2k}(\theta) = Z_{2k}(\gamma_-)(a,b)$ and
$h(\theta) = \tfrac12\Im\bigl(e^{-i\theta}Z_0(\gamma_+)(a,b)\bigr)
= \tfrac12|Z_0(\gamma_+)|\sin(A - \theta)$.
\end{enumerate}
\end{Lemma}

\begin{proof}
(a) Put $x = e^{2i\phi/5}x'$ and $(a',b') = \mathsf r_\phi(a,b)$. Then
$Q_0(x;a,b) = e^{6i\phi/5}Q_0(x';a',b')$ and $dx^2 = e^{4i\phi/5}dx'^2$, so
$e^{-2i\theta_0}Q_0(x;a,b)\,dx^2 = e^{-2i(\theta_0 - \phi)}Q_0(x';a',b')\,dx'^2$, and the direction
$\tfrac{2\theta_0 + 2\pi k}{5}$ of $x$ is the direction $\tfrac{2(\theta_0 - \phi) + 2\pi k}{5}$ of
$x'$. So the map carries trajectories, strips, their heights and the vertices, with their labels,
to the corresponding objects. With $\arg x = \arg x' + \tfrac{2\phi}{5}$,
$E(x;a) = e^{i\phi}E(x';a')$, so the branch of $\sqrt{Q_0(x;a,b)}\,dx$ normalised at the vertex $0$
is $e^{i\phi}$ times that of $\sqrt{Q_0(x';a',b')}\,dx'$; this is the case $k = 0$. As the Riccati
equation of \S\ref{subsec:det-qp} is invariant under affine changes of $x$ and
$s_k[\lambda^2Q] = \lambda^{1-k}s_k[Q]$, the forms $s_{2k}\,dx$ of $(a,b)$ are
$e^{i\phi(1-2k)}$ times those of $(a',b')$, with $\lambda = e^{i\phi}$ fixed by the case $k = 0$.
The last statement is $\phi = 5\pi$.

(c) Put $(a',b') = \mathsf r_{\theta_0}(a,b)$ and $\hb' = e^{-i\theta_0}\hb$, so that
$|\arg\hb'| < \tfrac\pi2$ and $D(a,b;\hb) = D(a',b';\hb')$. By (a), $0 \in \mathcal J(a',b')$, and
the periods of $(a',b')$ at the phase $0$ are $e^{i\theta_0(2k-1)}Z_{2k}(\theta_0)$, so that
$\hb'^{2k-1}$ times them is $\hb^{2k-1}Z_{2k}(\theta_0)$. Theorem~\ref{thm:det-lg-b} at $(a',b')$
with the phase $0$ is the claim. The bounds are uniform on the open half-plane because, as on the
slice, those of Steps~3 and~8 depend on $|u|$ only.

(b) By (a) we may take $\theta_0 = 0$. Let $\Sigma$ be the strip and $\Phi$ the primitive of
$\sqrt{Q_0}$ that maps it onto $\{0 < \Im\zeta < h\}$, with $\Re\Phi \to +\infty$ at the vertex
$0$. Near $x = \infty$ there is a coordinate $\tau$ with
$Q_0\,dx^2 = (d\tau^{-5/2})^2$ \cite[\S3.3]{BS}. On the sector $N_0$ of opening $\tfrac{4\pi}{5}$ in
$\tau$ about the vertex $0$, $|\tau| < \tau_0$, the function $\varpi = \tau^{-5/2}$, with the
branch that tends to $+\infty$ along the vertex, is univalent, with image
$\{|\varpi| > T\} \setminus (-\infty,-T]$. The trajectories of $\Sigma$ tend to the vertex $0$, so
they end in $N_0$, where $\Phi$ and $\varpi$ are primitives of the same branch of $\sqrt{Q_0}$:
$\Phi = \varpi + c_0$ there. By the identity theorem $\Phi^{-1}(\zeta) = \varpi^{-1}(\zeta - c_0)$
on $\{0 < \Im\zeta < h,\ \Re\zeta > T'\}$ for $T'$ large. Let $c \in [\tfrac h4,\tfrac{3h}{4}]$ and
$|\varepsilon| < \varepsilon_0$, and consider the half-line $\zeta(t) = ic + te^{i\varepsilon}$,
$t \ge 0$. It stays in the strip for $t|\sin\varepsilon| \le \tfrac h4$, and if $\varepsilon_0$
is small it has $\Re\zeta > T'$ before it leaves; from there on it lies in
$c_0 + \{|\varpi| > T\} \setminus (-\infty,-T]$. So $\Phi^{-1}(\zeta(t))$, continued by
$\varpi^{-1}(\zeta(t) - c_0)$, is a curve along which $e^{-i\varepsilon}\sqrt{Q_0}\,dx$ is real,
that is, a trajectory of the phase $\varepsilon$, and it tends to infinity with
$\arg\varpi \to \varepsilon$, that is, to the vertex $0$ of the phase $\varepsilon$. The same holds
at the vertex $2$. This gives trajectories $\ell_{\varepsilon,c}$ of the phase $\varepsilon$ from
the vertex $2$ to the vertex $0$, homotopic to the trajectory $\Im\Phi = c$ of $\Sigma$ in the
complement of the zeros, the ends moving in the zero-free neighbourhood of infinity. So the side
of $\ell_{\varepsilon,c}$ that contains the vertex $1$ contains exactly one zero, and the closed
path through the vertices $3, 4$, with its branch, has the class $\gamma_{\mathrm{vis}}(0)$.

The $\ell_{\varepsilon,c}$ are generic trajectories, so they lie in one domain $\Sigma_\varepsilon$
of the decomposition of \cite[\S3.4]{BS} for the phase $\varepsilon$, a horizontal strip or a
half-plane. By the local form at infinity used above, the asymptotic directions of the
trajectories of such a domain are locally constant, so all trajectories of $\Sigma_\varepsilon$ run
from the vertex $2$ to the vertex $0$ and are homotopic to $\ell_{\varepsilon,c}$ in the
complement of the zeros. It is not a half-plane: in a half-plane $\{\Im z > 0\}$ the trajectory
$\Im z = c'$ has flat distance at least $c'$ from the boundary, which contains a zero, hence from
every zero, so for $c'$ large it lies in a zero-free neighbourhood of infinity; and a curve there
from the vertex $2$ to the vertex $0$ has no zero or all three on the side of the vertex $1$. So
$\Sigma_\varepsilon$ is a horizontal strip joining the vertices $0$ and $2$, and $\varepsilon$ is
admissible, with $\gamma_{\mathrm{vis}}(\varepsilon) = \gamma_{\mathrm{vis}}(0)$.

(d) By \cite[Lemma~10.1]{BS}, as after Definition~\ref{def:det-R} (the argument uses neither
$|\theta| < \tfrac\pi2$ nor the labels of the vertices), the differential $e^{-2i\theta}Q_0\,dx^2$ has a strip joining the
vertices $j$ and $j+2$ with exactly one zero on the side of the vertex $j+1$. The vertex $k$ of
the phase $\theta + j\pi$ is the vertex $k + j$ of the phase $\theta$, and the two differentials
coincide; so the strip joins the vertices $0$ and $2$ of the phase $\theta + j\pi$. Saddle-free
phases exist, the saddle phases being countable.

(e) By (a), $\theta \in \mathcal J^\sharp(a,b)$ if and only if
$0 \in \mathcal J(\mathsf r_\theta(a,b))$. The point $\mathsf r_\theta(a,b)$ has the
representations $(\alpha - \tfrac45\theta + 2\pi m, (-1)^m\varsigma)$, $m \in \ZZ$, for which
$\tfrac54\alpha_m + A_+(\varsigma_m) = X_m - \theta$ with $X_{2n} = A + 5\pi n$ and
$X_{2n-1} = B - \pi + 5\pi n$, by $A_+(-\varsigma) = A_-(\varsigma) + \tfrac{3\pi}{2}$ (proof of
Lemma~\ref{lem:det-R}(a)). By
Lemma~\ref{lem:det-R}(a), $0 \in \mathcal J(\mathsf r_\theta(a,b))$ if and only if, for some $m$,
$-\tfrac\pi2 < X_m - \theta < \tfrac{3\pi}{2}$ and $\Im Z_0(\gamma_+) > 0$ for that representation,
that is, $0 < X_m - \theta < \pi$. On $\mathcal M$, $A_+ - A_- \notin \pi\ZZ$, as
$Z_0(\gamma_+)/Z_0(\gamma_-) \notin \RR$, and $A_+(0) - A_-(0) = \tfrac{3\pi}{2}$; as $\mathcal M$
is connected, $\pi < A - B < 2\pi$, and the closures of these intervals are disjoint. For $m = 0$ the class and the height are those of Lemma~\ref{lem:det-R}(a) at
$\mathsf r_\theta(a,b)$, carried back by (a).
\end{proof}

By (d), every $(a,b)$ with $\Delta \ne 0$ has admissible phases. The region $\mathcal R$ consists
of the points that have one in $(-\tfrac\pi2,\tfrac\pi2)$, and plays no further role in the
following statement. For a phase $\theta$ and $w > 0$ write
$e^{i\theta}U(w) = \{s : \operatorname{dist}(s, e^{i\theta}[0,\infty)) < w\}$.

\begin{Proposition}[Borel summability off the slice]\label{prop:det-borel-b}
Let $\Delta(a,b) \ne 0$ and $\theta_0 \in \mathcal J^\sharp(a,b)$, let $I$ be the component of
$\mathcal J^\sharp(a,b)$ that contains $\theta_0$, let $Z_{2k} = Z_{2k}(\theta)$ for $\theta \in I$
\textup{(}Lemma~\ref{lem:det-phase}(b)\textup{)}, and let
\[
  \widehat B_{a,b}(s) = \sum_{k\ge1}\frac{Z_{2k}}{(2k-2)!}\,s^{2k-2}
\]
be the Borel transform of $\sum_{k\ge1}\hb^{2k-1}Z_{2k}$ (on the slice, for
$-\tfrac\pi4 < \theta_0 - \tfrac54\arg a < \tfrac{3\pi}{4}$,
$\widehat B_{a,0}(s) = a^{-5/4}\widehat B(a^{-5/4}s)$ with $\widehat B$ of
\eqref{eq:lg-borel-transform}).
\begin{enumerate}[label=(\roman*)]
\item \emph{A strip.} The series has a positive radius of convergence, and $\widehat B_{a,b}$
continues analytically to $e^{i\theta_0}U(h(\theta_0))$. For every $w \in (0,h(\theta_0))$ there
are $M_w, \tau_w > 0$ with
$|\widehat B_{a,b}(s)| \le M_we^{\tau_w\Re(e^{-i\theta_0}s)}$ on $e^{i\theta_0}U(w)$.
\item \emph{The Borel sum.} For $w \in (0,h(\theta_0))$, $|\arg\hb - \theta_0| < \tfrac\pi2$ and
$\Re(e^{i\theta_0}/\hb) > \tau_w$, $D(a,b;\hb) \ne 0$ and
\begin{equation}\label{eq:ob-borel}
  \log D(a,b;\hb) - \frac{Z_0}{\hb} - \kappa_0
  = \int_0^{\infty e^{i\theta_0}}e^{-s/\hb}\,\widehat B_{a,b}(s)\,ds ,
\end{equation}
with the branch of Theorem~\ref{thm:det-lg-b}(ii).
\item \emph{The sector.} $\widehat B_{a,b}$ is even, and analytic on $\Omega_I \cup (-\Omega_I)$,
where $\Omega_I = \bigcup_{\theta \in I}e^{i\theta}U(h(\theta))$ contains the open sector
$\{\arg s \in I\}$. Let $\theta_1 < \theta_2$ in $I$ with $\theta_2 - \theta_1 < \pi$, and let
$R > 0$ be such that $D(a,b;\hb) \ne 0$ for
$\theta_1 - \tfrac\pi2 \le \arg\hb \le \theta_2 + \tfrac\pi2$ and $0 < |\hb| \le 1/R$. Then there
is $M$ with
\[
  |\widehat B_{a,b}(s)| \le Me^{R|s|} \qquad (\theta_1 \le \arg s \le \theta_2),
\]
and \eqref{eq:ob-borel} holds with every $\theta \in [\theta_1,\theta_2]$ in place of $\theta_0$,
for $|\arg\hb - \theta| < \tfrac\pi2$ and $\Re(e^{i\theta}/\hb) > R$. Such $R$ exist: if
$\theta_1' < \theta_1$ and $\theta_2' > \theta_2$ lie in $I$ and $\theta_2' - \theta_1' < \pi$, one
may take any $R > \max(V(\theta_1'),V(\theta_2'))/\log\tfrac32$, where $V(\theta)$ is the constant
of Theorem~\ref{thm:det-lg-b}(i) for the phase $\theta$.
\item \emph{Uniform strips.} For every compact $K \subset I$ and every
$w < \inf_K h$ there are $M, \tau$ with $|\widehat B_{a,b}(s)| \le Me^{\tau|s|}$ on
$\bigcup_{\theta \in K}e^{i\theta}U(w)$.
\end{enumerate}
\end{Proposition}

So the series $\sum_{k\ge1}\hb^{2k-1}Z_{2k}$ is Borel summable, in the sectorial sense, in every
direction of $I$, and its Borel sum is $\log D - Z_0/\hb - \kappa_0$ exactly. Cauchy's estimate
gives $|Z_{2k}| \le M_we^{\tau_ww}\,(2k-2)!\,w^{2-2k}$ for every $w < \sup_Ih$. By
Lemma~\ref{lem:det-phase}(d), for every saddle-free direction $\theta$ this applies to the direction
$\theta + j\pi$ for two values of $j$ modulo $5$; as the transforms are even, every saddle-free
direction is a direction of analyticity, with exponential bounds, of the Borel transforms of the
series that belong to the two diagonals.

\begin{proof}
\emph{Reduction to $\theta_0 = 0$.} Put $(a',b') = \mathsf r_{\theta_0}(a,b)$ and
$\hb' = e^{-i\theta_0}\hb$. By Lemma~\ref{lem:det-phase}(a),(c), $0 \in \mathcal J(a',b')$,
$D(a,b;\hb) = D(a',b';\hb')$, the height is the same, the component of $0$ is $I - \theta_0$, and
$\widehat B_{a',b'}(t) = e^{i\theta_0}\widehat B_{a,b}(e^{i\theta_0}t)$. With $s = e^{i\theta_0}t$,
$e^{-s/\hb} = e^{-t/\hb'}$, so (i)--(iv) for $(a,b)$ and $\theta_0$ are (i)--(iv) for $(a',b')$ and
the phase $0$. So let $\theta_0 = 0 \in \mathcal J(a,b)$, $h = h(0)$ and $u = 1/\hb$, with
$\Re u > 0$.

\emph{Proof of \textup{(i)} and \textup{(ii)}.} Steps~B1--B7 of the proof of
Proposition~\ref{prop:det-borel} go through with the following changes.
\begin{itemize}
\item Step~B1: \eqref{eq:lg-liouville} is replaced by $\mathcal W'' = (u^2 + \psi)\mathcal W$ with
$\psi = (4Q_0Q_0'' - 5Q_0'^2)/16Q_0^3$ of Step~2 of the proof of Theorem~\ref{thm:det-lg-b},
which is \cite[(1.3)]{Nem} with $\phi \equiv 0$ on $G = \Phi(\Sigma)$; after a translation of
$\zeta$, $G = \{0 < \Im\zeta < h\}$. As $Q_0$ has no zero in $\Sigma$, $\psi$ is analytic on $G$.
The function $\Im\Phi$ extends continuously to $\partial\Sigma$, with the values $0$ and $h$, so
for every $R_0$ the part of $\Phi^{-1}(\bar\Delta)$ in $|x| \le R_0$ is a compact subset of
$\Sigma$. Hence $|x| \to \infty$ uniformly as $|\Re\zeta| \to \infty$ in $\bar\Delta$, and
$\psi = O(|x|^{-5}) = O(|\zeta|^{-2})$ there, as $\zeta = \pm\tfrac25x^{5/2}(1 + o(1))$ at the two
ends. With the boundedness of $\psi$ on $\bar\Delta \cap \{|\Re\zeta| \le R\}$ this is
\cite[Condition~1.1]{Nem} on $\Delta$ with $\rho = 1$. The rest of Step~B1 does not use the form
of $\psi$.
\item Step~B2: the solutions $\mathcal W_0$, $\mathcal W_2$ and the bounds \eqref{eq:lg-bounds} are
those of Step~3, which is unchanged in the proof of Theorem~\ref{thm:det-lg-b}.
\item Steps~B3--B5 are unchanged: in Step~7,
$W_x[Y_0,Y_2] = 2u(1 + \varrho)$ with the same expression for $\varrho$.
\item Step~B6: \eqref{eq:lg-main} is replaced by Theorem~\ref{thm:det-lg-b}(i),
$D(a,b;\hb) = 2e^{i\pi/10}e^{Z_0u}(1 + \varrho)$, and $H_w$ by the half-plane $\Re u > \tau_w$.
There $|\varrho| < 1$, so $D \ne 0$, and $\mathcal LB_w = \operatorname{Log}(1 + \varrho)$ is the
branch of Theorem~\ref{thm:det-lg-b}(ii).
\item Step~B7: Theorem~\ref{thm:det-lg-b}(ii), for $\hb \to 0$ with $\hb > 0$, replaces
Theorem~\ref{thm:det-lg}(ii); it gives $b_{2k-2} = Z_{2k}$ and $b_n = 0$ for odd $n$.
\end{itemize}
Step~B8 is not needed, as $u = 1/\hb$. This gives (i) and (ii), with $\widehat B_{a,b} = B_w$ on
$U(2d_1) \supset U(w)$.

\emph{Proof of \textup{(iii)}.} The series is even. For $\theta, \theta' \in I$ the continuations
of (i) are defined on the convex sets $e^{i\theta}U(h(\theta))$ and $e^{i\theta'}U(h(\theta'))$,
which both contain a disc about $0$ on which both are the sum of the series
(Lemma~\ref{lem:det-phase}(b)); so they agree on the intersection, and together they define
$\widehat B_{a,b}$ on $\Omega_I$. As a union of convex sets containing $0$, $\Omega_I$ is
star-shaped about $0$; so is $\Omega_I \cap (-\Omega_I)$, which is therefore connected, and
$\widehat B_{a,b}(s) = \widehat B_{a,b}(-s)$ there by the identity theorem. So
$\widehat B_{a,b}(s) := \widehat B_{a,b}(-s)$ on $-\Omega_I$ extends it to an even function on
$\Omega_I \cup (-\Omega_I)$.

Let $\theta_1, \theta_2, R$ be as stated. On the closed sector
$\theta_1 - \tfrac\pi2 \le \arg\hb \le \theta_2 + \tfrac\pi2$ the zeros of $D(a,b;\cdot)$ do not
accumulate at $\hb = 0$, by Lemma~\ref{lem:det-phase}(c) at two phases $\theta_1' < \theta_1$,
$\theta_2' > \theta_2$ of $I$ with $\theta_2' - \theta_1' < \pi$, whose open half-planes cover
$\theta_1' - \tfrac\pi2 < \arg\hb < \theta_2' + \tfrac\pi2$. So there is $\epsilon > 0$ with
$\theta_2 - \theta_1 + 2\epsilon < \pi$ and
$\epsilon < \min(\theta_1 - \theta_1', \theta_2' - \theta_2)$ such that $D \ne 0$ for
$\theta_1 - \epsilon - \tfrac\pi2 \le \arg\hb \le \theta_2 + \epsilon + \tfrac\pi2$,
$0 < |\hb| \le 1/R$. Put $v = 1/\hb$,
$\alpha_1 = -\theta_2 - \epsilon - \tfrac\pi2$, $\alpha_2 = -\theta_1 + \epsilon + \tfrac\pi2$, so
that $\pi < \alpha_2 - \alpha_1 < 2\pi$, and
$\mathcal V = \{|v| \ge R,\ \alpha_1 \le \arg v \le \alpha_2\}$. On a simply connected
neighbourhood of $\mathcal V$ let $g(v)$ be the branch of
$\log D(a,b;1/v) - Z_0v - \kappa_0$ that tends to $0$ as $|v| \to \infty$; by
Lemma~\ref{lem:det-phase}(c) it is $\operatorname{Log}(1 + \varrho)$ for $|v|$ large, the same
function for both phases since $Z_0$ is the same. By Theorem~\ref{thm:det-lg-b}(ii) with $N = 2$
at the two phases, $|g(v) - Z_2/v| \le C|v|^{-3}$ on $\mathcal V$ for $|v|$ large, hence
$|g(v) - Z_2/v| \le C'|v|^{-2}$ on $\mathcal V$. Here only the closed subsectors
$|\arg\hb - \theta_j'| \le \tfrac\pi2 - \delta$, $j = 1, 2$, are used, which cover
$\theta_1 - \epsilon - \tfrac\pi2 \le \arg\hb \le \theta_2 + \epsilon + \tfrac\pi2$ for $\delta$
small, and on which the constants are bounded by Theorem~\ref{thm:det-lg-b}(iv) at the rotated
points; the uniformity on the open half-planes in Lemma~\ref{lem:det-phase}(c) is not needed.
By Lemma~\ref{lem:sr-laplace}, applied to
$F = g - Z_2/v$, the function $\widehat B_\sharp = Z_2 + \mathcal BF$ is holomorphic on
$\Theta = \{\theta_1 - \epsilon < \arg s < \theta_2 + \epsilon\}$, $|\widehat B_\sharp(s)| \le Me^{R|s|}$ there,
and for every $\theta$ of\/ $\Theta$,
\[
  \int_0^{\infty e^{i\theta}}e^{-vs}\,\widehat B_\sharp(s)\,ds = \frac{Z_2}{v} + F(v) = g(v) \qquad
  (|\arg v + \theta| < \tfrac\pi2,\ \Re(e^{i\theta}v) > R).
\]
Let $\theta \in \Theta$. Then $\theta \in I$, and by (i) and (ii) at the phase $\theta$ the function
$\widehat B_{a,b}$ is continuous and of exponential type on the ray $\arg s = \theta$, and its
Laplace transform along the ray is $g(v)$ for $v = \lambda e^{-i\theta}$, $\lambda$ large. So is
that of $\widehat B_\sharp$, and a Laplace transform determines a continuous function of exponential type
(Lerch's theorem). Hence $\widehat B_\sharp = \widehat B_{a,b}$ on $\Theta$. This gives the bound and
\eqref{eq:ob-borel} for $\theta \in [\theta_1,\theta_2] \subset \Theta$. If
$R > \max(V(\theta_1'),V(\theta_2'))/\log\tfrac32$, then $|\varrho| \le 2(e^{V|\hb|} - 1) < 1$ on
both half-planes for $|\hb| \le 1/R$, so $D \ne 0$ there.

\emph{Proof of \textup{(iv)}.} It suffices to take $K$ of diameter less than
$\tfrac\pi2$, as $K$ is a finite union of such compact sets. Let $K' \subset I$ be a compact
interval of length less than $\pi$ that contains $K$ in its interior, at distance
$\delta \le \tfrac\pi2$ from its ends, and let $R$ and $M$ be as in (iii) for
$K'$. A point of $N = \bigcup_{\theta \in K}e^{i\theta}U(w)$ with $|s| \ge w(1 + 1/\sin\delta)$ has
$\arg s \in K'$, where $|\widehat B_{a,b}(s)| \le Me^{R|s|}$. The rest of $N$ is bounded, and its
closure lies in $\bigcup_{\theta \in K}e^{i\theta}\overline{U(w)}$, as $K$ is compact, hence in
$\Omega_I$, as $w < h(\theta)$ on $K$; so $\widehat B_{a,b}$ is bounded on it.
\end{proof}

The strips and the convergence at $0$ rest on \cite[Thm.~1.1]{Nem}, applied at one phase at a
time; the constants $M_w$, $\tau_w$ are built (Steps~B3--B6) from the constants $K(\sigma)$ of
\cite[(1.11)]{Nem}, whose proof is \cite[(3.14)--(3.16)]{Nem}, and are not explicit here. The bounds (iii) and (iv), which are uniform on closed subsectors, do not use these
constants: they come from the Liouville--Green bound on two overlapping half-planes and
Lemma~\ref{lem:sr-laplace}, and the type $R$ is explicit in terms of the constant $V$ of
Theorem~\ref{thm:det-lg-b}(i); in fact any $R$ beyond which $D$ has no zeros in the sector will
do. Neither the $T$-system nor Lemma~\ref{lem:det-reflection} is used, and there is no numerical
input. The proposition is a statement about the directions of $\mathcal J^\sharp$ only. In a
direction outside $\mathcal J^\sharp$ and its reflection nothing is claimed. On the slice the edges
$A - \pi$ and $A$ of the sector below are the singular directions, by Theorem~\ref{thm:det-stokes},
so that sector cannot be enlarged there, while the strips of (i) are not optimal: the singular
points $\pm Z_0(\gamma_+)$ lie at twice the distance. Beyond a singular direction the Laplace
integral of $\widehat B_{a,b}$ is not $\log D - Z_0/\hb - \kappa_0$.

\emph{Near the slice.} In the setting of Lemma~\ref{lem:det-phase}(e) let $I = (A - \pi, A)$. There
$Z_{2k} = Z_{2k}(\gamma_-)(a,b)$, so the series $\sum_{k\ge1}\hb^{2k-1}Z_{2k}(\gamma_-)(a,b)$ is Borel
summable in every direction $\theta \in (A - \pi, A)$, with the sum
$\log D - Z_0(\gamma_-)/\hb - \kappa_0$ for $|\arg\hb - \theta| < \tfrac\pi2$ and $|\hb|$ small.
Both edges of the sector lie along $\pm Z_0(\gamma_+)$; the edge at $\pm\tfrac\pi2$ of
$\mathcal J(a,b) = (A - \pi, A) \cap (-\tfrac\pi2,\tfrac\pi2)$ in Lemma~\ref{lem:det-R}(a) comes only
from the normalisation $|\theta_0| < \tfrac\pi2$. For $\hb > 0$ the direction is $0$ if
$0 < A < \pi$; on the slice, where $A = \tfrac54\arg a + \tfrac{3\pi}{4}$, that is
$-\tfrac{3\pi}{5} < \arg a < \tfrac\pi5$.

\begin{Remark}[What does not extend]\label{rem:det-b-scope}
(a) Lemma~\ref{lem:det-tsystem} holds for all $(a,b)$,
\[
  D(a,b)\,D(\omega^{-2}a,\omega^{-3}b) = 4e^{i\pi/5} + 2e^{i\pi/10}D(\omega^{-1}a,\omega b),
\]
since the adjacent Wronskian does not depend on $b$.

(b) Lemma~\ref{lem:det-reflection} stays within one $\CC^\times$-orbit only on
$\Im(b^2/a^3) = 0$. So \eqref{eq:lg-Kreal} has no analogue off that locus, and our proof of
the median in Theorem~\ref{thm:det-stokes} does not extend.

(c) The proof of Theorem~\ref{thm:det-twoterm} uses the rotated points of the slice. Off it,
the Pl\"ucker relation $[02][13] = [01][23] + [03][12]$, with Theorem~\ref{thm:det-lg-b} applied
to the Wronskians $[03]$ and $[13]$, should give a two-term formula in the chamber
$\{e_{03},e_{13}\}$. Numerically, at $(a,b) = (e^{0.65\pi i}, 0.2\,e^{0.975\pi i})$, beyond
the slice wall, $D\,e^{-\kappa_0 - Z(\gamma_-,\hb)/\hb} - 1$ equals $e^{Z(\gamma_+,\hb)/\hb}$ to
relative accuracy $7\times10^{-4}$ to $5\times10^{-5}$ for $\hb = 0.12$--$0.04$, and decays
with it; the code is in the ancillary files. The chamber atlas, the walls of marginal
stability, the census (Theorem~\ref{thm:det-census}) and the Bohr--Sommerfeld rule off the
slice are left open.
\end{Remark}

\subsection{Effective constants and the census of the zeros}\label{subsec:lg-census}

The constant $V$ of Theorem~\ref{thm:det-lg}(i) and the threshold $A'$ of
Corollary~\ref{cor:det-bs} are not explicit as stated. At leading order they can be
made explicit. A sharper form of Step~7 and a computer-assisted enclosure of $V$ give
an explicit bound on the remainder $\varrho$ of \eqref{eq:lg-main}
(Lemma~\ref{lem:det-lg-eff}); with the $T$-system this bound locates every zero with
$|a| \ge \rho_0 = 4.5006$ in an explicit disc (Proposition~\ref{prop:det-zeros-eff}),
and a certified argument-principle count settles $|a| < \rho_0$
(Theorem~\ref{thm:det-census}). The certified chain rests on two lemmas, the exact residual
identity of the evaluator (Lemma~\ref{lem:ev-residual}) and the bound on the tails of the
trajectory (Lemma~\ref{lem:lg-tail}), and on the Volterra bound of the evaluator's seed. As above, $b = 0$ and $\hb = 1$; printed bounds are
rounded in the safe direction. By \eqref{eq:lg-Kreal} and \eqref{eq:lg-action},
$Z_2(\gamma_-)(a) = K_2a^{-5/4}$ with $K_2 = e^{-i\pi/4}\mathsf a_1$, so
$|K_2| = B(\tfrac14,\tfrac12)/16 = 0.327757\ldots$ and $\beta|K_2| = \tfrac{\pi}{10}$.
The bounds below do not use these values, which serve only for comparison and for
asymptotics; they use the certified constant $\bar K_2$ of
Lemma~\ref{lem:det-lg-eff}.

\emph{The evaluator.} The computer-assisted results (Lemma~\ref{lem:det-lg-eff},
Theorem~\ref{thm:det-census}, criterion (W) after Corollary~\ref{cor:det-golden}, the enclosure
of $\zeta_D(1)$, and the bounds of \S\ref{subsec:det-numerics}) use one evaluator, which
encloses $y_0(0;a)$, $y_0'(0;a)$, and hence $D(a)$ and its derivatives in $a$, in ball
arithmetic \cite{Arb}, by Taylor integration along the real axis from a WKB seed at a large
point $x = R$. Here $Q = x^3 + ax$ and $E = \tfrac25x^{5/2} + ax^{1/2}$. In this paragraph put
$u = a/x^2$ and $t = x^{-5}$. With
\begin{gather*}
  \delta = t\,g_2(u) + t^2g_4(u), \qquad g_2(u) = -\frac{5u^2 + 6u + 21}{32(1+u)^3},\\
  g_4(u) = -\frac{1105u^4 + 5340u^3 + 9798u^2 + 924u + 13041}{2048(1+u)^6},
\end{gather*}
where $t\,g_2 = s_2/s_0 = Q''/8Q^2 - 5Q'^2/32Q^3$ is the second WKB coefficient of
\S\ref{subsec:det-qp} relative to the first and $g_4$ is obtained in the same way from
$s_4$, put $P = \sqrt Q\,(1 + \delta)$ (principal root), $\ell = P'/P$,
\[
  \Phi(x) = E(x) - \int_x^\infty (P - E')\,dt, \qquad
  \hat y = P^{-1/2}e^{-\Phi}, \qquad
  r = P^2 - Q - \tfrac12\ell' + \tfrac14\ell^2 .
\]
As $(\log\hat y)' = -\tfrac12\ell - P$ and $P' = \ell P$,
$\hat y''/\hat y = P^2 - \tfrac12\ell' + \tfrac14\ell^2$, so $\hat y$ solves
$z'' = (Q + r)z$ exactly. This holds for every $\delta$; the choice of $\delta$ only makes $r$
small, of order $x^{-12}$, by the next lemma. Here $\ell = Q'/2Q + \delta'/(1 + \delta)$, so
$r = Q((1 + \delta)^2 - 1) - \tfrac12\ell' + \tfrac14\ell^2$ is rational in $(x, a)$. The seed
is $\hat y(1 + \varepsilon)$. If $\operatorname{Re} P \ge 0$ on $[R,\infty)$, which the evaluator
checks in ball arithmetic, and $V_r(x) = \int_x^\infty|r/P|\,dt$, the Volterra argument of
Step~3 of the proof of Theorem~\ref{thm:det-lg} on the real half-line gives
$|\varepsilon| \le e^{V_r} - 1$ and $|\varepsilon'| \le |P|(e^{V_r} - 1)$ on $[R,\infty)$; as
$\varepsilon \to 0$, $x^{3/4}P^{-1/2} \to 1$ and $\Phi - E \to 0$, the seed is $y_0$ itself, with
Sibuya's normalisation \eqref{eq:lg-sibuya}.

\begin{Lemma}[The residual]\label{lem:ev-residual}
Put $A = 2048(1+u)^6$ and
\begin{align*}
  H = A(1 + \delta) &= 2048(1+u)^6 - 64t(1+u)^3(5u^2 + 6u + 21)\\
  &\quad - t^2(1105u^4 + 5340u^3 + 9798u^2 + 924u + 13041).
\end{align*}
There is a polynomial $N \in \ZZ[u,t]$, of degree $21$ in $u$ and $5$ in $t$, such that
\begin{equation}\label{eq:ev-residual}
  x^{12}\,r = F(u,t) := \frac{N(u,t)}{2^{22}(1+u)^{11}H(u,t)^2}
\end{equation}
whenever $x \ne 0$, $1 + u \ne 0$ and $H \ne 0$. Moreover $F(0,0) = 13844061/32768$.
\end{Lemma}

\begin{proof}
Let $\theta = x\,d/dx$. On a function of $(u,t)$ it acts, by the chain rule, as the
derivation $-2u\,\partial_u - 5t\,\partial_t$, which multiplies $u^it^j$ by $-2i - 5j$. Put
$D_0 = A\delta = H - A$. Then $\theta\delta = D_1/((1+u)A)$ with
$D_1 = (1+u)(A\,\theta D_0 - D_0\,\theta A)/A$, a polynomial, as
$\theta A = -12uA/(1+u)$. As $xQ'/2Q = (3+u)/(2(1+u))$,
\[
  x\ell = \frac{M}{2K}, \qquad M = (3+u)H + 2D_1, \qquad K = (1+u)H,
\]
and $x^2\ell' = \theta(x\ell) - x\ell = (\theta M\cdot K - M\cdot\theta K - MK)/(2K^2)$.
With $x^{12}Q = t^{-3}(1+u)$, $x^{10} = t^{-2}$ and $(1+\delta)^2 - 1 = (H^2 - A^2)/A^2$,
\[
  x^{12}r = \frac{(1+u)(H^2 - A^2)}{t^3A^2}
  + \frac{M^2 - 4(\theta M\cdot K - M\cdot\theta K - MK)}{16K^2t^2} .
\]
As $A^2 = 2^{22}(1+u)^{12}$ and $K^2 = (1+u)^2H^2$, this is \eqref{eq:ev-residual} with
\begin{equation}\label{eq:ev-cleared}
  t^3N = H^2(H^2 - A^2) + 2^{18}(1+u)^9\,t\,\bigl(M^2 - 4(\theta M\cdot K - M\cdot\theta K
  - MK)\bigr),
\end{equation}
provided the right side is divisible by $t^3$. Its coefficients of $t^0$, $t^1$ and $t^2$
vanish, which is the WKB cancellation, and this, with the value of $N$, is a finite identity
in $\ZZ[u,t]$, checked by exact polynomial arithmetic. Finally
$F(0,0) = N(0,0)/(2^{22}\cdot 2048^2)$.
\end{proof}

The polynomial $N$, with $117$ terms, is listed in the ancillary files. On the boxes used by
the evaluator, $|u| \le q < 1$ and $\Pi = \sqrt{1+u}\,(1 + \delta) \ne 0$, so $1 + u \ne 0$ and
$H = A(1 + \delta) \ne 0$, and the lemma applies; the evaluator encloses $F$ and $\Pi$ on boxes
covering $\{|u| \le q\} \times [0, R^{-5}]$, which bounds $|r/P|$. The rational function $F$ is
therefore not a trusted component. The evaluator derives $g_2$, $g_4$, their derivatives and $F$
with exact rational arithmetic in SymPy; an independent check, in exact polynomial arithmetic in
FLINT without SymPy, recomputes $N$ from the definitions as in the proof of
Lemma~\ref{lem:ev-residual}, and confirms that the evaluator's data (the $g_j$ and $g_j'$, the
numerator of $F$ and its denominator $2^{22}(1+u)^{11}H^2$, factored) are exactly those of the
lemma. The certificates thus rest on Sibuya's theorem \cite[Thm.~6.1]{Sib}, which defines $y_0$,
and on the correctness of Arb \cite{Arb}.

\emph{The tails of $\ell_c$.} The certification of $V$ in Lemma~\ref{lem:det-lg-eff} integrates
the trajectory $\ell_c$ in ball arithmetic up to $|\xi| \approx 40$ at each end. The rest of each
end is controlled by the following lemma, in the variable $w = G(\xi)$ of Step~1, for which
$dw/dt$ is close to $\pm1$.

\begin{Lemma}[The tails of $\ell_c$]\label{lem:lg-tail}
Let $f = \xi^3 + \xi$, let $\psi$ be as in \eqref{eq:lg-liouville}, and let $k \in \{0, 2\}$.
Put $\chi = e^{-2\pi ik/5}\xi$, $c_0 = 1$, $c_2 = e^{2\pi i/5}$, $\sigma_0 = 1$,
$\sigma_2 = -1$, and, for $R_1 \ge 4$,
\[
  U_k = \bigl\{|\xi| > R_1,\ |\arg\chi| < \tfrac{\pi}{4}\bigr\}, \qquad
  G_k(\xi) = \tfrac25\chi^{5/2} + c_k\chi^{1/2},
\]
with principal powers of $\chi$, and $q = R_1^{-2}$,
\[
  \eta_0 = \frac{q^2}{4(1-q)}, \qquad
  K_\eta = \frac{\bigl(\tfrac25(1 + \tfrac52 q)\bigr)^{8/5}}{4(1-q)}, \qquad
  K_\psi = \frac{21 + 6q + 5q^2}{16(1-q)^3}.
\]
Let $g$ be a holomorphic branch of $f^{-1/2}$ on $U_k$, and let $\xi(t)$ solve
$d\xi/dt = g(\xi)$ with $\xi(t_N) \in B$, where $B \subset U_k$ is a closed disc. Let
$W_0 > 0$ and $I_0$ be such that $\Re G_k \ge W_0$ and $|\Im G_k| \le I_0$ on $B$, and put
$I_\eta = K_\eta W_0^{-3/5}/(\tfrac35(1 - \eta_0))$. Suppose that
$|\sigma_k G_k'(m)g(m) - 1| < \tfrac12$ for some $m \in B$, and that
\begin{equation}\label{eq:lg-tail-T}
  \text{(T1)}\quad \frac{\tfrac52 W_0}{1 + \tfrac52 q} > R_1^{5/2}, \qquad
  \text{(T2)}\quad \tfrac25\Bigl(\arctan\frac{I_0 + I_\eta}{W_0} + \arcsin\tfrac52 q\Bigr)
  < \frac{\pi}{4}.
\end{equation}
Then $s \mapsto \xi(t_N + \sigma_k s)$ is defined and lies in $U_k$ for all $s \ge 0$, it
tends to infinity along $\arg\xi = \tfrac{2\pi k}{5}$, the central direction of $S_k$, and
\begin{equation}\label{eq:lg-tail}
  \int_0^\infty \bigl|\psi\bigl(\xi(t_N + \sigma_k s)\bigr)\bigr|\,ds
  \le \frac{K_\psi}{(1 - \eta_0)W_0}\Bigl(\frac{1 + \tfrac52 q}{5/2}\Bigr)^2 .
\end{equation}
\end{Lemma}

\begin{proof}
\emph{Algebra.} On $U_k$, $G_k' = e^{-2\pi ik/5}(\chi^{3/2} + \tfrac12 c_k\chi^{-1/2})$, and
$G_k'^2 = f + 1/(4\xi)$ (for $k = 2$ this uses $e^{2\pi i} = 1$). So
$h = \sigma_k G_k'g$ satisfies $h^2 = 1 + e$, $e = 1/(4\xi f)$, and
$|e| \le |\xi|^{-4}/(4(1 - |\xi|^{-2})) \le \eta_0 < 1$ on $U_k$. If $h^2 = 1 + e$ with
$|e| < 1$, then $\Re h \ne 0$, as $\Re h = 0$ would make $h^2 \le 0$. As $U_k$ is connected,
$\Re h$ has one sign on $U_k$, and it is positive, since $|h(m) - 1| < \tfrac12$. From
$(h - 1)(h + 1) = e$ and $|h + 1| \ge 1$ we get $|h - 1| \le |e|$, so
$\Re h \ge 1 - \eta_0$ and $|\Im h| \le |e|$ on $U_k$. Next,
$G_k = \tfrac25\chi^{5/2}(1 + \kappa)$ with $\kappa = \tfrac52 c_k\chi^{-2}$, so
$|\kappa| = \tfrac52|\xi|^{-2} \le \tfrac52 q < 1$ and
\begin{equation}\label{eq:lg-tail-xi}
  |\xi|^{5/2} \ge \frac{\tfrac52|G_k|}{1 + \tfrac52 q}
\end{equation}
on the closure of $U_k$. There $\tfrac52\arg\chi + \arg(1 + \kappa)$, with
$|\arg(1 + \kappa)| \le \arcsin|\kappa|$, is an argument of $G_k$ of modulus less than
$\tfrac{5\pi}{8} + \tfrac{\pi}{2}$; when $\Re G_k > 0$ it differs from the principal one by
less than $2\pi$, so it is the principal one, and
\begin{equation}\label{eq:lg-tail-arg}
  |\arg\chi| \le \tfrac25\bigl(\arctan(|\Im G_k|/\Re G_k) + \arcsin\tfrac52 q\bigr).
\end{equation}
Finally $|\psi| \le K_\psi|\xi|^{-5}$ for $|\xi| \ge R_1$, from
$\psi = -\xi^{-5}(21 + 6\xi^{-2} + 5\xi^{-4})/(16(1 + \xi^{-2})^3)$.

\emph{The tail stays in $U_k$.} Write $\xi(s)$ for $\xi(t_N + \sigma_k s)$ and
$w(s) = G_k(\xi(s))$, and let $S \in (0,\infty]$ be the supremum of the $s'$ with
$\xi([0,s']) \subset U_k$. On $[0,S)$, $dw/ds = \sigma_k G_k'g = h$, so
$\Re w(s) \ge W_0 + (1 - \eta_0)s$. By \eqref{eq:lg-tail-xi},
$|e| \le |\xi|^{-4}/(4(1 - q)) \le K_\eta(\Re w)^{-8/5}$, and hence
\[
  |\Im w(s)| \le I_0 + K_\eta\int_0^\infty \bigl(W_0 + (1 - \eta_0)s'\bigr)^{-8/5}\,ds'
  = I_0 + I_\eta .
\]
If $S < \infty$, then, as $|g| \le (R_1^3 - R_1)^{-1/2}$ on $U_k$, $\xi(s)$ has a limit
$\xi(S)$ in the closure of $U_k$, where the two bounds persist. By \eqref{eq:lg-tail-xi}
and (T1), $|\xi(S)|^{5/2} \ge \tfrac52 W_0/(1 + \tfrac52 q) > R_1^{5/2}$, and by
\eqref{eq:lg-tail-arg} and (T2), $|\arg\chi(S)| < \tfrac{\pi}{4}$. So $\xi(S) \in U_k$, and
the solution continues in $U_k$ beyond $S$, a contradiction. Hence $S = \infty$. As
$s \to \infty$, $\Re w \to \infty$ while $|\Im w|$ stays bounded, so $|\xi| \to \infty$ by
\eqref{eq:lg-tail-xi}, $\arg w \to 0$ and $\kappa \to 0$, and so $\arg\chi \to 0$.

\emph{The integral.} By \eqref{eq:lg-tail-xi},
$|\psi(\xi(s))| \le K_\psi|\xi|^{-5} \le K_\psi((1 + \tfrac52 q)/\tfrac52)^2(\Re w)^{-2}$,
and $\int_0^\infty (W_0 + (1 - \eta_0)s)^{-2}\,ds = 1/((1 - \eta_0)W_0)$.
\end{proof}

In the computation of Lemma~\ref{lem:det-lg-eff} the last discs are centred at
$40.0833 + 0.0007\,i$ (end $S_0$, after $2860$ steps) and $-32.4629 + 23.6125\,i$ (end
$S_2$, after $3042$ steps), with radii $3.3\times10^{-13}$ and $1.2\times10^{-11}$. With
$R_1$ equal to $0.999$ times the least modulus on the disc ($40.0433\ldots$ and $40.1020\ldots$), ball
arithmetic gives $W_0 \ge 4075.16$ and $4085.72$, $I_0 \le 0.171$ and $0.508$,
$I_\eta \le 6.6\times10^{-4}$, and $|\sigma_k G_k'g - 1| \le 5\times10^{-8}$ at the centre.
(T1) reads $10172.0 > 10146.7$ and $10198.4 > 10184.0$, the left side of (T2) is at most
$6.8\times10^{-4}$, and the right side of \eqref{eq:lg-tail} is at most $5.180\times10^{-5}$
and $5.167\times10^{-5}$. These constants are checked in ball arithmetic by the code in the ancillary files.

\begin{Lemma}[Effective constants; computer-assisted]\label{lem:det-lg-eff}
Let $\ell_c$ be the trajectory of $\Sigma$ through $\xi = s\,i$, where $s$ is the
double-precision number nearest to $0.53$. Then $V \le \bar V := 4.23408$ in
\eqref{eq:lg-V}. Let $\bar K_2 = 0.32788$. For $a \ne 0$ with
$|\arg a| \le \tfrac{2\pi}{5}$, the remainder $\varrho$ of \eqref{eq:lg-main}, extended
by continuity to the closed sector, satisfies
\begin{equation}\label{eq:lg-eff}
  |\varrho(a)| \le \bar\varrho(|a|), \qquad
  \bar\varrho(r) := \frac{\bar K_2}{r^{5/4}}
  + \frac12\Bigl(e^{\bar V r^{-5/4}} - 1 - \frac{\bar V}{r^{5/4}}\Bigr).
\end{equation}
In particular $D(a) \ne 0$ for $|\arg a| \le \tfrac{2\pi}{5}$ and $|a| \ge 2.372$, and
there $|\arg D(a) - \arg(2e^{i\pi/10}e^{Z_0(\gamma_-)(a)})| \le
\arcsin\bar\varrho(|a|)$ modulo $2\pi$, which is at most $0.182$ for $|a| \ge 4.5$,
$0.0104$ for $|a| \ge 20$ and $6.5\times10^{-4}$ for $|a| \ge 148.37$.
\end{Lemma}

\begin{proof}
\emph{The remainder.} We sharpen the end of Step~7. The Wronskian there is constant,
so we may let $\Re\zeta \to +\infty$ along $\ell_c$. Then $\varepsilon_0 \to 0$ and
$u^{-1}\varepsilon_0' \to 0$ by \eqref{eq:lg-bounds}, and
$\varrho = \lim(\varepsilon_2 + \varepsilon_2'/2u)$. As in Step~3, with the two ends
exchanged,
$\varepsilon_2(\zeta) = \int_{-\infty}^{\zeta}(2u)^{-1}(1 - e^{-2u(\zeta-\tau)})\,
\psi(\tau)(1 + \varepsilon_2(\tau))\,d\tau$ and
$\varepsilon_2' = \int_{-\infty}^{\zeta}e^{-2u(\zeta-\tau)}\psi(1 + \varepsilon_2)\,d\tau$,
so the exponentials cancel and
\begin{equation}\label{eq:lg-varrho-exact}
  \varrho = \frac{1}{2u}\int_{\ell_c}\psi(\tau)\bigl(1 + \varepsilon_2(\tau)\bigr)\,d\tau .
\end{equation}
With $|\varepsilon_2| \le e^{V_-/|u|} - 1$ and $dV_- = |\psi(\tau)|\,d\tau$, this gives
$|\varrho| \le \tfrac12(e^{V/|u|} - 1)$, which improves the factor $2$ of (i) to
$\tfrac12$, and
\[
  \Bigl|\varrho(a) - \frac{1}{2u}\int_{\ell_c}\psi\,d\tau\Bigr|
  \le \tfrac12\bigl(e^{V/|u|} - 1 - V/|u|\bigr).
\]
The integral $\int_{\ell_c}\psi\,d\tau$ does not depend on $a$, and the computation
below gives $|\int_{\ell_c}\psi\,d\tau| \le 2\bar K_2$, so
$|(2u)^{-1}\int_{\ell_c}\psi\,d\tau| \le \bar K_2|a|^{-5/4}$. As the right side above
increases with $V$ and $V \le \bar V$, this gives \eqref{eq:lg-eff} on the open
sector. As
$1 + \varrho = D\,e^{-Z_0(\gamma_-)}/(2e^{i\pi/10})$ is continuous on the closed sector
minus $0$, the bound extends to it. The other statements follow, as $\bar\varrho$ is
decreasing and $|\arg(1 + \varrho)| \le \arcsin|\varrho|$ for $|\varrho| < 1$.

\emph{The bounds on $V$ and on $\int_{\ell_c}\psi$} are computer-assisted. Parametrised by $t = \Re\zeta$, $\ell_c$
solves $d\xi/dt = f_\Sigma(\xi)^{-1/2}$, $\xi(0) = s\,i$, and
$V = \int|\psi(\xi(t))|\,dt$. In ball arithmetic \cite{Arb} the trajectory is enclosed
in $5902$ discs by Taylor integration. Each step combines an a priori enclosure, a
Taylor step of order $8$ with a rigorous remainder, and the factor
$\exp(\sup\Re(\Delta\,\partial_\xi f_\Sigma^{-1/2}))$ that bounds the derivative of the
time-$\Delta$ flow map; it keeps the radii of the discs below $10^{-10}$. The branch of
$f_\Sigma^{-1/2}$ is tracked by overlap tests. On each step $\int|\psi|\,dt$ is bounded
through the Taylor polynomial of $\psi\circ\xi$ and explicit error terms. Once
$|\xi| > 40$, Lemma~\ref{lem:lg-tail} applies to the last disc at each end, with the constants
listed after it: each of the two tails of $V$ is less than $5.2\times10^{-5}$, and so is its
contribution to the box for $\int_{\ell_c}\psi\,d\tau$ below; the trajectory ends in $S_0$ and
in $S_2$. A
trajectory joining $S_0$ to $S_2$ that avoids the turning points lies in a half-plane
domain or a strip domain \cite{BS}; as $S_0$ and $S_2$ are not adjacent, it lies in a
strip domain joining them, which is $\Sigma$ by the uniqueness in
Lemma~\ref{lem:det-strip}; so the computed curve is $\ell_c$ with $c = \Im\Phi(s\,i)$. The same computation encloses
$\int_{\ell_c}\psi\,d\tau$ in the box centred at $0.46362 - 0.46352\,i$ of half-width
$1.1\times10^{-4}$ in each component, so
$|\int_{\ell_c}\psi\,d\tau| \le |0.46373 + 0.46363\,i| < 0.65575 < 2\bar K_2$. By
Lemma~\ref{lem:det-lg-coeff}(c) with $k = 0$ and $F_1 = \tfrac12\psi$,
$(2u)^{-1}\int_{\ell_c}\psi\,d\tau = Z_2(\gamma_-)(a)$, so the integral equals
$2K_2 = 0.463519\,(1 - i)$, which lies in the box, and $|K_2| < \bar K_2$; the bound
does not use this. The computation takes $2.4$~s on one core;
the code and a checker that re-verifies the certificate are in the ancillary files.
\end{proof}

\begin{Proposition}[Zeros of $D$ with $|a| \ge \rho_0$; computer-assisted]\label{prop:det-zeros-eff}
Let $\rho_0 = (2\pi/\beta)^{4/5} = 4.500551\ldots$ and, for $n \ge 1$,
\[
  \hat a_n = \Bigl(\frac{(2n+1)\pi}{\beta}\Bigr)^{4/5}e^{3\pi i/5}, \qquad
  \eta_n = 2\bar\varrho\Bigl(\Bigl(\frac{(2n+1)\pi - 1}{\beta}\Bigr)^{4/5}\Bigr),
\]
\[
  r_n = \frac45\,\eta_n\,
  \frac{\bigl(((2n+1)\pi + \eta_n)/\beta\bigr)^{4/5}}{(2n+1)\pi - \eta_n}, \qquad
  U_n = \{|a - \hat a_n| < r_n\},
\]
with $\bar\varrho$ as in Lemma~\ref{lem:det-lg-eff}. The $\hat a_n$ are the solutions with
$|Z_0(\gamma_+)(a)| > \pi$ of the leading Bohr--Sommerfeld condition
$e^{Z_0(\gamma_+)(a)} = -1$ on the wall
$\arg a = \tfrac{3\pi}{5}$, and $\iota\hat a_n = -|\hat a_n|$. The discs $U_n$ and
$\iota U_n$, $n \ge 1$, are pairwise disjoint, each contains exactly one zero of $D$,
which is simple, and $D$ has no other zeros with $|a| \ge \rho_0$. The zero $a$ in $U_n$
satisfies $|Z_0(\gamma_+)(a) + (2n+1)\pi i| < \eta_n$. Here $\eta_1 < 0.212$,
$r_1 < 0.117$, $\eta_{79} < 1.30\times10^{-3}$, $r_{79} < 3.1\times10^{-4}$, and
$\eta_n = \frac{2\beta\bar K_2}{(2n+1)\pi}(1 + O(n^{-1}))$, where
$2\beta\bar K_2/\pi < 0.2001$; with $|K_2|$ in place of $\bar K_2$ this constant would
be $\tfrac15$, as $\beta|K_2| = \tfrac{\pi}{10}$.
\end{Proposition}

\begin{proof}
\emph{Reduction near the wall.} Let $\tfrac{2\pi}{5} \le \arg a \le \tfrac{4\pi}{5}$
and $|a| \ge \rho_0$, and write $Z_+ = Z_0(\gamma_+)(a) = \beta e^{3\pi i/4}a^{5/4}$. The
points $\omega^{-1}a$ and $\omega^{-2}a$ lie in the closed sector of
Lemma~\ref{lem:det-lg-eff}, and by \eqref{eq:lg-rot} with $N = 1$,
$Z_0(\gamma_-)(\omega^{-1}a) = Z_+$ and $Z_0(\gamma_-)(\omega^{-2}a) = -Z_0(\gamma_-)(a)$.
So, with $d = e^{-\kappa_0}D$ and $\varrho_j = \varrho(\omega^{-j}a)$,
Lemma~\ref{lem:det-tsystem} gives
\[
  d(a) = \frac{1 + d(\omega^{-1}a)}{d(\omega^{-2}a)}
  = e^{Z_0(\gamma_-)(a) + Z_+}\,\frac{1 + e^{-Z_+} + \varrho_1}{1 + \varrho_2},
  \qquad |\varrho_j| \le \bar\varrho(|a|) \le \bar\varrho(\rho_0) < 0.181 :
\]
the case $N = 1$ of the proof of Theorem~\ref{thm:det-twoterm}(i), with explicit
remainders. The zeros of $D$ there are the zeros of $F = 1 + e^{-Z_+} + \varrho_1$, and
at a zero $|1 + e^{-Z_+}| = |\varrho_1|$. The map $a \mapsto Z_+$ is injective on the
sector, onto $\tfrac{5\pi}{4} \le \arg Z_+ \le \tfrac{7\pi}{4}$, with
$|Z_+| = \beta|a|^{5/4}$ and $Z_+(\hat a_n) = -(2n+1)\pi i$.

\emph{Rouch\'e.} For $z \in \CC$,
$|e^{-z} - 1| \ge |z| - (e^{|z|} - 1 - |z|) = 2|z| + 1 - e^{|z|}$. Let $0 < \eta < \pi$.
On $\{|\Im z| \le \pi,\ |z| \ge \eta\}$ the function $1 - e^{-z}$ has no zero, its
modulus is at least $1$ on $\Im z = \pm\pi$, and it tends to $1$ as
$\Re z \to +\infty$ and to $\infty$ as $\Re z \to -\infty$; by the minimum modulus
principle, $|1 - e^{-z}| \ge \min(1, 2\eta + 1 - e^{\eta})$ there. For
$\eta = 2\epsilon$ with $0 < \epsilon \le 0.3$ this exceeds $\epsilon$. Now let $a$ be
a zero in the sector, and choose $n \in \ZZ$ such that $z = Z_+ + (2n+1)\pi i$ has
$|\Im z| \le \pi$; then $1 + e^{-Z_+} = 1 - e^{-z}$. As $|\varrho_1| < 0.181$, we get
$|z| < 0.37$, and $n \ge 1$, because $|Z_+| \ge 2\pi$ and $\Im Z_+ < 0$. Hence
$|Z_+| > (2n+1)\pi - 1$, that is, $|a| > r_n' := (((2n+1)\pi - 1)/\beta)^{4/5}$, so
$|1 - e^{-z}| \le \bar\varrho(r_n') = \tfrac12\eta_n$ and $|z| < \eta_n$. On the circle
$|z| = \eta_n$, likewise $|a| > r_n'$ and $|\varrho_1| \le \tfrac12\eta_n <
|1 - e^{-z}|$. The disc $|z| < \eta_n$ lies inside the open image sector, as
$\eta_n < 1 < (2n+1)\pi/\sqrt2$, where $\varrho_1$ is holomorphic. So Rouch\'e's
theorem, applied to $F$ and $1 - e^{-z}$ as functions of $Z_+$, gives exactly one zero
of $F$ in $|z| < \eta_n$, and it is simple; as the other factors of $d$ do not vanish
and $a \mapsto Z_+$ is conformal, it is a simple zero of $D$. On $U_n$,
$|a| \le |\hat a_n| + r_n \le 2(((2n+1)\pi + \eta_n)/\beta)^{4/5}$, so
$r_n\sup_{U_n}|dZ_+/da| \le 2^{1/4}\eta_n\,\frac{(2n+1)\pi + 1}{(2n+1)\pi - 1} < 1$,
by $|dZ_+/da| = \tfrac54|Z_+|/|a|$. Hence $U_n$, which lies in the open sector as
$r_n < |\hat a_n|\sin\tfrac\pi5$, is mapped into $|z| < 1$, and the $U_n$ are pairwise disjoint, by injectivity. The
preimage of $|z| < \eta_n$ lies in $U_n$, since $|da/dZ_+| = \tfrac45|a|/|Z_+|$ and
$|a| \le (((2n+1)\pi + \eta_n)/\beta)^{4/5}$ on it. A zero in $U_n$ has
$|Z_+ + (2n+1)\pi i| < 1$, so of the discs $|Z_+ + (2m+1)\pi i| < \eta_m$ it lies only in
the one with $m = n$. So $U_n$ contains
exactly one zero, and every zero in the sector lies in some $U_n$.

\emph{The other sectors.} For $|\arg a| \le \tfrac{2\pi}{5}$ and $|a| \ge \rho_0$
there is no zero, by Lemma~\ref{lem:det-lg-eff}, as $\bar\varrho(\rho_0) < 1$. By
Lemma~\ref{lem:det-reflection}, $\iota$ preserves $|a|$, the zeros and their
multiplicities; it maps the two sectors treated onto
$\tfrac{4\pi}{5} \le \arg a \le \tfrac{6\pi}{5}$ and
$-\tfrac{4\pi}{5} \le \arg a \le 0$, and $U_n$ onto $\iota U_n$, which lies in the open
sector $\tfrac{4\pi}{5} < \arg a < \tfrac{6\pi}{5}$, disjoint from all $U_m$. These
four closed sectors cover all directions, as $\tfrac{6\pi}{5} \equiv -\tfrac{4\pi}{5}$.
\end{proof}

\begin{Theorem}[The zeros of $D$ on the symmetric slice; computer-assisted]\label{thm:det-census}
The zeros of $D$ are the points $a_n$ and $\iota a_n = \omega^{-1}\bar a_n$, $n \ge 0$,
all simple and pairwise distinct, where
\begin{enumerate}[label=(\alph*)]
\item $a_0 \in -2.5069568761107874 - 0.0178290083854868\,i + [\pm10^{-16}](1 + i)$;
\item for $n \ge 1$, $a_n$ is the zero in $\iota U_n$ and $\iota a_n$ the zero in
$U_n$, with $U_n$ as in Proposition~\ref{prop:det-zeros-eff}; for $1 \le n \le 79$ the
Krawczyk square of $a_n$, computed as in \S\ref{subsec:det-numerics}, lies in
$\iota U_n$.
\end{enumerate}
In particular, for every $n \ge 0$ the disc $|a| < \rho_n$,
$\beta\rho_n^{5/4} = 2\pi(n+1)$, contains exactly $2(n+1)$ zeros, and for $n \ge 1$
\[
  \bigl|\beta|a_n|^{5/4} - (2n+1)\pi\bigr| < \eta_n,
\]
where $\eta_n = \frac{2\beta\bar K_2}{(2n+1)\pi}\bigl(1 + O(n^{-1})\bigr)$ and
$2\beta\bar K_2/\pi < 0.2001$.
\end{Theorem}

\begin{proof}
\emph{The zeros with $|a| < \rho_0$.} Let $P$ be the polygon with the $720$ vertices
$4.501\,e^{2\pi ij/720}$, rounded to double precision; it lies in
$4.50095 \le |a| < 4.5011$, outside the circle $|a| = \rho_0$. On each edge
$S = [p, q]$ of $P$, Taylor's formula at the midpoint $c$, with the coefficients
$D^{(k)}(c)/k!$, $k \le 6$, and a bound for $D^{(7)}/7!$ on a box containing $S$, all
enclosed with the evaluator of \S\ref{subsec:det-numerics} run in truncated power
series in $a$, gives a convex box that contains $D(S)$ and not $0$. So the argument of
$D$ varies by less than $\pi$ along $S$, and its increment is the principal value of
$\arg(D(q)/D(p))$. The sum of the $720$ increments lies in $2\pi(2 \pm 0.044)$, so $D$
has exactly two zeros inside $P$, counted with multiplicity. Krawczyk's test, as in
\S\ref{subsec:det-numerics}, shows that $D$ has a simple zero $a_0$ as in (a), the only
one in a square of half-width $3.5\times10^{-16}$. By Lemma~\ref{lem:det-reflection},
$\iota a_0 = -0.757736 + 2.389767\,i$ is a simple zero too, and $\iota a_0 \ne a_0$; both
lie inside $P$. Hence $a_0$ and $\iota a_0$ are the only zeros inside $P$, and so the
only zeros with $|a| < \rho_0$.

\emph{The zeros with $|a| \ge \rho_0$.} By Proposition~\ref{prop:det-zeros-eff} they
are simple, one in each of the disjoint discs $U_n$ and $\iota U_n$, $n \ge 1$, and
the zero in $\iota U_n$ is the reflection of the zero in $U_n$. For $1 \le n \le 79$ the
Krawczyk square of $a_n$ lies in $\iota U_n$. The zero in $U_m$ has
$|Z_0(\gamma_+)| \in ((2m+1)\pi - \eta_m, (2m+1)\pi + \eta_m)$, and $|a| < \rho_n$ means
$|Z_0(\gamma_+)| < 2\pi(n+1)$; so $|a| < \rho_n$ contains the zeros in $U_m$ and
$\iota U_m$ exactly for $m \le n$, which with $a_0$ and $\iota a_0$ gives $2(n+1)$. The
bound follows from $|Z_0(\gamma_+)(\iota a_n)| = \beta|a_n|^{5/4}$.

The proof is computer-assisted. Besides the analytic chain (Theorem~\ref{thm:det-lg}(i),
Lemmas~\ref{lem:det-strip}, \ref{lem:det-reflection} and~\ref{lem:det-tsystem}) it
rests on the certified bounds on $V$ and on $|\int_{\ell_c}\psi\,d\tau|$ of
Lemma~\ref{lem:det-lg-eff}, on Sibuya's normalisation of $y_0$, on the
evaluator, whose residual identity is Lemma~\ref{lem:ev-residual}, and on the correctness of Arb
\cite{Arb}. The count inside $P$ uses
no asymptotic input. It takes $700$~CPU-s (a jet of order $6$ at the midpoint and one
of order $7$ on a box, per edge), and the Krawczyk tests for $a_0, \dots, a_{79}$ take
$96$~CPU-s. The code, the certificates and a checker are in the ancillary files.
\end{proof}

\begin{Remark}\label{rem:det-census}
At $N = 1$, Theorem~\ref{thm:det-census} makes parts (a)--(c) of
Corollary~\ref{cor:det-bs} explicit, with no threshold, except for the expansion
\eqref{eq:lg-maslov}. The zeros near the wall are the $\iota a_n$, $n \ge 1$, within the
angle $\arcsin(r_n/|\hat a_n|) = O(|a_n|^{-5/2})$ of it, and their index in (a) is
$m(\iota a_n) = n$. Indeed, with the branch of \eqref{eq:lg-ext} continued to
$|a| \ge \rho_0$, where $D(\omega^{-1}a) \ne 0$, one has
$\mathcal Z_+(a) = Z_0(\gamma_+)(a) + \log(1 + \varrho(\omega^{-1}a))$ (principal
logarithm, $|\varrho| < 0.181$): on the connected set
$\{|\arg z| \le \tfrac{2\pi}{5},\ |z| \ge \rho_0\}$ both
$\log D(z) - \kappa_0$ and $Z_0(\gamma_-)(z) + \log(1 + \varrho(z))$ are continuous
logarithms of $e^{-\kappa_0}D(z)$, and their difference, a constant in $2\pi i\ZZ$, tends
to $0$ as $|z| \to \infty$. So $|\mathcal Z_+(a) + (2n+1)\pi i| < \eta_n + 0.2 < 2\pi$
at the zero in $U_n$; as $\mathcal Z_+ \in (2\ZZ + 1)\pi i$ there, it equals
$-(2n+1)\pi i$. So the labelling of (c), by half the number of zeros of smaller
modulus, holds for every $n \ge 1$, and it is that of \S\ref{subsec:det-numerics}.
For $N = 1$ the theorem gives only $|\mu_n - \tfrac12| < \eta_n/2\pi$, that is, below
$0.034$ at $n = 1$ and $2.1\times10^{-4}$ at $n = 79$; this bound is about twice the
leading correction in \eqref{eq:lg-maslov} and does not fix the sign of
$\mu_n - \tfrac12$. The count (b) holds at $R = \rho_n$ for every
$n \ge 0$. The certified values of $\mu_n$ in \S\ref{subsec:det-numerics}, for
$3 \le n \le 79$ and with the action truncated after $Z_{16}$, are far sharper; they are
not implied by the theorem, which settles only their labelling.
\end{Remark}

\section{Comparison with the conventions of Karube--Robotis--Zuliani}
\label{app:krz-conventions}

The quantum central charge paths of \S\ref{subsec:entry} were studied
in \cite{KRZ}. For the reader comparing the two papers we list the
points where our conventions differ from those of \cite{KRZ}; nothing
below is used elsewhere in the paper.
\begin{enumerate}[label=(\roman*)]
\item \emph{$\CC$-action.} We use the convention of \cite{HLJR},
  $w\cdot(Z,\mathcal{P})=(e^{w}Z,\ \mathcal{P}(\,\cdot\,-\operatorname{Im}w/\pi))$.
  In \cite{KRZ} the action is normalised by
  $w\,\mathcal{P}(0,1]=\mathcal{P}(\operatorname{Im}w/\pi,\,
  1+\operatorname{Im}w/\pi]$, so a path written $w_t\cdot\tau$ there
  is $(-w_t)\cdot\tau$ here.
\item \emph{Asymptotics of flat sections.} In the quantum parameter $z$
  of \eqref{eq:ray} we write the flat section attached to an
  eigenvalue $u$ of $c_1\star$ as of exponential order $e^{-u/z}$
  \eqref{eq:simple-asym}, as in \cite[(3.14), Cor.~3.19]{KRZ}. In
  \cite[\S4]{KRZ} the asymptotics along a ray are written with $u$
  replaced by $-u$; the two conventions are not equivalent here, as
  $u\mapsto-u$ is not a symmetry of the spectrum
  $\{0,9,9\zeta_3,9\zeta_3^2\}$ in this example.
\item \emph{Eigenvalue labels.} We attach $\mathcal{O}(k)$ to the
  eigenvalue $9\zeta_3^{-k}$ of $c_1\star$ on the cubic fourfold
  (Proposition~\ref{prop:natural-sod}). In \cite[Prop.~3.23]{KRZ}
  the eigenvalue $9$ is attached to $\mathrm{R}_{\mathcal{O}(2)}\mathcal{O}$,
  and the labels of $\mathcal{O}(1)$, $\mathcal{O}(2)$ are the complex
  conjugates of ours.
\item \emph{Central charge on $\mathrm{Ku}(Y)$.} For the cubic threefold
  we use the central charge $Z(\alpha,\beta)=-iZ_{\alpha,\beta}
  =H^2\mathrm{ch}_1^\beta+i\bigl(H\mathrm{ch}_2^\beta
  -\tfrac12\alpha^2H^3\mathrm{ch}_0^\beta\bigr)$ of \cite{BLMS,FP}. The
  expression in \cite[\S2.5]{KRZ} is $-\overline{Z(\alpha,\beta)}$.
\item \emph{Lattice.} On $K_{\mathrm{num}}(\AX)\supseteq A_2=
  \langle\lambda_1,\lambda_2\rangle$ we use the basis of \cite{BLMS}.
  In \cite{KRZ}, $V_1,V_2$ are any objects of $\AX$ whose Chern
  characters form a basis (subject to a nonvanishing condition); for comparison
  one can take the classes $3\lambda_2$ and $-3\lambda_1+15\lambda_2$.
\item \emph{Shifts.} We follow \cite{LPZ} for the objects $F_C$,
  $F'_C$. The objects of the same names in \cite{KRZ} are $F_C[1]$ and
  $F'_C[1]$.
\end{enumerate}

\acknowledgments

This research was conducted with extensive assistance from artificial intelligence. Large language
models of the Claude family (Anthropic), including Claude Opus~5.5, Claude Fable~5.2 and Claude
Sonnet~5.6, used through Claude Code, assisted with literature searches and with checking citations
against their sources; with developing arguments and drafting proofs; with writing the code for the
computer-assisted proofs and the numerical checks; with the Lean~4 formalization; with independent
reviews of the proofs, in sessions separate from those that produced them; and with drafting,
editing and typesetting the text. The author chose the problems and the direction of the work,
decided what the paper contains, and takes full responsibility for its content. The
computer-assisted steps can be reproduced from the ancillary files and the accompanying repository,
and the formalized statements are checked by Lean.
Pacific Northwest National
Laboratory (PNNL) is a multi-program national laboratory operated for
the U.S. Department of Energy (DOE) by Battelle Memorial Institute
under Contract No.  DE-AC05-76RL01830.

\bibliographystyle{JHEP}
\bibliography{refs}

\end{document}